\documentclass[11pt]{article}
\makeatletter
\def\input@path{{manuscript/}}
\makeatother
\usepackage{publication_style}
\RequirePackage{amsmath,amssymb,amsthm,mathtools}
\newtheorem{theorem}{Theorem}[section]
\newcolumntype{L}[1]{>{\raggedright\arraybackslash}p{#1}}
\graphicspath{{figures/}{../figures/}}

\newcommand{\R}{\mathbb{R}}
\newcommand{\one}{\mathbf{1}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\interior}{\operatorname{int}}
\newcommand{\dd}{\,\mathrm{d}}

\hypersetup{pdfauthor={Kerem Kat},pdftitle={Physical Chaos and Infinitely Many Attracting Cycles in Minimal Bimolecular Reaction Networks}}
\title{Physical Chaos and Infinitely Many Attracting Cycles in Minimal Bimolecular Reaction Networks}
\author{Kerem Kat\\[2pt]
 \small Independent Researcher\\
 \small\texttt{keremkat@gmail.com}\\
 \small\href{https://orcid.org/0009-0005-5871-5185}{ORCID iD 0009-0005-5871-5185}}
\date{}

\begin{document}
\maketitle

\begin{abstract}
Three species and four directed reactions are necessary and sufficient
for an autonomous mass-action system to have an ergodic physical measure
of compact support and positive entropy. These minima hold even when
each side of every reaction contains at most two molecules. At these
counts exactly two quadratic reactions are needed in the bimolecular
class. Conservation raises the minimum species count to four.

In network 27a of Banaji and Boros, infinitely many such physical
measures coexist with infinitely many attracting periodic orbits
at common rates. Their supports are pairwise disjoint. The rate set
has Hausdorff dimension at least $7/2$ and full packing dimension.
In the two essential parameters the bounds are $3/2$ and two.
Every prescribed pair of finite multiplicities occurs on a set
of positive rate volume.

We prove the dimension bounds for two-parameter surface families
unfolding a quadratic homoclinic tangency to a strongly dissipative
saddle whose Jacobian varies to first order along the tangency
curve. The periodic and chaotic measures can have any nonempty
compact metric space as their common set of weak limits, up to
homeomorphism. Their entropies can follow a prescribed continuous
profile in a positive interval even at fixed mean concentrations.

An analytical pulse construction gives hyperbolic returns conjugate
to full shifts in 27a and a six-term system. The latter answers the
$(6,3)$ and $(4,2)$ cases of Problems 5.5 and 5.6 of Plesa and
Sprott by counterexample and also exhibits infinite coexistence.
At explicit rational rates we prove time-one topological entropy
above $0.0028328521$ in 27a and $0.025426$ in CS6, where we
determine the basins of two nested attractors. Whether these particular rates
give physical chaos remains open.
\end{abstract}

\phantomsection
\addcontentsline{toc}{part}{I\texorpdfstring{\quad}{ }The question and the principal results}
\setcounter{part}{1}
\section{How small can a network with observable chaos be?}

A chaotic invariant set may be invisible to almost every initial
condition. Even an orbit attracted to a set containing a horseshoe
could spend almost all its time elsewhere in that set. How few
species and reactions can give a positive volume of initial
concentrations the same limiting statistics with positive entropy?

Three species and four reactions suffice. At the same rates,
infinitely many distinct chaotic statistics and infinitely many
attracting cycles can occur. Each has a basin of positive volume.
Initial concentrations determine which behavior one observes.

Theorems~\ref{main:min}--\ref{main:analytical} on
pages~\pageref{main:min}--\pageref{main:analytical} state the results.
Figure~\ref{fig:proof-map} gives the proof dependencies.
The detailed contents begin on page~\pageref{sec:contents}.

\clearpage
\subsection{Principal results}

We use ordinary autonomous mass action with positive rate constants and
nonnegative integer complexes. Each directed reaction counts once.
A \emph{quadratic reaction} consumes two molecules, counted with
multiplicity. A quadratic network bounds the size of each reactant
complex by two. A \emph{bimolecular} network imposes this bound on both
sides. All entropies of flows refer to the time-one map.

A flow-invariant probability $\pi$ is \emph{physical} if its
statistical basin
\[
 \left\{x:\frac1T\int_0^T\delta_{\phi_t x}\,dt
                 \ \longrightarrow\ \pi\ \text{weakly as }T\to\infty\right\}
\]
has positive Lebesgue volume. By \emph{physical chaos} we mean the
existence of an ergodic physical measure of compact support and
positive metric entropy. Our topological criterion is positive
entropy on a compact invariant set in the closed nonnegative orthant.
An attractor is a compact invariant set attracting a neighborhood.
It need not be transitive. In a conserved mass class we take
neighborhoods and volume relative to that class.

\begin{theorem}[Minimal physical chaos]\label{main:min}
Three species and four directed reactions are simultaneously minimal
for either entropy criterion. In the bimolecular class these counts
are sharp, and the minimum number of quadratic reactions at these
counts is two. Network 27a of Banaji and Boros attains all three minima:
\[
 X\xrightarrow{k_1}\varnothing,\qquad Y\xrightarrow{k_2}2Z,\qquad
 X+Z\xrightarrow{k_3}2X,\qquad 2Z\xrightarrow{k_4}2Y .
\]
At $(12/5,1,1,1/240)$ it has a zero-volume attractor of topological
entropy greater than $0.0028328521$. Physical chaos occurs on a set
of positive four-dimensional volume at other rates.
\end{theorem}

\begin{theorem}[Conservation]\label{main:conserve}
Under a positive linear conservation law the sharp counts for either
criterion are four species and four directed reactions. A network
with exactly two molecules on each side attains physical chaos
simultaneously on every positive total-mass class for a common set
of rates of positive volume. It also admits a trapping construction
with positive topological entropy on every such class. At the
conservative minimum with bimolecular complexes at least two
quadratic reactions are necessary and three suffice for positive
topological entropy.
\end{theorem}

A \emph{sink} below is a hyperbolic attracting periodic orbit.
Each physical measure counted in Theorems~\ref{main:finite}
and~\ref{main:infinite} is ergodic with compact support and
positive metric entropy.

\begin{theorem}[Finite coexistence]\label{main:finite}
For all integers $j,k\ge1$, a set of positive four-dimensional
rate volume in 27a gives at least $j$ physical measures and at least
$k$ sinks with pairwise disjoint supports. The set may depend
on $j,k$.
\end{theorem}

\begin{theorem}[Infinite coexistence]\label{main:infinite}
In every neighborhood of the 27a contact vector of
Theorem~\ref{thm:square-physical}, the rates giving infinitely
many physical measures and infinitely many sinks with pairwise
disjoint supports have Hausdorff dimension at least $7/2$ and
packing dimension four. Removing clock and concentration scalings
gives bounds $3/2$ and two in the essential parameters. These
conclusions hold on each side of the contact.
\end{theorem}

\clearpage
The dimension bounds in Theorem~\ref{main:infinite} persist with
a further requirement. The sink laws and chaotic physical measures
can have any prescribed nonempty compact metric space as their
common set of weak limits, up to homeomorphism. These limits
can agree on the mean concentrations of all species. More generally,
fix finitely many H\"older observables. At each successful parameter
there is a nondegenerate interval of positive entropies. On any
chosen compact metric space we can prescribe any continuous
function into that interval as the entropy of the limiting laws,
keeping all the chosen averages constant across the space.
Both approximating sequences have entropies tending to zero
(Theorem~\ref{thm:common-chaotic-limits}).

The bound $7/2$ is sharp among rate vectors admitting a sequence
of sinks with the regular quadratic returns specified in
Theorem~\ref{thm:periodic-sheet-bound}. The upper bound there
counts inverse branches without prescribing their itineraries.

For finite counts each of finitely many parameter intervals
allows a small perturbation of the graph on which selection takes
place. The admissible widths may shrink to zero as the counts
increase. Positive rate volume for infinite coexistence remains
open. Corollary~\ref{cor:other-dimensions} gives the corresponding
results for CS6 and the conservative system. In the latter the
same choice of rates works on every positive mass class.

\begin{theorem}[Global basins at explicit rates]\label{main:basin}
For CS6 at rates $(2,1,1/2,1)$ in the order of
\eqref{eq:reactions}, there are nested attractors
$\mathcal A_{\mathrm{in}}\subsetneq \mathcal A$ in $O=(0,\infty)^3$.
The outer attractor is nontransitive. Their time-one topological
entropies agree and exceed $0.025426$. Writing $E$ for the
positive equilibrium and $\Gamma_1,\Gamma_2$ for the two outer
periodic orbits, their basins in $O$ are
\[
 \operatorname{Basin}(\mathcal A)=O\setminus W^s(E),\qquad
 \operatorname{Basin}(\mathcal A_{\mathrm{in}})=
 O\setminus\bigl(W^s(E)\cup W^s(\Gamma_1)\cup W^s(\Gamma_2)\bigr).
\]
Both basins are open and have full volume in $O$.
\end{theorem}

Here $W^s$ denotes the set of points converging to the indicated
invariant set. Theorem~\ref{main:basin} describes where orbits
accumulate. Determining the distribution of time spent there is a
separate problem. For example, at the same CS6 rates there is
just one section cycle of period four and there are three of
period eight. All are saddles. A test for observable expansion
must account for arbitrarily long periods.

\begin{theorem}[Analytical realization]\label{main:analytical}
For each $m\ge2$, network 27a at rates $(2,1,1,q/4)$ for all
sufficiently small $q>0$ has a compact invariant set on which an
induced return is uniformly hyperbolic and conjugate to the full
two-sided shift on $m$ symbols.
A bimolecular four-species, four-reaction lift gives this coding on
every positive mass class at common rates.
With additional species and unrestricted molecularities, four
reactions at rational rates also suffice for a uniformly hyperbolic
attracting basic set of positive entropy relative to a
three-dimensional stoichiometric class.
\end{theorem}

\subsection{How to keep earlier attractors while selecting new ones}

At a homoclinic tangency an unstable curve of a saddle returns
tangent to its stable curve. The signed distance at the fold
measures how the tangency splits. In a suitable range of this
distance, a long stay near the saddle followed by the excursion
looks like a quadratic interval map with a strongly contracting
second coordinate. Selection of parameters for this return gives a
physical measure. A different choice can produce a sink.

To make both choices at common chemical rates we first use
two independent contacts (Figure~\ref{fig:contacts}). Holding
one statistical return in reserve gives a quantitative bound
on how far the graph of parameters may move as new cycles are
added (Figure~\ref{fig:graphs}).

For infinitely many measures there is no fixed final return
to reserve. Instead, at each step we vary two integer passage
lengths to fit the next selection interval inside the previous
one, keeping almost all its length. The resulting limit graph
must preserve the statistical estimates of \emph{every} earlier
step. We count how many such graphs can be kept apart
(Figure~\ref{fig:prefix}). This gives the extra half dimension
in Theorem~\ref{main:infinite}.

\begin{table}[htbp]
\centering\small
\caption{Two uses of the same reaction diagrams. The last column
locates the tangency. Statistical selection takes place nearby.
The full enclosures are in Theorems~\ref{thm:square-physical}
and~\ref{thm:cs6-statistics-tangency}.}
\label{tab:rates}
\begin{tabular}{@{}llll@{}}
\toprule
Network & Trapping rates & Contact slice & Contact $a_\dagger$\\
\midrule
27a & $(12/5,1,1,1/240)$ & $(a,1,1,1/(100a))$ & $\simeq 2.08461$\\
CS6 & $(2,1,1/2,1)$ & $(a,1,1/2,1)$ & $\simeq 1.99624$\\
\bottomrule
\end{tabular}
\end{table}

\subsection{Relation to prior work}

Willamowski and R\"ossler~\cite{WillamowskiRossler1980} gave a
three-species open mechanism with five reversible elementary steps,
hence ten directed reactions. Plesa and Sprott~\cite{PlesaSprott2026}
reported twenty three-species quadratic examples using numerical
Lyapunov exponents. Their smallest example, CS6, has four directed
reactions, three quadratic. Their examples with two quadratic
reactions use at least five reactions.

\paragraph{Which reactions are counted?}
We count directed mass-action reactions. Plesa and Sprott
\cite[Appendix A]{PlesaSprott2026} instead start with one reaction
for each collected coordinate monomial and allow equal-coefficient
fusion. In that construction network 27a requires five reactions,
as shown in Section~\ref{sec:square-horseshoe}. A different system
in Theorem~\ref{thm:27a-analytical-pulse} has six coordinate terms,
three quadratic, and four reactions after fusion, two quadratic.
Its transitive sensitive invariant set disproves the $(6,3)$
exclusion in Problem~5.5 and the $(4,2)$ exclusion in Problem~5.6.
One product has size three. The separate four-reaction exclusion
with products of size at most two remains open under fusion.

For chaos defined by positive entropy on a compact invariant set,
we prove the exclusion for at most three reactions under either
count. The lower bound of two quadratic reactions applies at the
bimolecular minimum. The unrestricted one-quadratic question
allows more reactions and larger products.

The lower bounds have a different origin. Independent reaction
vectors admit a monotone linear functional
\cite{Banaji2017,BanajiBorosHofbauer2024}. At the minimum a
positive dependence is necessary even when the invariant set meets
the boundary. The argument in Section~\ref{sec:lower} recovers that
dependence by restricting to reactions that admit a nonnegative circulation.
Appendix~\ref{app:single-mixed} then uses the product bound to
exclude the remaining one-quadratic configurations.

\paragraph{From a tangency to simultaneous statistics.}
The bifurcation theory of sinks near tangencies goes back to
Newhouse and Robinson \cite{Newhouse1979,Robinson1983}.
Palis and Takens \cite{PalisTakens1993} develop the passage from
a quadratic tangency to a nearly one-dimensional return.
For the H\'enon family, see Benedicks and Carleson
\cite{BenedicksCarleson1991} on the dynamics, Benedicks and Young
\cite{BenedicksYoung1993} on invariant measures, and Benedicks and
Viana \cite{BenedicksViana2001} on their basins.
Mora and Viana \cite[Theorem A]{MoraViana1993} obtain strange
attractors on a positive-measure set in generic unfoldings.
Colli \cite[Theorem A]{Colli1998} obtains infinitely many
coexisting H\'enon-like strange attractors on a dense subset of
an open set of maps. Here we seek infinitely many positive-entropy
physical measures and infinitely many sinks at the same parameters
of a specified family, and estimate the dimension of those
parameters.

Wang and Young~\cite[p.~353]{WangYoung2008} obtain
Sinai--Ruelle--Bowen (SRB) measures for a positive length of
parameters under their rank-one hypotheses. For strongly dissipative
H\'enon-like families, the estimates of Berger and De Simoi
\cite[Proposition~1.4 and its proof]{BergerDeSimoi2016}
give lower bounds approaching $1/2$ for the Hausdorff dimension of
parameters with infinitely many periodic sinks as the determinant
tends to zero. These estimates alone allow the two sets of
parameters to be disjoint.

We apply the Wang--Young parameter count on every statistical
interval of a limiting graph. The losses in relative length
are summable over all stages.
We use Berger and De Simoi in the analysis of single contacts.
The dimension bound for \emph{coexistence} comes from a
separation estimate within the construction in
Section~\ref{sec:dimension}. It counts only branches that retain
both behaviors.

\subsection{How the proofs fit together}
\label{sec:guide}

\begin{figure}[htbp]
\centering
\includegraphics[width=.94\linewidth]{proof_map.png}
\caption{Dependencies of Theorems~\ref{main:min}--\ref{main:analytical}.
The arrows summarize deductions in the proofs. The middle groups distinguish parameter selection
from bounds at specified rates. The trapping calculation for 27a also supplies
the starting point for the conservative perturbation.}
\label{fig:proof-map}
\end{figure}

\paragraph{Chemical complexity.}
Section~\ref{sec:lower} gives the rank and reaction bounds.
Appendix~\ref{app:single-mixed} excludes a single quadratic reaction
at the bimolecular minimum, and Theorem~\ref{thm:conservative-two-sources}
does so under conservation. For the matching examples see
Theorems~\ref{thm:bimolecular-minimum} and~\ref{thm:conservative-bimolecular}
for trapping, and Theorem~\ref{thm:square-physical} and
Corollary~\ref{cor:rate-mass} for physical measures.

\paragraph{Coexistence.}
Proposition~\ref{prop:unfolded-physical} gives the local statistical
mechanism. With two independent contacts, Corollary~\ref{cor:entropy-separation}
controls entropy ratios and rate volume. For arbitrary counts,
Theorem~\ref{thm:surface-curve} quantifies the allowed graph perturbation
and Lemma~\ref{lem:statistical-packing} supplies the intervals for
repeated selection. Theorem~\ref{thm:surface-infinite-dimension}
proves the surface result and Corollary~\ref{thm:27-infinite-dimension}
gives \cref{main:finite,main:infinite}. Theorem~\ref{thm:common-chaotic-limits}
identifies the common limits. Corollary~\ref{cor:fused-pulse-coexistence}
gives a purely analytical application.

\paragraph{Explicit dynamics and general realization.}
For \cref{main:basin} see Section~\ref{sec:cs6-model} and
Part~\ref{part:global}, especially Theorem~\ref{thm:cs6-full-basin}
and Corollaries~\ref{cor:cs6-entropy-location} and~\ref{cor:cs6-inner-basin}.
For \cref{main:analytical} see Theorem~\ref{thm:27a-analytical-pulse},
Corollary~\ref{cor:pulse-mass} and Theorem~\ref{thm:four-reaction-plykin}.

\paragraph{Restrictions on reaction networks.}
The following three results are independent of the parameter selection argument.

\begin{center}
\small
\begin{tabular}{@{}L{.49\linewidth}L{.44\linewidth}@{}}
\toprule
Question & Result \\
\midrule
Which six-term systems with two quadratic terms remain possible?
& Theorem~\ref{thm:six-two-forms} gives two forms. \\[3pt]
Which two quadratic sources can occur under conservation?
& Corollary~\ref{cor:conservative-lists} gives five pairs. \\[3pt]
Can a rational change remove the large product of the fused pulse?
& Theorem~\ref{thm:fused-pulse-rational-transport} excludes this direction of transport. \\[3pt]
\bottomrule
\end{tabular}
\end{center}

\subsection{Notation and verification}

\begingroup
\renewcommand{\arraystretch}{1.24}
\noindent
\begin{tabular}{@{}L{.23\linewidth}L{.52\linewidth}L{.19\linewidth}@{}}
\toprule
Symbol & Meaning & First detailed use\\
\midrule
$\Gamma,\ r$ & Stoichiometric matrix and its rank & \S\ref{sec:lower}\\
$k_i,\ M$ & Ordered reaction rates and conserved total mass & \S\S\ref{sec:square-horseshoe}--\ref{sec:conservation}\\
$P,\ P^j$ & Oriented first return on the specified section and its $j$th iterate & \S\ref{sec:square-horseshoe}\\
$H,\ J$ in 27a & Logarithmic depth $-\log x$ and the transverse height interval & \S\ref{sec:square-horseshoe}\\
$a,b,c,d$ in CS6 & Four chemical rates, with normalized parameters $\alpha=b/c,\ \beta=a/c$ & \S\ref{sec:cs6-model}\\
$\lambda,\sigma$ & Stable and unstable saddle multipliers & \S\ref{sec:physical-minimum}\\
$a_\dagger$ & First rate at the contact of the network under discussion & \S\ref{sec:contacts}\\
$\mu_1,\mu_2$ & Signed critical values for the independent contacts & \S\ref{sec:double-physical}\\
$s=h(t)$ & Sink selection graph over a statistical parameter interval & \S\ref{sec:fat-graph}\\
$D,N_i,\chi_\pm$ & Alphabet size, word length at depth $i$ and bounds on contraction exponents & \S\ref{sec:orbit-tree}\\
$O,E,W^s$ & Positive orthant, equilibrium and stable set & \S\ref{sec:positive-basin}\\
$\mathcal A,\mathcal A_{\rm in}$ & Outer and inner CS6 flow attractors & \S\S\ref{sec:chaotic-attractor} and \ref{sec:cs6-inner}\\
\bottomrule
\end{tabular}
\endgroup

\paragraph{What the computations establish.}
For the statistical results the interval calculations verify local
return maps, manifold contacts, their curvature and their
variation with rate. The choice of parameters on successive graphs,
the statistical conclusion for the flow and the dimension estimate
are analytical. For the explicit rates, the interval calculations
instead verify crossings, trapping and basin estimates on entire
sets. The proof of the lower bound on quadratic reactions also uses
a finite classification over integer source and product assignments.

Appendix~\ref{app:artifacts} identifies the data and programs for each
step. It distinguishes checking a stored certificate from recomputing
the underlying flow enclosures. The plots of individual CS6 orbits
illustrate the original search only.

\paragraph{Conventions for local notation.}
All return coordinates refer to the current network and section.
In Section~\ref{sec:dimension}, $D$ counts symbols, $L$ is the log
expansion of the secondary saddle, $E$ bounds normalized passage
costs, $B$ sets the incoming height and $K_\omega$ gives a terminal
stable coordinate. Earlier $K$ denotes a trapping rectangle and
$R$ the ratio of saddle exponents. The function $R_b$ in the
dimension proof measures signed separation from a target graph.
In the CS6 basin analysis $E$ denotes the equilibrium.
A time change preserves the ordering of section crossings but can
alter entropy per unit time. We specify the clock at each transfer.

\clearpage
\begingroup
\phantomsection\label{sec:contents}
\small
\setcounter{tocdepth}{2}
\tableofcontents
\endgroup

\clearpage
\part{Chemical complexity and minimal networks}
\section{Lower bounds from recurrence}
\label{sec:lower}

A nonstationary recurrent orbit must return arbitrarily close to
its starting point. When the reaction vectors are independent a
linear functional increases along every such orbit, ruling out
recurrence. The next step is to see why positive entropy requires
three independent directions even on the boundary of the orthant.

\begin{samepage}
\begin{theorem}[One-extra-reaction principle]\label{thm:extra}
Consider an autonomous mass-action system
\begin{equation}\label{eq:mas}
  \dot x=\Gamma v(x),\qquad x\in\R_{\ge0}^{n},
\end{equation}
with $m$ directed reactions and stoichiometric rank
$r=\rank\Gamma$. If the flow of \eqref{eq:mas} has a nonstationary recurrent
point, then
\[
  m\ge r+1.
\]
\end{theorem}
\end{samepage}

\begin{proof}
Write the $j$th rate as $v_j(x)=k_jx^{\alpha_j}\ge0$. Since $r\le m$, it
suffices to rule out $m=r$. Then $\Gamma:\R^m\to\R^n$ has full column rank, so
$\Gamma^\top:\R^n\to\R^m$ is onto; choose $\ell\in\R^n$ with
$\Gamma^\top\ell=\one_m$. For the linear function $L(x)=\ell^\top x$,
\begin{equation}\label{eq:lyap}
  \dot L(x)=\ell^\top\Gamma v(x)=\one_m^\top v(x)
  =\sum_{j=1}^m v_j(x)\ge0.
\end{equation}
Because $\Gamma$ is injective, $\Gamma v(x)=0$ if and only if $v(x)=0$, so
\eqref{eq:lyap} is strict at every non-equilibrium point of $\R^n_{\ge0}$.

Let $x_0$ be nonstationary and recurrent. There is $t_0>0$ for which
$L(\phi_{t_0}(x_0))>L(x_0)$. Recurrence supplies times $t_k\to\infty$ with
$\phi_{t_k}(x_0)\to x_0$. For all sufficiently large $k$, monotonicity gives
$L(\phi_{t_k}(x_0))\ge L(\phi_{t_0}(x_0))>L(x_0)$, whereas continuity and
recurrence give $L(\phi_{t_k}(x_0))\to L(x_0)$, a contradiction.
\end{proof}

Theorem~\ref{thm:extra} is a recurrence formulation of the dynamic-triviality
obstruction: \emph{recurrence requires a reaction-space circulation}. The
underlying linear Lyapunov function is standard. Banaji~\cite[\S3.3]{Banaji2017}
states the criterion in the form used here: a network is dynamically trivial
exactly when some linear scalar function increases along every positive orbit
for every positive kinetics, equivalently when $\im\Gamma^\top$ contains a
nonzero nonnegative vector. Banaji, Boros and
Hofbauer~\cite[\S\S2.3--2.4]{BanajiBorosHofbauer2024} record that a network with
linearly independent reaction vectors is dynamically trivial, admits no
positive limit set, and forbids periodic orbits on every locally invariant
face; minimal-Hopf work shows that at least three species and four irreversible
reactions are required for Hopf bifurcation in bimolecular mass-action
networks, and classifies the three-species four-reaction bimolecular networks
that admit it~\cite{BanajiBoros2023}. That classification does not reach CS6:
two of its reactions have three-molecule product complexes, so CS6 is not
bimolecular in the sense of \cite{BanajiBoros2023}, where both the reactant and
the product complex of every reaction must be at most bimolecular. Two things
are added here. First, the
recurrence formulation and the strictness of \eqref{eq:lyap} on all of
$\R^n_{\ge0}$ dispose of the closed orthant in one step, with no reduction to
invariant faces. Second, it upgrades to a statement about entropy, which is
what a claim about chaotic sets actually needs.

\begin{corollary}[Zero entropy at rank saturation]\label{cor:entropy}
If $m=r$, then every compact invariant set $K\subset\R^n_{\ge0}$ of
\eqref{eq:mas} satisfies $h_{\mathrm{top}}(\phi|_K)=0$.
\end{corollary}

\begin{proof}
Let $\mu$ be a $\phi_1$-invariant Borel probability measure on $K$. By the
Poincar\'e recurrence theorem, $\mu$-almost every point is recurrent for
$\phi_1$, hence recurrent for the flow; by the proof of
Theorem~\ref{thm:extra} every such point is an equilibrium. So $\mu$ is carried
by the fixed-point set of $\phi_1$ and $h_\mu(\phi_1)=0$. The variational
principle~\cite[Thm.~8.6]{Walters1982} gives
$h_{\mathrm{top}}(\phi_1|_K)=\sup_\mu h_\mu(\phi_1)=0$, and
$h_{\mathrm{top}}(\phi|_K)=h_{\mathrm{top}}(\phi_1|_K)$.
\end{proof}

\begin{lemma}[Zero entropy in stoichiometric dimension at most two]
\label{lem:planar-entropy}
If $r\le2$, every compact invariant set $K\subset\R^n_{\ge0}$ has
$h_{\mathrm{top}}(\phi_1|_K)=0$, even if $K$ meets several stoichiometric
classes.
\end{lemma}

\begin{proof}
Let $\mu$ be an ergodic $\phi_1$-invariant probability measure on $K$.
Choose a point $x$ which is both recurrent and generic for $\mu$: its
empirical measures $N^{-1}\sum_{j=0}^{N-1}\delta_{\phi_j(x)}$ converge weakly
to $\mu$. Such points have full measure, by recurrence and the ergodic theorem
applied to a countable dense subset of $C(K)$.

The entire orbit of $x$ lies in the affine space $x+\im\Gamma$.
The polynomial vector field restricts smoothly to this space, including a
neighborhood of its intersection with the boundary of the orthant. In
dimension one a recurrent point is stationary. In dimension two, multiply the
restricted vector field by a smooth cutoff of compact support on the
plane, equal to one near $K\cap(x+\im\Gamma)$. The resulting complete
flow agrees with the original orbit of $x$. Identify the plane with
the sphere minus one point. By the recurrence assertion of the
Poincar\'e--Bendixson theorem \cite[Thm.~1.5.23, p.~66]{FisherHasselblatt2019},
a recurrent point that is not fixed is periodic. This assertion requires
no finiteness assumption on the equilibria.

Thus $x$ lies on an equilibrium or a periodic flow orbit $C$. Since $C$ is
compact, genericity gives $\mu(C)=1$. On $C$, the time-one map is the identity
or is conjugate, using time along the orbit, to a circle rotation. Its entropy
is zero. Every ergodic invariant measure on $K$ consequently has zero
entropy, and ergodic decomposition and the variational principle give the
claim. The choice of a single generic orbit is why no assumption that $K$
lies in one class is needed.
\end{proof}

\begin{proposition}[Cyclic-support entropy obstruction]
\label{prop:cyclic-support}
For the mass-action system \eqref{eq:mas}, set
\[
 I=\{j:\text{some }a\in\ker\Gamma\cap\R_{\ge0}^{m}
                     \text{ has }a_j>0\},\qquad
 r_I=\rank\Gamma_I,\quad m_I=|I|.
\]
Every recurrent orbit has $v_j=0$ for $j\notin I$ and lies in an
affine translate of $\im\Gamma_I$. Nonstationary recurrence requires
$r_I\ge1$ and $m_I\ge r_I+1$. If $r_I\le2$, every compact invariant
set has zero time-one entropy. Thus positive entropy requires
$r_I\ge3$ and $m\ge m_I\ge r_I+1\ge4$.
\end{proposition}

\begin{proof}
Write $\gamma_j$ for the columns of $\Gamma$ and
$C=\{\Gamma a:a\ge0\}$ for their closed polyhedral cone.
If $j\notin I$, then $-\gamma_j\notin C$: membership would supply
a nonnegative circulation positive at $j$.
Separation gives $\ell_j$ with
$\ell_j^\top\gamma_k\ge0$ for every $k$ and
$\ell_j^\top\gamma_j>0$. Such a functional vanishes on every
$\gamma_k$ with $k\in I$, by pairing with a circulation positive at $k$.
Sum and scale these finitely many functionals to obtain $\ell$ with
\[
 (\Gamma^\top\ell)_j=0\quad(j\in I),\qquad
 (\Gamma^\top\ell)_j\ge1\quad(j\notin I).
\]
When $I$ contains every index take $\ell=0$.
The linear function $L=\ell^\top x$ is nondecreasing and
$\dot L\ge\sum_{j\notin I}v_j$.
Recurrence and the argument of Theorem~\ref{thm:extra} force $L$
to be constant on a recurrent orbit. All rates outside $I$ vanish
there, so the orbit solves the polynomial field $\Gamma_Iv_I$
and is confined to an affine translate of $\im\Gamma_I$.
A nonstationary such orbit requires $r_I\ge1$.
Summing one circulation witness for each member of nonempty $I$
gives a strictly positive kernel vector of $\Gamma_I$; hence
$m_I-r_I\ge1$.

For entropy choose a recurrent generic point for an ergodic
time-one invariant probability measure on a compact invariant set,
as in Lemma~\ref{lem:planar-entropy}. Its orbit solves the reduced
polynomial field on its affine space, including at orthant boundary
points. If $r_I\le2$, the same planar recurrence argument makes
that orbit stationary or periodic. Genericity puts the measure on
that compact orbit, where the time-one map has zero entropy.
Ergodic decomposition and the variational principle finish the proof.
\end{proof}

\begin{corollary}[Four-reaction lower bound]\label{cor:four}
If a mass-action flow has positive topological entropy on some compact
invariant set, then it has at least four directed reactions. In particular,
this holds for every mass-action flow containing a Smale horseshoe.
If it has exactly four reactions, then $\rank\Gamma=3$,
$\ker\Gamma$ is generated by a strictly positive vector, and every
proper subset of its reaction vectors is linearly independent.
\end{corollary}

\begin{proof}
Lemma~\ref{lem:planar-entropy} forces $r\ge3$, and
Corollary~\ref{cor:entropy} excludes $m=r$. Since $m\ge r$, one obtains
$m\ge r+1\ge4$. A Smale horseshoe suspends to a compact invariant set with
positive flow entropy, so it is included.
For $m=4$, Proposition~\ref{prop:cyclic-support} gives
$3\le r_I\le m_I-1\le3$. Thus $I$ contains all four indices and
$\rank\Gamma=3$. The kernel has dimension one and contains a
strictly positive vector $a$. A dependent proper subset would
give a nonzero kernel vector with a zero coordinate, impossible
for a multiple of $a$.
\end{proof}

The last conclusion says that the four reaction vectors form a
positive circuit. Positive dependence and the one-dimensional kernel
at this reaction count are standard structural objects
\cite[\S3]{BanajiBoros2023}; here their necessity follows from positive
entropy even on the closed orthant. This condition is not sufficient
for chaos and does not require every reaction rate to be positive
at every boundary point.

\begin{remark}
This settles the $c\le3$ clause of Problem~5.6 in \cite{PlesaSprott2026}
for chaos defined by positive entropy on a compact invariant set.
Plesa and Sprott detect chaos numerically and do not fix a formal definition of
``chaotic set,'' so this specification matters. Corollary~\ref{cor:four}
includes every stoichiometric rank and the closed orthant. Recurrence alone is
not a definition of chaos: lower-rank systems may have periodic orbits.
The next section treats the two four-reaction restrictions.
\end{remark}

\section{Sharp bimolecular counts by a two-step return}
\label{sec:square-horseshoe}

\begin{theorem}[Four reactions with two quadratic reactants]
\label{thm:square-trapping}
Use ordinary mass action, with the displayed rate multiplying the
reactant monomial, including for a repeated species. The network
\[
 X\xrightarrow{12/5}\varnothing,\qquad
 Y\xrightarrow{1}2Z,\qquad
 X+Z\xrightarrow{1}2X,\qquad
 2Z\xrightarrow{1/240}2Y
\]
has a compact attractor of zero volume in the strictly positive
orthant with time-one entropy greater than $0.0028328521$.
On a compact invariant subset of its section the second iterate
of the upward return has the full two-sided binary shift as a factor.
These conclusions persist on an open neighborhood of the four rates.
\end{theorem}

In concentrations $(X,Y,Z)$ the velocities are
\[
 (-12X/5+XZ,\ -Y+Z^2/120,\ 2Y-XZ-Z^2/120).
\]
Divide coordinates by the equilibrium $(1/50,6/125,12/5)$ to get
$(x,y,z)$, leaving time unchanged. The sources and products here are those of network 27a in
\cite[Appendix B]{BanajiBoros2023}, with their $(X,Y,Z)$ equal to
our $(Z,X,Y)$. The logarithm of the first
coordinate resolves excursions very close to the face $x=0$.
We first prove a uniform estimate on the other section coordinate.

\begin{proposition}[Return height after a deep excursion]
\label{prop:square-return-height}
In physical time let $a=12/5$, $b=1$, $c=1/50$, so that
\[
 x'=ax(z-1),\qquad y'=z^2-y,\qquad z'=(2y-xz-z^2)/50 .
\]
On the upward section $z=1$ write $H=-\log x$ and
$J=[.964715,.964717]$. Suppose a positive trajectory with $y\in J$
initially has exactly one intervening contact, a transverse downward
crossing, before its next transverse upward return. If $H>32$ at
return, then $y\in\operatorname{int}J$ there.
\end{proposition}
\begin{proof}
Above $z=1$ we have $y\ge.964715$, so at the downward crossing
$x\ge2y-1\ge.92943$. Thereafter $x$ decreases to below $e^{-32}$.
Suppose $z\ge.7$ from $x=.01$ until return. Then $W=z+.04y$
satisfies $W'=.02z(z-x)\ge.00966$. Its increase is at most $.34$,
since $y'\le1-y$ bounds the increase of $y$ by one. Thus
$\Delta H\le.72(.34/.00966)<26$, contradicting
$\Delta H>32-\log100>26$.

Set time zero at the last $z=.7$ before return and denote the
remaining flight time by $T$. Then $x(0)\le.01$. If $z'(0)>0$,
take the component of $z<.7$ ending there. From its interior minimum
up to time zero, $v=z'$ satisfies $v\le B=.407-.55z$. Indeed
\[
 v'=.02z[z+x(1.4-2.4z)]-[1+.02(x+2z)]v,
\]
and on $[0,.7]$ we have $.45B>.02z^2$ and $B>z(1.4-2.4z)$,
so $v'+.55v<0$ at contact. The same terminal bound is immediate if $v(0)=0$.
Thus $y(0)\le.795+.35x(0)<1$.
In particular $W(0)<.74$.
Now $W'\le W^2/50$, so $T\ge50(1/.74-1)>17$.
Also $x(t)\le\exp(-32+.72(T-t))$.

Define $Y(z)=\sum_{n=2}^{12}a_n z^n$ by $a_2=1$ and
\[
 a_n=-\frac1{50}\sum_{i=2}^{n-1} i a_i
       (2a_{n+1-i}-\mathbf1_{\{n+1-i=2\}}),\qquad 3\le n\le12 .
\]
For $E=Y-z^2+Y'(2Y-z^2)/50$, finite rational sums give
\[
 .96471621<Y(1)<.96471622,\quad
 \sum_{n=3}^{12}n|a_n|<.151,\quad
 \sum_{m=13}^{23}|[z^m]E|<1.8\cdot10^{-7}.
\]
The lower coefficients of $E$ vanish by construction, and
$0<Y'<2.151$, $0<Y<1$ on $[.7,1]$. Thus $d=y-Y(z)$ obeys
\[\begin{gathered}
 d'=-(1+.04Y')d-E+.02xzY',\\
 |d(T)|\le e^{-17}+1.8\cdot10^{-7}
       +.02(2.151)e^{-32}/.28<2.3\cdot10^{-7}.
\end{gathered}\]
Indeed $|d(0)|<1$, and the integral of the last forcing term
uses $\int_0^T e^{-(1-.72)(T-t)}\,\dd t<1/.28$.
This gives the strict inclusion.
\end{proof}

\begin{lemma}[First return enclosures]\label{lem:square-tubes}
Write $P$ for the next upward crossing and $\tau$ for its time.
On each closed rectangle below the vertical interval is $J$.
Every initial point has a transverse downward crossing followed
by a transverse upward crossing, with no other intervening contact.
Everywhere $60<\tau<200$, $37<H\circ P<190$.
The two rightmost columns bound $H\circ P$ on entire vertical faces.
\[
\begin{array}{c|c|cc}
 &H&\text{left face}&\text{right face}\\\hline
 A &[115,142] &(129,130)&(79,80)\\
 B &[147,184] &(72,73)&(38,39)\\
 C &[82,126]  &(187,188)&(107,108)\\
 D &[39,70]   &(110,111)&(187,188)
\end{array}
\]
\end{lemma}
\begin{proof}[Computer-assisted proof]
With $u=z-1$ integrate in $(H,y,u)$, using
\[
 H'=-12u/5,\quad y'=(1+u)^2-y,\quad
 50u'=2y-(1+u)(1+u+\exp(-H)).
\]
Cover $[39,70]\cup[82,142]\cup[147,184]$ by closed columns of
width $1/16$, and repeat separately at each of the eight endpoints
in the table. Every run includes the entire height $J$ and starts at
$u=0$. The producer \path{code/square_horseshoe.cpp} uses the native
directed interval backend of CAPD~\cite{KapelaEtAl2021}, an order 18 \texttt{IOdeSolver}
and a \texttt{C0HOTripletonSet}. We rely on CAPD for the inclusion
of each full step in \texttt{getLastEnclosure()} and of the endpoint
in the propagated set.

There are three consecutive groups of steps. End each group at
the first endpoint with $u$ strictly positive, negative, positive,
respectively, throughout the endpoint enclosure. Whenever the full
step enclosure meets $u=0$, require $2y-1-\exp(-H)$ to have strict
sign $+,-,+$, respectively, over the enclosing box.
Every zero in a group thus has the prescribed crossing orientation.
The initial zero accounts for the first group. Each subsequent group
has precisely one crossing per trajectory by opposite endpoint
signs and the impossibility of consecutive zeros in the same direction.
The strict end tests separate the groups even for crossings at step
joins. Hull all possible contact steps in the last group in both
$H$ and time. This gives bounds for the first return without locating
the event by interpolation.

The transcript \path{data/square_horseshoe.json} records each input
interval in units of $2^{-10}$, the step count and outward rounded
$H$ and time intervals in units of $2^{-12}$.
The exact audit \path{code/check_square_horseshoe.py} checks the
partition, face and flight inequalities, dependencies and rational
estimates of Proposition~\ref{prop:square-return-height}. The target
\texttt{square-replay} recompiles and reintegrates every
column and face. The frozen audit alone assumes the integration results.

A second implementation, \path{code/square_crosscheck.cpp}, uses
$\lambda=\log x$, $V=2y-1$, $z$ and the clock $t=50s$. Its
derivatives with respect to $s$ are
\[
  120(z-1),\qquad 50(2z^2-V-1),\qquad 1+V-z^2-z\exp(\lambda).
\]
It verifies the same inequalities on columns of width $1/32$
and on the eight faces using order 22 and \texttt{C0HORect2Set}.
This calculation shares the CAPD library but reads no return bounds
from the transcript.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:square-trapping}, coding and entropy]
The section maps and flight times are continuous by transversality
and absence of earlier contacts. The positive orthant is preserved
by the equations, with strict positivity by scalar comparison on
finite solution segments. Proposition~\ref{prop:square-return-height}
puts every image height strictly inside $J$. The face inequalities give
\[
 A\longrightarrow C,\quad B\longrightarrow D,\qquad
 C\longrightarrow A,B,\quad D\longrightarrow A,B .
\]
An arrow means that every path in the source joining its vertical
sides has a subpath mapped across the target inside it. Indeed the
image endpoints straddle the full target interval. Take a first hit
of the far side and the last hit of the near side preceding it,
reversing orientation when necessary. The height bound keeps the
whole intervening image in the target.

Prescribe a bi-infinite word in $A,B$ at even times. At the next odd
time use $C$ after $A$ and $D$ after $B$. Each finite block is realized
by repeated subpath selection starting with a horizontal segment.
Compactness of the product of the closed rectangles and closedness
of the transition equations give an entire orbit for the word.
Take $\Lambda$ to consist of all time-zero points of all such orbits.
It is compact by projection of the compact space of words and orbits,
and $P^2\Lambda=\Lambda$. The first return is injective since its
predecessor must be the immediately preceding upward crossing.
Thus on $L=\Lambda\cup P\Lambda$ the map $P$ is a homeomorphism.
Even labels are unique and vary continuously because $A,B$ are
disjoint closed sets. This proves the claimed factor for $P^2$
on $\Lambda$. No separation of $A$ from $C$ is required.

The suspension over $L$ with roof $\tau$ embeds by following the
flow, since consecutive returns have no intermediate upward section
point. Its image is compact and invariant. We prove the stronger
entropy estimate below using more of the trapping rectangle.
Finally, in the same fixed coordinates, continuous dependence and
transverse first returns on the compact source union preserve the
itinerary and all strict face, height and time inequalities for
sufficiently small changes of the four rates. The path argument
applies anew. No explicit radius or hyperbolicity is assumed.
\end{proof}

\subsection{An attracting set at the bimolecular minimum}
\label{sec:square-trapping}
\begin{proof}[Completion of the proof of Theorem~\ref{thm:square-trapping}]
In the same equilibrium units and upward section,
$H=-\log x$, $z=1$ and $J=[.964715,.964717]$. Put
\[
 K=[33,193]\times J .
\]
On all of $K$ the first upward return $P$ has just one intervening
contact, transverse downwards. Both crossings are transverse and
\[
 104<\tau<200,\qquad 33.30<H\circ P<190.58 .
\]
For the original columns use the recorded time and image enclosures
with these stricter tests. The four missing intervals in $H$ are
\[
 [33,39],\qquad [70,82],\qquad [142,147],\qquad [184,193].
\]
The same CAPD integration and crossing tests on closed columns of
width $1/16$ give the displayed bounds there.
The verifier \path{code/check_square_trap.py} changes only the
input and output range guards in the original producer, retaining
the full height interval, the order 18 solver and the time tests.
It authenticates the parent record, joins the 512 additional
columns in \path{data/square_trap.json} to the original 2048
columns and checks the entire partition and strict bounds in integer
arithmetic. The frozen audit assumes the CAPD enclosures.
The target \texttt{square-replay} repeats the integrations.

\begin{figure}[tbp]
\centering
\includegraphics[width=\linewidth]{square_return.png}
\caption[Return enclosures and tangent growth in network 27a]{Network 27a at $(12/5,1,1,1/240)$. The blue rectangles
enclose the first upward return for the whole height interval $J$
in equilibrium units. They use the two CAPD transcripts above.
Ochre dots mark midpoints of the eight face enclosures in
Lemma~\ref{lem:square-tubes}. The projection hides the height
coordinate. The tangent estimates at right are floating-point
samples from \texttt{data/square\_statistics.json}, described in
Section~\ref{sec:conclusions}. They do not certify physical chaos.}
\label{fig:square-return}
\end{figure}

Proposition~\ref{prop:square-return-height} now applies everywhere
since $H\circ P>32$. Hence $P(K)\subset\operatorname{int}K$.
It is a smooth embedding by transversality and uniqueness of the
preceding crossing. The intersection $B=\bigcap_{j\ge0}P^j K$
is invariant and attracts $K$ by nested compactness.
The whole coded section set together with its odd visits lies in
$B$, since every bi-infinite coded trajectory stays in $K$.
The suspension of $B$ embeds in the flow.

\paragraph{A labelled graph with two time allowances.}
The short and long flights have different costs. We keep the
two labels separate when passing from return entropy to elapsed
time. For this calculation alone use $x$ for the integer-scaled
horizontal coordinate.

Use the 2560 positive-width rows of \path{data/square_horseshoe.json}
and \path{data/square_trap.json}, sorted by input. Write
$x=4096H$, $d_i=135168+256i$, $I_i=[d_i,d_{i+1}]$ for
$0\le i<2560$. Row $(a,b,n,l_i,u_i,s_i,t_i)$ gives
$I_i=[4a,4b]$, $x\circ P\in[l_i,u_i]$ and $4096\tau\le t_i$.

Fix $m=693$. Label the two sides of an interior cut of
$I_m$ by left and right. First allow the whole column $I_m$
on either side, then separate the labels by a gap.
Start with $[d_0,d_{2560}]$. At state $[v,w]$ intersect the index
set $\{i:I_i\cap[v,w]\ne\varnothing\}$ with $i\le m$ for the
left letter, $i\ge m$ for the right. For each nonempty result $S$
form the successor
\[
 [v',w']=[\min_{i\in S}u_i,\ \max_{i\in S}l_i].
\]
Drop it if $v'\ge w'$. Append unseen intervals until closure.
Call the adjacency matrix $M_m(X,Y)$ with edge weights $X,Y$
respectively, adding weights for parallel edges.
The endpoints belong to finite lists, so this procedure terminates.
There are 85 states, 23 on cycles. The two
restrictions can end at $d_m+80$ and start at $d_m+176$.
Indeed, replacing every noninitial state $[v,w]$ by
$[v+1/2,w-1/2]$ and intersecting it with these actual half
intervals before forming $S$ gives the same successors, with
the same inward displacement on output. The check compares
only the lists of successor indices in breadth-first order,
left before right. The displacement leaves strict crossings.
A path spanning the restricted interval meets both witness
columns, so its image has a subpath spanning the successor in
one direction or the other. Iteration and compactness realize
every bi-infinite graph path in $B$. The labels are separated,
and a label word together with its initial state determines the
path. Hence the label factor has the graph's entropy, also
for every invariant path law since the block entropy loss is
at most $\log 85$. Invariant label laws lift to $B$ by compactness
and averaging on the closed set of realizations.

Put $C=1312565/8192$, $A=1123391/8192$. Write $i\to j$ if
$I_j\cap[l_i,u_i]\ne\varnothing$. With $a_i=A$ for $i\le693$
and $a_i=C$ otherwise, set $V^0=0$ and iterate
\[
 V_i^{k+1}=\max\{V_i^k,\ 2t_i-8192a_i+\max_{i\to j} V_j^k\}.
\]
The integer check gives $V^{19}=V^{18}$. For $V=V^{18}$,
$\tau+(V_j-V_i)/8192$ is thus at most the allowance of the
current letter. The split column satisfies both inequalities.
Choose either incident column measurably at grid faces. The
potential difference integrates to zero. The same transition
list bounds nearby maps since all omitted pairs have a positive
gap. An arbitrarily small increase of both allowances suffices
for nearby flight times.

Let $M=M_{693}$. The graph gives the section bound
$\log\rho(M(1,1))$, and the flow bound is the unique positive
$h_*$ with
\[
 \rho(M(e^{-h_* A},e^{-h_* C}))=1.
\]
Indeed on a maximizing irreducible component use the Markov law
with edge probabilities $e^{-h_* a}r_j/r_i$ for a right Perron
vector $r$ and edge allowance $a$. Taking logarithms and
averaging gives entropy $h_*$ times mean allowance. The invariant
lift, the mean time estimate and the suspension formula
\cite[Theorem~4.1.4]{FisherHasselblatt2019} give the claimed bound.

The test \path{code/test_square_crossings.py} carries out the
graph, potential and determinant checks in exact arithmetic.
Here are the finite data for the spectral estimate. With
$D(X,Y)=\det(1-M(X,Y))$ one obtains
\begin{align*}
 D&=\sum_{k=0}^{23}\epsilon_k X^{b_k}Y^{k-b_k},\\
 (b_k)&=(0,0,1,1,1,2,2,3,3,4,4,4,4,5,5,5,5,6,6,6,6,7,7,7).
\end{align*}
Here $\epsilon_k=\pm1$ with negative signs at
$k=1,2,4,5,8,9,11,14,16,17,19,22$.
To reproduce a determinant, enumerate simple directed cycles
starting at their least vertex and sum over vertex-disjoint
subsets, including the empty subset, multiplying the negative
of each cycle's weight. This is the permutation expansion.
One finds $D(1/z,1/z)<0$ at $z=1.54738$ and
$D(e^{-h A},e^{-h C})<-10^{-8}$ at $h=0.0028328521$,
using Taylor orders 13 and 14 for the exponential lower and
upper bounds. A negative determinant implies spectral radius
above one by continuity from the zero matrix. This proves
$h_{\rm top}(P|_B)>\log(1.54738)$ and the asserted time-one
bound. The strict spectral inequality absorbs the small increase
in the two time allowances under perturbation.

All forward segments from $K$ between
successive crossings approach this suspension by continuity
and the uniform flight bound. A small open flow box over
$\operatorname{int}K$ and its forward images give an open
neighborhood of the suspension in its basin.

In $(H,y,z)$ the divergence is $-1-(e^{-H}+2z)/50$. Thus in
the positive section area element
\[
 \frac{2y-1-e^{-H}}{50}\,\mathrm{d}H\,\mathrm{d}y
\]
the Jacobian of $P$ is strictly less than $e^{-104}$, by
Liouville's formula applied to two section tangents and the
velocity. Consequently $B$ has zero area, and its suspension
has zero volume by the bounded flight time and smooth flow.
Transverse first returns, strict trapping and the coding
persist by compactness and smooth dependence. Negative divergence
on this compact collection of flights also persists.
\end{proof}

The next construction identifies a limit of the preceding
computer-assisted argument. We keep the horizontal and flight
data and allow the map itself to vary.

\begin{proposition}[A sink obstruction to induction from column bounds]
\label{prop:square-column-sinks}
There are analytic orientation-preserving embeddings of $K$
strictly into itself with arbitrarily small positive constant
Jacobian and analytic roofs satisfying every horizontal image
and flight enclosure of the 2560 columns and the eight extra
faces. They have a unique fixed point, a flip saddle with
$122547<1024H<122548$ and trace in $(-3,-3/2)$, yet the union
of basins of finitely many sinks has full section area.
Thus even with these additional saddle data, expansion on
positive area cannot follow from the crossing information.
This construction makes no assertion of realization by a
mass-action field.
\end{proposition}
\begin{proof}
Use the preceding $x=4096H$ units and rescale $J$ to $[-1,1]$.
Set $c=490190$. At each grid face intersect all its horizontal
enclosures, including the zero-width rows. At a face left of $c$
keep only values strictly above the face, and on the right keep
only those strictly below. In each column other than 1386 keep
only values strictly above its right endpoint on the left of $c$,
or below its left endpoint on the right. These restrictions
leave positive room. Explicitly, taking minima of upper
endpoints minus maxima of lower endpoints, with the extra
one-sided restrictions included, the least widths over faces
and over these columns are respectively 77 and 580.
The least width of the intersections of the time intervals at
faces is 1322 in transcript units. The same test file verifies
all three minima directly from the rows.

Choose one value in the interior of each retained interval,
avoiding all grid faces and $[c-10,c+10]$. Require all chosen
values distinct and different from $c\pm20$. In column 1386,
whose enclosure is $[488512,492151]$, prescribe
$g(x)=c-2(x-c)$ on $[c-10,c+10]$ and constant values
$c+20,c-20$ to its left and right. Use the chosen column
constants everywhere else, except in tiny collars of the grid
faces. In each collar join the constants linearly to the
prescribed face value, with one segment per incident column.
Take collars so narrow that all these slopes have absolute
value above $10^5$, and every chosen value and $c\pm20$
lies in the interior of a constant piece. This continuous
piecewise affine function lies strictly in each enclosure.
It is above the diagonal to the left of $c$ and below to its
right, by the endpoint inequalities on each segment.

In the interiors of the constant pieces choose finitely many
disjoint compact intervals, one per piece, containing all
the chosen values and $c\pm20$ in their union of interiors.
They can be chosen by taking the closed hull of the designated
points in each piece and adding small margins, using any interior
interval if the piece contains no designated points. Each interval
maps strictly into one of the intervals. Every nonconstant
piece has both endpoint images in these interiors. Trim a little
from each end of every such piece, so that outside the remaining
closed intervals the image still lies in those interiors with
uniform margin. Leave $[c-2,c+2]$ in the central interval.

Smooth the corners in arbitrarily small neighborhoods and
approximate in $C^1$ by a polynomial $f$ (approximate the
derivative and integrate). Keep uniform closeness to $g$ on
the whole domain and derivative closeness on the compact
constant intervals and the trimmed pieces. For small $\epsilon>0$
take
\[
 (x,y)\longmapsto(f(x)-\epsilon y,\ \epsilon(x-c)).
\]
This polynomial embedding has determinant $\epsilon^2$.
All strict enclosure and trapping conditions persist, and on
the boxes over the compact constant intervals it is a strict
contraction mapping each box into one box. Iteration
therefore converges to a periodic sink on each resulting cycle
of boxes. Fixed points solve $f(x)-\epsilon^2(x-c)=x$.
Away from $(c-2,c+2)$ the original strict sign has a uniform
margin, and inside it the difference is strictly decreasing
with $f'$ close to $-2$. This gives the stated unique saddle.
For the roof interpolate linearly between interior choices at
the faces, then approximate uniformly by a polynomial.

An orbit avoiding the boxes forever must stay on the trimmed
pieces. On a horizontal graph of slope at most one in absolute
value, the map over any such piece is again a graph of slope
at most one, since the horizontal derivative along it has
absolute value at least $3/2$ centrally and $50000$ elsewhere.
Each specified successive restriction to a vertical strip cuts
out at most one interval by monotonicity. Thus on each initial
horizontal line the length surviving $n$ steps is at most
\[
 (d_{2560}-d_0)
 \left(\frac23+\frac{5120}{50000}\right)^n .
\]
Here the sum of inverse expansions counts one central branch
and at most two collar branches per column. Fubini gives zero
area for the survivor set, as asserted.
\end{proof}

Theorem~\ref{thm:square-trapping} supplies an open basin at the minimum counts. The existence
of a physical measure with positive metric entropy
still requires a statistical argument on a positive-volume set.

\begin{theorem}[Sharp bimolecular minimum]\label{thm:bimolecular-minimum}
Three species and four directed reactions are simultaneously
minimal for positive entropy even if both complexes in each
reaction have size at most two. At those counts under this
restriction the minimum number of quadratic reactants, counted
by reactions, is two. All three minima still hold when positive
entropy is required on a compact attractor of zero volume.
\end{theorem}
\begin{proof}
Lemma~\ref{lem:planar-entropy} and Corollary~\ref{cor:four} give
the species and reaction lower bounds. Appendix~\ref{app:single-mixed}
excludes at most one quadratic reaction at these counts for every
positive rate vector, including compact invariant sets meeting
the boundary. Theorem~\ref{thm:square-trapping} attains all three
bounds simultaneously.
\end{proof}

\paragraph{Relation to Problem 5.6.}
Under Definitions A.1--A.2 of \cite{PlesaSprott2026}, terms from
different coordinate equations can share a reaction only when
the reactants and absolute coefficients agree. In the original
field the $X$ term contributes one reaction, the $Y$ terms two,
and the $XZ$ and $Z^2$ terms one each after fusion. For example
the $Y$ terms have coefficients $-k_2$ and $2k_2$. The fused
$Z^2$ reaction is $2Z\to Y+Z$ at rate $2k_4$.

Even diagonal changes $X=\alpha x$, $Y=\beta y$, $Z=\gamma z$
with positive factors cannot lower this count. To obtain four
reactions all three pairs would have to fuse. In the order
$Y,XZ,Z^2$, cancellation of common monomial and clock factors gives
\[
  \gamma=2\beta,\qquad \alpha=\gamma,\qquad \gamma=\beta .
\]
The first and last conditions are incompatible. Thus the same
field has minimum count $(5,2)$ under this construction and these
changes of units. This argument concerns the displayed field alone.
For a fused $(4,2)$ example we change the two reactions involving
$Y$ in Section~\ref{sec:27a-analytical-pulse}.

\section{Conservation with one additional species}
\label{sec:conservation}
A conservative network has a strictly positive left-null vector
of its stoichiometric matrix. We use rank-preserving species addition
\cite[Thm.~1 and \S4]{BanajiBorosHofbauer2022Species}.
We first keep every complex
bimolecular. The resulting return is a perturbation of the
original one. We then give a second construction that preserves
the return exactly at the expense of the molecularity bound.

\subsection{Conservation with bimolecular complexes}

\begin{theorem}[Sharp conservative bimolecular minimum]
\label{thm:conservative-bimolecular}
Even with both complexes of size at most two, four species and
four directed reactions are simultaneously necessary and sufficient
under positive linear conservation for positive entropy on a compact invariant set.
In fact, for every sufficiently large $M$, take
\[
 X\xrightarrow{12/5} W,\qquad
 Y+W\xrightarrow{1/M}2Z,\qquad
 X+Z\xrightarrow{1}2X,\qquad
 2Z\xrightarrow{1/120}Y+Z .
\]
On the class $X+Y+Z+W=M$ a compact positive invariant set has
time-one entropy greater than $0.0028328521$. The second iterate of
an upward return has the full two-sided binary shift as a factor
on a compact invariant subset of its domain. Both assertions
persist under sufficiently small simultaneous perturbations of
the rates and total mass.
The coded suspension lies in a compact attracting set of zero
relative volume with relatively open basin. All conclusions
also hold replacing the first reaction by
$X+W\xrightarrow{12/(5M)}2W$. For this fully quadratic version
the same fixed rates work on \emph{every} mass simplex of total
$m>0$, with entropy bound $0.0028328521(m/M)$.
Only the second reaction in either network changes any species
by more than one molecule.
\end{theorem}
\begin{proof}
Lemma~\ref{lem:planar-entropy} requires rank at least three
and Corollary~\ref{cor:four} requires at least four reactions. Conservation then requires at
least four species.
For attainment use rank-preserving species addition as in
\cite{BanajiBorosHofbauer2022Species}. For a reaction
$\alpha_i\to\beta_i$ with rate $\kappa_i$, write
$\sigma_i=|\beta_i|-|\alpha_i|$, $r_i=\max(0,\sigma_i)$
or $r_i=2-|\alpha_i|$.
Use
\[
 \alpha_i+r_i W\xrightarrow{\kappa_i M^{-r_i}}
 \beta_i+(r_i-\sigma_i)W .
\]
Both sides now have equal size, at most two.
The appended row is minus the sum of the old rows, preserving
rank and the reaction-space kernel. Each mass class is bounded
and forward complete. On the displayed class the original
reaction flux acquires the factor $(1-\sum_j x_j/M)^{r_i}$
in the old concentrations $x_j$. Thus the reduced field converges
in $C^1$ on compact subsets of the positive orthant to the
original field in the original time. The differing exponents
preserve the degree bound here without requiring an exact
time change.

Start with 27a replacing $2Z\to2Y$ by $2Z\to Y+Z$ at twice
the rate, leaving the field unchanged. This gives the two networks.
Each has rank three, so the mass simplex is
a single nonnegative stoichiometric class. In the original
concentrations in the first version only the second flux changes, from $Y$ to
$Y(1-(X+Y+Z)/M)$. In the second version the first
flux acquires the same factor. Keep the original section and normalization.
The whole rectangle $K$ of Theorem~\ref{thm:square-trapping}
and its flight segments up to return form a compact positive
tube, by continuity of the first-return time. Take its compact
positive neighborhood, which lies in $X+Y+Z<M$ for all large
$M$. At each initial point the two subsequent crossings and the
initial crossing are transverse, and the intervening closed
time intervals outside small crossing neighborhoods are disjoint
from the section. Continuous dependence, the implicit function
theorem and a finite cover therefore preserve the order of the
crossings and give uniform convergence of the return maps and
times on the source rectangles. In particular all strict face,
height and time inequalities used in the proof of
Theorem~\ref{thm:square-trapping} persist, including the image
height strictly inside $J$. The two time allowances may increase
arbitrarily little, as shown in the proof of that theorem.
The same subpath selection and suspension argument gives the
claimed factor and entropy on the graph $W=M-X-Y-Z$.
Strict trapping and negative divergence in the log chart persist
as well, so the nested intersection and volume argument applies.
For each such $M$, the reduced field also varies continuously
in $C^1$ there when mass and rates vary independently, proving
persistence. The proof gives no explicit mass threshold.

Finally in the fully quadratic version, writing $\rho=m/M$,
a trajectory $q(t)$ including its slack coordinate on mass
$M$ gives $\rho q(\rho t)$ on mass $m$ by homogeneity.
The section coding is unchanged and every mean flight time
is divided by $\rho$. This proves the assertion simultaneously
on all positive mass classes.
\end{proof}

\subsection{At least two quadratic sources at the conservative minimum}
\label{sec:conservative-two-sources}

\begin{theorem}\label{thm:conservative-two-sources}
For four species and four directed reactions with a strictly positive
linear conservation law, positive time-one entropy on a compact
invariant set requires at least two quadratic sources if both sides
of each reaction have size at most two.
\end{theorem}
\begin{proof}
Choose a nonperiodic, nonstationary generic orbit recurrent in both
directions as in Theorem~\ref{thm:clock-order-obstruction}. It lies in
the interior, since a proper face intersected with a conservation
class has dimension at most two. The stoichiometric rank must be three
by the same planar argument. Averaging the positive fluxes against the flow average of the
ergodic probability gives a strictly positive kernel vector. Thus any three columns
are independent. No two sources coincide, since combining equal
monomials would leave at most three directions with a positive
dependence. Every species occurs in a source, since otherwise the
averaged balance makes its entire row zero, giving a second conservation
law. Neither side of a reaction can be empty by conservation.

If the sources are all unary or pure squares, the Jacobian has
nonnegative off-diagonal entries. The flow preserves order by the
segment argument of Theorem~\ref{thm:clock-order-obstruction}, and
preserves the positive weighted sum of coordinates. Comparing two
solutions to the solution from their componentwise maximum therefore
makes the weighted $\ell^1$ distance nonincreasing, excluding entropy.
It remains to consider three unary sources $A,B,C$ and one mixed
source $A+D$, up to relabelling.

Normalize the conserved weight of $D$ to one. The unary arrows form
an acyclic dependency graph, with edges from each source to each
product species. Indeed weights cannot increase along an edge, and
equality requires a single product molecule, so a cycle contradicts
column independence. Expanding unary products recursively down to $D$
therefore expresses each weight as a positive integer. Instead, expand
the product of $A+D$ only until reaching $A$ or $D$ on each branch.
If the result is $mA+nD$, then $m>1$. To see this, assign to each
species its number of terminal $A$ molecules in this stopped expansion.
This linear functional vanishes on the reaction vectors from $B,C$,
equals $-1$ on that from $A$ by acyclicity, and equals $m-1$ on the
mixed arrow. Apply it to the positive kernel relation.
Conservation now forces $m=2$, $n=0$ and the weight of $A$ to be one.

Thus $A$ follows a single unary path to $D$. Every unary arrow occurs
in the full expansion of the mixed product to $D$, since that expansion
gives a kernel relation using the mixed arrow once and the kernel is
generated by a strictly positive vector. Write $a,b,c,k$ for the
rates from $A,B,C,A+D$ and use species names for concentrations.
If the path is $A\to D$, then $\dot D=A(a-kD)$, so recurrence forces
$D$ constant and the orbit is planar.

If the path is $A\to B\to C\to D$, the mixed product is $2A$.
Write $\langle\cdot\rangle$ for stationary averages, using the
phase average of the time-one measure. Then
$\dot A=A(kD-a)$ gives $\langle D\rangle=a/k$ by integrating
the logarithmic derivative along times tending to infinity at which the generic orbit returns
arbitrarily near its initial point, and
$\operatorname{Cov}(A,D)=0$ by averaging $\dot A$.
Writing $U=B+C$, the equations $\dot U=aA-cC$ and
$\dot C=bB-cC$ give
\[
 \operatorname{Cov}(U,A)=\frac ca\operatorname{Cov}(U,C)
 =\frac ca(1+c/b)\operatorname{Var}(C).
\]
Since $A+U+D$ is constant, $\operatorname{Var}(A)=0$,
again excluding the chosen orbit.

Finally let the path be $A\to B\to D$. The remaining $C$ occurs in
the stopped expansion, so the mixed product and the product from $C$
are respectively $(A+C,A)$, $(2C,A)$ or $(C,2A)$.
Let $\delta=0$ in the first case and $\delta=1$ otherwise.
If $w$ is the weight of $C$, put $P=A+wC$ and $M=P+B+D$.
In the clock $\dd s=A\,\dd t$ the equations become
\[
 P'=k(M-P-B)-a,\qquad
 A'=cP/A-c-a-\delta k(M-P-B),\qquad B'=a-bB/A .
\]
On the convex domain $P>A>0$, $B>0$, $P+B<M$, reversing time
and replacing $A$ by $-A$ makes all off-diagonal derivatives
nonnegative. The order and planar projection argument of
Theorem~\ref{thm:clock-order-obstruction} applies verbatim. Indeed
the clock ranges over both half-lines by interior recurrence, and the
original field in these affine coordinates is Lipschitz on the closed
class. This excludes the last case.
\end{proof}

\subsection{An exact change of clock}

\begin{proposition}[Exact conservative lift with one species]
\label{prop:exact-conservative-lift}
Consider an ordinary mass-action network with reactions
$\alpha_i\xrightarrow{\kappa_i}\beta_i$, $1\le i\le m$, and field
$f(x)=\sum_i\kappa_i x^{\alpha_i}(\beta_i-\alpha_i)$.
Set
\[
 \sigma_i=\one^\top(\beta_i-\alpha_i),\qquad
 q=\max(0,\sigma_1,\ldots,\sigma_m).
\]
The network obtained by adjoining one species $S$ and replacing each
reaction by
\begin{equation}\label{eq:conservative-lift}
 \alpha_i+qS\xrightarrow{\kappa_i}\beta_i+(q-\sigma_i)S
\end{equation}
has the same number of distinct reactions, stoichiometric rank and
reaction-space kernel, and conserves total concentration.
Its flow is forward complete on every nonnegative stoichiometric class.
On the total-mass level $s+\one^\top x=M$, its $x$ coordinates satisfy
\[
 \dot x=(M-\one^\top x)^q f(x).
\]
For any compact positive return tube $C$ containing the complete return
segments in question and $M>\max_C\one^\top x$, the return map is
unchanged under the graph embedding $L_M(x)=(x,M-\one^\top x)$.
If $a=\min_C(M-\one^\top x)^q$ and
$b=\max_C(M-\one^\top x)^q$, the old and new return times obey
\[
 0<a\le b<\infty,\qquad T/b\le\widetilde T\le T/a.
\]
Compact symbolic returns of positive entropy with a continuous roof
bounded above and away from zero therefore retain positive flow entropy.
Hyperbolic return horseshoes persist relative to the lifted
stoichiometric class.
\end{proposition}

\begin{proof}
Both $q$ and $q-\sigma_i$ are nonnegative integers, so
\eqref{eq:conservative-lift} has ordinary nonnegative integer complexes.
Projection onto the original species preserves distinct reactions.
Its stoichiometric matrix is
\[
 \widetilde\Gamma=
 \begin{pmatrix}\Gamma\\-\one^\top\Gamma\end{pmatrix}.
\]
Its rank and kernel equal those of $\Gamma$, and its column sums
vanish. Every rate is $s^q\kappa_i x^{\alpha_i}$, giving
$\dot x=s^q f(x)$ and $\dot s=-s^q\one^\top f(x)$.
The mass-action sign condition preserves the nonnegative orthant.
Each nonnegative class is closed and bounded by its conserved total,
so its polynomial flow is forward complete.

The graph map identifies the part $\one^\top x<M$ of each original
positive class with the positive part of the corresponding lifted class.
On $C$, the factor
$h(x)=(M-\one^\top x)^q$ is bounded positively. Original time $u$
and lifted time $t$ satisfy $du/dt=h(\phi_u(x))$, so the oriented
paths and section crossings are identical, while
\[
 \widetilde T(\xi)=\int_0^{T(\xi)}
             \frac{du}{h(\phi_u(\xi))}.
\]
This proves the roof bounds and the affine conjugacy of the return maps.
For a return-invariant probability measure $\nu$ of positive entropy,
the suspension formula \cite[Thm.~4.1.4]{FisherHasselblatt2019} gives
\[
 \frac{h_\nu(P)}{\int\widetilde T\,d\nu}
 \ge a\,\frac{h_\nu(P)}{\int T\,d\nu}>0.
\]
For a symbolic factor of an iterate, first lift a positive-entropy
symbolic measure and average its finitely many phases.
Return-map hyperbolicity is preserved by the affine conjugacy.
Neither the original numerical flow entropy nor hyperbolicity in
the extra conserved-mass direction is asserted.
\end{proof}

\section{The CS6 network and its rates}
\label{sec:cs6-model}

We use a second four-reaction system to compare observable chaos
with global attraction. The first two products in this network
contain three molecules each. CS6 therefore meets the quadratic
reactant bound but falls outside the bimolecular class.
At the rates reported by Plesa and Sprott~\cite{PlesaSprott2026}
its reactions are
\begin{equation}\label{eq:reactions}
\begin{aligned}
 2Y&\xrightarrow{2}X+2Y, &
 X+Y&\xrightarrow{1}2Y+Z,\\
 Y+Z&\xrightarrow{1/2}Z, &
 Z&\xrightarrow{1}\varnothing,
\end{aligned}
\end{equation}
with mass-action equations
\begin{equation}\label{eq:cs6}
\dot x=2y^2-xy,\qquad
\dot y=xy-\tfrac12 yz,\qquad
\dot z=xy-z.
\end{equation}
Its stoichiometric matrix is
\[
\Gamma=\begin{pmatrix}
1&-1&0&0\\
0&1&-1&0\\
0&1&0&-1
\end{pmatrix},
\qquad \rank\Gamma=3,
\qquad \ker\Gamma=\operatorname{span}\{(1,1,1,1)^\top\}.
\]
Thus CS6 is a rank-three positive circuit with exactly one reaction more than
its rank. The reaction surplus $m-r=1$ is the smallest compatible with
nonstationary recurrence, and already suffices for chaos. This surplus is
distinct from the usual reaction-network deficiency.

\subsection{A two-parameter normal form}

Give the four reactions in \eqref{eq:reactions} arbitrary positive rates
$a,b,c,d$. The family is
\begin{equation}\label{eq:fourrate}
 \dot x=ay^2-bxy,\qquad
 \dot y=bxy-cyz,\qquad
 \dot z=bxy-dz.
\end{equation}
Set
\[
 u=\frac{bc}{ad}x,\qquad
 v=\frac{c}{d}y,\qquad
 w=\frac{c^2}{ad}z,\qquad
 \tau=dt.
\]
Then \eqref{eq:fourrate} becomes
\begin{equation}\label{eq:normal}
 u'=\alpha v(v-u),\qquad
 v'=\beta v(u-w),\qquad
 w'=uv-w,
 \qquad
 \alpha=\frac bc,
 \quad \beta=\frac ac.
\end{equation}
CS6 corresponds to $(\alpha,\beta)=(2,4)$. The positive equilibrium is
$(u,v,w)=(1,1,1)$, corresponding to $(x,y,z)=(4,2,8)$.

We will use this normalization twice. Part~\ref{part:physical}
varies the rates to obtain physical measures. Part~\ref{part:global}
returns to the displayed rates to locate the basin of attraction.

\clearpage
\part{Physical chaos and coexistence}
\label{part:physical}
\section{From a dissipative tangency to physical chaos}
\label{sec:physical-minimum}

Attraction controls distance to a set. Physicality requires
convergence of time averages. To pass from a local return to
such averages we must choose parameters giving a basin of
positive area on a section, then account for the times between
crossings. The following argument applies to either network.
A quadratic tangency gives a fold in the return map. An orbit
that spends a long time near the saddle before revisiting the fold
contracts strongly in one direction. We use the resulting quadratic
family to select parameters with observable expansion, then return
to the original flow and its physical clock.

\begin{proposition}[Unfolding a dissipative contact]\label{prop:unfolded-physical}
Consider a smooth one-parameter family of smooth flows on an
open subset of $\mathbb R^3$ with a cooriented transverse section
and a smooth first return $P$ in the chosen direction defined
near a saddle cycle and along a homoclinic orbit to it.
Suppose the return to one phase of the saddle is
$P^j$ with multipliers $0<|\lambda|<|\sigma|^{-2}<1$. Suppose
the stable and unstable curves of this phase have quadratic contact
at a nonperiodic point, with the signed critical value of their
separation having nonzero parameter derivative there. In every
neighborhood of this parameter a set of positive length admits
an ergodic physical measure with compact support in the
open set and positive time-one metric entropy.
\end{proposition}

The proof has three steps. We keep the transverse variable in the
rescaling, since a limit depending on only one variable would miss
a standing hypothesis of the rank-one theorem of Wang and
Young~\cite{WangYoung2008}. We then verify the hypotheses for
parameter selection at a specific quadratic map.
Finally we show why a statistical basin for the induced map gives
a basin of positive volume for the flow.

\begin{lemma}[Renormalization at the fold]\label{lem:fold-renormalization}
Under the hypotheses of Proposition~\ref{prop:unfolded-physical}
let $\mu$ be the signed critical value in local coordinates,
with $\mu=0$ at the contact. Set $q=\sigma(0)^{-n}$.
There are centers $\mu_n=O(|q|)$ and a constant $Q_0\ne0$
such that, with $\mu=\mu_n-q^2\eta/Q_0$, the excursion followed
by $n$ local saddle steps admits rescaled coordinates in which
the maps converge to
\[
  (x,y)\longmapsto(\eta-x^2+\kappa y,0)
\]
in joint $C^3$ on each fixed compact box in $(x,y,\eta)$.
The constant $\kappa\ne0$ can be chosen arbitrarily small in
modulus. On each fixed rescaled rectangle the maps are embeddings
for large $n$. Whenever the final image lies in the rectangle,
the passage is a first return to it.
\end{lemma}
\begin{proof}
Center the parameter at the tangency and straighten the local
stable and unstable axes at the chosen saddle phase. In smooth
coordinates its map $P^j$ can be put in the form
\[
 u'=\lambda u(1+uvR),\qquad v'=\sigma v(1+uvS),
 \qquad 0<|\lambda|<|\sigma|^{-2}<1.
\]
All coordinates and coefficients may depend smoothly on the parameter.
To verify the form, first linearize on each axis. For a scalar
contraction $g(t)=\gamma t A(t)$ with $A(0)=1$, use the coordinate
$t\prod_{i\ge0} A(g^i(t))$ and use the inverse on the expanding axis.
The iterates and all their fixed finite-order derivatives in space and
parameter decay geometrically on a small interval. This follows by
induction from the differentiated recurrence, using $g(0)=0$ for the
pure parameter terms and allowing a slightly slower geometric rate
at each order. Thus the product converges smoothly. If the remaining
factors of $\lambda u,\sigma v$ on the opposite axes are respectively
$A_1(v),A_2(u)$, replace $(u,v)$ simultaneously by
\[
 \left(u\prod_{k\ge1} A_1(\sigma^{-k}v)^{-1},
       v\prod_{k\ge0} A_2(\lambda^ku)\right).
\]
The two new factors are one on both axes by cancellation, giving the
claimed form by smooth division.

For an $n$-step local passage write $\rho=\sigma^{-n}$. With entry
$u_0$ and exit $v_n$ prescribed in small fixed intervals the cross
relations are
\[
 u_n=\lambda^n K_n(u_0,v_n),\qquad
 v_0=\rho H_n(u_0,v_n),\qquad
 (K_n,H_n)\longrightarrow(u_0,v_n)
\]
jointly in $C^4$ including the parameter.
Indeed substitute $u_i=\lambda^i U_i$, $v_i=\sigma^{i-n}V_i$.
Obtain $U_i$ by multiplying $u_0$ by the factors $1+u_jv_jR_j$
for $0\le j<i$, and $V_i$ by multiplying $v_n$ by the reciprocal
factors $(1+u_jv_jS_j)^{-1}$ for $i\le j<n$.
On a fixed small supremum ball of these sequences the product map
differs from the constant sequences $(u_0,v_n)$ by
$O((1+n)^4|\sigma|^{-n})$ in $C^4$.
Indeed each log factor and its derivatives have the bound
$C(1+n)^4|\lambda|^j|\sigma|^{j-n}$, summable with the stated bound
since $|\lambda\sigma|<1$. The product equations are contractions
for large $n$, with the asserted convergence by implicit differentiation.

Choose the exit $(0,v_*)$ on the homoclinic orbit and a later
entry $(u_*,0)$, both within these coordinates and distinct from the
saddle. The finite excursion sends $(u,v_*+w)$ to
\[\begin{gathered}
 (W(u,w,\mu),Z(u,w,\mu)),\\
 Z=\mu+C(\mu)u+Q(\mu) w^2+O(u^2+|uw|+|w|^3),
 \qquad C(0)Q(0)\ne0.
\end{gathered}\]
Here $v_*=v_*(\mu)$ continues the critical point of the second output
restricted to $u=0$, and we have renamed its critical value $\mu$.
It is a valid parameter by transverse unfolding. Nonvanishing of $C$
follows from invertibility. The remainder is a smooth sum of the three
indicated monomials with smooth coefficients.

Let $q=\sigma(0)^{-n}$ and choose $\mu_n$ by
\[
 \mu_n=\rho H_n(W(0,0,\mu_n),v_*(\mu_n)),
\]
with all quantities on the right evaluated at $\mu_n$. The right side
tends uniformly to zero with first derivatives on a parameter interval,
giving a unique small solution, first exponentially small and hence
$O(|q|)$ since $n|\mu_n|\to0$.
With $Q_0=Q(0)$ and fixed $r>0$, set
\[
 \mu=\mu_n-q^2\eta/Q_0,\qquad
 w=-qx/Q_0,\qquad u=rq^2 y,\qquad \kappa=-r Q_0 C(0).
\]
The matching equation for the excursion and the saddle passage is
$Z=\rho H_n(W,v_*(\mu)-qx'/Q_0)$.
Subtract the centering equation and multiply by $-Q_0/q^2$.
The left side tends to $\eta-x^2+\kappa y$. On the right
$\rho/q\to1$ and the centered parameter-only term vanishes by
the uniform first derivative bound tending to zero. The change in
$W$ is $O(q)$ and contributes $o(1)$ since $\partial_1H_n\to0$.
The remaining term tends to $x'$ since $\partial_2 H_n\to1$.
These estimates hold with three derivatives by the $C^4$ convergence
and the scaled affine substitutions. The implicit function theorem
gives the claimed first component. Finally
$y'=\lambda^n K_n/(rq^2)\to0$ with three derivatives by strong
dissipation. Indeed shrink the parameter interval until
$\sup_\mu|\lambda(\mu)|\,|\sigma(0)|^2<1$, so three differentiations
cost at most a polynomial in $n$ against geometric decay. Negative multipliers present no difficulty in these
signed formulas.

The maps are embeddings on a neighborhood of each fixed rescaled
rectangle for large $n$, as compositions of transverse first returns.
The exit rectangle is visited only at the start and possibly at the end.
Indeed intermediate points of the fixed finite excursion on the
homoclinic orbit are distinct from its start. All preceding local
iterates have $|v_i|\le|\sigma|^{-1}(|v_*|+o(1))$ for $i<n$
by the product estimate. When $j>1$ the intervening section
points on the local passage stay in disjoint neighborhoods of the
other saddle phases. Compactness for each fixed $n$ thus provides
the genuine first return to the exit rectangle whenever the final
image lies inside.
\end{proof}

We use $\eta$ for the parameter of the rescaled quadratic map,
reserving $a$ for a chemical rate. The choice below makes the
critical orbit land on a repelling fixed point after three steps.

\begin{lemma}[Parameter selection for the quadratic limit]
\label{lem:fold-selection}
Let $I=[-11/10,8/5]$, $f_\eta(x)=\eta-x^2$, and
$F_\eta(x,y)=f_\eta(x)+\kappa y$. Let $p$ be the positive root
of $p^3+2p^2=2$ and put $\eta_*=p+p^2$. Fix a sufficiently
small $\kappa\ne0$. There is a closed interval about $\eta_*$
on which the limit $(F_\eta,0)$ maps $I\times[-1,1]$ into
its interior. For all sufficiently large $n$ the embeddings of
Lemma~\ref{lem:fold-renormalization} trap this rectangle and
admit SRB measures on a set of $\eta$ of positive length.
\end{lemma}
\begin{proof}
We have $0.839<p<0.840$. Thus $f=f_{\eta_*}$ maps $I$ strictly
inside itself, and the critical orbit is
$0\mapsto\eta_*\mapsto-p\mapsto p\mapsto p$. We check
Definition 1.1 of \cite{WangYoung2008} directly.

Off the singularities, the density
$D(x)=|(x^2-p^2)(x-\eta_*)|^{-1/2}$ satisfies
\[
 |f'(x)|D(f(x))/D(x)=2/\sqrt{\eta_*+x}.
\]
Indeed $f(x)-p=p^2-x^2$ and $f(x)+p=\eta_*^2-x^2$.
The right side has infimum greater than one on $I$.
Choose $b>1$ below this infimum and below $2p$.
For any sufficiently small $\delta>0$ the bounded density
$D_M=\min(D,M)$ still gives expansion by $b$ when $|x|\ge\delta$,
for $M$ sufficiently large. If the numerator density is untruncated
the identity suffices. Otherwise where $|f'|\ge b$ the claim is
immediate, and on $|f'|<b$ the denominator density is uniformly
bounded since $b<2p$, so use $|f'|\ge2\delta$.
This includes the singularities by continuity. Telescoping gives
exponential growth at any rate $\lambda_0<\log b$ after a fixed
initial length. For segments ending in $(-\delta,\delta)$ the prefactor
$c_0>0$ can be chosen independently of $\delta$, using the positive
lower bound on $D_M$ and the uniform upper bound there.

For recovery choose $1<L<2p<U<L^2$ and a small neighborhood of
$p$ on which $L<|f'|<U$. For $0<|x|<\delta$,
$f^3(x)=p+O(x^2)$ and $|(f^3)'(x)|\ge c|x|$.
For a fixed sufficiently large $K$, let
\[
 m=\left\lfloor(2\log(1/|x|)-K)/\log U\right\rfloor .
\]
Then the next $m$ steps starting at $f^3(x)$ stay in this neighborhood
since $U^m x^2\le e^{-K}$. The first two images are also separated
from zero, as is the forward critical orbit. At time $m+3$ the
derivative is bounded below by
$c|x|L^m\ge c' (L/\sqrt U)^m$. Decrease $\lambda_0>0$ and choose
$\delta$ small so this exceeds $c_0^{-1}e^{\lambda_0(m+3)/3}$
throughout the punctured neighborhood. The recovery time is comparable
to $\log(1/|x|)$ and $f''=-2$. This gives all the required estimates.

The continuation of the critical value with fixed itinerary is
$\sqrt{\eta+p(\eta)}$, where $p(\eta)+p(\eta)^2=\eta$.
Its derivative at $\eta_*$ is $(1+(1+2p)^{-1})/(2\eta_*)<1$,
whereas the moving critical value has derivative one.
Finally $\partial_y F_\eta=\kappa\ne0$. For sufficiently small
$|\kappa|$ we can fix a closed interval containing $\eta_*$
in its interior so that
$F_\eta(I\times[-1,1])\subset\operatorname{int} I$ throughout.
This verifies all standing hypotheses in \cite[pp.~352--353,
Section~3.9]{WangYoung2008} for the limiting family.

Take $n$ sufficiently large after fixing the limiting family.
The return embeddings map the rectangle strictly inside itself and
are arbitrarily close in joint $C^3$ to $(F_\eta,0)$.
The theorem of \cite[p.~353]{WangYoung2008} gives SRB measures for
a positive measure set of $\eta$. Here an SRB measure has a positive
Lyapunov exponent almost everywhere and absolutely continuous
conditional measures along unstable manifolds.
\end{proof}

\begin{lemma}[Suspension of the selected measure]\label{lem:fold-suspension}
At each successful parameter in Lemma~\ref{lem:fold-selection},
for $n$ sufficiently large, an ergodic component of the selected
SRB measure suspends to an ergodic physical measure
of compact support and positive time-one metric entropy.
\end{lemma}
\begin{proof}
We first pass from the rectangle to a closed surface to apply
the ergodic component theorem. The return embedding extends on
a neighborhood of the rectangle to a smooth sphere diffeomorphism.
It preserves orientation by transversality and the coorientation
of the section. For an interior point $z$ and the embedding $T$,
the embeddings $T(z)+(T(z+t(x-z))-T(z))/t$ on a slightly enlarged
convex rectangle extend smoothly at $t=0$ to its affine linearization.
Join the latter to the identity through positive affine embeddings.
The velocity of each isotopy in moving coordinates, cut off by a
smooth function of the starting coordinates equal to one near the
rectangle and supported inside the enlargement, integrates to an
extension equal to the identity near infinity.

The invariant probability from Wang and Young is supported on the
nested intersection of forward images in the interior, where the
extension has identical local dynamics. It has a positive exponent
almost everywhere and absolutely continuous unstable conditionals.
The sum of its exponents is negative because the absolute determinant
is uniformly below one on the rectangle. Hence neither exponent
vanishes. By Pugh and Shub \cite[Theorem~3]{PughShub1989}, up to
a null set this probability splits into countably many invariant
pieces whose normalized restrictions are ergodic and physical.
Restriction to a positive-mass piece preserves absolute continuity
of the unstable conditionals by restriction and renormalization on
plaques. Theorem~A of Ledrappier and Young \cite{LedrappierYoung1985}
therefore identifies the entropy of each component with its positive
Lyapunov exponent. Choose any such component. Its basin meets the
rectangle in positive area, since every basin orbit visits the interior
and inverse images of null sets are null.

Suspend this component with the actual flow return time.
On the fixed compact rectangle the roof is continuous, bounded and
bounded away from zero. The first-return property makes the suspension
faithful. The time-one entropy equals the positive section entropy
divided by the mean roof by \cite[Theorem~4.1.4]{FisherHasselblatt2019}.
For a flow-invariant set its indicator is constant almost everywhere
along almost every roof fibre by translation invariance and Fubini.
Translation across the roof identifies these constants on successive
fibres, so base ergodicity gives flow ergodicity.
For each continuous observable, the ratio of sums of its integrals
on consecutive flights to sums of their durations converges on the
section basin to the suspension average. An incomplete last flight
contributes a vanishing error. Short flow boxes thicken this basin to
positive volume. All the flight tubes are compact in the open set
for the fixed choices of parameters.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:unfolded-physical}]
Choose the transverse scale in Lemma~\ref{lem:fold-renormalization}
so that Lemma~\ref{lem:fold-selection} applies. As $\mu_n\to0$
and $q^2\to0$, the whole rescaled parameter interval maps into
the prescribed neighborhood for large $n$. For each such $n$,
the affine change from $\eta$ to $\mu$ and the smooth local
change back to the original parameter preserve positivity of
length. Lemma~\ref{lem:fold-suspension} gives the required flow
measure at every selected parameter.
\end{proof}

\section{Physical measures at the minimum counts}
\label{sec:contacts}
The local argument now reduces the problem to verifying a saddle, a
quadratic zero of the separation of its invariant curves, and a
nonzero rate derivative there. The saddle is fixed for 27a and
has period four for CS6. All enclosures in these two verifications
are outward rounded.

\subsection{Physical chaos at the bimolecular minimum}
\label{sec:square-physical}
For network 27a the key event is a quadratic contact after three
returns from a narrow strip through the fold. The 25 preceding
steps connect that strip to the unstable manifold of a single saddle.

\begin{theorem}[Physical chaos in network 27a]\label{thm:square-physical}
Take the four reactions of Theorem~\ref{thm:square-trapping} with
rates $(a,1,1,1/(100a))$. At some parameter $a_\dagger$ in
\[
             2.084609901530<a<2.084609901998
\]
the first upward return has a fixed saddle with a transversely
unfolded quadratic homoclinic tangency. In every neighborhood of
$a_\dagger$ a positive Lebesgue measure set of parameters gives
an ergodic physical measure supported on a compact
subset of the open orthant, with strictly positive time-one metric
entropy. Its statistical basin has positive three-dimensional
volume. This attains simultaneously the minimum of three species
and four directed reactions and, at those counts, two quadratic
reactants, with all products also of size at most two.
\end{theorem}

We now verify the geometric hypotheses of
Proposition~\ref{prop:unfolded-physical}. Interval integration
bounds the local returns and their derivatives. A graph transform
then locates the two invariant curves. The decisive test is that
the minimum of their signed separation moves through zero as
the rate varies.

In the equilibrium units $(1/50,a/50,a)$ let $H=-\log x$ and
$u=z-1$. Write $P=(f,g)$ for the first upward return to $u=0$
in the coordinates $(H,y)$. Append $\dot a=0$ to
\[
 \dot H=-au,\qquad
 \dot y=(1+u)^2-y,\qquad
 50\dot u=2y-(1+u)(1+u+e^{-H}).
\]
Throughout the argument the rate is constant along each orbit.
Its inclusion in the state computes derivatives in the family.

\paragraph{Boxes and arrows.}
In \path{code/check_square_tangency.cpp} the six centers
$a_0,y_0,c,t,l,p$ are named \texttt{a}, \texttt{y}, \texttt{critical},
\texttt{top}, \texttt{low} and \texttt{saddle}, respectively.
For orientation these are approximately
\[
 2.08460990176418,\quad .96471610512746,\quad
 69.2691,\quad 194.1584,\quad 36.6271,\quad 114.4020 .
\]
The exact inputs are the compiled binary64 constants, with the
parameter inclusion checked by interval arithmetic.
Take
\[
 r=2^{-19},\quad b=2^{-29},\quad w=2^{-32},\quad
 |a-a_0|\le w,\quad |y-y_0|\le b.
\]
Use horizontal radius $r$ at every center except $p$, where it is
$2r$. Write $p_i$ for the 25 centers of the array \texttt{pre}
in the order listed, starting with $i=1$, and $p_0=c$.
The arrows in the certificate are
\[
 p\to p,\qquad p_i\to p_{i-1}\quad(1\le i\le25),\qquad
 c\to t\to l\to p .
\]
An arrow specifies a target center, without asserting horizontal
containment. We call the first 26 arrows regular and use the
remaining three to follow the fold.

\begin{lemma}[Validated first returns for 27a]\label{lem:27a-returns}
Each arrow has a transverse first return throughout its source
box, with a flight time in $(1,400)$. At the center of each
source, including $y_0,a_0$,
the two residuals from the target and $y_0$ are strictly below
$10^{-10},10^{-11}$ in absolute value. On each whole box,
$|g-y_0|<b$ by the centered mean value bound in all three variables.
The horizontal center satisfies $|p_{25}-p|<r$.

On the regular arrows the following are strict bounds.
The entries to the right of the $\partial_H$ column are absolute
upper bounds.
\[
\begin{array}{c|c|cc|ccc}
 &\partial_H&\partial_y&\partial_a&\partial_{HH}&\partial_{Hy}&\partial_{yy}\\\hline
 f&(-3,-1.1)&1/3&100&1&20&20\\
 g&(-.0002,.0002)&.005&.02&.01&2&2
\end{array}
\]
At $p$ improve the upper endpoint of $f_H$ to $-1.9$ and the
bounds on $|f_y|,|f_a|$ to $.2,50$.
\end{lemma}
\begin{proof}[Computer-assisted proof]
The target \texttt{contacts} performs all $58$
integrations, a point and a box per arrow, with native directed
intervals, the CAPD order 22 \texttt{IC2OdeSolver},
\texttt{C2Rect2Set}, and \texttt{IC2PoincareMap} in the
\texttt{MinusPlus} direction. We rely on CAPD for the transverse
first return and the simultaneous enclosures through order two.
The checks include a flight time in $(1,400)$ and positive
terminal section speed. The initial speed is positive on all boxes.
The routine \texttt{computeDP} includes the variable hitting time
in both derivative orders. Its second-order entries are Taylor
coefficients, so we double diagonal entries only. Positivity on
the flights follows from the mass-action equations and the positive
initial conditions. The target \texttt{square-tangency-crosscheck}
repeats the inequalities at orders 22, 24 and 26, with direct
implicit differentiation of the section condition at order 24.
As a normalization control, for $x'=0,y'=x^2,u'=r,r'=1$
from $(2,0,0,-1)$ the upward hit at time two has second output
$y_0-2rx^2$, with Taylor entries $2,-8$ for $xx,xr$.
\end{proof}

\begin{lemma}[Saddle and invariant graphs]\label{lem:27a-graphs}
For $|a-a_0|\le w$ the box at $p$ contains a unique fixed point
$q$ of $P$. It is a saddle with $0<|\lambda|<1<|\sigma|<4$
and $|\lambda||\sigma|^2<.064$. Its unstable and stable curves
have local graphs $y=U(H,a)$ and $H=S(y,a)$ satisfying
\[
 \begin{aligned}
 |U_H|&\le .001,& |U_{HH}|&\le .1,& |U_a|&\le 1,\\
 |S_y|&\le 1/4,& |S_{yy}|&\le100,& |S_a|&\le70 .
 \end{aligned}
\]
The unstable graph continues along the $25$ regular arrows from
$p_{25}$ to $c$, giving a graph $y=V(H,a)$ on $|H-c|\le r$
with the same bounds as $U$.
\end{lemma}
\begin{proof}
In the box at $p$ solve $f(H,y,a)=H'$ for $H$ with $y,H'$
prescribed in the box. By Lemma~\ref{lem:27a-returns}, both
faces overshoot since
$10^{-10}+.2b+50w<.9(2r)$. The cross map $(y,H')\mapsto(g,H)$
is strictly contracting in maximum norm. Indeed the derivative
row sums are bounded by $.005+.0002(1.2/1.9)$ and $1.2/1.9$.
Simultaneous substitution on a two-sided sequence therefore gives
one full orbit in this box, a fixed point $q$. On the half-lines
with respectively the past or future confined there, prescribing
$H$ or $y$ at time zero similarly gives graphs $y=U(H,a)$ and
$H=S(y,a)$. Their tails converge to $q$ by the same contraction.
Indeed $k$ simultaneous substitutions at distances greater than
$k$ from the endpoint use no endpoint data. Comparison with the
constant sequence at $q$ there gives error bounded by the box
diameter times $(1.2/1.9)^k$.
The derivative bounds give $|\det DP|<.016$ and
$1.895<|\operatorname{tr}DP|<3.005$, with negative trace.
The return preserves orientation by the transverse flow, so its
multipliers satisfy $0<|\lambda|<1<|\sigma|<4$ and
$|\lambda||\sigma|^2<.064$. The two graphs are pieces of the
unstable and stable manifolds, respectively.

For the unstable graph the derivative bounds in the statement
propagate along any regular
arrow whenever the graph covers the source. Indeed, differentiating
along it with respect to $H$ gives
$|f'|>1.099$, $|g'|<.00021$, $|f''|<1.08$, $|g''|<.015$.
The next slope is $g'/f'$ and the next curvature is
$(g''-(g'/f')f'')/(f')^2$. At fixed outgoing abscissa the
parameter derivative has modulus at most
$.02+.005+.001(100+1/3)<1$. Each $p_i$ graph reaches both
target edges because $10^{-10}+b/3+100w<.1r$. Restrict the
local unstable graph to the $p_{25}$ interval and continue it
in order down to $c$. Denote the graph there by $V$.

For the stable graph pull back by solving
$f(H,y,a)=S(g(H,y,a),a)$ in the local box. The absolute implicit
denominator exceeds $1.899$, so the slope is at most
$(.2+.005/4)/1.899$ and the parameter derivative at most
$(50+70+.02/4)/1.899$. For the second derivative take the
direction $(S_{\rm new}'(y),1)$ with slope bounded by $1/4$.
The two directional second derivatives of $f,g$ are bounded
by $31,3.01$, respectively, and the first derivative of $g$
along this direction by $.0051$. Thus the second derivative
of the pulled-back graph is at most
$(31+3.01/4+100(.0051)^2)/1.899<100$.

These inductions apply first with constant terminal data on finite
strings. The estimates pass to the half-line graphs. In detail the
cross equations contract uniformly, have bounded derivatives of each
fixed order on the compact boxes, and their implicit derivatives
on finite strings are bounded independently of length by the
geometric inverse series and induction. A diagonal limit on each
finite set of indices therefore gives the same derivatives through
order two by compactness, using the third-order bounds for
equicontinuity. Smoothness also follows from the implicit function
theorem on bounded sequences.
\end{proof}

\begin{lemma}[Signed separation after the three fold returns]
\label{lem:27a-fold}
Write $(L,Y)=P^3(H,V(H,a))$ and
$\Delta(H,a)=L-S(Y,a)$ on $|H-c|\le r$.
For $|a-a_0|\le w$ this separation is well defined and satisfies
\[
 \begin{aligned}
 |\Delta(c,a_0)|&<6\cdot10^{-9},&\quad|\Delta_H(c,a)|&<10^{-7},\\
 .1<\Delta_{HH}&<1,& \Delta_a&<-35.
 \end{aligned}
\]
\end{lemma}
\begin{proof}[Computer-assisted proof]
The excursion routine verifies horizontal containment successively
in the boxes at $t,l,p$, in each case with error less than $r$.
Starting with $[-r,r]$ as horizontal error, it propagates the
center residual plus the interval derivative applied to the
incoming error, $[-b,b]$ and $[-w,w]$. For the single input $H=c$,
$a=a_0$ it also propagates zero initial horizontal and parameter
error, still allowing the entire height band at each step. This
gives $|L(c,a_0)-p|<4\cdot10^{-9}$.
At $a_0$, the horizontal coordinate of $q$ differs from $p$ by
at most $(10^{-10}+.2b)/2.9$, using the derivative of $f-H$.
Since $S$ can vary by at most $2b/4$ at this parameter,
these two bounds give the stated estimate for $\Delta(c,a_0)$.

To check the derivative bounds, start with the curve $(H,V)$ and
the estimates of Lemma~\ref{lem:27a-graphs} for its two spatial
derivatives and its parameter derivative.
For each scalar output $j=f,g$, propagate a tangent $v$, acceleration
$d$ and parameter derivative $e$ by the three rules
\[
 D j\,v,\qquad D j\,d+D^2 j[v,v],\qquad D j\,e+\partial_a j ,
\]
where $D$ acts on spatial coordinates only. Finally subtract
$S_yY_{HH}+S_{yy}Y_H^2$ from $L_{HH}$ and
$S_yY_a+S_a$ from $L_a$. In the slope test only, evaluate the
first spatial derivative matrix at $H=c$ by adding to its
center value the mixed derivative enclosures times the height
and parameter deviations. Then subtract $S_yY_H$ from $L_H$.
All signs and bounds above use interval operations.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:square-physical}]
Apply Lemma~\ref{lem:27a-fold} on the entire parameter interval.
Since $.1r>10^{-7}$, for each parameter there is one interior
minimum with abscissa $m(a)$, smoothly varying. Its value differs
from $\Delta(c,a)$ by at most $10^{-7}r$, by convexity. Its
derivative is $\Delta_a(m(a),a)<-35$. Since
$35w>6\cdot10^{-9}+10^{-7}r$, this minimum passes through zero
at an interior parameter $a_\dagger$. The image curve is regular
because the three returns are local diffeomorphisms. This proves
quadratic contact with the stable curve and transverse unfolding.
It is a homoclinic contact since the initial graph is part of the
unstable manifold and the point at $c$-scale is far from the saddle.

In the straightened coordinates of the rescaling, the excursion
restricted to the unstable axis has second output
$Z(0,w,a)=B(w,a)\Delta(\chi(w,a),a)$.
Here $\chi$ is the abscissa on the fold input graph after the
preceding regular steps, so $\chi_w\ne0$. The finite remaining
steps after the fold are diffeomorphisms carrying the stable
curve to the stable axis. Smooth division of defining functions
therefore gives $B\ne0$. At contact the derivative of the critical
value is $B\Delta_a\ne0$ and $2Q_0=B\Delta_{HH}\chi_w^2\ne0$.

The local map here is $P$. The excursion consists of regular
steps, three fold steps and any local steps needed to place its two
ends inside the straightened chart. The flights stay on compact
positive tubes for each fixed induced return. Thus
Proposition~\ref{prop:unfolded-physical} applies. Restoring chemical
concentrations preserves positive volume at each parameter. By the
variational principle, a compactly supported probability of positive
metric entropy requires positive topological entropy on its support.
Theorem~\ref{thm:bimolecular-minimum} therefore gives all three
lower bounds.
\end{proof}

\begin{corollary}[Independent rates and conservation]\label{cor:rate-mass}
A Borel set of successful rate vectors for this network has
positive four-dimensional Lebesgue measure. Moreover four species
and four reactions suffice for physical chaos relative to a class
even with all complexes of size exactly two. A Borel set of rates
of positive four-dimensional volume works simultaneously on every
positive total-mass class.
\end{corollary}
\begin{proof}
Complete $a$ to local rate coordinates
$(a,k_2,k_3,k_4-1/(100a))$ with $k_2,k_3$ here denoting the
two unit rates in the displayed order of Theorem~\ref{thm:square-trapping}.
The saddle and tangency persist as functions of the three extra
parameters by smooth dependence of the manifolds and invertibility
of the two equations $\Delta=\Delta_H=0$ in $(a,H)$.
Thus every nearby slice has a positive-measure set of successes.

For the measurability needed here, fix one sufficiently long
renormalized return and shrink the extra parameter neighborhood
so the same joint $C^3$ closeness to the fixed limiting family
holds on every slice. Use a single compact positive neighborhood
of all these flight tubes and a smooth cutoff of the fields outside
it. Consider pairs of starting points staying in this compact
neighborhood forever whose continuous empirical probabilities
converge to the same ergodic probability of positive time-one
entropy. This condition is Borel in the rates and the pair.
Use rational times for containment, integer horizons for convergence
in the compact space of probabilities, and a countable dense family
of continuous test functions for invariance and ergodicity. For
ergodicity require the integrated squared errors of their continuous
time averages from their means to tend to zero, by the mean ergodic
theorem. Entropy is the supremum of the entropy rates of nested
finite dyadic partitions generating the Borel sets, each computed
from the masses of finite joins. These are Borel since the flow is
jointly continuous. A positive volume of such pairs is equivalent
by Fubini to a positive-volume basin there for one such measure.
The suspension proof supplies this on each successful parameter
from the chosen return. Integrating the pair criterion over the
rate slices now proves the first assertion.

For the second assertion use the fully quadratic construction of
Theorem~\ref{thm:conservative-bimolecular} with first rate
$a/M$ and fourth rate $1/(50a)$. The replacement of the last reaction
there leaves the projected field unchanged in the limit. The reduced
fields converge with all fixed finite derivatives jointly in
parameter and space on the compact tubes as $M\to\infty$.
Consequently for each sufficiently large fixed $M$ the unfolded
contact persists, and the same proof gives a positive-measure
parameter set, possibly depending on $M$. Fix one such $M$ and
repeat the slice and pair argument in the three free concentration
coordinates on that class, using local rate coordinates
$(Mk_1,k_2,k_3,k_4-1/(50Mk_1))$. This gives the Borel set
of positive volume at that single mass.
Dilation by $m/M$ carries the mass-$M$ flow to the mass-$m$ flow
with a constant clock change by homogeneity. It preserves positive
relative basin volume and multiplies time-one entropy by $m/M$.
Theorem~\ref{thm:conservative-bimolecular} again gives minimality
in species and reactions.
\end{proof}

\subsection{Observable chaos in the CS6 family}
\label{subsec:cs6-statistics-tangency}
\begin{theorem}[Physical chaos near the CS6 contact]\label{thm:cs6-statistics-tangency}
Keep $(b,c,d)=(1,1/2,1)$ and vary the first reaction rate $a$.
For some $a_\dagger$ with
\[
 |a_\dagger-1.996235657764|<234\cdot10^{-12}
\]
the upward return has a saddle of least period four with a
transversely unfolded quadratic homoclinic tangency.
Every neighborhood of $a_\dagger$ contains a positive Lebesgue measure
set of first rates with an ergodic physical measure of positive
time-one entropy. The same property holds on a set of positive
four-dimensional measure in every neighborhood of
$(a_\dagger,1,1/2,1)$.
\end{theorem}
\begin{proof}
Write $P$ for the upward return to $y=2$ and $F=P^4=(g,f)$ in the
original $(x,z)$ coordinates. The field is
\[
 \dot x=y(ay-x),\qquad \dot y=y(x-z/2),\qquad \dot z=xy-z .
\]
In the normalization of \eqref{eq:normal} this gives $\alpha=2,\ \beta=2a$.
The target \texttt{contacts} verifies the interval tests. We give the verification details because
a fold in a scalar projection alone would not ensure contact with
the stable manifold.

\paragraph{Sections and enclosures.}
The nineteen centers $C_i=(x_i,z_i)$, $0\le i\le18$, and
$a_0$ are the binary64 inputs in \path{code/check_cs6_tangency.cpp}.
Take $r=2^{-25}$, $w=2^{-32}$ and $|a-a_0|\le w$.
The box $B_i$ has radii $(3R_i/5,R_i)$ about $C_i$, with
$R_2=2r$ and otherwise $R_i=r$. The arrows for $F$ are
\[
 2\to2,\qquad 18\to17\to\cdots\to3\to0\to1\to2 .
\]
An arrow sets the target center for the residual calculation.
The saddle is in $B_2$, the critical arc in $B_0$ and its image in
$B_1$. Approximately the three centers $C_2,C_0,C_1$ are
$(2.75572,3.10967)$, $(2.80075,3.23211)$ and $(2.74156,3.10809)$.

Use the same directed second-order CAPD setup as in the 27a
tangency proof, now with variables $(x,z,y-2,a)$ and $\dot a=0$.
Each call checks upward initial and terminal velocities, terminal
section membership and flight time in $(1,40)$.
On each arrow integrate both the center and the whole box with
its parameter interval. On $0\to1$ split at each of the four
returns. If the preceding center has enclosure $p$ and the
derivative over the source has enclosure $D$, take the next
center $m$ at the midpoint of $p$ and enclose the input deviations
by $p-m+D E$, where $E$ is the original deviation box. Include
the unchanged rate coordinate. For each new step intersect the
first derivative enclosure with its value at $m$ plus the Hessian
applied to the deviation box. Recenter the value and derivative at
the actual center image using $p-m$ and these same mean value
bounds. Compose derivatives through order two by the chain rule.
This verifies componentwise center residuals below $2\cdot10^{-10}$
in absolute value. A separate two-return integration on $B_2$
excludes periods one and two. Positivity on the flight tubes follows
from the equations.

\paragraph{Regular arrows and graphs.}
For each source other than $B_0$ put $R=R_i$, $T=R_j$ at the
target, and $(e_x,e_z)=F_{a_0}(C_i)-C_j$.
The following inequalities are checked by interval arithmetic,
including the indicated derivative ranges on the whole box.
With $s=g_z/f_z$ and $b_*=g_x-s f_x$, the checks are
\[
\begin{aligned}
 f_z R+|e_z|+|f_x|3R/5+|f_a|w+T&<0,\\
 |e_x-s e_z|+|b_*|3R/5+|g_a-s f_a|w+|s|T&<3T/5 .
\end{aligned}
\]
Thus for prescribed $x$ and target $z'$ in the boxes we can
solve $f=z'$ uniquely in the source. The second bound puts $g$
inside the target range after eliminating the source $z$ deviation
from the mean value equations. Here the entries may be averages
along the same segment and are enclosed by the same intervals.
On $2\to2$ the cross map $(x,z')\mapsto(g,z)$ has both absolute
row sums below $1/2$, namely $|b_*|+|s|$ and
$(1+|f_x|)/|f_z|$. As in the preceding graph construction, the
two-sided and half-line contractions give a fixed point $q$ of $F$
and its unstable and stable graphs $x=U(z,a)$ and $z=S(x,a)$.
On this box the trace is in $(-4,-2)$ and the determinant has
modulus below $10^{-3}$. Orientation gives positive determinant,
hence saddle multipliers $\lambda,\sigma$ with
$0<|\lambda||\sigma|^2<4\cdot10^{-3}$.

We record the derivative inductions explicitly. For $i\ge2$ start
with $u=U_z\in[.35,.44]$, $|U_{zz}|\le200$, $|U_a|\le4$.
Set $d=f_z+f_xu$, $v=(u,1)$ and $u'=s+u b_*/d$.
The replay proves $d<-1$ and the same bounds on the three outgoing
derivatives
\[
 u',\quad
 \frac{D^2g[v,v]-u'D^2f[v,v]+(g_x-u'f_x)U_{zz}}{d^2},
 \quad g_a-u'f_a+(g_x-u'f_x)U_a .
\]
Here and below $D^2$ denotes spatial derivatives.
For $i=2,1$ pull back a stable graph with
$p=S_x\in[.10,.12]$, $|S_{xx}|\le100$, $S_a\in[4,6]$.
The equation $f=S(g,a)$ has a unique solution on the strip over
the target $z'$ range by the endpoint and height tests and
$D_*=f_z-pg_z<-2.8$. Put $p'=-f_x/f_z+p b_*/D_*$ and $v=(1,p')$.
The three bounds propagate under
\[
 p',\quad
 \frac{S_{xx}(Dg\,v)^2+pD^2g[v,v]-D^2f[v,v]}{D_*},
 \quad\frac{S_a+p g_a-f_a}{D_*}.
\]
The seed graphs at $B_2$ may be taken to be
$x=x_2+.39(z-z_2)$ and $z=z_2+.11(x-x_2)+5(a-a_0)$.
The half-line limit has the same bounds by the smooth contraction
argument for 27a.

At $a_0$ enclose $q-C_2$ by applying $(I-A)^{-1}$ to the
center residual, with $A$ in the derivative enclosure on $B_2$.
The replay checks $|z_{18}-z_2|<r$ and
\[
 |x_{18}-q_x|+.44(|z_{18}-q_z|+r)+4w<3r/5 .
\]
Hence the restriction of $U$ covers the $z$ interval of $B_{18}$
inside that box. Continue it down the chain to obtain $x=V(z,a)$
on $B_0$. Pull $S$ back through $1\to2$ to obtain $z=W(x,a)$ on
$B_1$.

\paragraph{Contact.}
On $B_0$ the centered first derivative bound places the whole
image inside $B_1$. Define
\[
 \Delta(z,a)=f(V(z,a),z,a)-W(g(V(z,a),z,a),a).
\]
The verified bounds are
\[
 |\Delta(z_0,a_0)|<3\cdot10^{-10},\quad
 |\Delta_z(z_0,a)|<2\cdot10^{-7},\quad
 -30<\Delta_{zz}<-10,\quad \Delta_a<-2 .
\]
For the first bound use
\[
 |W(x_1,a_0)-z_1|\le
 \frac{|f(C_1)-q_z-S_x(g(C_1)-q_x)|}{2.8}
\]
with $S_x$ ranging over its enclosure, at $a_0$. Indeed $g(C_1)$
is inside the stable domain and the intervening segment in $z$
lies in the strip by monotonicity of $f$ and the center residual bound. Add the centered image
error of $C_0$ allowing the full $x$ displacement $3r/5$, then
use the slope bound for $W$.
For the remaining tests put $p=W_x$ from the pullback formula,
$u=V_z$, $v=(u,1)$ and $Y=Dg\,v$. Evaluate
\[
\begin{aligned}
 \Delta_z&=Df\,v-pY,\\
 \Delta_{zz}&=D^2f[v,v]-pD^2g[v,v]+(f_x-pg_x)V_{zz}-W_{xx}Y^2,\\
 \Delta_a&=f_a-pg_a+(f_x-pg_x)V_a-W_a .
\end{aligned}
\]
At $z_0$ use the center derivative plus the two mixed Hessian
columns for the $x$ and rate offsets.

Since $10r>2\cdot10^{-7}$, for every rate in the interval there
is a unique interior maximum. Its value has derivative below $-2$,
and its modulus at $a_0$ is bounded by
$3\cdot10^{-10}+2\cdot10^{-7}r<2w$. Thus it vanishes at an
interior parameter. The image is regular by invertibility and
$B_0$ is disjoint from $B_2$, giving the claimed quadratic contact
and transverse unfolding.

Apply Proposition~\ref{prop:unfolded-physical} with $j=4$.
The intermediate $P$ crossings can be kept outside the shrinking exit
rectangle. Indeed on the local passage the other three phases lie
near distinct points of the four-cycle, and on the finite excursion
there are only finitely many intervening crossings, distinct from
the exit by nonperiodicity. Thus the induced return remains a first
return on the section. The positive-measure conclusion in the four
rates follows by the same implicit continuation and measurable
slicing argument using $(b,c,d)$ as the extra coordinates.
\end{proof}

\subsection{Parameter intervals and statistics near the two contacts}
\label{sec:square-response}

\begin{theorem}[Entropy and response near a contact]\label{thm:square-response}
At either contact of Theorems~\ref{thm:square-physical}
and~\ref{thm:cs6-statistics-tangency}, write
$\sigma_*<-1$ for the expanding multiplier, $T_*$ for the physical
period of the saddle and $\pi_*$ for its flow probability. Put
$d_n=|\sigma_*|^{-n}$. Fix $0<\epsilon<1$.
For every sufficiently large $n$ there are two disjoint rate intervals
$J_n^+,J_n^0$ of lengths comparable to $d_n^2$, at distance comparable
to $d_n$ from $a_\dagger$. They lie on the same side of the contact
for fixed $n$, alternating sides with parity.
\begin{itemize}
\item On a Borel subset of $J_n^+$ of relative length at least $1-\epsilon$
there is an ergodic physical measure $\pi$ with
\[
 h_\pi(\phi_1)\asymp \frac{1}{\bigl|\log |a-a_\dagger|\bigr|}.
\]
\item Throughout $J_n^0$ there is a periodic sink with flow
probability $\pi$ and least period $nT_*+O(1)$.
\end{itemize}
For both choices of $\pi$, uniformly in those parameters,
\[
 \left|\log |a-a_\dagger|\right|(\pi-\pi_*)
 \ \longrightarrow\ \frac{\log|\sigma_*|}{T_*}\,\mathcal E
\]
in the dual norm of Lipschitz observables modulo constants on a
common compact set, with the same nonzero functional $\mathcal E$
for the two intervals at a given contact.
The supports converge in Hausdorff distance to the closure of the
homoclinic flow orbit.
\end{theorem}

The following estimate will also be used after restricting one
parameter to a graph. The interval must be chosen before the graph.

\begin{proposition}[Uniform parameter selection]\label{prop:uniform-selection}
Take $I,\eta_*$ from Lemma~\ref{lem:fold-selection}, put
$X=I\times[-1,1]$ and fix sufficiently small $\kappa\ne0$.
For every $0<\epsilon<1$ there are an arbitrarily short closed
interval $J$ containing $\eta_*$ in its interior, a tolerance
$\xi>0$ and bounds $0<h_-<h_+<\infty$ with the following property.
Let $T_\eta$ be orientation-preserving embeddings of a neighborhood
of $X$, jointly $C^3$ and spatially smooth at each parameter, with
\[
 \|T_\eta-(\eta-x^2+\kappa y,0)\|_{C^3(X\times J)}<\xi .
\]
Then $T_\eta(X)\subset\operatorname{int}X$ on $J$. There is a compact
$K_T\subset J$ of length greater than $(1-\epsilon)|J|$ such that
for every $\eta\in K_T$ the map has an ergodic physical SRB
probability in $X$ whose entropy per iterate equals its positive
Lyapunov exponent and belongs to $[h_-,h_+]$. Only $K_T$ and the
probabilities need depend on the embedding family.
\end{proposition}

\begin{proof}
Strict trapping follows by compactness from Lemma~\ref{lem:fold-selection}.
The theorem on p.~353 of \cite{WangYoung2008} gives positive measure.
For the relative estimate we use the final count on p.~439 of its
proof and specify how its constants are chosen.

\emph{Constants before the interval.}
Fix a strict upper bound $K_0$ for the joint $C^3$ norms on a
preliminary interval, large enough also to dominate $1/|\kappa|$.
The one-dimensional map at $\eta_*$ and the limiting family are
fixed. In particular the transversality constant in
\cite[Eq.~(16)]{WangYoung2008} is
$1-(1+(1+2p)^{-1})/(2\eta_*)>0$ by Lemma~\ref{lem:fold-selection}.
Choose the target expansion, recurrence and distortion constants
in the order of \cite[Sections~6.1 and 12.4]{WangYoung2008}.
For the parameter estimates, Proposition~10.1 there uses the
joint norm bound and the fixed growth prefactor $c_2$ for the
continuation radius. Proposition~11.1 fixes the comparison time
and derivative ratio from the limit family. In the distortion
estimate of Appendix~A.26 there, the additional term
$nK^{K\alpha n}e^{-\lambda' n}$ decays exponentially by taking
$K\alpha\log K<\lambda'/2$ with the common bounds. Thus the comparisons
of parameter lengths with orbit lengths and the deletion rates
in Section~12.4 use common bounds. The two remaining smallness
conditions are on the parameter neighborhood and on the upper
bound $b$ for the joint embedding error. In particular the
generation parameter $\theta$ tends to zero with $b$.

\emph{Relative loss.}
By \cite[Sections~13.2C--D, 13.3D and 13.4]{WangYoung2008}, once the
initial conditions of Section~13.1 hold, the deleted fraction
is at most
\[
 C e^{-\alpha n_0}+
 C\sum_{N=2^\ell n_0,\ \ell\ge0}(1+N)
                 \exp(C\theta N-cN),\qquad \alpha,c>0 .
\]
Here $(1+N)\exp(C\theta N)$ bounds the number of critical
continuations counted per interval, and the interval lengths
sum to at most twice the starting length in the enlarged cover.
Allow $C\theta<c/2$. Choose $n_0$ so large that even with
$-cN/2$ in the exponential the bound is below $\epsilon/2$.

\emph{The interval and then the tolerance.}
Shrink $J$ about $\eta_*$ so that the postcritical orbit through
$n_0$ has strict separation from the critical neighborhood in
Section~13.1. Require also $|x_i(J)|<\delta$ through $n_0$,
where $x_i(\eta)=f_\eta^i(0)$. This is possible
by finite-time continuity. For this fixed $J$ the one-dimensional critical
curve has a finite first time of length greater than $3\delta$
as in that section. Indeed put
$p(\eta)+p(\eta)^2=\eta$, $p(\eta)>0$. The function
$x_3(\eta)-p(\eta)$ has a simple zero at $\eta_*$ by the
transverse crossing of $x_1(\eta)=\sqrt{\eta+p(\eta)}$
and the two subsequent regular steps. For $i\ge3$,
\[
 |x_{i+1}(\eta)-p(\eta)|
 =|x_i(\eta)+p(\eta)|\,|x_i(\eta)-p(\eta)|.
\]
While $|x_i(J)|\le3\delta$, the first factor is uniformly
greater than one since $x_i(\eta_*)=p$ and $2p>1$. Thus a
nonzero initial displacement cannot stay in this range forever.
At the first excess the length is at most
$3\delta\sup|f_\eta'|+|J|$ by the mean value theorem. Choose
$\delta$ and then $J$ small enough that this step too stays in
the separated neighborhood of the fixed point. Up to this finite
subdivision time the perturbed critical curves are uniformly close to the
limiting ones for small joint error, by the finite-iterate
comparison of Section~13.1. Thus the first subdivision precedes
a critical return and the separation through $n_0$ persists.
Choose $\xi$ below all these error thresholds and small enough
for the bound on $\theta$. These choices concern the fixed
limit and the upper bounds alone. Inner regularity now gives
the asserted compact restriction.

There is also a uniform positive lower bound on the entropy of
the selected ergodic component per rescaled return.
Indeed \cite[Lemmas~5.4--5.5 and Sections~6.1, 9.4]{WangYoung2008}
give, on the unstable curves used in the construction, backward
tangent contraction over $k$ steps bounded by
\[
 \delta^{-1}K^{K\theta k}e^{-\lambda' k}.
\]
Here $\lambda'>0$ is fixed from the target growth rate, $K$ is
bounded independently of the small embedding error and
$\theta\to0$. This is precisely the free-terminal-time estimate of
Lemma~5.5 passed to the limiting curves in Section~9.4.
It gives contraction with exponent at least $\lambda'/2$.
The measure in Section~9.1, Step~3 is obtained by saturating the
absolutely continuous part on these curves by finite iterates.
At regular points the backward estimate implies a forward exponent
at least $\lambda'/2$, unchanged by finite shifts.
Shrink $\xi$ so the absolute determinant is uniformly below one.
There is then exactly one positive exponent. By the ergodic
component, entropy formula and basin arguments in
Lemma~\ref{lem:fold-suspension}, we can take $h_-=\lambda'/2$
and $h_+$ larger than $\log\sup\|DT_\eta\|$ using the common
derivative bound. This step uses only the rectangle dynamics.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:square-response}]
Use Lemma~\ref{lem:fold-renormalization} with $j=1$ for 27a
and $j=4$ for CS6. Both saddle derivatives have negative trace
and positive determinant. Denote the scalar parameter in the
rescaled quadratic family by $\eta$ and its distinguished value
by $\eta_*=p+p^2$, reserving $a$ for the original rate parameter.
Here $q=\sigma_*^{-n}$, $\mu=\mu_n-q^2\eta/Q_0$ and
$\mu_n/q\to v_*(0)\ne0$ by the centering equation.
The coordinate $\mu$ has nonzero derivative in the chemical rate
$a$. Thus two disjoint fixed nondegenerate compact intervals of
$\eta$ give the claimed interval lengths, locations and parity.
On a small fixed interval about $\eta=0$ the limit map
$(\eta-x^2+\kappa y,0)$ is a strict contraction of a small square
into its interior, choosing $|\kappa|$ sufficiently small.
For example take half-width $1/8$, $|\eta|\le1/32$ and
$|\kappa|<1/8$. The actual rescaled return inherits this property.
Its fixed point gives a periodic sink. The first-return property
excludes a smaller flow period.

For $J_n^+$ apply Proposition~\ref{prop:uniform-selection} with
half the requested loss. The ratio of maximum to minimum absolute
derivative of $\eta\mapsto a$ tends to one on $J$, giving the
stated proportion for large $n$.

\paragraph{Passage times and observables.}
Index the homoclinic section points $(z_\ell)_{\ell\in\mathbb Z}$
using single upward returns along the fixed finite excursion
from $z_0$ to $z_m$, and full $P^j$ steps on both local tails.
For each such flight let $\tau_\ell$ be its duration at contact.
With $\pi_*F=\int F\,d\pi_*$ put
\[
 \mathcal E(F)=
 \sum_{\ell\in\mathbb Z}\int_0^{\tau_\ell}
       (F(\phi_t z_\ell)-\pi_*F)\,dt .
\]
This series converges absolutely and uniformly for
$\operatorname{Lip}(F)\le1$. In fact the centered flight integral
vanishes on the saddle flight and is uniformly Lipschitz in the
starting point and rate on the local chart. This follows by smooth
dependence and transversality, subtracting a constant from $F$
to bound its supremum on the compact tubes. Both tails approach
the saddle geometrically. The distance function to the saddle
orbit shows $\mathcal E\ne0$.

Uniformly over bounded rescaled parameters and input boxes,
the elapsed time for one excursion and $n$ local steps is
$nT_*+O(1)$ and the corresponding centered integral is
$\mathcal E(F)+o(1)$ on the same Lipschitz ball.
Indeed the $m$ excursion flights converge uniformly to the fixed
ones. For the $n$ local flights, the product equations for
$(U_i,V_i)$ give distance at step $i$ to the continued saddle at most
$C(\gamma^i+\gamma^{n-i})$ for some $\gamma<1$ independent of $n$.
The change of the saddle and rate costs $O(nd_n)$ in the sum.
The first and last $k$ local flights converge for fixed $k$ to the
corresponding incoming and outgoing tails by continuity of the
forward and inverse local maps. The remaining centered sum is
bounded by $C(\gamma^k+nd_n)$. The identical estimate for the
roof after subtracting $T_*$ per local step proves the clock bound.
These orbit estimates also prove Hausdorff convergence of the
supports. Every complete block from a point of the section support
lies in the suspension support and approximates every fixed finite
part of the homoclinic orbit, while the middle flights approach
the saddle orbit.

Integrate the uniform estimates against the selected section law
and divide by its mean roof. This gives
$n(\pi-\pi_*)\to\mathcal E/T_*$ in the stated norm.
Since $\bigl|\log |a-a_\dagger|\bigr|=n\log|\sigma_*|+O(1)$,
this proves the asserted limit. The entropy law follows by division
of the return entropy by the same mean roof.
\end{proof}

\subsection{Relative normalization and infinitely many attracting cycles}
\label{sec:square-newhouse}

\begin{theorem}[Infinite sinks on either side of a contact]\label{thm:square-newhouse}
For each contact of Theorems~\ref{thm:square-physical}
and~\ref{thm:cs6-statistics-tangency}, in every one-sided
neighborhood on either side of $a_\dagger$ a set of scalar
parameters of Hausdorff dimension at least $1/2$ gives infinitely
many distinct hyperbolic attracting periodic orbits in a common
compact subset of the open orthant.
\end{theorem}
\begin{proof}
We use \cite[Definition~1.1 and Proposition~1.4]{BergerDeSimoi2016}
for H\'enon-like families of small determinant. To apply this result
directly we need a relative error estimate in the second coordinate.
Use the local coordinates, excursion, centering $\mu_n$ and signed
quantity $q=\sigma(0)^{-n}$ of Lemma~\ref{lem:fold-renormalization}.
Abbreviate $C_0=C(0)$ and $D_0=W_w(0,0,0)\ne0$, the latter by
invertibility. Set
\[
 \begin{aligned}
 u_n^0&=\lambda(\mu_n)^n
 K_n(W(0,0,\mu_n),v_*(\mu_n);\mu_n),\\
 \mu&=\mu_n+q^2 s/Q_0,\qquad
 w=qx/Q_0,\qquad u=u_n^0+q^2y/(Q_0 C_0),\\
 b_n&=C_0D_0\,\lambda(0)^n/q .
 \end{aligned}
\]
The exit map $T_s$ has the form
\[
 (x',y')=(x^2+s+y+A_{n,s}(x,y),\ b_n(x+B_{n,s}(x,y))),
\]
where $\|A_n\|_{C^4}+\|B_n\|_{C^4}\to0$ jointly in $(x,y,s)$
on every fixed compact box.
Indeed the earlier product estimates hold through order five by
replacing the fourth powers of $1+n$ by fifth powers. In the first
component $u_n^0=o(q^2)$, so subtracting the centering equation
and multiplying by $Q_0/q^2$ gives the asserted first coordinate
exactly as in the earlier rescaling. In the second component put
\[
 \begin{aligned}
 J&=K_n(W(u,w,\mu),v_*(\mu)+qx'/Q_0;\mu),\\
 J_0&=K_n(W(0,0,\mu_n),v_*(\mu_n);\mu_n).
 \end{aligned}
\]
Since $K_n$ tends to projection on its first argument in $C^5$,
$(J-J_0)/q\to D_0x/Q_0$ in $C^4$ by the integral difference
formula. Also $\lambda(\mu)^n/\lambda(0)^n\to1$ and
$(\lambda(\mu)^n-\lambda(\mu_n)^n)/\lambda(0)^n=O(nq^2)$
in these norms. Subtracting $u_n^0$ from the second output and
dividing by $q^2 b_n/(Q_0 C_0)$ proves the relative estimate.

Take $-3<s<1$ and multiply both errors by a fixed smooth cutoff
equal to one on $[-4,4]^2$ and supported inside $[-5,5]^2$.
These extensions are global diffeomorphisms for large $n$.
Their determinants divided by $-b_n$ converge uniformly to one
and they agree with the polynomial diffeomorphism off a compact
set, so each is a proper local diffeomorphism of degree of absolute
value one. This verifies Definition~1.1 and the small determinant
condition of the cited proposition. All periodic orbits lie in
$(-4,4)^2$. Indeed the maximum absolute coordinates $X,Y$
on such an orbit satisfy
$Y\le |b_n|(X+1)$ and $X^2\le X+4+Y$.
Hence every sink supplied by the proposition is a sink of the
actual exit return. Each gives a distinct attracting flow cycle,
by the first-return property on the box. All the corresponding
flights for large $n$ stay in common compact tubes in the open
orthant by the excursion and local passage estimates in
Theorem~\ref{thm:square-response}.
The conversion back to the rate is bi-Lipschitz for each fixed
$n$. Since $\mu_n/q\to v_*(0)\ne0$, the whole parameter interval
approaches the contact from alternating sides. Taking arbitrarily
large $n$ of each parity proves the bound, even using only the
dimension estimates tending to $1/2$ as $|b_n|\to0$ in the proof
of the cited proposition.
\end{proof}

\section{Physical measures and coexistence at common rates}
\label{sec:two-physical}

We start with a single adjustable rate. Each newly chosen sink
persists in an open interval, leaving room for the next choice.
To obtain two physical measures we need a second independent
direction in rate space. We verify this independence in 27a
before transferring the argument to CS6 and to conserved mass classes.

\subsection{Physical chaos and arbitrarily many sinks at the same rates}
\label{sec:physical-coexistence}

We first keep finitely many sinks while choosing another
homoclinic contact. This one-parameter construction will also
let us prescribe sinks in one of two disjoint return domains
in the two-parameter argument below.

\begin{theorem}[Finite coexistence in a scalar family]\label{thm:physical-coexistence}
For each of the scalar families in Theorems~\ref{thm:square-physical}
and~\ref{thm:cs6-statistics-tangency}, every one-sided neighborhood
of the contact contains a nonempty open interval $J$ with the
following property. For every integer $k\ge1$, every nonempty
open subinterval of $J$ contains a set of rates of positive
Lebesgue measure for which the flow simultaneously has
\begin{itemize}
\item at least $k$ distinct hyperbolic attracting periodic orbits,
\item an ergodic physical measure of positive time-one
metric entropy.
\end{itemize}
The corresponding $k+1$ ergodic probabilities have pairwise disjoint statistical basins
of positive volume. Their supports may all be required to lie in
any prescribed neighborhood of the original closed homoclinic
orbit set, by choosing $J$ sufficiently close to the contact.
For each finite $k$ the simultaneous property holds on a set
of positive four-dimensional volume in every rate neighborhood
of either contact.
\end{theorem}

\begin{proof}
Use the extended H\'enon-like family $T_s$ of
Theorem~\ref{thm:square-newhouse} with one fixed sufficiently
large outer passage length $n$, choosing its parity for the
desired side of the original contact. For CS6 use $P^4$ and the
phase separation in Theorem~\ref{thm:cs6-statistics-tangency}.

\paragraph{Dense secondary contacts.}
By \cite[Theorem~2.3(ii) and the periodic approximation in
Section~2.2]{BergerDeSimoi2016}, there is an open interval of $s$ near
$-2$ in which parameters with nondegenerately unfolded quadratic
homoclinic tangencies of periodic saddles are dense. Here the
family hypotheses hold by the relative $C^4$ normalization and
the global extension already proved. Take a relatively compact
open subinterval and let $J$ be its image in chemical rates.

For the density assertion, the theorem first gives at each
parameter a transversely unfolding contact of stable and unstable
arcs of a point in a continued hyperbolic basic set. The point
need not be periodic. Approximate it by periodic points in that
set. The corresponding arcs and their continuations converge
locally in $C^2$ in arc and parameter coordinates. Indeed the
local plaques have uniform bounds through order three on a
smaller parameter interval by the contracting graph equations,
and the given pieces are obtained by fixed finite iterates.
Equivalently, on each half-orbit solve for bounded displacements
in stable and unstable coordinates with the free coordinate at
the endpoint prescribed. The linear part has bounded inverse
by geometric summation in the two directions, uniformly on
the basic set. On a smaller common ball the nonlinear remainder
composed with this inverse is contracting, giving the derivative
bounds by implicit differentiation. At each fixed iterate the
base orbits converge, so a diagonal limit on finite strings and
uniqueness give the asserted plaque convergence. The two equations
setting the graph difference and its first spatial derivative
to zero have invertible Jacobian in position and parameter.
Thus the approximating periodic contacts occur arbitrarily close
with both nondegeneracies intact.

\paragraph{Returning from the extension.}
Every bounded complete orbit of $T_s$, including the entire
secondary homoclinic orbit, stays strictly inside the box of
agreement with the genuine chemical return. Indeed the coordinate
suprema satisfy
\[
 Y\le |b_n|(X+1),\qquad X^2\le X+4+Y,
\]
just as for periodic orbits, by taking suprema over all integer
times. Thus $X<3$, $Y<1$ for large $n$. On $[-4,4]^2$ write
$M=\sup\|DT_s\|$ and $d=\sup|\det DT_s|$, taking the suprema
also over $s$. We have $M=O(1)$ and $d=o(1)$ as $n$ increases.
For any periodic saddle of period $p$, its contracting and expanding
multipliers therefore satisfy
\[
 0<|\lambda||\sigma|^2
   =|\det DT_s^p|\,|\sigma|\le(dM)^p<1.
\]
In particular there is no restriction on the secondary period.

Each periodic contact now admits the rescaling of
Lemma~\ref{lem:fold-renormalization} applied to
$T_s^p$ and a fixed finite excursion. The smaller return is
genuine. The other $p-1$ phases stay away from its exit during
the local passage by choosing the saddle charts small and disjoint.
The remaining finite excursion points are separated from the exit
by nonperiodicity. All these pieces stay inside $(-4,4)^2$ by
the preceding margin and continuity, using convergence to the
saddle on the tails. Between outer returns the original chemical
section cannot revisit the smaller exit by the outer first-return
property. Consequently the smaller return and its actual roof
can be used directly for the chemical flow.

\paragraph{Keeping earlier sinks.}
In any given open subinterval choose such a periodic contact.
Rescale at it with a sufficiently long local passage. As in the
contraction argument of Theorem~\ref{thm:square-response}, an
open parameter interval arbitrarily close to this contact has
a hyperbolic sink. Its least period in outer returns is the fixed
excursion length plus the local passage length times $p$, by
the first-return property. Thus one may require this period to
exceed any given bound. Keep a smaller open interval of persistence
inside the given subinterval. By density choose another periodic
contact in this smaller interval and repeat, each time increasing
the period beyond all previous ones. After $k$ steps there is
an open interval throughout which all $k$ sinks persist. Distinct
outer cycles give distinct chemical cycles by first return.

Choose one more periodic contact inside this common interval.
Write $\eta_*=p_*+p_*^2$, with $p_*^3+2p_*^2=2$ and $p_*>0$,
for the preperiodic parameter of
Lemma~\ref{lem:fold-selection}. Use the statistical
part of the rescaling proof at $\eta_*$ to obtain a parameter set
of positive measure still inside the common interval.
The parameter changes are smooth local
diffeomorphisms. The suspension gives the claimed physical
measure. Its entropy distinguishes it from the periodic
probabilities, which are mutually distinct, and convergence of
empirical probabilities makes the basins disjoint.

All outer visits in this construction have $w=O(|q|)$ and
$u=O(q^2)$ in the original exit coordinates. The finite-excursion
and geometric tail bounds of Theorem~\ref{thm:square-response}
thus give the claimed localization uniformly, regardless of the
number of subsequent rescalings. Finally, at the last periodic
contact the finite collection of sinks persists under all small
changes of the four rates. That contact also continues over the
three extra rates by its two nondegeneracies. Applying the same
positive-measure slice and measurable pair argument used for
independent rates gives the volume claim.
\end{proof}

The interval $J$ is independent of $k$. The subsets of successful
rates inside it may depend on $k$.

\begin{corollary}
At the simultaneous parameters the $k+1$ flow probabilities
can be chosen mutually singular yet of diameter
$O(d_n/n)$ in the Lipschitz dual norm of
Theorem~\ref{thm:square-response}, uniformly in $k$.
Here $n$ is the outer passage length and $d_n=|\sigma_*|^{-n}$
uses the original saddle. Each probability is at distance
comparable to $1/n$ from the original saddle measure.
\end{corollary}
\begin{proof}
Distinct ergodic flow probabilities are mutually singular by
the ergodic theorem. Every outer return used above starts in
the same $O(d_n)$ exit box at the same rate. For any two of
these returns, the finite excursion differences are $O(d_n)$.
On the local passage both prescribed endpoint differences are
$O(d_n)$, so the product equations bound the differences at
step $i$ by $C d_n(\gamma^i+\gamma^{n-i})$ for some $\gamma<1$.
Thus the roof and every flight integral of a unit Lipschitz
observable normalized to vanish at a fixed point differ over
the two complete returns by $O(d_n)$. Every probability in the
theorem is a suspension over outer returns, by splitting each
induced return into its consecutive outer returns and averaging
their visits. Taking ratios of the averaged integrals and roofs
of order $n$ gives the diameter bound. The common nonzero
first-order response of Theorem~\ref{thm:square-response}
applies to all these outer returns by its uniform proof.
\end{proof}

\subsection{Two independent rate directions at the 27a contact}

\begin{lemma}\label{lem:square-ratio}
At the contact of Theorem~\ref{thm:square-physical}, the splitting
of the manifolds and the saddle index
$R=\log(1/|\lambda|)/\log|\sigma|$ have independent differentials
in chemical rates. Each of the four chemical rates separately
unfolds the contact. More precisely, use the family
\[
 (k_1,k_2,k_3,k_4)=(a,1,1,(1+t)/(100a)).
\]
Along its contact curve $a=a(t)$ at $t=0$ the quantity needed
for the secondary index is
$-240<L'(0)<-220$, where $L=-\log|\lambda\sigma|$.
The same calculation gives the additional estimates
\[
 -240<R'(0)<-90,\qquad
 -0.6<\left.\frac{d}{dt}\log|\sigma|\right|_{t=0}<-0.3 .
\]
\end{lemma}
\begin{proof}[Computer-assisted proof]
Multiplying the first two rates by $b$ and the last two by $d$
takes a solution $X(\tau)$ to $(b/d)X(b\tau)$ by homogeneity
of the linear and quadratic terms. Thus $a=k_1/k_2$ and
$1+t=100ak_4/k_3$ parametrize the rates up to concentration
and time scaling. In the displayed family divide concentrations by
$((1+t)/50,a(1+t)/50,a)$. The equations of the contact proof
are unchanged except for
\[
 50\dot u=(1+t)(2y-(1+u)(1+u+e^{-H})).
\]
Let $G(a,t)$ be the minimum value of $\Delta$ in that proof.
All strict local inequalities persist for sufficiently small $t$,
and we evaluate derivatives at $t=0$.

The verifier \path{code/check_square_ratio.cpp}, run by
\texttt{make contacts}, uses the boxes
of the original tangency certificate. It adjoins $\dot t=0$ and
uses CAPD order 22 first returns with the same direction, flight
time and terminal speed tests. For the 29 first derivatives it
uses \texttt{C1HORect2Set} and \texttt{computeDP}. On regular
arrows it verifies $|f_t|<530$ and $|g_t|<1/10$.
The bound one on the unstable graph derivative thus propagates
also for $t$, since $.1+.005+.001(530+1/3)<1$.
For either parameter $j$, the interval $[-600,600]$ is checked
invariant under the stable pullback
\[
 B\longmapsto
 \frac{B+[-1/4,1/4]g_j-f_j}{f_H-[-1/4,1/4]g_H}
\]
on the full saddle box. Apply this enclosure twenty times to
bound $S_j$ more tightly. Propagate $(0,[-1,1])$ through the
three excursion arrows by the inhomogeneous first derivative
rule in the contact proof. Subtract $S_yY_j+S_j$ from $L_j$.
At the minimum there is no contribution from its displacement
since $\Delta_H=0$. The verified bounds are
\[
 -131<G_a<-126,\qquad 120<G_t<133 .
\]
Hence $a'(0)=-G_t/G_a$. Holding the three other chemical rates
fixed, the first two partial derivatives of the splitting are
nonzero multiples of $G_a+G_t/a<0$, and the other two are
nonzero multiples of $G_t$. This proves all four transversality
claims at the same parameter.

For the saddle derivatives one further order 22
\texttt{C2Rect2Set} return appends the integral $L$ of
$1+(1+t)(2(1+u)+e^{-H})/50$ starting at zero.
At the fixed point $q$ we have $\det DP=e^{-L}$ by Liouville's
formula, since the incoming and outgoing section speeds coincide.
The horizontal and vertical radii used for this integration are
$2^{-27},2^{-34}$. Indeed
\[\begin{gathered}
 |q_H-p|\le(10^{-10}+.2b+50w)/2.9<2^{-27},\\
 |q_y-y_0|\le10^{-11}+.0002\,2^{-27}+.005b+.02w<2^{-34}
\end{gathered}\]
by the fixed point equation. Here $q_H,q_y$ denote coordinates.
Write $T=\operatorname{tr}DP(q)$ for the spatial return trace
and use primes for differentiation along the contact. The code
solves
\[
 (I-DP)q'=P_a a'+P_t
\]
and computes $L',T'$ by applying the respective differentials
to $(q',a',1)$ in section and parameter variables. The second
derivative convention for the trace is the same as in the
contact proof. With $U=\log|\sigma|$ the identities are
\[
 \sigma=\frac{T-\sqrt{T^2-4e^{-L}}}{2},\qquad
 \lambda=e^{-L}/\sigma,\qquad
 U'=\frac{T'+\lambda L'}{\sigma-\lambda},\qquad
 R'=\frac{L'U-LU'}{U^2}.
\]
The checks give $181<L<182$, $-240<L'<-220$, $-3<\sigma<-2$
and the displayed derivative bounds. This proves independence
on the two-dimensional quotient and therefore in rate space.
\end{proof}

\subsection{Independent contacts and quantitative volume estimates}
\label{sec:double-physical}

Two independent contacts let us prescribe the two passage lengths
separately. This gives bounds on the ratio of the entropies and on
the volume of successful rates in Corollary~\ref{cor:entropy-separation}.
The construction for arbitrary multiplicities in
Section~\ref{sec:orbit-tree} uses a single fold repeatedly.

\begin{theorem}[Two independent homoclinic contacts]\label{thm:double-contact}
In a smooth two-parameter family of section diffeomorphisms,
suppose a saddle fixed point with $-1<\lambda<0$, $\sigma<-1$
and $|\lambda||\sigma|^2<1$ has both a transverse homoclinic
point and a transversely unfolded quadratic
homoclinic contact. Suppose along the contact curve the derivative
of $R=\log(1/|\lambda|)/\log|\sigma|$ is nonzero.
Arbitrarily close along that curve there are two distinct quadratic
homoclinic contacts to the same saddle with independent critical-value
differentials. Their local passages and excursions can be chosen
to give two separate first returns under simultaneous rescaling.
\end{theorem}

\begin{figure}[htbp]
\centering
\includegraphics[width=\linewidth]{contact_geometry.png}
\caption{Independent contacts in Theorem~\ref{thm:double-contact}.
In separate oriented local charts the model separations are
$w_i^2+\mu_i$. Solid curves show contact, dashed curves show
$\mu_1>0$ and $\mu_2<0$. The axes at right are the two
contact loci in critical-value coordinates. This is a schematic
of the local equations, without a chemical rate scale.}
\label{fig:contacts}
\end{figure}

\begin{proof}
Use the coordinates and cross relations of
Lemma~\ref{lem:fold-renormalization}. Write
$(\mu,t)$ for parameters with $\mu$ the critical value and
$t$ the remaining parameter, centered at the initial contact.
First restrict to $\mu=0$. All estimates on the local cross maps
$K_j,H_j$ hold with $t$ derivatives by the same product estimates.
Write $v_*,u_*$ for the nonzero exit and entry coordinates and
$W,Z$ for the fixed excursion. Here
\[
 Z(u,w)=Cu+Qw^2+O(u^2+|uw|+|w|^3),
 \qquad W(0,0)=u_*,
\]
where $w=v-v_*$ and $CQ\ne0$.

Fix one transverse orbit. Its departure $(0,v_r)$ and arrival $(u_r,0)$
are away from the saddle and continue smoothly for small $t$.
At its arrival the continued image of the unstable axis is a
graph $u=A(v,t)$ with $A(0,t)=u_r$. At departure the pullback of
the stable axis is a graph $v=B(u,t)$ with $B(0,t)=v_r$.

\paragraph{A second contact on the first contact curve.}
Follow the auxiliary excursion, take $k$ local steps, follow the
original excursion, take $l$ local steps and then follow the
auxiliary excursion again. The incoming unstable graph and target
stable graph at the middle excursion have equations
\[
 u=\lambda^k A_k(w,t),\qquad
 v_{\rm target}=\sigma^{-l} B_l(u_{\rm target},t),
 \qquad A_k\to u_r(t),\quad B_l\to v_r(t)
\]
in $C^2$ on small fixed neighborhoods. For the first equation
solve $v=\sigma^{-k} H_k(A(v,t),v_*+w)$ at the initial end of
the local passage and substitute in $K_k$. For the second solve
$u=\lambda^l K_l(u_{\rm target},B(u,t))$ and substitute in $H_l$.
The implicit derivatives are bounded by convergence of the cross
maps.

Thus take the critical value $D_{kl}(t)$ near $w=0$ of
\[
 Z(\lambda^k A_k,w)
  -\sigma^{-l} B_l(W(\lambda^k A_k,w),t).
\]
The critical point is unique locally, has nonzero second derivative
and lies at $w=O(e)$, $e=|\lambda|^k+|\sigma|^{-l}$. Uniformly,
\[
 D_{kl}=C u_r\lambda^k-v_r\sigma^{-l}+o(e),
\]
with derivative of the error $o((k+l)e)$ as $k,l\to\infty$.
Indeed Taylor expansion at $w=0$ gives the value estimate, and
in its parameter derivative one holds the critical point fixed
by stationarity. Differentiating either power costs at most
$O(k+l)$ times its modulus.

Take $k$ large and choose $l=kR(0)+O(1)$ with parity making
the two leading terms before subtraction of equal sign. The log
ratio of their moduli is
\[
 F(t)=\log|C u_r/v_r|+(l-kR(t))\log|\sigma(t)|.
\]
It is bounded at zero and $F'(t)/k\to-R'(0)\log|\sigma(0)|\ne0$
uniformly for $|t|\le M/k$ with each fixed $M$. For $M$
large this range includes a subinterval with endpoint values
$-1,1$ and $|F|\le1$. On it
$D_{kl}/(v_r\sigma^{-l})=\exp F-1+o(1)$ with derivative error
$o(k)$. Hence the second contact occurs at a simple zero.
The two critical values therefore have independent differentials
in the full parameter plane. Transporting the comparison back
to the departure and arrival axes changes the differential
only by a nonzero factor. Indeed a defining function of a regular
graph, pulled back by a diffeomorphism, differs from any other
regular defining function by a smooth unit, and the derivative
along the comparing arc vanishes at contact.

\paragraph{Separation.}
The second orbits contain points tending to the auxiliary departure
as $k\to\infty$, whereas that departure is outside the original
homoclinic closure by transversality. The primary closure varies
continuously by its geometric tails. Thus fix a sufficiently large
$k$ giving two distinct orbits. Take one exit on each unstable
tail in the straightened chart. Each exit has positive distance
from all the other section visits of both orbits and the saddle,
since each orbit accumulates only at the saddle. Use small disjoint
exit neighborhoods. For each of the two rescalings the intermediate
visits avoid both neighborhoods. Indeed the finite excursion and
any fixed number of initial and terminal local visits converge to
the corresponding visits on that homoclinic orbit. The remaining
local visits are uniformly close to the saddle by the bound
$C(\gamma^i+\gamma^{n-i})$, $\gamma<1$. These estimates are
uniform on fixed compact rescaled boxes as parameters approach
the double contact. Hence each induced return to its exit is
also a first return to the union of the two exits whenever it
lands back in its box.
\end{proof}

\paragraph{Two-parameter normalization.}
Return to the single primary contact. Use local parameters
$(\mu,t)$ where $\mu$ is its transverse critical value and $t$
varies along the contact. This calculation applies with either
sign of the expanding multiplier. For 27a use the coordinates
of Lemma~\ref{lem:square-ratio}. In the relative
normalization of Theorem~\ref{thm:square-newhouse} now set
\[
 q(t)=\sigma(0,t)^{-n},\qquad
 b_n(t)=C_0(t)D_0(t)
       \bigl(\lambda(0,t)\sigma(0,t)\bigr)^n .
\]
Subscripts zero on excursion coefficients mean evaluation at
$\mu=0$ for the current $t$. Reflect both rescaled coordinates
and put $s=-\eta$. The maps on compact boxes become
\[\begin{gathered}
 T_{n,\eta,t}(x,y)=
 \bigl(\eta-x^2+y+A_n(x,y,\eta,t),\
       b_n(t)(x+B_n(x,y,\eta,t))\bigr),\\
 \|A_n\|_{C^4}+\|B_n\|_{C^4}\longrightarrow0
\end{gathered}\]
jointly including $t$ on a small fixed interval.

Work on a closed parameter box where
the strong dissipation inequalities have strict margins. In the
cross relations the errors of $K_n,H_n$ from the projections, with
any fixed finite number of derivatives, are polynomial in $n$
times an exponentially small bound, by the product proof with
the extra parameter. Relative derivatives of either nonzero
multiplier power, in particular $q(t)$, cost at most powers of
$n$. The centering equation gives $\mu_n(t)=O(|q(t)|)$ uniformly
and $\partial_t^j\mu_n=O((1+n)^{d_j}|q(t)|)$ at each fixed order
by implicit differentiation. Indeed comparison of the two powers
of $\sigma$ at $\mu_n$ and zero costs $\exp(O(n|\mu_n|))$,
which tends uniformly to one by the initial exponential estimate.
Thus for $\mu=\mu_n(t)-q(t)^2\eta/Q_0(t)$ the ratios of the
multiplier powers at $\mu$ to those at $0$ tend to one with
these derivatives, by taking logs of their absolute values.
After subtracting the centering identities, the normalized
differences in the first component and $(J-J_0)/q$ in the second
are integrals of derivatives against the scaled increments.
Their leading terms are unchanged, and each remainder contains
a cross-map error, a factor $q$, a multiplier-ratio error or
a power bounded by $|\lambda(\mu,t)\sigma(0,t)^2|^n$.
All are exponentially small even after polynomial losses.
This gives the stated joint convergence with the same implicit
solve for the first coordinate as before.

\begin{lemma}\label{lem:secondary-27-contact}
For the normalized maps $T_{n,\eta,t}$ above with $1.87<\eta<1.90$,
for all large $n$ there is a contact curve $\eta=\eta_n(t)$
converging in $C^1$ to a constant $\eta_0$ in this interval.
There the fixed saddle near $(p_\eta,0)$, $p_\eta+p_\eta^2=\eta$,
$p_\eta>0$, has both a quadratic homoclinic contact unfolding
transversely in $\eta$ and a transverse homoclinic point.
Both entire orbits stay in $(-3,3)^2$.
\end{lemma}
\begin{proof}
Write $f(x)=\eta-x^2$, $g(x)=\sqrt{\eta-x}$, $p=p_\eta$.
There is a unique $\eta_0\in(1.87,1.90)$ with
\[
 \eta^2-\eta=\sqrt{\eta+p}.
\]
Indeed $0.95<p<0.97$, the left side passes from below to above
the right side and has strictly larger derivative since
$p'=1/(1+2p)$. At this parameter the critical orbit is
\[
 0\longmapsto\eta\longmapsto-(\eta^2-\eta)
 \longmapsto-p\longmapsto p.
\]
The zero of $f^4(x)-p$ at $x=0$ is quadratic since only the
first step is critical. Its value has nonzero $\eta$ derivative
there since $f^3(0)+p=\eta+p-(\eta^2-\eta)^2$ crosses zero
simply and $f^4(0)-p=(p-f^3(0))(p+f^3(0))$.
The other route $-p\mapsto p$ is regular with a backward
orbit on the positive branch. Indeed both $0$ and $-p$ have
pasts $g^j(x)$ converging to $p$. The second iterate of $0$
and the third of $-p$ lie inside $[.65,1.3]$ by substitution,
where $g$ maps strictly inside with $|g'|<.67$.
All the intermediate branch derivatives are nonzero.

We justify persistence despite the singular limiting map
$(x,y)\mapsto(f(x)+y,0)$. At $(p,0)$ its eigenvalues are
$-2p,0$. The fixed point persists by the implicit function theorem.
On a small fixed box around it solve the first output for
$x$ given $y,x'$. The limiting cross map is
$(y,x')\mapsto(0,\sqrt{\eta+y-x'})$, with derivative row
sums near $0,1/p$. In the maximum norm giving $y$ weight four,
the second bound becomes $5/(8p)<1$. On a small weighted box
centered at the continued fixed point the cross maps are thus
uniform contractions into the box. On half-lines the same
argument as for the original saddle gives local stable and
unstable graphs converging in joint $C^2$ by the geometric
inverse series for implicit derivatives. For the limiting
map the unstable graph is $y=0$ and the stable graph is
$x=\sqrt{\eta+y-p}$.

Follow a fixed sufficiently long finite segment of each indicated
past from that local unstable graph. Since every intermediate
derivative is nonzero, its continued image is a graph over $x$
near $0$ or $-p$, converging in joint $C^2$ to height zero.
After respectively four steps or one step, subtract the stable
graph evaluated at the outgoing height from the outgoing abscissa.
The resulting differences converge in joint $C^2$ to
$f^4(x)-p$ and $f(x)-p$. The first and its spatial derivative
have a regular common zero in $(x,\eta)$ and the second a regular
spatial zero. The implicit function theorem gives the asserted
curve and transverse orbit. The finite segments and both local
tails stay inside the stated box by their limiting margins.
\end{proof}
\begin{lemma}\label{lem:secondary-27-index}
On the secondary contact $\eta=\eta_n(t)$ of
Lemma~\ref{lem:secondary-27-contact}, let $\lambda_n,\sigma_n$
be the contracting and expanding multipliers of the continued
fixed saddle of $T_{n,\eta,t}$. Its index
$R_n=\log(1/|\lambda_n|)/\log|\sigma_n|$ has derivative different from zero
at $t=0$ for all sufficiently large $n$. With
$L(t)=-\log|\lambda(0,t)\sigma(0,t)|$ for the primary saddle
and $p+p^2=\eta_0$, $p>0$,
\[
 \lim_{n\to\infty}\frac{R_n'(0)}n
       =\frac{L'(0)}{\log(2p)}<0 .
\]
\end{lemma}
\begin{proof}
The fixed points tend in $C^1$ to $(p,0)$ by joint convergence,
$\eta_n\to\eta_0$ in $C^1$, and invertibility of the limiting
fixed point equation. The expanding eigenvalue is simple and
tends in $C^1$ to the constant $-2p$. The determinant relative
to $-b_n(t)$ at these points tends to one in $C^1$, directly
by differentiating the displayed relative normalization.
Consequently along the secondary contact
\[
 -\log|\lambda_n\sigma_n|
    =nL(t)-\log|C_0(t)D_0(t)|+o_{C^1}(1).
\]
Divide by $n\log|\sigma_n|$ and add $1/n$ to obtain
$R_n/n\to L(t)/\log(2p)$ in $C^1$. The last derivative
bound of the saddle calculation in Lemma~\ref{lem:square-ratio}
gives $-240<L'(0)<-220$. Also both secondary multipliers are
negative by orientation preservation and
$|\lambda_n||\sigma_n|^2\to0$.
\end{proof}
\begin{theorem}[Two physical measures for 27a]\label{thm:double-physical}
In 27a take rates $(a,1,1,(1+t)/(100a))$ in the order of
Theorem~\ref{thm:square-physical}. In every neighborhood of
$(a_\dagger,0)$ from Theorem~\ref{thm:square-physical}, a
positive planar measure set of $(a,t)$ gives two ergodic physical
measures of positive time-one metric entropy with
disjoint compact supports in the open orthant. This holds
separately on either side of the continued contact curve and
on a set of positive four-dimensional volume in every neighborhood
of the contact rate vector.
\end{theorem}
\begin{proof}
In equilibrium units the coefficient $1/50$ in the $\dot u$
equation becomes $(1+t)/50$. Use the outer H\'enon normalization
of Theorem~\ref{thm:square-newhouse} with large fixed passage
length and $s=-\eta$. The center has
$\mu_n/\sigma(0,t)^{-n}\to v_*(0,t)\ne0$ and the parameter
displacements from it are $O(|\sigma(0,t)|^{-2n})$.
Since $\sigma(0,t)<-1$, either side is obtained by fixing
the parity of the passage length. Lemmas~\ref{lem:secondary-27-contact}
and~\ref{lem:secondary-27-index} verify the hypotheses of
Theorem~\ref{thm:double-contact} for the outer return. All
constructions stay inside its box of agreement since the two
chosen homoclinic orbits and their saddle have a compact margin
there. First return to this box excludes any extra chemical
section visits to the smaller exits. Fix one of the resulting
double contacts inside the prescribed neighborhood. Use the two critical
values $\mu_1,\mu_2$ as local parameters centered there. For each
excursion its own $v_{*,i}$ continues the critical point of the
outgoing transverse component along the unstable axis, and
$Q_i\ne0$ denotes its quadratic coefficient at the double contact.

Use a common local passage length $n$ and $q=\sigma(0,0)^{-n}$.
For $i=1,2$ let $c_{i,n}(\mu_{3-i})$ solve the centering
equation of the original rescaling with the other parameter fixed.
These functions tend to zero in $C^4$ by the product estimates
and implicit differentiation, and $c_{i,n}(0)=O(|q|)$.
Solve simultaneously
\[
 \mu_i=c_{i,n}(\mu_{3-i})-q^2\eta_i/Q_i,\qquad i=1,2 .
\]
On fixed compact $\eta$ boxes this is a contraction on a small
closed parameter square for large $n$. The solution is a smooth
change of parameters with invertible derivative, $\mu=O(|q|)$
and all positive-order derivatives through order three $O(q^2)$
by implicit differentiation. In particular
$\sigma(\mu)^{-n}/q\to1$ with these derivatives.

Use the original rescaling separately at each exit, with
$w_i=-qx_i/Q_i$, $u_i=r_i q^2 y_i$. Both maps converge jointly
in $C^3$ including both parameters to
\[
 (x_i,y_i)\longmapsto
 (\eta_i-x_i^2+\kappa_i y_i,0),\qquad \kappa_i\ne0 .
\]
Indeed in each matching equation subtract its centering identity
at the same value of $\mu_{3-i}$. The change in its own parameter
is exactly $-q^2\eta_i/Q_i$, so the derivative tending to zero
of the centering right side absorbs the parameter-only error
even after division by $q^2$. The remaining product and Taylor
bounds apply with both parameters by the same chain rule.

Choose $r_i$ small and fixed intervals about $\eta_*$ as in
Proposition~\ref{prop:uniform-selection}. Each map traps its rectangle.
For all large $n$, at each fixed other parameter the good set
of $\eta_i$ has relative length above $3/4$, by the uniform
parameter exclusion argument there. The success conditions are
measurable by the pair-of-orbits criterion used for independent
rates, applied separately to starts in the two rectangles
with section area and actual suspended empirical probabilities.
Indeed the returns and roof functions are smooth on these compact
families, and the same convergence and ergodicity tests apply.
Fubini gives simultaneous success on at least half the area.
The two compact suspended trapping intersections are disjoint.
Otherwise a common orbit would have to visit both exits, contrary
to the first-return separation. The suspension and flow-box
argument gives positive three-dimensional basin volume for each.

Finally apply the concentration and clock changes of
Lemma~\ref{lem:square-ratio}. The resulting four parameters $(a,t,b,d)$ are smooth
local rate coordinates since $b=k_2$, $d=k_3$, $a=k_1/k_2$ and
$1+t=100a k_4/k_3$. Thus the positive-area conclusion gives
positive four-dimensional volume.
\end{proof}

\begin{corollary}[Two physical measures and sinks for 27a]\label{cor:double-physical-many-sinks}
The two physical measures in Theorem~\ref{thm:double-physical}
can coexist with any prescribed finite number of distinct hyperbolic
periodic sinks on a set of positive rate volume in the same neighborhoods.
\end{corollary}
\begin{proof}
At a double contact keep $\mu_1=0$ and use $\mu_2$ as parameter.
In the second exit apply the H\'enon normalization and the proof
of Theorem~\ref{thm:physical-coexistence} up to the last periodic
contact, before statistical selection.
This gives the prescribed sinks and a further quadratic
homoclinic contact unfolding transversely along $\mu_1=0$.
Its saddle is strongly dissipative by the determinant estimate
there. The first contact has remained exact. Thus its critical
value and the new contact value have independent differentials,
and all selected sinks persist near their common zero.

For separation choose the second-exit normalization sufficiently
deep from the outset. All bounded full orbits of that extension,
including the new saddle and contact orbit, have successive outer
blocks avoiding a fixed neighborhood of the first marked exit by
the separation proof. They also stay disjoint from the entire
first homoclinic closure, since visits to the second exit are
recurrent with bounded gaps for fixed outer depth and the first
closure avoids that exit. More explicitly, the second orbit is
contained in the finite union of the compact flight segments
of bounded complete outer orbits through the second box, whereas
the first orbit and saddle have no second-box visit. The two
compact closures therefore have positive distance. The further
rescalings inherit separation by the finite excursion and
geometric tail argument.

Apply the simultaneous statistical proof, now with separate saddle
multipliers and $q_i=\sigma_i(0,0)^{-n}$ for the two local passages.
The second saddle may be periodic, so take its period map for
local steps and keep the other phases out of its exit as in the
periodic contact argument. In the joint centering equations use
$q_i^2$ for the $i$th parameter displacement. With
$d=\max_i|q_i|$ the solution is $O(d)$ with positive-order
derivatives $O(d^2)$ through order three. The two powers relative
to $q_i$ still tend to one with derivatives since $nd\to0$.
For each equation subtract the centering identity at the current
other parameter, leaving a displacement of order $q_i^2$ in
its own parameter even when $|q_i|\ll d$. Hence the separate
rescalings converge jointly as before and the same intersection
of the two high-relative-measure sets proves the claim.
\end{proof}

\begin{corollary}\label{cor:entropy-separation}
The two positive entropies in Theorem~\ref{thm:double-physical}
and Corollary~\ref{cor:double-physical-many-sinks} can have ratio
greater than any prescribed $H>1$ on a set of positive rate volume.
More precisely, fix the independent pair of contacts just before
statistical selection, and fix $\beta_1,\beta_2\ge1$. Every
sufficiently small radius-$r$ ball about these rates contains a
set of planar area $\gtrsim r^{2(\beta_1+\beta_2)}$ in the two
controls, or volume $\gtrsim r^{2+2(\beta_1+\beta_2)}$ in four
rates, on which the two measures satisfy
\[
 h_i\asymp(\beta_i\log(1/r))^{-1}\qquad(i=1,2).
\]
The entropy comparison constants can be chosen independently of
the fixed $\beta_i$. In particular without a ratio requirement
the volume lower bound is of order $r^6$.
\end{corollary}
\begin{proof}
Use separate passage lengths
\[
 n_i=\left\lceil\frac{\beta_i\log(1/r)}{\log|\sigma_i|}\right\rceil+N
\]
with $\sigma_i$ evaluated at the pair of contacts. The joint
proof only needs $\max n_i\max |q_i|\to0$ for the multiplier
comparisons, with $q_i=\sigma_i^{-n_i}$. We have
$|q_i|\asymp r^{\beta_i}$, so a fixed sufficiently large $N$
puts the whole box inside the ball with room for two independent
scale intervals of length comparable to $r$. Implicit
differentiation gives the absolute Jacobian from the two
rescaled parameters to the critical values as
\[
 (1+o(1))\,|q_1q_2|^2/|Q_1Q_2|.
\]
All further coordinate changes have Jacobians bounded away from
zero. By Theorem~\ref{thm:square-response} the selected return
entropies are bounded above and below by fixed positive constants,
and the roofs are comparable to $n_i$. Include the resulting
flow entropy bounds in the Borel pair test. Taking arbitrarily
small relative losses on both coordinate lines proves the
estimates by Fubini, even with relative success arbitrarily
close to one in the resulting curved boxes. Taking $\beta_1=1$
and $\beta_2$ sufficiently large gives the ratio assertion.
\end{proof}

\subsection{Independent contacts in the CS6 family}

\begin{lemma}\label{lem:cs6-contact-det}
At the period-four contact of Theorem~\ref{thm:cs6-statistics-tangency}
let $G$ denote the critical value of the graph difference $\Delta$ in
that proof. Keep $c=1/2,d=1$ and vary $a,b$. Write $L=-\log\det DF(q)$
at the continued fixed saddle of $F=P^4$. On the curve $G(a(b),b)=0$
at $b=1$,
\[\begin{gathered}
 -3.7<G_a<-3.3,\qquad -3.3<G_b<-2.8,\\
 -1<a'(1)<-.7,\qquad 23<\frac{d}{db}L(a(b),b)<33 .
\end{gathered}\]
Thus splitting and log determinant are independent. Of the four
rates exactly $a,b,c$ unfold the contact individually.
\end{lemma}
\begin{proof}[Computer-assisted proof]
Replace $x$ by $bx$ and retain the symbol $x$ in the new coordinates.
The equations and augmented scalar are
\[
 \dot x=by(ay-x),\qquad \dot z=xy-z,\qquad
 \dot y=y(x-z/2),\qquad \dot h=1+by,\quad h(0)=0.
\]
At the fixed point the integrated scalar equals $L$ by Liouville's
formula, since the divergence of the spatial field is
$\dot y/y-1-by$ and the endpoint section speeds agree.
All strict graph and return estimates persist locally with $b$.

The verifier \path{code/check_cs6_ratio.cpp}, run by
\texttt{make contacts}, uses the nineteen boxes
and the entire $a$ interval of the original contact proof, at $b=1$.
It adjoins $\dot a=\dot b=0$, uses CAPD order 22 with
\texttt{C1HORect2Set} and takes four upward returns from each box,
checking both endpoint speeds and total time in $(1,40)$.
The corrected derivative from \texttt{computeDP} includes the
return-time contribution to $h$.

Write $F=(g,f)$. On all unstable arrows the parameter derivative
bound $|U_b|\le50$ propagates by the same formula as for $U_a$
in the contact proof. For each $j=a,b$ the pullback of a stable
graph with derivatives $(p,S_j)$ sends them to
\[
 \left(\frac{p g_x-f_x}{f_z-pg_z},\
       \frac{S_j+p g_j-f_j}{f_z-pg_z}\right).
\]
The replay checks invariance of $|S_j|\le100$ at the saddle
using $p\in[.10,.12]$ from the original proof. Starting with these
intervals it iterates this pair enclosure twenty times on $B_2$
then once on $B_1$ to bound $(W_x,W_j)$. Stationarity gives
\[
 G_j=f_j-W_xg_j+(f_x-W_xg_x)V_j-W_j
\]
on $B_0$, with $|V_a|\le4$, $|V_b|\le50$. This gives the first
two bounds and $a'=-G_b/G_a$.
On $B_2$ solve
\[
 (I-DF)q'=F_a a'+F_b
\]
by the two by two inverse formula. The checks give $40<L<41$
and the claimed bound on $L'$ by applying the integrated scalar's
differential to $(q'_x,q'_z,0,a',1,0)$ in the order
$(x,z,y-2,a,b,h)$.

By \eqref{eq:normal}, general chemical rates have the same
normalized equations as this slice at $a/(2c),b/(2c)$.
Thus the $c$ derivative of the continued splitting, up to a
smooth nonzero factor at contact, is $-2(aG_a+bG_b)\ne0$.
Changing $d$ alone acts by concentration and clock changes.
\end{proof}

\begin{theorem}[Two physical measures and sinks for CS6]\label{thm:cs6-double-physical}
In every neighborhood of $(a_\dagger,1)$, keeping $c=1/2,d=1$,
a positive planar measure set of $(a,b)$ gives two ergodic
physical measures of positive time-one metric entropy
with disjoint compact supports in the positive orthant.
This holds separately on either side of the continued contact
curve and can include any prescribed finite number of distinct
hyperbolic periodic sinks. It holds on sets of positive
four-dimensional measure in every neighborhood of the contact rates.
\end{theorem}
\begin{proof}
Use the two-parameter relative normalization above with $t=b-1$,
now based on $F=P^4$. The contact has negative multipliers and
$|\lambda||\sigma|^2<.004$. The signed centers obey
$\mu_n/\sigma^{-n}\to v_*\ne0$, while the outer parameter windows
have width $O(|\sigma|^{-2n})$ at $t=0$. Thus either side may
be selected by the parity of the outer passage length $n$.
The intervening section phases avoid the outer exit by the
period-four separation in Theorem~\ref{thm:cs6-statistics-tangency}.

Lemma~\ref{lem:secondary-27-contact} uses only the normalized
family, so again gives a transverse orbit and an unfolded
quadratic contact at a secondary saddle. Its expanding multiplier
tends to $-2p<-1$ and the determinant is positive by orientation,
so its stable multiplier is negative. The determinant tends to
zero, giving strong dissipation. The proof of
Lemma~\ref{lem:secondary-27-index} now gives the opposite sign,
\[
 \lim_{n\to\infty}\frac{R_n'(0)}n
       =\frac{L'(1)}{\log(2p)}>0,
\]
where $L'(1)$ denotes differentiation on the primary contact
curve in $b$. Only nonvanishing matters. In
Theorem~\ref{thm:double-contact} one still chooses the parity
of $l$ to match the signs and reverses the order of the two
endpoint values of the log ratio if necessary.
Fix the outer length first. The resulting double contact can be
chosen close enough to its secondary contact to remain on the
chosen side. The two simultaneous rescalings, measurable
intersection and separation proof of Theorem~\ref{thm:double-physical}
now apply, as does Corollary~\ref{cor:double-physical-many-sinks}.
Finally the map from the slice and two positive parameters $c,d$
to the full rates is $(a,b,c,d)\mapsto(2ca,2cb,c,d)$.
It has nonsingular derivative and preserves the asserted properties
by \eqref{eq:normal}.
\end{proof}

\subsection{Independent contacts on every mass class}
\label{sec:conservative-double}

\begin{theorem}[Finite coexistence on every mass class]\label{thm:conservative-double}
Use the fully quadratic version of
Theorem~\ref{thm:conservative-bimolecular}, in the order
\[
 X+W\longrightarrow2W,\qquad Y+W\longrightarrow2Z,\qquad
 X+Z\longrightarrow2X,\qquad 2Z\longrightarrow Y+Z.
\]
There are positive rate vectors with the following property.
In every neighborhood of each such vector, for every prescribed
finite $k$, a Borel set of positive four-dimensional volume gives
two ergodic physical measures of positive time-one
entropy and at least $k$ distinct hyperbolic attracting periodic
orbits on \emph{every} total-mass class $m>0$. On each class the
$k+2$ probabilities have pairwise disjoint compact supports in
the positive orthant and pairwise disjoint basins of positive
relative volume. For each successful vector these probabilities
can also be taken ergodic and physical for the time-one map
outside a countable exceptional set of masses.

The rate conclusion holds in relative Lebesgue measure on each
coordinate slice through the indicated vectors varying at least
one rate from each pair $\{1,2\}$ and $\{3,4\}$. In particular two
independent rates suffice. After fixing the common clock by
$k_3=1$ the successful set has positive three-dimensional volume.
The species and reaction counts are simultaneously minimal under
positive linear conservation.
\end{theorem}

\begin{proof}
Use coordinates
\[
 (k_1,k_2,k_3,k_4)=b\left(a\epsilon,\epsilon,1,
                                  \frac{1+t}{50a}\right).
\]
Their inverse is $b=k_3$, $\epsilon=k_2/k_3$, $a=k_1/k_2$,
$1+t=50ak_4/k_3$. On the reference class of mass $1/\epsilon$
divide the field by $b$ and eliminate $W$. Writing $S=X+Y+Z$
gives
\[
 \left(\begin{array}{c}
 -aX(1-\epsilon S)+XZ\\
 -Y(1-\epsilon S)+(1+t)Z^2/(50a)\\
 2Y(1-\epsilon S)-XZ-(1+t)Z^2/(50a)
 \end{array}\right).
\]
At $\epsilon=0$ this is the family of
Theorem~\ref{thm:double-physical}. The last reaction has half
the original change and twice its rate. All derivatives converge
on compact positive tubes, which have $S<1/\epsilon$ for
sufficiently small positive $\epsilon$.

\paragraph{Continuation before parameter selection.}
Fix one of the double contacts constructed in the proof of
Theorem~\ref{thm:double-physical}, with outer passage sufficiently
long that the secondary saddle has $-2<\sigma<-1$ and
$0<|\lambda||\sigma|^2<1$. Choose the double contact close
enough to the simple contact to retain the auxiliary transverse
orbit. The same continuation argument applies to any fixed
choice of the finite excursions satisfying these strict bounds.
Keep a compact neighborhood of the saddle and all three closed
orbit sets inside the region of genuine outer return.
The outer map and its roof continue smoothly on this neighborhood.
Indeed the transverse hitting equations continue each of the
fixed finite flights. The intermediate passages avoid the outer
exit by a strict margin on a slightly smaller compact neighborhood,
using transverse flow boxes at the ends. Thus the continued
returns still record successive visits to the outer exit along
these itineraries.

The two critical values $\mu=(\mu_1,\mu_2)$ extend smoothly in
$(a,t,\epsilon)$ by smooth dependence of the local saddle manifolds,
finite excursions and nondegenerate critical points. Invertibility
of $\partial_{(a,t)}\mu$ continues their common zero to a curve
$(a(\epsilon),t(\epsilon))$. The strict multiplier bounds and
the separation of the two exits persist. The finite excursion
pieces have strict margins and the local tails are uniformly
close to the continued saddle beyond a fixed number of steps,
as in Theorem~\ref{thm:double-contact}. A marked exit of the
composite orbit can still be separated from the closed simple
and transverse orbit sets. We continue these geometric data
before selecting any sinks or physical measures.

Take any sufficiently small positive $\epsilon$ on this curve
and any $b>0$. With $\ell_i=\log k_i$,
\[
 \begin{aligned}
 da&=a(d\ell_1-d\ell_2),\\
 dt&=(1+t)(d\ell_1-d\ell_2-d\ell_3+d\ell_4),\\
 d\epsilon&=\epsilon(d\ell_2-d\ell_3).
 \end{aligned}
\]
On each indicated pair of free coordinates the first two rows
have determinant of modulus $a(1+t)$. The contribution from
$\partial_\epsilon\mu\,d\epsilon$ is $O(\epsilon)$ since the
contact was fixed before continuation. Hence the critical values
are independent on every such pair.

\paragraph{Selection and transport.}
On each two-parameter slice apply the proof of
Corollary~\ref{cor:double-physical-many-sinks} in these two critical
values. Along $\mu_1=0$ the second exit supplies the prescribed
sinks and one further transversely unfolding contact. At that
contact the first critical value and the new splitting are
independent. The simultaneous rescalings therefore give positive
area in every neighborhood while retaining the sinks and
separating the two expanding supports. Every expanding probability
gives zero mass to every sink basin by ergodicity and positive
entropy, so its support misses these open basins.

A trajectory $q(s)$ at mass one gives $m q(ms)$ at mass $m$
by homogeneity. This transports the physical measures and basins,
preserves the section multipliers and multiplies time-one entropies
by $m$. In particular using a rate-dependent reference mass costs
no rate parameter. For larger coordinate slices continue the common
zero over the other free rates by the implicit function theorem.
On the unit simplex use the measurable pair-of-orbits test
from the proof of Theorem~\ref{thm:double-physical}, allowing
starts anywhere and requiring the limiting measure to be supported
in a specified compact set. Applying this separately to two
disjoint finite unions of closed rational boxes in the interior
in free coordinates and taking the countable union detects existence
of two such measures with disjoint compact interior supports. Existence
of at least $k$ distinct interior hyperbolic sinks is open by
continuation. Thus the joint condition is Borel and Fubini gives
the stated volumes.

For an ergodic flow probability at unit mass, only countably
many $m>0$ can make $\phi_m$ nonergodic. Indeed a nonconstant
$\phi_m$-invariant function in $L^2$ yields a nonzero frequency
$j/m$ by Fourier expansion of its translates over $[0,m]$,
since the constant mode is flow invariant. Distinct frequencies
give orthogonal eigenfunctions in separable $L^2$. For any other
$m$, a subsequential empirical limit $\nu$ of $\phi_m$ at a
flow-basin point is $\phi_m$-invariant. Its translates averaged
over $[0,m]$ give the flow probability. Extremality among
$\phi_m$-invariant probabilities and continuity in time imply
that $\nu$ equals this probability. Compactness of the simplex
then gives convergence. Take the union of the exceptional sets
for the $k+2$ measures and use dilation. Finally minimality follows
from Lemma~\ref{lem:planar-entropy} and Corollary~\ref{cor:four}
by the variational principle.
\end{proof}

\section{Physical chaos with infinitely many attracting cycles}
\label{sec:infinite-coexistence}

The quantifier on the number of cycles now changes. We construct
a single rate vector supporting infinitely many sinks while a
separate return domain supports a physical measure of positive
entropy. The first step keeps the sinks on a smooth parameter graph.
The last step separates a family of such graphs to estimate Hausdorff
dimension in the original rates.

\subsection{Infinitely many sinks on a smooth parameter graph}
\label{sec:fat-graph}

The two independent contacts allow us to reserve one excursion
for an expanding physical measure while selecting sinks at the
other. The statistical parameter must still vary over a set of
positive length after infinitely many sink selections. We first
construct a smooth graph on which the total loss of length can
be made arbitrarily small. We will then vary the graph itself.

\begin{lemma}[A smooth parameter graph with infinitely many sinks]
\label{lem:fat-graph}
Let a smooth family of surface diffeomorphisms have parameters
$(s,t)$ near $\{0\}\times J$, $J$ a compact nondegenerate interval.
Suppose along $s=0$ a continued saddle fixed point has negative
multipliers with $1<|\sigma|<2$ and $0<|\lambda||\sigma|^2<1$.
Assume it has both a continued transverse homoclinic orbit and a
continued quadratic homoclinic contact unfolding transversely in
$s$, with fixed finite excursions and smooth charts. Given
$\epsilon>0$ there is an arbitrarily $C^3$-small smooth graph $s=h(t)$
with infinitely many distinct hyperbolic sinks at every $t$ in
a compact subset of $J$ of length at least $(1-\epsilon)|J|$.
The construction can be confined to any open neighborhood of
the saddle and the two closed homoclinic orbit sets, in the space
of parameter and phase point.
\end{lemma}

\begin{figure}[htbp]
\centering
\includegraphics[width=\linewidth]{sink_graph.png}
\caption{Two steps of Lemma~\ref{lem:fat-graph}, with the base
interval rescaled to $[0,1]$ and vertical displacements magnified.
The illustration removes relative lengths $1/8$ and $1/12$ on
successive steps. The new graph remains in the first sink window
on the retained core. The widths illustrate the construction and
are independent of the chemical parameter values.}
\label{fig:graphs}
\end{figure}

The key is to put a new homoclinic contact of the \emph{original}
saddle inside a window where a sink already exists. This allows
the same construction to start again while the sink persists.
We first connect the original saddle to an auxiliary saddle by a
tangency, then connect them in the reverse direction transversely.
Pulling the second connection back toward the first produces
the required homoclinic contact.

There are two scales to track. The parameter intervals on which
the construction works shrink only inversely with the passage
length. On each interval the change of the parameter graph is
exponentially small. This difference in scales will let us join
the pieces smoothly.

Throughout the next three lemmas assume the hypotheses of
Lemma~\ref{lem:fat-graph} and fix the open neighborhood there.
Use the local axes and finite excursion $(W,Z)$ of
Theorem~\ref{thm:double-contact}, centering the critical value
coordinate $\mu$ at $s=0$. All quantities in the next choice of
lengths are evaluated at $\mu=0$ and depend smoothly on $t$.
Write $(0,v_r),(u_r,0)$ for the departure and arrival of the
transverse orbit and $C=Z_u$, $Q=Z_{ww}/2$ at the contact.
The coordinate $w$ measures displacement from the critical
departure $v_*$. Write $R=\log(1/|\lambda|)/\log|\sigma|$.
The construction below needs no derivative condition on $R$.

\begin{lemma}[A sink and a tangency to an auxiliary saddle]
\label{lem:graph-incoming}
For every sufficiently large $k$ of the parity making
$Q C\lambda^k u_r>0$, partition $J$ into equal intervals of
length comparable to $\delta/k$, where $\delta>0$ is fixed
and sufficiently small. On each interval one can choose an
integer $n$ so that
\[
 q=\sigma^{-n},\qquad
 B=Q C\lambda^k u_r/q^2\in[.50,2.10].
\]
In the rescaled window
\[
 \mu=\mu_n(t)-q^2\eta/Q,\qquad -.21\le\eta\le .69 ,
\]
the return consisting of the contact excursion and $n$ local
steps has a hyperbolic sink and a saddle. In the interior of
this window the original unstable manifold has a quadratic
contact with the stable manifold of the new saddle, unfolding
transversely in $\eta$. Its parameter graph $\eta=\eta(t)$
has uniformly bounded derivatives of each fixed order after
rescaling the interval to unit length.
\end{lemma}

\begin{proof}
At the interval center, increasing $n$ by one multiplies $B$ by
$|\sigma|^2<4$. Thus we can take the first $n$ giving
$B\ge .51$ there, which gives $B<2.04$. We have
$n=kR(t)/2+O(1)$ at the center and
$|(\log B)'|=O(k)$, proving the assertion after shrinking
$\delta$. All fixed orders of derivatives of $B$ in the unit
interval coordinate are bounded independently of $k$ and the
interval.

Use the $n$-passage rescaling of the original contact with
centering $\mu_n$ as in Lemma~\ref{lem:fold-renormalization}.
In the given window the spatial coordinates are
\[
 w=-qx/Q,\qquad u=q^2 y.
\]
Here and below $q,Q$ retain their values at $\mu=0$.
By the joint rescaling estimates the return converges on fixed
compact boxes to
\[
 (x,y)\longmapsto(\eta-x^2-Q C y,0),
\]
with any fixed finite number of derivatives, including in
$\eta$ and the unit interval coordinate. Indeed the product
and centering arguments apply to any fixed finite order in a
smooth family. Write $P=(1+\sqrt{1+4\eta})/2$, so
$\eta=P^2-P$. There is a hyperbolic sink near $(P-1,0)$ and
a saddle near $(-P,0)$, uniformly since $.70\le P<1.48$.
Indeed the limiting derivative matrices have eigenvalue pairs
$(2(1-P),0)$ and $(2P,0)$ respectively, with
$|2(1-P)|<.96$ and $2P\ge1.40$.
The sink has least original period $n$ plus the fixed excursion
length by first return.

After the transverse excursion and $k$ local steps the original
unstable manifold has equation $u=\lambda(\mu,t)^k A_k(w,\mu,t)$
as in the double contact proof. On bounded $x$ intervals it
therefore has scaled height $y=B/(QC)+o(1)$, with the same
derivative estimates, since $k|\mu|\to0$ exponentially.
In particular its image has leading first coordinate
$\eta-x^2-B$. Near $(-P,0)$ the local stable graph of the new
saddle converges smoothly to the inverse negative branch solving
$\eta-x^2-Q C y=-P$. This follows by the same weighted cross-map
argument as in Lemma~\ref{lem:secondary-27-contact}, with
$2P\ge1.40$ and a sufficiently large vertical weight.
The difference after one return between the first coordinate
and the stable graph at the outgoing height is consequently
\[
 P^2-B-x^2+o(1).
\]
This estimate is used only near $x=0$, $P^2=B$, where the
image is in the graph chart. The inequalities $P(-.21)^2=.49<.50$
and $P(.69)^2>2.10$ place every limiting contact in the interior.
More precisely, $B-\sqrt B$ increases on $[.50,2.10]$.
Its lower clearance is $.71-\sqrt{.50}>.00289$ and its upper
clearance is $\sqrt{2.10}-1.41>.039$.
The derivative $d(P^2)/d\eta=2P/(2P-1)$ is positive and the
second $x$ derivative tends to $-2$. The value and slope
equations thus have a smooth solution giving a quadratic
contact unfolded transversely in $\eta$. The implicit function
theorem gives uniform bounds
through order three in the unit interval coordinate. The same
argument applies to any fixed order by taking one more derivative
of the comparison.
\end{proof}

\begin{lemma}[A transverse connection back to the original saddle]
\label{lem:graph-outgoing}
For all sufficiently large $k$ in Lemma~\ref{lem:graph-incoming},
the unstable manifold of the new saddle crosses the stable
manifold of the original saddle transversely throughout the
rescaled window. On each parameter interval this connection
can be chosen smoothly with one fixed finite itinerary.
\end{lemma}

\begin{proof}
The choice of $B$ leaves no control over the parity of $n$.
To recover sign control, aim at the original transverse departure
after $n-d$ local steps.
Choose a bounded positive integer $d$, constant on each interval,
so that
\[
 Q\operatorname{sgn}(q)(\sigma^d v_r-v_*)>c>0.
\]
This is possible uniformly by negative expansion and $v_r\ne0$.
With $h=|q|$, prescribe $x=-z/\sqrt h$ and $|y|\le e_0$
for a fixed small $e_0>0$. The equation to hit the original
stable manifold is, as in the outgoing graph of the double
contact proof,
\[
 Z(q^2y,w)=\sigma(\mu,t)^{-(n-d)}
     B_{n-d}(W(q^2y,w),\mu,t),\qquad B_{n-d}\to v_r .
\]
Here $B_{n-d}$ denotes the cross-relation graph function,
distinct from the scalar $B$. Divide by $h$, using
$\mu_n/q\to v_*$. The equation becomes
\[
 z^2=Q\operatorname{sgn}(q)(\sigma^d v_r-v_*)+o(1)
\]
with a small $C^1$ error on compact $z,y$ boxes.
The positive root gives a stable arc $x=-L(y)$ with
$L\asymp h^{-1/2}$ and bounded slope. Indeed before division
the $y$ derivative is $O(h^2)$, so $L'=O(\sqrt h)$.

Pull this arc back repeatedly on the negative branch of the
$n$-passage return, written $(F,G)$ in the scaled coordinates.
Uniformly for $|y|\le e_0$, $|x|\le A h^{-1/4}$, for any
fixed $A$, one has
\[
 \begin{aligned}
 F&=\eta-x^2-QCy+o(1+x^2),&
 F_x&=-2x+o(1+|x|),\\
 F_y&=-QC+o(1),&
 |G|+|G_x|+|G_y|&=o(1).
 \end{aligned}
\]
To see this extension of the compact estimates, solve the
matching equation for the outgoing local coordinate
$v_n=v_*-qF/Q$. The change of $Z$ from its centered value
is $O(q^2(1+x^2))$ and the change in $W$ is $O(h(1+|x|))$.
Since $\partial_2H_n\to1$ and $\partial_1H_n\to0$,
the solution has $v_n-v_*=O(h(1+x^2))=O(\sqrt h)$.
In the divided equation the cubic Taylor remainder is
$O(h(1+|x|^3))$, with $x$ derivative $O(h(1+x^2))$
and $y$ derivative $O(h(1+|x|))$. Implicit differentiation
therefore gives the two displayed first derivatives, and
$G=\lambda(\mu,t)^n K_n/q^2$ gives the remaining bounds.
Only inputs of size $O(h^{-1/4})$ are needed to pull back
the first arc of size $O(h^{-1/2})$.

Here are details ensuring that the same finite pullback works
smoothly throughout each parameter interval. Fix a small
$r>0$ with $P-r>.65$, within the horizontal size of the new
saddle chart. For a graph $x=-L(y)$ with $L\ge P-r$, bounded
slope, and $L\le C_0 h^{-1/2}$, solve
\[
 F(-X,y)+L(G(-X,y))=0,\qquad X\ge P-r .
\]
At $X=P-r$ the left side is at least
$(2P-1)r-r^2-O(e_0)-o(1)>0$ for small $e_0$. At
$X=A h^{-1/4}$ it is negative for $A^2>2C_0$.
Its $X$ derivative is strictly below $-1.2$.
Thus the graph remains in the same class, choosing a common
slope bound larger than $2+2\sup|QC|$ and $C_0$ large enough
initially. In fact for a fixed input slope bound $M$ the
output slope is at most $(\sup|QC|+o(1)(1+M))/1.2$ by
implicit differentiation, and $Ah^{-1/4}<C_0h^{-1/2}$.
Its new maximum is at most
$C\sqrt{1+\max L}$. This recurrence brings the maximum into
a fixed bounded interval after finitely many steps uniformly
on each parameter interval for the fixed $k,n$. On a bounded
interval the new maximum is at most
$\sqrt{\eta+\max L}+O(e_0)+o(1)$.
The square-root map fixes $P$ and has derivative uniformly below
one on $[P-r,\infty)$ if $r$ is sufficiently small. Hence after
further steps the graph lies entirely in the local saddle chart
with $|X-P|\le r$. The unstable graph there converges in $C^1$
to $y=0$, so the two graphs cross transversely. All solves
are smooth on the whole parameter interval.
\end{proof}

\begin{lemma}[Renewal of the homoclinic contact inside the sink window]
\label{lem:graph-renewal}
On each interval of Lemma~\ref{lem:graph-incoming}, there is a
smooth parameter graph of transversely unfolding quadratic
homoclinic contacts to the original saddle. Along the graph
the new sink and the original transverse orbit persist, and
all three orbits stay in the prescribed neighborhood. For any
fixed finite $r\ge3$ the graph in the original coordinate $s$
can be chosen exponentially small in $k$ in the $C^r$ norm
with respect to $t$.
\end{lemma}

\begin{proof}
For fixed lengths on a given interval, Lemma~\ref{lem:graph-outgoing}
gives an arc of the original stable manifold crossing the local
unstable graph of the new saddle. Pull it back sufficiently many
additional iterates near the new saddle. It converges to the
new local stable graph through the incoming contact, in $C^4$
jointly with the two parameters. To spell this out, in straightened
new saddle coordinates $(U,V)$ the crossing arc reads
$V=b(U)$ near $U=0$. One may first bring the crossing closer
to the saddle by a fixed number of inverse iterates, uniformly
on the compact family. For $m$ further steps its preimage solves
\[
 V_m=b(\lambda_{\rm new}^{m} K_m(U_0,V_m)),\qquad
 V_0=\sigma_{\rm new}^{-m} H_m(U_0,V_m).
\]
The first solve is contracting and the second tends to zero
through four derivatives by the product estimates. Here the
new multipliers also satisfy strong dissipation since the
derivative tends to a rank-one matrix with expanding eigenvalue
$2P$. The stable segment at the incoming contact can equivalently
be carried a fixed number of steps forward into this smaller
chart before pulling the approximation back. These choices
are uniform by compactness, with no derivative bound uniform
in $k$ needed at this stage. For convergence of the new contact
graph through order $r$, approximate the arcs through order $r+1$
before applying the two-equation implicit function theorem. The
product estimates hold to each fixed order for the finitely many
compact families at this stage.

Consequently the critical value and slope equations for the
incoming arc against the approximating arc still have a regular
solution. This gives a quadratic homoclinic contact of the original
saddle unfolding transversely in $\eta$, hence in $s$. Take $m$
large enough that the new contact graph is arbitrarily close in
$C^r$ in the unit interval coordinate to the above heteroclinic
one. The sink is still present throughout. The original
transverse orbit persists by openness. All the indicated itineraries
stay in the prescribed open neighborhood for large $k$, then
large $m$. In fact the $n$-passage pieces, including the extended
branch, have exit and next exit deviations at most $O(\sqrt{|q|})$
in unscaled coordinates. The $k$ and $n-d$ pieces use the two
original excursions at their corresponding ends. Each local
passage is close to its endpoint tails and the original saddle
by the product estimates. The additional passages near the new
saddle consist of such blocks as well. This gives containment
regardless of how many blocks occur.

Finally the coordinate change back from $\mu$ to $s$ has bounded
derivatives and vanishes at $\mu=0$ for every $t$. Both the
centering $\mu_n$ and the term $q^2\eta/Q$ are exponentially small
in $k$ even after polynomial derivative losses. Returning from
the unit interval to $t$ costs at most $O(k^r)$ through order
$r$. This proves the exponential estimate.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:fat-graph}]
Apply Lemma~\ref{lem:graph-renewal} on the intervals of
Lemma~\ref{lem:graph-incoming} with $r=3$.
Fix a sequence of positive losses $\epsilon_j<1/2$
summing to less than $\epsilon$. At the first stage keep a closed
central proportion $1-\epsilon_1$ of each interval. Multiply the
correction by a smooth cutoff equal to one on a neighborhood of
this core and zero near the endpoints. Its derivatives cost only
polynomial factors in $k$ for the fixed loss. Thus the global
$C^3$ change is arbitrarily small, and on every retained closed
interval there is a continued contact and a sink.

At each subsequent stage work separately on the finitely many
retained intervals. Straighten the current graph by subtracting
it from $s$, and use the new critical value coordinate there.
The new contact is to the original fixed saddle, so strict
multiplier bounds and the original transverse orbit are retained
by choosing all changes small. Each stage starts with smooth
data on a neighborhood of each compact core. Its constants may
depend on that stage. Choose $k$ sufficiently large afresh so that
the new sink period exceeds all previous periods and the new
$C^3$ change after cutoff is as small as desired. Retain central
proportions $1-\epsilon_j$ and keep the graph unchanged off the
previous cores. Choose a summable budget for the changes,
reducing the remaining budget after each step below half the
uniform persistence radius of all selected hyperbolic sinks
on the retained compact cores, including their containment in
the prescribed neighborhood. Thus the graphs converge in $C^3$,
all sinks persist on the nested intersection, and the total
length lost is at most $|J|\sum_j\epsilon_j$. This proves the
lemma with $C^3$ convergence. For a smooth limit bound the
stage-$j$ changes also in $C^{j+3}$ by $2^{-j}$. The same
argument uses only finitely many more derivatives at each stage.
\end{proof}

\subsection{A positive-length coexistence set on a smooth curve}
\label{sec:surface-curve}
\paragraph{The primary family.}
Let $f_{\mu,\tau}$ be a jointly smooth two-parameter family of
orientation-preserving embeddings of an open subset of an oriented
surface into the surface, defined near $(\mu,\tau)=(0,0)$.
Suppose a saddle fixed point has multipliers
\[
 0<|\lambda|<1,\qquad |\sigma|>1,\qquad |\lambda||\sigma|^2<1
\]
and a nontrivial quadratic homoclinic tangency at the origin of
parameter space. Require the entire homoclinic orbit and its limit
to lie in the domain. Assume that the signed critical value of the
separation of the two arcs has nonzero differential. Use this value
as $\mu$ and a smooth coordinate along the contact as $\tau$.
For the continued saddle on $\mu=0$ assume
\[
 \mathcal L(\tau)=-\log|\lambda(0,\tau)\sigma(0,\tau)|,\qquad
 \mathcal L'(0)\ne0 .
\]
This condition concerns the Jacobian at the primary saddle. The
index derivative needed in Theorem~\ref{thm:double-contact} will
be obtained at a different saddle.

\paragraph{From the primary family to secondary saddles.}
Choose a departure and arrival on the two local axes. The finite
excursion between them is an embedding on a neighborhood by
compactness and injectivity. The proof of
Lemma~\ref{lem:fold-renormalization} with saddle period one
therefore applies. Its local products and its exclusion of earlier
visits use only iterates of the embedding. For outer passage length
$n$, set $q(\tau)=\sigma(0,\tau)^{-n}$. The relative normalization
in the proof of Theorem~\ref{thm:square-newhouse} and its
two-parameter estimate preceding Lemma~\ref{lem:secondary-27-contact}
give, after reflection,
\[
 \begin{aligned}
 \mu&=\mu_n(\tau)-q(\tau)^2\eta/Q_0(\tau),\\
 T_{n,\eta,\tau}(x,y)&=
  (\eta-x^2+y+A_n,\ b_n(\tau)(x+B_n)),\\
 b_n(\tau)&=C_0(\tau)D_0(\tau)e^{-n\mathcal L(\tau)} .
 \end{aligned}
\]
Here $Q_0$ is the quadratic coefficient, $C_0=Z_u$ and $D_0=W_w$
at the fold in the excursion coordinates. They are nonzero by
quadratic contact and invertibility. The errors tend to zero in
joint $C^4$ on fixed compact boxes. The parameter derivatives
of each multiplier power divided by that power cost at most
polynomial factors in $n$ on a sufficiently small fixed neighborhood.
The map on the outer box $[-3,3]^2$ is a first return whenever
its image lies there. The ratio $\mu_n/q$ tends uniformly to the
nonzero departure coordinate, so the rescalings lie off the contact for bounded $\eta$.
When $\sigma<0$, the parity of $n$ selects either side.
When $\sigma>0$ the construction selects only one side.

At any of the simple critical itineraries constructed below,
write $p+p^2=\eta_0$, $p>0$. The continuation argument of
Lemma~\ref{lem:secondary-27-contact} gives a secondary contact
curve $\eta_n(\tau)\to\eta_0$ in $C^1$, a transverse homoclinic
orbit and an expanding multiplier $\sigma_n\to-2p$ in $C^1$.
The relative estimate gives
$\det DT_{n,\eta,\tau}=-b_n(\tau)(1+o_{C^1}(1))$ at this
saddle, since both entries in the second row contain $b_n$.
Hence its stable multiplier $\lambda_n$ is negative and
$|\lambda_n||\sigma_n|^2\to0$. As in
Lemma~\ref{lem:secondary-27-index}, along this curve
\[
 \frac{1}{n}\frac{\log(1/|\lambda_n|)}{\log|\sigma_n|}
 \longrightarrow \frac{\mathcal L(\tau)}{\log(2p)}
 \quad\text{in }C^1 .
\]
Thus the secondary index derivative is nonzero for all large
$n$, for either sign of $\mathcal L'(0)$.

\begin{theorem}[A fixed statistical return on a smooth curve]
\label{thm:surface-curve}
Under the primary family hypotheses above, every neighborhood of
the contact parameter contains a smooth embedded curve and a
compact subset of that curve of positive arclength. At every
parameter in this subset infinitely many distinct hyperbolic
periodic sinks coexist with an ergodic physical measure of positive
entropy. The statistical return can be fixed before
the sink construction. In its affine parameter coordinates
the graph budget in the proof is proportional to
$\xi |q_N|/N$ before imposing the strict geometric margins,
where $\xi$ is the selection tolerance and $N$ the fixed
passage length. All these orbits and the measure's
support can be confined to any given open neighborhood of the
homoclinic orbit and its saddle. When $\sigma<0$ the conclusion
holds separately on both sides.
\end{theorem}
\begin{proof}
Use the itinerary of Lemma~\ref{lem:secondary-27-contact} and
the index calculation above. Fix an outer passage sufficiently
long, with the chosen parity when applicable, and apply
Theorem~\ref{thm:double-contact} at the secondary saddle.
Its expanding multiplier is negative of modulus below two, since
it approaches $-2p$ with $p<.97$, and the subsequent double
contact can be chosen arbitrarily close. Use the original simple
contact of this saddle for sinks and its second, composite
contact for the physical measure. Call their independent
critical values $s$ and $v$, respectively. The auxiliary
transverse orbit persists at the double contact. It is distinct
from both contact orbits by transversality. Choose a marked
exit of the composite orbit. The saddle and the entire closed
simple and transverse orbit sets avoid a compact neighborhood
of this marker. They have a compact neighborhood of their own
avoiding it and lying inside the normalized outer box. These margins persist for the continuations
along $s=0$.

First on $s=0$ fix a sufficiently deep rescaling of the composite
contact, say $v=c_N(0)-q_N^2\tau/Q$ in the notation of the
joint rescaling. Use this same affine parameter coordinate for
all $s$. Take the fixed closed $\tau$ interval $J$ about
$\eta_*$ in Proposition~\ref{prop:uniform-selection} for
relative success above $3/4$. The rescaled family on $s=0$
can be taken strictly within the required joint $C^3$ tolerance
by increasing $N$. Also its exit lies inside the marker
neighborhood.

\emph{Size of the graph perturbation.}
Here $\tau$ denotes the rescaled statistical parameter. Freeze
$q_N=\sigma_{\rm sec}(0,0)^{-N}$ and $Q$ at the double contact.
The effective parameter in the centered family is
\[
 \eta(\tau)=\tau+
 Q\frac{c_N(h(\tau))-c_N(0)}{q_N^2}.
\]
Indeed use the same frozen spatial scales at all $s$, continuing
the critical point in the unscaled coordinates. On $|s|\le1/N$
the centering equation gives
$|\partial_s^j c_N|\le C_j N^j|q_N|$ for $0\le j\le3$.
To see this, the multiplier power at the center differs in
modulus from $|q_N|$ by a factor $\exp(O(N(|s|+|c_N|)))$
bounded by the preliminary exponential centering estimate.
Its mixed derivatives of order $j$ cost $O(N^j)$ relative to
the power. The remaining cross factors have bounded derivatives,
and the implicit denominator is $1+O(N|q_N|)$. Successive
differentiation gives the claim.

Let $H=\|h\|_{C^3(J)}\le1/N$. The chain rule yields
\[
 \|\eta-\mathrm{id}\|_{C^3}
 \le C |q_N|^{-1}(NH+N^2H^2+N^3H^3)
 \le 3C NH/|q_N|.
\]
For the centered family use $Ns$ as the second coordinate.
On a fixed enlargement of $J$ the return has bounded joint
derivatives through order four in $(x,y,\eta,Ns)$. Indeed the
ratios of multiplier powers to their frozen values and their
scaled derivatives are bounded, the centered numerator loses
its constant term exactly, and the stable power divided by
$q_N^2$ still decreases exponentially. These are the product
and Taylor estimates of Lemma~\ref{lem:fold-renormalization}
with each $s$ derivative divided by $N$.
Consequently substitution changes the return in joint $C^3$
by at most $C'NH/|q_N|$. Choose $N$ first for error below
$\xi/2$ at zero, then require
$H\le c\,\xi |q_N|/N$ for a sufficiently small fixed $c>0$,
decreasing the budget further for the open marker conditions. The return is still a trapping first return by
strict containment and intermediate separation.

Apply Lemma~\ref{lem:fat-graph} with parameter $t=\tau$ to
the simple contact on this interval, requiring all its sinks
to stay in the neighborhood avoiding the marker, with loss less
than $1/4$. On the resulting graph the statistical proof supplies
positive-entropy physical measures on a subset of $J$ of
relative length above $3/4$. Its intersection with the compact
infinite-sink set has positive length. Take a compact subset
of positive length by inner regularity. Its graph is carried
to the primary parameters by a smooth local diffeomorphism,
since both pairs of splitting coordinates have full rank
and the rescalings at fixed depths have nonzero slopes.
This gives positive arclength.

For the phase assertion, shorten the original contact arc and
take the outer passage long enough from the outset. All outer
blocks through the normalized box then lie in the prescribed
neighborhood. Indeed the fixed excursion and any fixed number of
steps at the two ends of the local passage converge to the
corresponding homoclinic segments at $\mu=0$. The remaining steps
are within $C(\gamma^i+\gamma^{n-i})$ of the continued saddle at
local time $i$, with $\gamma<1$ uniform on the shortened arc.
These choices still permit arbitrarily large outer lengths.

The statistical return to its rectangle is a first return of
$f=f_{\mu,\tau}$ of constant integer length $M$ for each fixed
construction. Indeed it is a first return for the outer map and
the outer blocks are first returns to the outer box. If $\nu$
is a selected ergodic physical probability there, set
\[
 \bar\nu=\frac1M\sum_{j=0}^{M-1}(f^j)_*\nu .
\]
The $M$ levels over the support are disjoint by first return and
injectivity. They are cyclically permuted, so $\bar\nu$ is ergodic
and $M h_{\bar\nu}(f)=h_{\bar\nu}(f^M)=h_\nu(f^M)>0$, by the
entropy power rule and conjugacy of the levels. Averaging each
observable over one block shows that the rectangle basin lies in
the basin of $\bar\nu$. The change of section coordinates preserves
positivity of area. Distinct sinks of the outer map give distinct
sinks of $f$ since the outer box records all their returns. The
marker separates these cycles from the statistical return.
\end{proof}

The preceding proof reserves a fixed statistical return. It gives
an explicit perturbation budget after the return length has been
chosen. We next remove the restriction to one statistical return
and estimate the size of the resulting parameter set.

\section{The size of the infinite coexistence set}
\label{sec:dimension}

One smooth graph of parameters contributes a single dimension
before concentration and clock changes. To gain another half
dimension we vary the graph while retaining positive length
for the statistical selection on each branch. The argument
takes place entirely on a surface.

\subsection{Finite alphabets near the Chebyshev parameter}
To bound the Hausdorff dimension of the union of the retained
graphs we need many choices of transverse passage, with control
of both separation and derivatives. We construct them at a
secondary contact for which the limiting horizontal map is
arbitrarily close to $x\mapsto 2-x^2$.

\begin{lemma}
\label{lem:chebyshev-alphabet}
In the primary family above one can take limiting secondary
contact parameters $\eta_0<2$ arbitrarily close to two. Given $\delta>0$
one can arrange at such a secondary contact a finite alphabet of
$D$ regular branches and numbers $\chi_-,\chi_+>0$ with
\[
 (1-\delta)\log D<\chi_-<\chi_+<(1+\delta)\log D .
\]
The following estimates persist on a parameter neighborhood. In
the straightened saddle coordinates, prescribing initial stable
coordinate $U$ and terminal unstable coordinate $V$ near zero,
each word $\omega$ of $N\ge1$ symbols gives an orbit segment with
initial unstable coordinate $H_\omega(U,V)$ and terminal stable
coordinate $K_\omega(U,V)$. Its length is $mN$ plus a fixed
overhead, where $m$ is the block length. Uniformly in words and
lengths, with $D_\omega=\partial_2 H_\omega$,
\[
 \begin{aligned}
 c e^{-\chi_+N}\le |D_\omega|&\le C e^{-\chi_-N},\\
 \|H_\omega\|_{C^r}+\|K_\omega\|_{C^r}&\le C_r,\qquad
 \|\log|D_\omega|\|_{C^r}\le C_r(1+N).
 \end{aligned}
\]
The norms include parameters, for each fixed finite $r$.
All the graphs $b_\omega(U)=H_\omega(U,0)$ lie close to the
same transverse departure $v_r$ and have its sign, bounded away
from zero. If equal-length words first differ after $j$ common
symbols, their graphs at each $U$ differ by at least
$c e^{-\chi_+j}$. All segments stay in $(-3,3)^2$ in the outer
normalized coordinates and avoid a common neighborhood of
the fold point.
\end{lemma}
\begin{proof}
Put $f_\eta(x)=\eta-x^2$, $p+p^2=\eta$, $p>0$, and
$g_\pm(x)=\pm\sqrt{\eta-x}$. For a large fixed integer $l$ take
the root near two of
\[
 \eta-\eta^2=g_-^l(-p).
\]
The right side converges in $C^1$ to $-1-p$ by uniform contraction
on $[-2.1,-.9]$ near $\eta=2$ and the differentiated recurrence.
The limiting difference has a simple zero at two with derivative
$-8/3$, and the finite difference there is negative. Thus the
root lies below two and tends to two. At this parameter
$f_\eta^{l+3}(0)=p$, with nonzero parameter derivative of the
difference from $p$ by the simple root and the noncritical final
$l+1$ steps. The contact is quadratic since only the initial
step is critical. The same positive inverse tails from $0,-p$
converge to $p$, as is immediate at two and persists nearby by
finite continuation into a contracting neighborhood. The proof of
Lemma~\ref{lem:secondary-27-contact} now applies with $l+3$
in place of four. The index proof uses the same determinant and
the new value of $p$. In particular the actual expanding
multiplier has modulus below two after $l$ is fixed and the
outer passage is sufficiently long.

Build the alphabet first at $\eta=2$ for the limiting map
$(x,y)\mapsto(2-x^2+y,0)$. Write $x=-2\cos(\pi\theta)$ on
$[0,1]$. The horizontal map on $y=0$ is conjugate to the
full tent map, with fixed point $\theta=2/3$ corresponding to
$p=1$. Take a small closed angular interval $I$ about this
point. Inside $I$ take a much smaller closed interval $I_r$
around the coordinate of $g_+^a(-p)$ for some fixed large $a$,
disjoint from the fixed point. The interval may be chosen
to shadow the transverse itinerary through $-p$ to $p$ for
any prescribed finite initial length. Each monotonicity interval
of the $m$th tent iterate has length $2^{-m}$ and covers $[0,1]$.
Take those contained in the interior of $I_r$, restricting each
to the preimage of $I$. There are $D\asymp |I_r|2^m$ such
branches. They have positive mutual gaps, and all intermediate
inputs avoid the endpoints and the critical point, since those
would land at endpoints. The inverse derivatives in $x$ have
modulus between $c_0 2^{-m}$ and $C_0 2^{-m}$ by the sine ratio
at the two ends of the segment, with constants independent of $m$.
Only the iterate is used here. The measure transfer below
allows overlapping phases of a symbolic block.

For precise control near the singular limit first use preliminary
coordinates $u=y-U_0(x)$, $v=x-S_0(y)$ from the local unstable
and stable graphs. These converge to $y,x-\sqrt{\eta+y-p}$
by the local cross equations, and are nonsingular on a common
small box. The interval $I$ corresponds to a fixed interval of
$v$ about zero at the limit. One may enlarge it slightly when
solving for preimages. For a symbol $i$ write the crossed equations
\[
 v_j=h_i(u_j,v_{j+1}),\qquad u_{j+1}=k_i(u_j,v_{j+1}).
\]
At the limit $k_i=0$. Along $u_j=0$ the displayed inverse
derivative bounds hold for $h_{i,v}$. Also $h_{i,u}$ is uniformly
bounded, since the initial abscissa on a prescribed branch solves
$2-x^2+y=x_1$ with $x$ bounded away from zero and $x_1$
determined by the terminal coordinate alone. Fix $m$ large,
then a sufficiently thin
stable interval, then $l$ large, then the outer passage long.
By continuation of these finitely many regular branches the
bounds for $|h_{i,v}|$ hold with factors $1/2,2$ and the
$C^1$ norms of $k_i$ are arbitrarily small. All images in crossed
coordinates lie in the interior of the corresponding intervals,
and the ranges of $h_i$ for distinct symbols have positive gaps
even allowing the stable input to vary. All intermediate steps
avoid a fixed neighborhood of the fold since the finite limiting
segments do. Include also the local inverse branch through $p$,
for which $|h_v|$ is near $1/2$ and $k$ is likewise small.
It supplies the initial and terminal padding.

The equations on the finite string contract in the supremum
norm with a sufficiently large fixed weight on $u$. Indeed
$|h_v|<.7$, $|h_u|$ is bounded, and the weighted contribution
from $k$ can be made arbitrarily small. All fixed finite
derivatives of their solution, including parameter derivatives,
are bounded independently of string length by implicit
differentiation and the geometric inverse series. Here derivatives
of the simultaneous substitution itself have bounded operator norms
of each fixed order since each output uses just one local equation.
Only smoothness for the fixed continued branches is needed for
these higher bounds.

For the derivative and gap estimates, the suffix starting at
$j+1$ has a graph $v_{j+1}=B(u_{j+1},V)$ with bounded slope.
Allow also terminal conditions with uniformly bounded slope in
the stable input. For example take a common slope bound larger
than $2+4\sup|h_u|$, and choose $k_i$ sufficiently small.
The equation $v_{j+1}=B(k_i(u_j,v_{j+1}),V)$ then has denominator
$1-B_u k_{i,v}$ in $(1/2,3/2)$ and the new slope is
$h_{i,u}+h_{i,v} B_u k_{i,u}/(1-B_u k_{i,v})$, preserving
the bound. The factor multiplying $B_V$ is
\[
                 \frac{h_{i,v}}{1-B_u k_{i,v}}.
\]
Thus every symbol contributes between $c_1 2^{-m}$ and
$C_1 2^{-m}$ in modulus with absolute constants independent
of $m$. Its logarithmic modulus has bounded derivatives of
every fixed order along the solution by the suffix estimates
and the positive lower bound for fixed $m$. Summation gives
the stated linear bound for the logarithm. For two suffixes
with pointwise gap $g$, evaluate the two implicit equations
at the first solution and use the mean value theorem in
$v_{j+1}$. The new gap is at least $c_1 2^{-m}g$.
Start with the fixed mutual gap at the differing symbols.
The exponents $m\log2-\log C_1$ and $m\log2-\log c_1$
can be widened slightly to give the claimed inequalities since
$\log D=m\log2+O(1)$.

Finally, the fully straightened chart need not have uniform size
as the outer passage grows. For the now fixed map prepend and
append sufficiently many local steps through $p$. The initial
$v$ and terminal $u$ then lie arbitrarily near zero by contraction
towards the respective axes. Indeed the local branch has $h(u,0)=0$ and $k(0,v)=0$,
so the two bounds decay geometrically with the padding lengths.
Here is the derivative cost of padding. Denote by $P_0$ the sum
of the two padding lengths and by $z$ the string of undetermined
coordinates in the preliminary chart. Write its substitution as
$z=\mathcal T(z,\omega_0)$, where $\omega_0$ collects the two
prescribed endpoints and the family parameters. Each row, also
in the padding, uses a fixed number of inputs and belongs to a
finite list of smooth functions on compact boxes. In the weighted
supremum norm, for some $\nu<1$,
\[
 \|\mathcal T_z\|\le\nu,\qquad
 \|D^r\mathcal T\|\le C_r,\qquad
 \|(1-\mathcal T_z)^{-1}\|\le(1-\nu)^{-1}.
\]
The bounds are independent of $N,P_0$. At order $r$ the only
term containing $D^rz$ is $\mathcal T_z D^rz$ on the right.
All others involve derivatives of $\mathcal T$ through order $r$
and lower derivatives of $z$. This proves the bounds also for
mixed derivatives by induction, for the full string and each suffix.
For the logarithmic derivative estimate, the local inverse branch
in the padding contributes $P_0$ further logarithms with uniformly
bounded derivatives, since its horizontal derivative stays away
from zero and the same slope denominator applies. Thus the bound
before changing charts is $C_r(1+N+P_0)$. We now fix $P_0$
independently of the word and its length. The lower bound on
the horizontal derivative may lose a factor depending on this
fixed padding.

The preliminary and straightened
charts preserve both axes, so the endpoint conditions take the
form $u_0=A(U,v_0)$ and $v_{\rm end}=E(u_{\rm end},V)$,
with $A_v,E_u$ arbitrarily small near zero and $A_U,E_V$
bounded away from zero in modulus. To avoid evaluating a chart outside
its domain, first solve the padded string with preliminary
endpoints prescribed. Its two other endpoints are uniformly
small by padding and have bounded derivatives independently
of the padding lengths. Now substitute them in $A,E$ and
solve for the prescribed preliminary endpoints by contraction
on a small closed box, shrinking the ranges of $U,V$ as needed.
The derivative of the endpoint substitution is uniformly small
in the two unknowns, by the small cross derivatives of $A,E$
and the just proved bounds. Differentiating this two-dimensional
solve by the same inverse series adds only bounded factors in
each fixed order. These conditions preserve the slope estimates.
The last condition contributes
the nonzero factor $E_V$, the first contributes a denominator
$1-A_v B_u$ at the initial graph, and conversion of the initial
unstable output along $U$ fixed contributes a smooth derivative
bounded away from zero. The same mean value argument transfers
the pointwise gaps. Padding and chart changes cost only fixed
factors. On $U=0$ the initial points lie on the local unstable
axis and the first marked interval is on one side of the
saddle. Its relative size about the transverse departure can
be made arbitrarily small by the choice of $I_r$. Indeed the
local inverse on the axis has bounded distortion under all
padding lengths, by summing the Lipschitz bound on the logarithm
of its absolute derivative over geometrically contracting
intervals. Shrink
the endpoint box and parameter neighborhood to retain this
margin. The uniform derivative estimates at every fixed order
also give compact closure of the target graphs in the smooth
topology on a smaller closed box by diagonal extraction.
This proves the lemma.
\end{proof}

\subsection{Hausdorff dimension of the coexistence set}
\label{sec:orbit-tree}

\begin{theorem}[Infinite coexistence in two-parameter surface families]
\label{thm:surface-infinite-dimension}
Let a smooth two-parameter family of orientation-preserving
surface embeddings have a transversely unfolded quadratic
homoclinic tangency to a fixed saddle at $(0,0)$.
Assume $|\lambda||\sigma|^2<1$ with $|\sigma|>1$, and a nonzero
derivative of $\log|\lambda\sigma|$ along the tangency curve,
as in Section~\ref{sec:surface-curve}. In every neighborhood of $(0,0)$,
the parameters for which infinitely many distinct hyperbolic
periodic sinks coexist with infinitely many ergodic physical SRB
probabilities of positive entropy have Hausdorff dimension at
least $3/2$ and packing dimension two. All the indicated supports
and cycles are compact and pairwise disjoint. They may be confined
to any given open neighborhood of the closed homoclinic orbit.
For any prescribed finite numbers of measures and sinks the
parameter set has positive area. If $\sigma<0$ all these assertions
hold separately on each side of the tangency.
\end{theorem}

\paragraph{Strategy.}
In Section~\ref{sec:surface-curve} one return produced all the
sinks and a second return produced the physical measure. Here a
single fold has two uses at each step. We can put a contracting
rectangle or a statistical rectangle beside the next contact.
A long word gives many choices of where to place that contact.
The scales square at each fold, so $D^N$ words separated at
roughly $D^{-2N}$ can contribute half a dimension. The parameter
along the contact must still contribute a full dimension.
For this we vary two integer lengths, one fixing the return scale
and one fixing the incoming height. Their joint variation fills
almost all the base interval with copies of the statistical
parameter interval, separately for every word. Only after taking
the limiting graphs do we select all the measures.

\paragraph{Choice of secondary saddle.}
Fix $0<\delta<1/20$ and use Lemma~\ref{lem:chebyshev-alphabet}.
Take the outer passage of Section~\ref{sec:surface-curve}
sufficiently long, with the requested parity when applicable.
Its first return on the normalized box has fixed length
$b_{\rm out}$ including the excursion and its intermediate
orbits stay in the prescribed open set. Use the simple secondary
contact and the transverse excursion. From now on $\lambda,\sigma$
refer to this saddle of the outer return, both negative.
Write $s$ for the simple critical value and $t$ for the parameter
along the contact. Set
\[
 A=\log(1/|\lambda|),\qquad L=\log|\sigma|,\qquad
 \mathcal R=A/L .
\]
By the secondary index calculation of Section~\ref{sec:surface-curve}
and the choice of alphabet near $\eta_0=2$, on a small slab
$[-a_0,a_0]\times T$ we have
\[
 \tfrac12<L_-\le L\le L_+<\log 2,\qquad
 2+1/\delta<A_-\le A\le A_+,\qquad
 |\mathcal R_t|\ge 2r_0>0,\quad |\mathcal R_s|\le M_0 .
\]
Here $T$ is a compact interval of positive length. Choose
$0<b_0<\min(a_0,r_0/(1+M_0))$. On every graph $s=g(t)$
over any subinterval with $\|g\|_{C^1}\le b_0$ we have
$|(\mathcal R(g(t),t))'|\ge r_0$.

\paragraph{Symbolic passages.}
Use an alphabet of size $D\ge2$ and transverse passages indexed by
words $\omega$ of length $N$, in the straightened saddle chart.
In cross coordinates, prescribing the initial stable coordinate
$U$ and terminal unstable coordinate $V$ gives the initial unstable
and terminal stable coordinates
\[
 H_\omega(U,V),\qquad K_\omega(U,V).
\]
Lemma~\ref{lem:chebyshev-alphabet} gives the following bounds
on fixed small boxes about $U=V=0$, including parameter derivatives.
\begin{enumerate}
\item The cross maps have bounded derivatives of each fixed order,
and $D_\omega=\partial_2 H_\omega$ satisfies
\[
 c e^{-\chi_+ N}\le |D_\omega|\le C e^{-\chi_- N},
 \qquad \|\log|D_\omega|\|_{C^r}\le C_r(1+N)
\]
for each fixed $r$. Here $0<\chi_-\le\chi_+$.
\item The target graphs $b_\omega(U)=H_\omega(U,0)$ and their
limits belong to a compact smooth family $\mathcal B$ of graphs
bounded away from zero, all of the same sign. Compactness here
means compactness in every fixed finite derivative norm.
For words of equal length first differing after $j$ common symbols,
$|b_\omega-b_{\widetilde\omega}|\ge c e^{-\chi_+ j}$ pointwise.
\item The passages have lengths tending uniformly to infinity,
and remain in the allowed open region, as do the local
saddle passages and the two given excursions.
\end{enumerate}
Put
\[
 \theta=5\delta\log D,\quad u_*=\delta\log D,\qquad
 E=\chi_++(\theta+4u_*)L_+ .
\]
Then $\theta(A_--2L_+)>2\chi_+$ controls contraction of the
stable coordinate. The inequality $\chi_-+\theta L_->\chi_+$
ensures that later changes preserve gaps between different words.

\paragraph{The inductive data.}
At a node there is a compact base interval, a finite excursion
$(W,Z)$ from the original saddle exit and a family of target
contacts. More precisely, for every $b\in\mathcal B$,
\[
 R_b(u,v,s,t)=Z(u,v,s,t)-b(W(u,v,s,t),s,t)
\]
has a quadratic critical zero on $u=0$ at a smooth graph
$s=s_b(t)$, $v=v_b(t)\ne0$, unfolding transversely in $s$.
The contacts have common neighborhoods with uniform strict
bounds for the implicit solves and smooth derivatives of
every fixed order. Here and below constants at a node may
depend on that node, uniformly over its target family.
The following lemmas all use this setting.

\paragraph{Dependence of constants.}
The alphabet, padding and saddle box are chosen once. Thus
$D,\chi_\pm$, the constant $c$ in the word separation bound,
$L_\pm,A_\pm,\theta,E$ and $u_*$ are common to all depths.
At a node the bounds on $C,Q$ and $\partial_s\mu$ below
and their reciprocals, the cell margins, polynomial exponents
$C_*$, the reverse passage adjustment $d$ and the minimum word
length may depend on the parent excursion. They are uniform
over the target family there. At each depth take the largest
threshold over the finitely many parents before choosing $N$.
For any preassigned $\zeta>0$ this includes the threshold beyond
which the relevant polynomial losses are at most $e^{\zeta N}$.
No positive lower bound on the sizes of successive charts is used.

\begin{lemma}[Initial contact graphs]\label{lem:orbit-initial}
There is an initial node over $T$ with all $s_b$ arbitrarily
small in $C^3$, and with a constant $c_0>0$ such that
\[
 |s_{b_\omega}(t)-s_{b_{\widetilde\omega}}(t)|
 \ge c_0 e^{-\chi_+ j}
\]
for every $t\in T$ and every pair of equal-length words
differing first after $j$ common letters.
\end{lemma}
\begin{proof}
For the initial node append a fixed sufficiently long local
passage to the simple excursion. Indeed pulling back each target
through this passage gives a graph converging uniformly with
derivatives to the local stable axis, by the product equations.
Hence all these contact graphs are arbitrarily small through
three derivatives. For the separation estimate, the fixed local
pullback has transverse derivative bounded away from zero.
The two graph values
therefore retain a fixed fraction of their gap, by the mean
value theorem in the implicit graph equation. Comparing the
two extrema in a common fixed small critical interval preserves
the gap since the graph ordering holds everywhere. The bounded
parameter derivative gives the assertion.
\end{proof}

At later nodes we will replace $c_0$ by an explicit lower
bound depending on the preceding word length. Different targets at
one node use the same finite excursion. The only change when
selecting a target is to subtract its graph in the contact
equation. This allows unbounded word lengths at each node
without changing the constants of that node.

\paragraph{Centering after a long symbolic passage.}
Fix a word $\omega$ at the node. Use as parameter $\mu$
the critical value of
$R_{b_\omega}$ and put $w=v-v_*(\mu,t)$ where $v_*$ continues
its critical point on $u=0$. Thus $R=R_{b_\omega}$ has expansion
$\mu+Cu+Qw^2+O(u^2+|uw|+|w|^3)$ as before.
Both $C,Q$ are bounded away from zero at the node, the former
by invertibility of the finite excursion. Evaluate
\[
 D_0=D_\omega(W(0,0),0),\qquad
 q=\sigma^{-n},\qquad \rho=q D_0,\qquad h=|\rho|
\]
at $\mu=0$ in these coordinates. For the transverse arrival
$u_r$ of Lemma~\ref{lem:graph-incoming}, set $B=QC\lambda^k u_r/\rho^2$.
The two lengths $n,k$ control, respectively, the rescaling
of the return and the height of the incoming unstable arc.

Evaluate $a=|QC u_r|,A,L,\mathcal R$ at $s=s_{b_\omega}(t)$
on the compact parent interval $T_0\subset T$. The value of $a$
is bounded above and away from zero, its derivatives of each
fixed order are bounded, and $\|\log|D_0|\|_{C^j(T_0)}\le C_j(1+N)$
by composition with the uniformly smooth contact data. Impose
the graph budget $b_0$ on every parent graph, as verified below.

\begin{lemma}[Packing parameter intervals at one word length]
\label{lem:statistical-packing}
Set $P(\tau)=(1+\sqrt{1+4\tau})/2$. Let $\tau_*$ be
either $\eta_*$ of Lemma~\ref{lem:fold-selection} or $3/100$.
Take a sufficiently short closed interval $J$ about $\tau_*$
inside $(1.50,1.58)$ or $(.01,.05)$ respectively. Fix
$0<\varepsilon<1/4$. For each sufficiently large $N$ and every
word of length $N$ there are finitely many disjoint closed cells
in $T_0$. On each cell there are integers $k\asymp N$ of the
parity making $QC u_r\lambda^k>0$ and
$(\theta+u_*)N\le n\le(\theta+4u_*)N$ such that, with
$\rho=\sigma^{-n}D_0$,
\[
 B=QC u_r\lambda^k/\rho^2,\qquad \tau=B-\sqrt B ,
\]
the coordinate $\tau$ maps a closed inner interval (the core)
diffeomorphically onto $J$. The cores cover at least
$(1-\varepsilon)|T_0|$ in length. On each cell
$cN\le|\tau'|\le C_1N$, $|\partial_t^j\tau|\le C_jN^j$ for
$j\ge1$, the inverse derivatives of positive order are $O_j(N^{-1})$
and $\sup|\tau'|/\inf|\tau'|<2$. Each collar has length at
least $c(J,\varepsilon)/N$ for a positive node-dependent constant.
\end{lemma}

\begin{proof}
For $\tau$ in the corresponding ambient interval set
\[
 \Phi_k(t,\tau)=\frac{k\mathcal R(t)}2+
 \frac{\log|D_0(t)|+\tfrac12\log(P(\tau)^2/a(t))}{L(t)} .
\]
Then $B=P(\tau)^2$ is equivalent to $n=\Phi_k(t,\tau)$.
The partial derivative $\partial_\tau\Phi_k$ is positive and
bounded above and below uniformly. All positive pure $t$
derivatives of each fixed order are $O(N)$ for $k=O(N)$,
and derivatives involving $\tau$ are bounded.

At a given $t$, the real $k$ for which
$(\theta+2u_*)N\le\Phi_k(t,\tau_*)\le(\theta+3u_*)N$
form an interval of length at least $c_1N$ inside
$[c_2N,C_2N]$. The lower bound uses the exponential upper
bound on $|D_0|$. The derivative $\partial_t\Phi_k(t,\tau_*)$
is affine in $k$ with slope $\mathcal R'(t)/2$ of modulus at least $r_0/2$.
Discarding $|\partial_t\Phi_k|<c_3N$ for suitably small $c_3$
leaves a subinterval of length at least $c_1N/4$ on which
the sign is fixed. Throughout a distance $C_3/N$ from $t$,
for any fixed $C_3$ and all sufficiently large $N$, the derivative
keeps this sign and modulus at least $c_3N/2$ for the whole
ambient $\tau$ interval by the second derivative bounds.
Thus an integer solution continues across the desired interval
within $O(1/N)$ of its start, as long as it stays in $T_0$.
Indeed $dt/d\tau=-\partial_\tau\Phi_k/\partial_t\Phi_k$.
Take $C_3$ larger than this uniform distance bound in units of
$1/N$, with room for the initial displacement below. Implicit
differentiation gives the stated derivative bounds. Along
$t=t(\tau)$ the logarithmic derivative of $|\tau'(t)|$ is
\[
 \frac{\Phi_{k,tt}\,t'(\tau)+\Phi_{k,t\tau}}{\Phi_{k,t}}
 -
 \frac{\Phi_{k,\tau t}\,t'(\tau)+\Phi_{k,\tau\tau}}{\Phi_{k,\tau}}.
\]
The two numerators are $O(1)$ since $\Phi_{k,tt}=O(N)$ and
$t'(\tau)=O(N^{-1})$. Thus a sufficiently short interval gives
distortion below two independently of $N$ and the word.

Enlarge $J$ slightly at both ends to $J^+$ inside the ambient
interval, retaining the distortion bound. Choose the collar
proportions so removing both collars costs at most $\varepsilon/4$
of the packed length. For each of the above subintervals of $k$
choose the endpoint $\tau_L$ of $J^+$ that gives the left
endpoint in $t$ according to the sign of $dt/d\tau$.

Fix a phase accuracy $0<\alpha<1/4$ small enough for the gap
estimate below. Its constants come from the preceding bounds
and are independent of $\alpha$. In the bounded range of $\mathcal R$
remove small open neighborhoods of the finitely many reduced
rationals of denominator at most $2/\alpha$. On the remaining
compact set the list $0,\mathcal R,\ldots,m\mathcal R$ modulo one is
$\alpha$-dense for some common finite $m$. Indeed irrational
rotations are dense and each remaining rational has mesh
less than $\alpha/2$. Strict density for a finite list persists
under small changes of $\mathcal R$, so compactness suffices. The removed
set in $t$ has length at most $\varepsilon|T_0|/4$ by choosing
the neighborhoods small, using $|\mathcal R'|\ge r_0$ and monotonicity.
Its complement has a uniformly bounded number of components.
These sets may depend on the word.

The allowed subinterval of $k$ contains $m+1$ consecutive
integers of the prescribed parity for large $N$. Increasing
$k$ by two adds $\mathcal R(t)$ to $\Phi_k(t,\tau_L)$. At every
remaining $t$ we can therefore choose $k,n$ with
$|\Phi_k(t,\tau_L)-n|<\alpha$. The available slack ensures
the required bounds on $n$. The derivative estimate places an
exact left endpoint within $C_4\alpha/N$ of $t$ by the
intermediate value theorem, provided there is this much room
on both sides. The entire cell has length between
$c_5|J^+|/N$ and $C_5|J^+|/N$.

In each remaining component start at its left end and place
the test point $2C_4\alpha/N$ to the right of the current
endpoint. Use the resulting cell and continue at its right end.
Stop when the remaining length is smaller than
$(3C_4\alpha+C_5|J^+|)/N$. The cells are disjoint, and the sum
of the preceding gaps is at most
$3C_4\alpha |T_0|/(c_5|J^+|)$. Choose $\alpha$ after $J^+$
to make this less than $\varepsilon|T_0|/4$, then take $N$
large enough to give the same bound on all terminal remainders.
This proves the assertion, including uniformity in the word.
\end{proof}

\begin{lemma}[Two choices at the same fold]\label{lem:orbit-fold}
On each cell of Lemma~\ref{lem:statistical-packing} use its
affine coordinate in $[0,1]$ for parameter derivatives.
There are centers $\mu_c,w_c=O(hN^{C_*})$ such that in the coordinates
\[
 \mu=\mu_c-\rho^2\eta/Q,\qquad
 w=w_c-\rho x/Q,\quad u=\rho^2 y,\qquad
 v'=v_*(\mu,t)+w_c-\rho F/Q
\]
the return $(x,y)\mapsto(F,G)$ has the estimates of
Lemmas~\ref{lem:graph-incoming} and~\ref{lem:graph-outgoing} with limiting form
$(\eta-x^2-QCy,0)$, including the extended branch
$|x|\le C_1h^{-1/4}$ for fixed $C_1$ and bounded $y$.
In either ambient window for $\eta$ there is a saddle near
$(-P(\eta),0)$. For each base point there is a unique
$\eta$ near $\tau=B-\sqrt B$ at which the image of the portion of the incoming
unstable arc parametrized by $x$ near zero has a quadratic contact with the stable
graph of this saddle. The contact unfolds transversely in $\eta$
and $\eta=\tau+o(1)$ uniformly on the cell.
\end{lemma}
\begin{proof}
The packed choices give
\[
 c e^{-E N}\le h\le C_0 e^{-(\chi_-+\theta L_-)N},\qquad
 \frac{|\lambda|^n}{h^2}
 \le C_0' e^{-[\theta(A_--2L_+)-2\chi_+]N}.
\]
All positive derivatives of $\log h$ of fixed order in $t$
are $O(N)$. Thus on a cell of length $O(1/N)$ the ratios of
the scales at its points have bounded derivatives in the unit
coordinate. So does $B=P(\tau)^2$ by the packing lemma.

After the finite excursion, use word $\omega$ and then $n$
local steps. Write $H_n,K_n$ for the local saddle cross maps
and prescribe next exit coordinate $v'$. Solve
\[
 V=\sigma(\mu,t)^{-n}H_n(K_\omega(W,V),v'),\qquad
 \mathcal T=H_\omega(W,V)-H_\omega(W,0).
\]
The first equation is contracting in $V$ by the bounded
derivatives and the factor $\sigma(\mu,t)^{-n}$.
The matching equation is $R=\mathcal T$ and
the next stable coordinate is
$\lambda(\mu,t)^n K_n(K_\omega(W,V),v')$.
On a polynomially small neighborhood of $u=w=\mu=0$,
uniformly for $v'$ in the fixed local exit box, we have
\[
 \mathcal T/\rho=v'+o(1),\qquad \mathcal T_{v'}/\rho=1+o(1).
\]
Each derivative of $\mathcal T/\rho$ of fixed order is bounded by a
polynomial in $N$. Indeed $V/q$ and $V_{v'}/q$ have the
corresponding leading terms $v'$ and one by the product
estimates. In the integral formula for $\mathcal T$ the factor
$D_\omega(W,\xi V)/D_0$, $0\le\xi\le1$, has polynomial
derivative bounds and tends to one by choosing the neighborhood
smaller than the reciprocal of the first logarithmic derivative
bound. On exponentially small neighborhoods of the center
the errors at the center and on substitution of exponentially
small increments are exponentially small with any prescribed
finite number of unit cell derivatives. All statements about
polynomial bounds here allow constants depending on the node.

We center again to remove the $w$ derivative introduced by
the symbolic passage. Solve the two equations
\[
 R-\mathcal T=0,\qquad R_w-\mathcal T_w=0
\]
at $u=0$, $w=w_c$, $\mu=\mu_c$ and $v'=v_*(\mu_c,t)+w_c$,
where partial derivatives hold $v'$ fixed. The perturbation of
the original equations is $O(h\,N^{C_*})$ in every
fixed derivative norm at the relevant scale. The limiting
Jacobian in $(\mu,w)$ has diagonal $1,2Q$ with zero top right
entry. Thus both shifts are $O(h\,N^{C_*})$ also
after any fixed number of $t$ derivatives by implicit
differentiation. The first equation gives
$\mu_c/\rho=v_*(0,t)+o(1)$.

In the scaling of the lemma take $C,Q$ at $\mu=0$.
To verify the return estimates, subtract the
centering equation and divide by $-\rho^2/Q$. With the outgoing
offset held fixed, the linear $x$ term vanishes exactly. The
coefficients of the scaled parameter, quadratic and stable terms
tend to the displayed ones. The outgoing term has coefficient
$1+o(1)$ by $\mathcal T_{v'}/\rho\to1$. On
$|x|\le C_1 h^{-1/4}$ and bounded $y$, first set $F=0$.
The divided residual is $O(1+x^2)$ by Taylor expansion.
Its derivative in $F$ has modulus uniformly near one for
$|F|\le C_2(1+x^2)$ with any fixed $C_2$, since all unscaled
increments are $O(\sqrt h)$. Thus for $C_2$ large there is a
unique solution in that interval. The Taylor errors from the
polynomial derivative bounds are exponentially small relative
to $1+x^2$. The same holds for any fixed derivatives in
$\log|x|$ on $|x|\ge1$, the bounded variables and the unit
cell coordinate. This follows by the integral remainder
formula, since each logarithmic derivative preserves the powers
of $x$, and by implicit differentiation of the outgoing term.
On bounded boxes use ordinary derivatives. Finally
$|\lambda|^n/h^2$ is exponentially small by
$\theta(A_--2L_+)>2\chi_+$, including polynomial derivative
losses. This proves the bounds for $G$. For the absolute
height derivative estimate on the extended branch, implicit
differentiation at fixed
$x$ gives $F_y=-Q(R_u-\mathcal T_u)/(\mathcal T_{v'}/\rho)=-QC+o(1)$, since $\mathcal T_u$
is exponentially small.

In both windows $P(\eta)>1$ and the limiting saddle
$(-P(\eta),0)$ has expanding multiplier $2P(\eta)$. The transverse
excursion followed by $k$ local steps gives an incoming unstable
arc with $y=B/(QC)+o(1)$ on bounded $x$ intervals. Indeed the
parameter shift has $k|\mu|\to0$ and $w_c=O(hN^{C_*})$.
After a single passage the horizontal displacement from the
stable graph of the new saddle is $P^2-B-x^2+o(1)$ near
$x=0$, $P^2=B$, with the same derivative estimates as before.
The derivative $\partial_\eta P^2=2P/(2P-1)$ is strictly
positive. Thus the critical value crosses zero near $\eta=\tau$
uniformly through each cell, on a slightly enlarged window.
\end{proof}

We pull each possible new target back towards this stable graph,
keeping track of the separation of two such pullbacks.

\begin{proposition}[Quantitative inverse graphs]\label{prop:inverse-graphs}
Use the negative branch of $(F,G)$ in Lemma~\ref{lem:orbit-fold}
on $|y|\le e_0$ as in Lemma~\ref{lem:graph-outgoing}. Take any
collection of terminal graphs $x=-L_1(y)$ depending on $\eta$
and the unit cell coordinate. Assume uniformly that
\[
 c\le \sqrt h L_1\le C,\qquad
 |\partial_y L_1|\le C,\qquad
 \|\sqrt h L_1\|_{C^4}\le C N^C ,
\]
including both parameters in the norm. For every $m>0$ there
are $i_*\le C_m\log N$ and $a_m>0$ such that the successive
inverse graphs $x=-L_i(y)$ at $i=i_*$ are within $N^{-m}$ in
joint $C^4$ of the local stable graph of the new saddle.
Moreover for every pair at every common parameter,
\[
 \inf_y|L_{i_*}-\widetilde L_{i_*}|
 \ge N^{-a_m}\sqrt h\,\inf_y|L_1-\widetilde L_1|.
\]
For sufficiently large $N$ the same $i_*$ works on the whole
collection. The constants and threshold may depend on $m$,
the node and the displayed bounds, independently of the word,
cell and size of the initial gap.
\end{proposition}
\begin{proof}
Put $P=(1+\sqrt{1+4\eta})/2$. For $i\ge2$ solve
\[
 F(-L_i(y),y)+L_{i-1}(G(-L_i(y),y))=0 .
\]
At $L_i=P-r$ the limiting lower bound before the height
error is $(2P-1)r-r^2>0$. Choose $r$ small, then $e_0$
so that $|QCy|$ costs less than half this margin. At the upper
endpoint the quadratic term dominates for large $C_1$. Thus
the estimates of Lemma~\ref{lem:orbit-fold} give a unique solution with $P-r\le L_i\le C_1 h^{-1/4}$,
$P-r>.65$, and a common height slope bound, enlarging the
initial bound if necessary. Here $G$ takes values inside the
height interval, and the derivative of the left side in the
unknown $L_i$ is below $-1.2$.

\emph{Lower bound on gaps.}
Put $d_i=h^{2^{-i}}$, $M_i=d_i L_i$.
Since $L_{i-1}\ge .65$, the equation and the relative error
bound for $F$ give
\[
 c L_{i-1}(G)\le L_i^2\le C L_{i-1}(G)
\]
for small $e_0$. Multiplying by $d_i^2=d_{i-1}$ and iterating
the two square-root bounds yields $0<c_1\le M_i\le C_1$
independently of $i$. In the unknown $X=M_i$ the equation is
\[
 d_i^2 F(-X/d_i,y)+M_{i-1}(G(-X/d_i,y))=0 .
\]
Between any two solutions the derivative in $X$ is bounded
above in modulus by a constant since $F_x=O(1+|x|)$, $G_x=o(1)$
and $|\partial_y L_{i-1}|$ is bounded. Evaluate the second
equation at the first solution. The two previous graphs are
then evaluated at exactly the same height, so the residual has
modulus at least $\inf_y|M_{i-1}-\widetilde M_{i-1}|$. Thus
\[
 \inf_y|M_i-\widetilde M_i|
 \ge c_2\inf_y|M_{i-1}-\widetilde M_{i-1}|.
\]
Any $O(\log N)$ steps lose only a polynomial factor. Dividing by
$d_i\le1$ can only increase the gap.

\emph{Cost of approximating the stable graph.}
The implicit derivative in $X$ has modulus at least $c d_i L_i$,
by the negative branch derivative estimate
$F_x(-L_i,y)=2L_i+o(1+L_i)$ and the height slope bound.
In the scaled equation the derivatives of the first term are
polynomially bounded on the root range. Indeed each derivative
of $d_i$ costs at most a polynomial times $d_i$, and an $X$
derivative acts as $X^{-1}\partial_{\log|x|}$, with $X\ge c_1$.
The same substitution keeps $G$ exponentially small through
four derivatives. At first order the height slope is already
bounded. The parameter derivatives therefore obey
$a_i\le C a_{i-1}+C N^{C_*}$, with the term involving the new
unknown derivative absorbed in the implicit denominator.
They remain polynomial through any fixed multiple of $\log N$
steps. At higher order $j$ the old order-$j$ derivatives enter
with only bounded factors, since the argument map preserves
parameters and the substituted height has exponentially small
first derivatives. Other terms are polynomial in $N$ and the
lower norms. Induction gives polynomial bounds up to order four.

Since $|\log h|=O(N)$, after $\lceil\log_2 N\rceil$ steps the
factor $d_i$ is bounded below. The unscaled graphs are now bounded
with polynomial derivative norms. A bounded number of further
steps suffices to enter the stable chart by the square-root
estimate of Lemma~\ref{lem:graph-outgoing}. Write $S$ for the positive magnitude of the
invariant graph in that chart. Set $Z=(y,\eta,t_{\rm cell})$,
where $t_{\rm cell}$ is the affine parameter on the unit cell,
and $A_i(Z)=(G(-L_i(Z),Z),\eta,t_{\rm cell})$.
Subtract the invariant equation at the same $Z$. Exactly
\[
 L_i-S=\frac{(L_{i-1}-S)\circ A_i}{D_i},
\]
where $D_i$ is the average, from $S$ to $L_i$, of
$F_x(-X,Z)+S_y(G(-X,Z),\eta,t_{\rm cell})G_x(-X,Z)$.
In this chart $D_i\ge1.2$ and $\|DA_i\|\le1+o(1)$.
Indeed the first derivatives of $L_i$ stay polynomial by the
implicit equation, whose old first derivative has coefficient
of modulus uniformly less than one after division by the implicit
derivative. The derivatives of the substituted height are
exponentially small. The same induction through order four
gives polynomial bounds independent of the number of further
steps, since the argument derivative contributes at most
$(1+o(1))^4$. The local cross equations through order five
give the extra derivative of $S$ needed to bound $D_i$ in
$C^4$. Hence the product rule gives, for the joint $C^j$ norms
$e_{i,j}$ of the differences and a common $\nu<1$,
\[
 e_{i,0}\le e_{i-1,0}/1.2,\qquad
 e_{i,j}\le\nu e_{i-1,j}+C N^{C_*}e_{i-1,j-1}
 \quad(1\le j\le4).
\]
Iterating first at order zero and then at each higher
order costs a fixed multiple of $\log N$ per order to obtain
any prescribed inverse power, choosing the lower-order accuracies
first with enough extra powers to absorb the polynomial factors.
This proves both conclusions with a common iteration count.
\end{proof}

\begin{lemma}[Separation through the reverse connection]
\label{lem:orbit-gap}
Fix a cell and word as in Lemma~\ref{lem:orbit-fold} with $N$
sufficiently large at this node. For every new target
$b\in\mathcal B$ one can replace the stable graph in
the fold calculation by a preimage of $b$, using the same passage
lengths for all $b$. The resulting contact is quadratic and
transverse in $\eta$. For any two targets separated pointwise
by at least $g>0$ throughout the target box, their contact
parameters in $\eta$ differ by at least $N^{-C}g$, uniformly
in the base point. The exponent and threshold depend on the node
but are independent of the cell, word, targets and $g$.
\end{lemma}
\begin{proof}
\emph{Resetting the target.}
In the reverse connection take $n-d$ local steps after the same
word $\omega$ and aim at an arbitrary new target $b\in\mathcal B$.
Use $d$ bounded and of suitable parity so that
$Q\operatorname{sgn}(\rho)(\sigma^d b(0)-v_*)$ is uniformly
positive, possible since $b(0)$ stays away from zero with fixed
sign. In the exact matching equations replace $n$ by $n-d$
and $v'$ by the evaluation of $b$ at the final stable coordinate.
This extra equation is contracting because that coordinate is
exponentially small with its derivatives. Divide the resulting
equation at $x=-z/\sqrt h$ by $h$. The same estimate for $\mathcal T$
now has leading term $\rho\sigma^d b(0)$ and gives
\[
 z^2=Q\operatorname{sgn}(\rho)(\sigma^d b(0)-v_*)+o(1).
\]
The centering shift $w_c$ is negligible on this scale.

\emph{Propagation of the terminal separation.}
Fix $\omega$ and vary $b$. Write the terminal preimage for
the positive root as $x=-L_1(y)$. The unscaled matching equation
has height derivative $O(h^2)$ and derivative of order $h$ in
$z$ at this root. Consequently
\[
 h^{1/2}L_1\asymp1,\qquad |(L_1)_y|=O(1).
\]
The scaled graph has polynomially bounded derivatives by the
implicit equation in $h^{1/2}L_1$ at the simple positive root.
For two terminal targets with pointwise gap at least $g>0$,
\[
 \inf_y h^{1/2}|L_1(y)-\widetilde L_1(y)|\ge c g .
\]
This estimate uses the exact equations, since an additive
asymptotic error could exceed $g$. In the local cross equation
$v'=b(U(v'))$, with $U$ the final stable coordinate, subtract
the two equations at the first solution.
The residual for the second is at least $g$ in modulus and
the implicit denominator is bounded above. Hence the $v'$ values
are separated by at least $c g$. The derivative of the required
incoming coordinate in $v'$ is comparable in modulus to $h$,
by the local factor $\sigma^{d-n}$ and the derivative of
$H_\omega$ in its second argument. After division by $h$
the residual gap is thus at least $c' g$. The resulting scalar
equation has bounded derivative in $h^{1/2}L_1$ throughout the
fixed compact root range, proving the assertion.

Apply Proposition~\ref{prop:inverse-graphs} with these terminal
preimages, taking the inverse power large enough to dominate
all polynomial losses in composing with the incoming arc through
four derivatives. The resulting graphs approximate the new stable
graph in this comparison with error tending to zero, while their
pointwise gap is still at least $N^{-C}g$ after decreasing the
bound by a fixed factor. This gap estimate uses no approximation.
Finally evaluate the two last graphs at the common outgoing
height of the incoming arc and subtract them from its outgoing
horizontal coordinate. The continuous graph difference has
positive absolute infimum on a connected height interval, so it
has constant sign there at each fixed parameter. Thus
taking the local extrema over a common closed interval about
the fold preserves a uniform one-sided gap. The $\eta$
derivatives of the critical values are polynomially bounded,
and bounded away from zero by the preceding $C^4$ approximation
and the incoming fold estimates. The two contact parameters are
thus separated by at least $N^{-C}g$ with $C$ independent of
the depth of the terminal words. In particular
$g\ge c e^{-\chi_+ j}$ for words first differing after $j$ common symbols
gives the same exponential separation up to a polynomial factor.
\end{proof}

\begin{lemma}[A new family of contacts in either window]
\label{lem:orbit-renewal}
Fix $\zeta>0$. At each node, for all sufficiently large word
lengths $N$, each word $\omega$ and each cell of
Lemma~\ref{lem:orbit-fold} yield a new node on any compact central
subinterval of the cell. All new contact graphs lie strictly
in either window and differ from $s_{b_\omega}$ in $C^3$
by at most $C N^{C_*}e^{-(\chi_-+\theta L_-)N}$.
For two new targets whose equal-length words first differ after
$j$ common letters, the new graphs are separated in $s$ by at
least $e^{-(2E+\zeta)N}e^{-\chi_+ j}$.
The threshold and comparison constants can depend on the parent
node and $\zeta$, uniformly over its words, cells and all new
targets, including arbitrarily long future words. Here the $C^3$
norm is in the original base variable $t$.
\end{lemma}
\begin{proof}
Stop the new finite excursion at the entrance to the new target,
without including that target. It consists of the transverse
excursion and the $k$ steps of the incoming arc, its passage
through the fold, the common finite number of inverse-graph
steps just constructed read forwards, and the final $n-d$
version of the passage. All lengths are fixed on the cell and
independent of the new target. It starts at the transverse
departure on the unstable axis up to a small displacement,
and ends with small stable coordinate in the target box.
The critical zeros of the preceding comparison are precisely
quadratic contacts of this new excursion with the targets.
Indeed the incoming and outgoing graph solves are regular
changes of arc coordinate and defining function. At a critical
zero they multiply the parameter differential by a nonzero
factor. Regularity persists on a neighborhood of each compact
core. Bounds for the next finite excursion itself need not
be uniform between stages. Compactness of the target family
and regularity of all finite solves suffice at each fixed node.
The actual orbit segments lie in the allowed region. Local
blocks use the same tail estimates as before, the word
passages stay in the allowed region by hypothesis, and copies
of the previous finite excursion remain arbitrarily close to
its compact contact family as $N$ increases. This follows
even on the extended branch since the unscaled exit deviations
are $O(\sqrt h)$.

To convert the separation of Lemma~\ref{lem:orbit-gap} from
$\eta$ to $s$ we lose at most a constant times $h^{-2}$ in
the inverse derivative. Since $h\ge c e^{-E N}$, the resulting
gap is at least $c' N^{-C}e^{-2EN}e^{-\chi_+ j}$, which gives
the stated estimate for sufficiently large $N$.
The entire family of new
contact graphs differs from $s_{b_\omega}$ by
$O(N^{C_*}e^{-(\chi_-+\theta L_-)N})$ through
three $t$ derivatives. This uses the polynomial bounds for the
scaled contact graphs, the centering estimates and the cell
lengths. For the sharper estimate in $\tau$,
the comparison with the incoming arc in Lemma~\ref{lem:orbit-gap}
is $P(\eta)^2-P(\tau)^2-x^2+o(1)$ in joint $C^4$. Indeed
$\tau$ and the unit cell coordinate are related by a change
with uniformly bounded derivatives in both directions. The
composed error from Proposition~\ref{prop:inverse-graphs} is
arbitrarily small after the polynomial losses. For value and
slope the limiting Jacobian in $(\eta,x)$ has diagonal entries
$2P/(2P-1),-2$ at $(\tau,0)$ and zero off-diagonal entries.
The implicit function theorem gives the asserted $C^3$ estimate.
Each graph remains in the chosen ambient window on the cell. Thus it is available for the next step
without any further restriction on the next word.
\end{proof}

\begin{figure}[htbp]
\centering
\includegraphics[width=\linewidth]{branch_separation.png}
\caption{How separation bounds mass in Theorem~\ref{thm:surface-infinite-dimension}.
Fix the base parameter and all earlier words. In this binary
illustration each forced letter halves the conditional mass.
Widths represent uniform letter probabilities, independent of the
geometric ordering of the graphs in $s$. The thresholds follow
from the separation estimate in the proof below.}
\label{fig:prefix}
\end{figure}

\paragraph{The two trapping rectangles.}
Fix $0<|\kappa|<1/50$ small enough for
Proposition~\ref{prop:uniform-selection}. In the coordinates
of Lemma~\ref{lem:orbit-fold} put $y=-\kappa Y/(QC)$ at
both input and output, evaluating $Q,C$ on the parent contact
at the corresponding $t$. On every new graph the normalized
return therefore converges in joint $C^3$ to
\[
             (x,Y)\longmapsto(\tau-x^2+\kappa Y,0).
\]
In the statistical window use $X=I\times[-1,1]$ of that
proposition. In the sink window take $|x|,|Y|\le1/4$. The
first output has modulus at most $1/20+1/16+1/200<1/4$
and the maximum row sum of the derivative is at most $.52$.
Thus strict trapping and contraction persist. The sink period
tends uniformly to infinity by the long consecutive stay near
the saddle and the visit to an exit separated from it. Both
returns are spatially smooth orientation-preserving embeddings
on slightly enlarged boxes. In both cases the contact with
the next target was constructed outside the trapping rectangle,
using the negative branch near $-P$.

\begin{proof}[Proof of Theorem~\ref{thm:surface-infinite-dimension}]
Start with Lemma~\ref{lem:orbit-initial} with $C^1$ norm at
most $b_0/4$. Fix $\zeta>0$. Alternate sink and statistical
stages, or prescribe any order containing infinitely many of
each. At each stage use Lemmas~\ref{lem:statistical-packing}
and~\ref{lem:orbit-renewal} in the appropriate window.
Choose $\varepsilon_i>0$ with sum below $1/8$ and allow
this relative loss of length for the cores at stage $i$.
For a sink choose a short interval $J_i$ about $3/100$.
At a statistical stage first choose a common
$J_i$ by Proposition~\ref{prop:uniform-selection} with relative loss
$\varepsilon_i/2$, short enough for distortion below two
at every current node. Use that entire interval on every core.
Fix the tolerance $\xi_i$ for the current trapping test, collars and packing
accuracy, then choose $N_i$ large enough for all these nodes
and words. This is possible since the parents are finite and
the estimates uniform over all words of length $N_i$.
Require also $N_i\ge i(1+\sum_{j<i}N_j)$.

For an infinite word sequence $\alpha=(\omega_1,\omega_2,\ldots)$
let $\mathcal C_i(\alpha)$ consist of its depth $i$ cells,
chosen on the preceding cores using only the first $i$ words.
Write $s_C^b$ for the successor graph on cell $C$ for target $b$,
$p(C)$ for its parent and $s_\varnothing^b$ for the initial
graph. Take smooth cutoffs $\psi_C$ supported inside the
disjoint cell interiors and equal to one on neighborhoods of
the entire closed cores. Set
\[
 h_\alpha=s_\varnothing^{b_{\omega_1}}
 +\sum_{i\ge1}\ \sum_{C\in\mathcal C_i(\alpha)}
 \psi_C\bigl(s_C^{b_{\omega_{i+1}}}-s_{p(C)}^{b_{\omega_i}}\bigr).
\]
Extend each summand by zero outside its cell. On a depth $i$
core the sum through $i$ is exactly $s_C^{b_{\omega_{i+1}}}$.
The next word selects this graph from an already controlled
family and imposes no condition on the current cell partition.
By disjointness and the polynomial cutoff costs the $C^3(T)$
norm of the whole depth $i$ increment is bounded by
$C_i N_i^{C_i}e^{-(\chi_-+\theta L_-)N_i}$, with $C_i$ fixed
before $N_i$. Make this at most $2^{-i-1}b_0$. The telescoping
identity holds for every possible successor target, so the
$C^1$ bound required in the next use of
Lemma~\ref{lem:statistical-packing} follows by induction.

For a statistical cell the current normalized family for
every successor target is within $\xi_i/2$ of the limit.
Fix $\tau(t)$, its inverse and all centering and scale data from
the parent word. Regard the chart-conjugated iterate as a
function of $(s,\tau,x,Y)$, including its smooth dependence on
the actual parameter in the chart. For fixed $N_i$ its derivatives
through order four are bounded on a compact neighborhood of
the graphs over the entire core and an enlargement of $X$.
This follows from compactness of the target family, regularity
of the finite solves and nonzero scales. By the chain rule
substitution of a graph perturbation of norm $a$ in $C^3(T)$
thus costs at most $K_i a$ in joint $C^3(X\times J_i)$ for
$a$ sufficiently small. Take the maximum over the finite cells.
The constant may contain inverse powers of $h$ and may grow
arbitrarily with $i$. After fixing this stage choose a positive
tail budget $a_i$ within that neighborhood and below
$\xi_i/(2(1+K_i))$. At sink stages use instead persistence
of the compact family of hyperbolic sinks. Decrease $a_i$ also
for any finite set of strict margins specified below. Require
each later increment $j>i$ to have norm below $2^{i-j-1}a_i$,
only finitely many requirements when choosing $N_j$.
This controls every earlier statistical core, including points
discarded at later stages. The unused half of the budget will allow finite-stage perturbations.
Every limiting family there is
jointly $C^3$ and spatially smooth, as required for selection.
If desired, require the $i$th increment also to have
$C^i$ norm below $2^{-i}$. For a fixed finite order the same
estimates hold by taking higher orders in the cross equations
and the inverse graph induction, increasing the length after
fixing the order. The resulting graphs are smooth.
The statistical entropies may also be separated by any prescribed
successive ratios. At the $j$th statistical stage fix the
positive bounds $c_j,C_j$ of Proposition~\ref{prop:uniform-selection}
before choosing the length. The entropy per original iterate
lies in $[c_j,C_j]/(b_{\rm out}M)$ by the averaging argument
below, where $M$ is the block length. Its minimum over the
finitely many cells is positive at each fixed stage, and the
next upper bound can be made arbitrarily small since $M\ge n$.
Include these bounds in the empirical tests below.

Choose the sink periods strictly increasing. All
orbits remain in the prescribed neighborhood by the localization
estimates for the finite excursions, words and extended branch.

\emph{Separation of the laws.}
Write $F$ now for the outer return, $q_0$ for its secondary saddle
and $M$ for the length of a statistical block in outer steps.
For a statistical block $F^M$ write $D'$ for the image of
$X$ under its section chart at a parameter on the graph.
The compact set
\[
 U=\bigcup_{\ell=0}^{M-1}F^\ell(D')
\]
is forward invariant and misses the original secondary saddle
$q_0$. Indeed the exit coordinate stays away from zero, and
injectivity would force $q_0\in D'$ if any level contained it.
This exclusion has a positive margin for the fixed stage over
its finitely many cores and compact family of target choices.
Preserve the margins in subsequent graph budgets.
When choosing a new statistical length require the middle of
its $n$ local steps to lie outside every earlier $U$ on that
branch. This holds uniformly on the rectangle for large $N_i$,
since the local two-endpoint estimates put the middle within
$O(\gamma^{\lfloor n/2\rfloor})$ of $q_0$ for a fixed $\gamma<1$.
Keep this strict separation under subsequent graph changes.

An ergodic physical probability $\nu$ for $F^M$ in $D'$
gives the probability $M^{-1}\sum_{\ell=0}^{M-1}(F^\ell)_*\nu$
for $F$. It is ergodic by testing $F$-invariant sets and is
physical by averaging each continuous observable over a block.
Its entropy for $F^M$ equals that of $\nu$ by affinity and
injectivity on the compact supports, so its entropy for $F$
is positive by the power rule. This argument needs no
first-return property of the symbolic block. The SRB property
passes to the average as well. Each finite level map carries
local unstable arcs for $F^M$ to local unstable arcs up to
restriction, by conjugacy on neighborhoods of the compact
supports. The same arcs work for $F$ since the intervening
finitely many inverse steps have bounded derivatives there.
On a common subordinate partition the conditionals of the
finite mixture are mixtures of conditionals, with weights
given by the densities of the component quotient measures
relative to the mixture quotient. They remain absolutely
continuous in arc length. The positive exponent is divided by
$M$ since each level has the same block exponents.

The new law gives
positive mass outside every earlier $U$, whereas each earlier
law is supported on its own $U$. In fact it gives $U$ zero mass
by ergodicity and forward invariance. Since $F^M(D')$ lies
strictly inside $D'$ for that earlier block, $F^M(U)$ lies
in the interior of $U$. Thus its support misses $U$ altogether,
by forward invariance of the support. The outer return to the
normalized box is a genuine first return of fixed length, so
different levels of the box on these invariant sets are
disjoint by injectivity. Averaging over its levels preserves
disjointness, ergodicity, physicality, the SRB property and
positivity of entropy in the original map.

Every positive-entropy ergodic law gives zero mass to open sink
basins, so its support also misses all the selected cycles.

\emph{Simultaneous selection.}
Only now apply uniform selection. On each limiting branch and
each statistical core its loss in $t$ is at most
$\varepsilon_i$ times the core length by distortion. Summing
over disjoint cores and then stages, the surviving successful
set on each branch has length at least
$(1-2\sum_i\varepsilon_i)|T|$. On each statistical rectangle test whether a set of pairs of
initial points of positive product area has empirical measures
converging to a common ergodic limit. This is the pair test used
in Corollary~\ref{cor:rate-mass}, now with discrete time.
Convergence and equality can be tested on a countable dense
family of continuous functions. Invariance and ergodicity are
Borel by the mean ergodic criterion, and entropy by taking a
countable generating sequence of finite partitions. For their common ergodic empirical
limit $\nu$ and the normalized iterate $H$, include the test
\[
 0<h_\nu(H)=\inf_{m\ge1}\frac1m\int\log\|DH^m\|\,d\nu .
\]
The right side is Borel by continuity at each finite time and
equals the largest exponent by subadditivity and ergodicity.
With the absolute determinant below one this tests the SRB
property by the entropy formula characterization of Ledrappier
and Young \cite{LedrappierYoung1985}, using the sphere extension
of Lemma~\ref{lem:fold-suspension}. The selected components satisfy this test.
Positive product area of successful pairs is equivalent by
Fubini to positive basin area for one such limit.
Each test is defined on a finite
union of cylinders times closed cores at its depth, with the
limiting graph continuous in the branch and base by the
summable budgets. The countable intersection is therefore
Borel. Restrict uniform independent letters times normalized
length to this event, obtaining a measure of positive mass.

\emph{Finite counts.}
For a fixed branch and finite depth $r$ replace $h_\alpha$
by $h_\alpha+v$ with $\|v\|_{C^3(T)}\le w_r$, where $w_r>0$
is below every $a_i/2$ for $i\le r$ and within the original chart
margin. The same selection applies on the original cores, since
the unused budgets control all charts through stage $r$. The
successful points may change. The loss of length is still at most
$2\sum_{i\le r}\varepsilon_i|T|$. For constant perturbations
$v=u$, the pair tests are Borel in $(u,t)$ and the map
$(u,t)\mapsto(h_\alpha(t)+u,t)$ has unit Jacobian. Fubini gives
positive area, with a compact successful subset by inner regularity.
There is no uniform lower bound here for $w_r$ as $r$ increases.

\emph{Dimensions.}
Let $\beta_0>0$ be the initial gap constant and
$\beta_i=e^{-(2E+\zeta)N_i}$. Choose the lengths also to give
$\beta_i\le\beta_{i-1}e^{-\chi_+N_i}$. Since
$\chi_-+\theta L_->\chi_+$, we can require both the depth $i$
increment and its tail budget $a_i$ to be smaller than
$\beta_{i-1}e^{-\chi_+N_i}/8$. Two survivors first differing
at depth $i$ after $j$ letters are thus separated by at least
$\beta_{i-1}e^{-\chi_+j}/2$ at fixed $t$. Distinct cell
partitions following this split cause no change to the estimate.
An interval of diameter $\beta_i/2\le r<\beta_{i-1}/2$
forces agreement through depth $i-1$ and through at least
\[
 \min\left(N_i,\left\lfloor
 \frac{\log(\beta_{i-1}/(2r))}{\chi_+}\right\rfloor\right)
\]
letters at depth $i$. Put $d=\log D/(2E+\zeta)$. Since
$D^{-N_j}=\beta_j^d$ for $j\ge1$ and $\log D/\chi_+>d$,
the unrestricted probability of this prefix is at most $C r^d$.
In the capped case use the current word alone. Otherwise use
the preceding word and the displayed prefix, absorbing the
first depth in the constant. Integration over the base
projection of a disk of diameter $r$ gives mass $O(r^{1+d})$
for the pushforward to the parameter plane. There is no
renormalization on individual fibres. The mass distribution
principle applies on the successful image. Indeed the evaluation
map is continuous and injective on the compact surviving set by
the gap estimate, so this image of the Borel event is Borel.

For packing dimension take $r_i=\beta_{i-1}e^{-\chi_+ N_i}/4$.
Then $-\log r_i=\chi_+N_i+o(N_i)$ by our growth requirement.
A disk of diameter $r_i$ forces agreement through word $i$
at each fixed $t$ and hence has mass at most
$C r_i D^{-N_i}$. Fix $0<p<q<1+(\log D)/\chi_+$. This upper
bound is below $r_i^q$ eventually. In any subset of the image
with positive outer mass $b$, a maximal $r_i/2$-separated
set must therefore have at least $b r_i^{-q}$ points. The
disjoint disks of radius $r_i/5$ about them have sum of
$p$th powers of diameters tending to infinity. Every countable
cover has a member meeting the image in positive outer mass,
so the $p$-dimensional packing measure is infinite.

The changes of parameter coordinates are locally bi-Lipschitz
at each fixed outer depth by the nonzero transverse derivative
of the simple critical value and the nonzero rescaling
$\partial_\eta\mu=-q(t)^2/Q_0(t)$ in Section~\ref{sec:surface-curve}. Since $E<(1+10\delta)\log D$,
and $\chi_+<(1+\delta)\log D$, taking $\zeta$ and then
$\delta$ to zero gives both stated dimensions. This yields
no positive Hausdorff measure assertion at the
endpoint exponent.
\end{proof}

\begin{corollary}[Dimension of infinite coexistence in network 27a]
\label{thm:27-infinite-dimension}
In every neighborhood of the 27a contact of
Theorem~\ref{thm:square-physical}, the parameters giving infinitely
many hyperbolic attracting periodic orbits and infinitely many ergodic
physical measures of positive time-one metric entropy, with pairwise
disjoint compact supports, have Hausdorff dimension
at least $3/2$ in the two controls $(a,t)$ of
Lemma~\ref{lem:square-ratio} and at least $7/2$ in the four rates.
The packing dimensions are two and four, respectively, on each
side of the contact. The Hausdorff bounds also hold on each side.
Any prescribed finite numbers occur on sets of positive planar
area and positive four-dimensional volume, respectively.
\end{corollary}
\begin{proof}
The first upward return is an orientation-preserving embedding
near the closed homoclinic orbit by transversality, uniqueness
and first return. Theorem~\ref{thm:square-physical} gives the
unfolding and Lemma~\ref{lem:27a-graphs} gives
$|\lambda||\sigma|^2<.064$. The proof of
Lemma~\ref{lem:square-ratio} gives $\sigma<-2$, $\lambda<0$
and $-240<\mathcal L'(0)<-220$
along the contact. Apply Theorem~\ref{thm:surface-infinite-dimension}
in a relatively compact neighborhood with positive flight tubes
and continuous return time bounded above and away from zero.
The suspension argument of Lemma~\ref{lem:fold-suspension}
applies to each of the selected measures and gives positive
entropy and basin volume. Distinct section supports give disjoint
suspensions by uniqueness of successive upward hits. The positive
area assertion follows from the finite part of the surface theorem.
For each exponent $1+d$ obtained in the proof, take the product
of the parameter measure with area on small intervals of the
clock and concentration controls $b,d'$ given by $k_2,k_3$.
The rate map
\[
 (a,t,b,d')\longmapsto
 \bigl(ab,b,d',(1+t)d'/(100a)\bigr)
\]
is locally bi-Lipschitz and the two scalings preserve coexistence. Thus positive planar
area also gives positive four-dimensional volume for finite counts.
The resulting ball bound is $O(r^{3+d})$. Taking the supremum
over these exponents gives $7/2$. At the completed word scales
the area factor likewise adds two to the packing lower bound,
which therefore approaches four.
\end{proof}

\begin{corollary}[Dimension in CS6 and under conservation]\label{cor:other-dimensions}
The Hausdorff bound $7/2$ and full packing dimension for
infinitely many measures and sinks, and positive volume for
arbitrary finite multiplicities, also hold in the CS6 family in every
neighborhood of the primary contact on each side. In the
conservative family of Theorem~\ref{thm:conservative-double}
they hold in every neighborhood of each sufficiently small positive
continuation of the primary contact described below, on each side,
for rates giving the simultaneous property on every mass class.
\end{corollary}
\begin{proof}
For CS6 apply Theorem~\ref{thm:surface-infinite-dimension}
to the period map $P^4$. The negative multipliers and
$|\lambda||\sigma|^2<.004$ are established in the proof of
Theorem~\ref{thm:cs6-statistics-tangency}, and
Lemma~\ref{lem:cs6-contact-det} gives $23<\mathcal L'(1)<33$.
Use the phase separation and the two free scalings of
Theorem~\ref{thm:cs6-double-physical} to lift as for 27a.
For the conservative family continue the \emph{primary} contact
before choosing the outer passage. In the $(a,t,b,\epsilon)$
coordinates of Theorem~\ref{thm:conservative-double}, let $G$ be
the primary critical value and let $\mathcal L$ be minus the log
Jacobian at the continued saddle of the section return. Both are
smooth at $\epsilon=0$ by compactness of the positive flight tubes,
hyperbolic continuation and the nonzero second derivative at the
fold. The clock $b$ does not affect the section map. At the original
contact $G_a\ne0$ and
\[
 \det\frac{\partial(G,\mathcal L)}{\partial(a,t)}
 =G_a\,\frac{d}{dt}\mathcal L(a(t),t,0)\ne0
\]
by Lemma~\ref{lem:square-ratio}. Thus $G=0$ continues as
$a=a(t,\epsilon)$, with the same strict rank, sign and dissipation
conditions throughout a neighborhood. Fix any sufficiently small
$\epsilon>0$ there. Theorem~\ref{thm:surface-infinite-dimension}
now applies on the $(a,t)$ slice with no dependence of this
choice of $\epsilon$ on the requested dimension exponent.
The fixed compact tubes lie in $S<1/\epsilon$. As in
Theorem~\ref{thm:conservative-double}, dilation transports
the statistical and periodic conclusions to every mass class.
The coordinate-slice argument below integrates the estimates in
the other rates and gives the full dimension bound. For finite counts the same
product boxes below allow constant perturbations in $s$ of a
fixed positive width through any prescribed finite depth.
Integrating their positive area bounds gives positive rate volume.
\end{proof}

\begin{corollary}[Dimensions on coordinate slices]
\label{cor:infinite-coordinate-slices}
Take a coordinate slice through any of the preceding primary contacts,
including the conservative continuations. In 27a and its conservative
lift allow $d$ free rates with at least one from each of
$\{1,2\}$ and $\{3,4\}$ and designate any free rate. In CS6
vary at least two of $a,b,c$, designate any free member of this
triple and optionally vary the fourth rate as well.

In every such slice the set giving both infinite multiplicities
has Hausdorff dimension at least $d-1/2$ and packing dimension $d$
in every neighborhood on either side. Almost every sufficiently
close choice of the other free rates gives, on each side arbitrarily
near the corresponding contact, a successful fibre of Hausdorff
dimension at least $1/2$ and packing dimension one.
Corollary~\ref{cor:compact-endpoint} gives a compact subset
attaining both bounds. There are uncountably many pairwise disjoint compact
sets of successful parameters, each of positive $\mathcal H^{d-1}$
measure on a smooth hypersurface of the slice.

The assertions also hold near the continued double contacts of
Theorem~\ref{thm:conservative-double} for sufficiently long outer
passages and sufficiently small positive continuation. For the
conservative system the same parameters work on every positive
mass class.
\end{corollary}
\begin{proof}
For the conservative assertion we first check the hypotheses
in chemical coordinates at the fixed primary contact. On any
cross pair of free log rates, the Jacobian of $(a,t)$ has
determinant of modulus $a(1+t)$. The row $d\epsilon$ is
$O(\epsilon)$ by Theorem~\ref{thm:conservative-double}. Hence
the two rows $dG,d\mathcal L$ on that pair remain independent
for all sufficiently small $\epsilon>0$, by the preceding
determinant computation. Also every individual entry of $dG$
remains nonzero by Lemma~\ref{lem:square-ratio} at $\epsilon=0$
and continuity in these log-rate differential formulas. These
are finitely many open conditions on the primary data alone.

For the double contacts apply the same test to the
\emph{simple} secondary contact through the double contact.
At zero continuation its defining equation in the primary
coordinates is
\[
 \mu-\mu_n(t)+q(t)^2\eta_n(t)/Q_0(t)=0 .
\]
The last two terms tend to zero in $C^1$ by
Section~\ref{sec:surface-curve}. Hence all components of the
normal remain nonzero. On this contact the negative logarithm
of the secondary determinant divided by $n$ tends in $C^1$
to $\mathcal L(t)$ by the relative normalization, so the pair
determinants remain nonzero too. Fix the large outer length
before continuing. Smoothness at $\epsilon=0$ and the same
$O(\epsilon)$ log-rate differential then preserve all these
conditions. Apply the surface theorem with this secondary
saddle as the fixed saddle of the outer return, transferring
over its disjoint first-return levels as before.

Write $i$ for the designated rate, $j$ for its companion among
the free indices and $\xi$ for the remaining $d-2$ coordinates.
Use $t=k_j$ itself as the tangential coordinate. Indeed
$(G,k_j,\xi)$ are smooth coordinates since $G_{k_i}\ne0$.
Along $G=0$ the derivative of $\mathcal L$ in this $t$ is
nonzero by the pair determinant. For CS6 the corresponding
rank and normal tests follow from Lemma~\ref{lem:cs6-contact-det}
and the change to $(a/(2c),b/(2c))$. These strict inequalities
hold throughout a small box. Fix the alphabet with
$\log D/(2E+\zeta)>\gamma$. The change to the simple secondary
critical value $s$ keeps $(t,\xi)$ fixed and is regular by the
nonzero rescaling derivative and transverse unfolding.

Here are details of the extra parameters in the proof of
Theorem~\ref{thm:surface-infinite-dimension}. Work on product
boxes in $(t,\xi)$. Inductively the current contact graphs are
smooth on a neighborhood of each compact parent box. For every
word, apply Lemma~\ref{lem:statistical-packing} at a fixed
$\xi$ using half the allotted loss. All its constants can be
chosen uniformly over the parent by compactness, including the
lower bound on the total $t$ derivative of the index. To keep
the next boxes rectangular, subdivide the parent $\xi$ box into
boxes of side comparable to $N^{-3}$, applying the construction
at their centers. For each chosen $k,n$ the endpoints of the
$t$ intervals move by $O(N^{-3})$ over such a box. Indeed
$\partial_\xi\Phi_k=O(N)$ and $|\partial_t\Phi_k|\ge cN$,
with second partials $O(N)$ throughout the relevant neighborhood.
The bounds on the contact graphs in these estimates may depend
on the parent. At each box center let $c_i/N,\ell_i/N$ be uniform
lower bounds on collar and core lengths. Fix
$0<w<\min(c_i/5,\varepsilon_i\ell_i/24)$, then take $N$
large enough that endpoints move less than $w/N$. Enlarge each
central core by $2w/N$ on each side and support its cutoff in
the $3w/N$ enlargement. The fixed core contains every moving
preimage of $J_i$ and its cutoff stays in the moving cell.
Unused ends cost at most $6w/N$ per core, hence less than a
quarter of the allotted loss in total. Discard collars in
the $\xi$ boxes at cost less than the remaining quarter.
The joint cutoffs cost $O_i(N^{3r})$ at order $r$.
The implicit derivative
bounds apply in the rescaled product coordinates as well, by
the same chain rule. Require the graph increments to meet the
same tail budgets in joint $C^3$. For selection at fixed $\xi$
use the full moving preimage of $J_i$, charging the unused
ends of the enlarged core to the loss. All estimates are uniform
before choosing the next length. The cells may depend on the word.

The resulting successful set of pairs of letter sequence and
base point is Borel by the same empirical tests. Every branch
retains a positive fraction of the base volume. Thus for a set
of $(k_j,\xi)$ of positive volume the successful sequences have
positive letter probability. For two such sequences at the
same base point first differing at depth $\ell$ after $j'$
common letters, their parameters satisfy
\[
 |k_i-k_i'|\ge c|s-s'|\ge (c/2)\beta_{\ell-1}e^{-\chi_+ j'} .
\]
The shared history through the parent and the tail budgets suffice
for this estimate even if the two packings differ at the split.
The prefix count now bounds the restricted letter mass of every
fibre interval of diameter $r$ by $C' r^\gamma$. Take a compact
set of successful sequences of positive mass in each such fibre
by inner regularity. Their designated rates form a compact set
of dimension at least $\gamma$. Integrating the fibre estimates
over the other rates gives the bound $d-1+\gamma$ on the slice.
At the completed word scales $r_\ell$ multiplied by the fixed factor
$\min(1,c)$, the displayed separation gives agreement through
word $\ell$. Integrating the restricted prefix probabilities over
the $d-1$ remaining coordinates gives packing dimension at least
$d-1+(\log D)/\chi_+$ by the same disjoint-ball argument. This
approaches $d$ as the alphabet estimates approach equality.
For the almost-everywhere assertion use a fixed short closed
box of base points about the contact, chosen before $\delta$.
This is possible since the primary normal and tangent derivative
bounds are strict throughout the box. For each fixed alphabet
the normalized maps converge there to the same limiting family,
independent of the base point, by Section~\ref{sec:surface-curve}.
The simple itinerary and all finite regular branches therefore
continue over the whole box for sufficiently long outer passages.
The transverse slab may shrink with the alphabet. The index
derivative along the contact, divided by the outer length, has a
uniform nonzero limit for the chosen itinerary. Thus no shrinkage
of the base is needed.

Repeat with $\delta,\zeta$ tending to zero, with outer boxes
lying in successively thinner tubes on the desired side and
with total relative losses less than $2^{-l}$ on every branch
of repetition $l$. Fubini bounds the fraction of base points
with zero successful letter probability by $2^{-l}$. Almost
every base point therefore has positive successful probability
in all but finitely many repetitions. In each such fibre the
preceding prefix and completed-word estimates give the two lower
bounds $\log D/(2E+\zeta)$ and $(\log D)/\chi_+$ on any compact
restriction of positive letter probability. Taking their suprema
gives the assertions, without a claim of positive critical measure.

Finally, keep a compact subset of positive base volume on each
limiting graph by inner regularity. At common base points the
separation estimate just proved keeps any two such subsets
disjoint. The higher derivative choice in the proof of
Theorem~\ref{thm:surface-infinite-dimension} applies to the
product cutoffs as well, so each subset lies on a smooth graph.
Projection to the base gives positive $\mathcal H^{d-1}$ measure.
There are uncountably many sequences of words.
\end{proof}

\subsection{A compact coexistence set of dimension three halves}
\label{sec:restart-endpoint}

The preceding lower bounds come from a sequence of alphabets.
We show how to attain them on one compact set. First we bound
the width of the sets obtained from any one alphabet.

\begin{proposition}[Width of the fixed-alphabet construction]
\label{prop:prefix-ceiling}
In the proof of Theorem~\ref{thm:surface-infinite-dimension},
put $\gamma=\chi_-+(\theta+u_*)L_-$. The depths can be chosen
so that the entire set constructed by the nested cores, before
the empirical tests, has Hausdorff dimension at most
\[
            1+\frac{\log D}{2\gamma}<\frac32 .
\]
Each transverse fibre has the same upper bound minus one.
This still holds for the union over admissible adaptive choices
of depths under a fixed rule for the finite choices described below.
\end{proposition}
\begin{proof}
After a prefix through word $i$ there is one family of cores
fixed by this prefix. On them the partial graph through stage
$i$ is a contact in a bounded normalized window. Its unscaled
splitting is $\mu_c-\rho^2\eta/Q$ and $|\rho|\le C_i e^{-\gamma N_i}$
by the lower bound on $n$. Thus at fixed base the spread over
all possible successor targets is bounded by
$C'_i e^{-2\gamma N_i}$ using the nonzero derivative of the
parent splitting. The constants for these bounds are determined
before the depth, by uniformity over the words at this stage.
Fix the cutoffs, partitions, windows and other finite choices
deterministically from the finite history through the current
word, independently of future depths and letters.
Require $C'_i\le e^{N_i/i}$ by increasing the depth threshold
and require the tail budget to be at most
$\beta_i=\exp(-(2E+\zeta)N_i)$ as well.

Take one extension per prefix as a reference graph, defined
on the entire base whether or not its points survive. The
whole surviving image over that prefix is in a tube of width
$O(e^{-(2\gamma-1/i)N_i})$ about this graph of uniformly bounded
slope. For $N_i=n$ the earlier lengths sum to at most $n/i$.
Counting compositions and then letters gives at most
$2^{1+n/i} D^{n+n/i}$ tubes, with no factor for the number
of cells. Each tube of width $r$ costs $O(r^{s-1})$ in
$s$-dimensional covering content, or $O(r^{s-1})$ in
$(s-1)$-dimensional content on each fibre. For
$s>1+\log D/(2\gamma)$ the sum over $n\ge i$ is bounded
by a geometric tail tending to zero as $i\to\infty$.
Finally $\gamma>(1+2\delta)\log D$ since $L_->1/2$.
\end{proof}

\begin{corollary}[Compact sets of prescribed dimension]
\label{cor:compact-endpoint}
In Theorem~\ref{thm:surface-infinite-dimension} use local coordinates
with the primary contact given by $\mu_{\rm pr}=0$ and $t$ along it.
Fix a sufficiently short closed interval $T$ of positive length
about the contact in this base and $0<e<1$. Every open tube about
the contact over $T$ contains a compact set of parameters giving
both infinite multiplicities, with the same localization and
choice of side. Its projection $T'$ has length $>(1-e)|T|$.
The set has Hausdorff dimension $3/2$, packing dimension two
and zero $\mathcal H^{3/2}$ measure. Every fibre over $T'$
has Hausdorff dimension $1/2$, packing dimension one and zero
$\mathcal H^{1/2}$ measure.

In a $d$-rate slice of Corollary~\ref{cor:infinite-coordinate-slices},
use a box $T$ of the other $d-1$ rates and its Lebesgue volume.
The corresponding compact set has Hausdorff dimension $d-1/2$,
packing dimension $d$ and zero $\mathcal H^{d-1/2}$ measure,
with the same fibre conclusions.
\end{corollary}

\begin{proof}
Choose the first outer passage long enough to stay in the
specified tube over $T$, using the uniform rescaling on
the fixed base as in the preceding slice argument. The resulting
change of transverse coordinate is bi-Lipschitz on the compact
slab. Fix a branch of the original construction with
compact successful base $B\subset T$ of length greater than
$(1-e/3)|T|$, by the summable losses and inner regularity.
Write $h$ for its limiting graph. On the surviving cores its finite
partial graphs are true transverse unfoldings of quadratic
homoclinic contacts to the same secondary saddle. Indeed the
terminal target $H_\omega(U,0)$ reaches the stable axis after
the finite word, and the incoming arc is on the unstable manifold
of that saddle. All intervening maps are local diffeomorphisms.
The logarithmic determinant varies along these graphs. On the
initial secondary contact its tangential derivative divided by
the outer length converges to the derivative of the primary
log determinant, by the relative determinant formula in Section~\ref{sec:surface-curve}. Fix the outer length first, then shrink the slab and
the initial $C^1$ budget to preserve nonvanishing. The saddle
is strongly dissipative there.

At step $j$ choose a finite stage whose contact graphs approximate
$h$ on $B$ to within $2^{-j-1}$. On each of the finitely many
cores meeting $B$ apply the original construction afresh in a
$2^{-j-1}$ tube of its contact, keeping the base coordinate $t$.
Work inside the original tube and on the chosen side, and transfer
by the same outer first-return levels. A finite subdivision into
closed intervals suffices by compactness, with disjoint interiors.
Choose the new alphabet and lengths on each interval to give
both dimension lower bounds within $1/j$ of their limiting values,
with the width bound of Proposition~\ref{prop:prefix-ceiling}.
No earlier statistical choices have to survive the restart.

Pick $\epsilon_j>0$ with $\sum_j2\epsilon_j<e/2$.
On each interval first make the total loss smaller than
$\epsilon_j/2$, then take a compact successful subset of the
product of sequences and base of relative product mass
$>1-\epsilon_j$. Retain the closed set of base points where
the compact section has letter probability at least $1/2$.
Section mass is upper semicontinuous by compactness and reverse
Fatou, and the loss of base length is at most twice the product
loss by integration. Intersect $B$ with all these
retained bases, taking the finite union over intervals at
each $j$. The resulting compact $T'$ has length $>(1-e)|T|$.
Restrict all compact pieces to $T'$ and take their union with
the graph of $h$ there. This is compact by uniform convergence
in distance to the graph. Every fibre over $T'$ has Hausdorff
dimension $1/2$ and packing dimension one by the prefix estimates
on positive-mass sections. Integrating those estimates over
$T'$ adds one to the lower bounds, using at each $j$ an interval
with positive retained length. The opposite bounds and zero
critical Hausdorff measures follow by countable subadditivity
of Hausdorff measure, the strict strip bounds on each piece
and smoothness of the single added graph.

For rate slices use the product cores and cutoffs of
Corollary~\ref{cor:infinite-coordinate-slices}. At each restart
the tangential derivative is taken with the other $d-2$ base
coordinates fixed. It stays nonzero uniformly over the finite
closed cores, so a finite subdivision into product boxes with
disjoint interiors suffices. All losses above are now relative
volumes. The reference graphs have uniformly bounded joint
first derivatives at each restart. Covering a tube of width
$r$ about one graph costs $O(r^{-(d-1)})$ balls, and integration
of the prefix bounds adds $d-1$ to the lower dimensions.
The fixed transverse coordinate changes preserve these estimates.
Finally repeat in shrinking tubes with summable $e$. Almost
every base point then belongs to all but finitely many of the
compact projections, giving the asserted compact fibre sets.
\end{proof}

\subsection{A sharp dimension bound from one marked phase of each sink}
\label{sec:periodic-sheet-bound}

Proposition~\ref{prop:prefix-ceiling} counts a prescribed family
of words. Here we count inverse branches of the actual periodic
return. The hypothesis concerns the size and regularity of a chart
at a marked point of the sink. The rest of the period can include
arbitrarily many fold visits.

Let $P_p$ be a smooth family of surface embeddings with $d\ge1$
real parameters $p$. Local maps are allowed on open domains where
the iterates used below are defined. Fix a bounded coordinate box
$(u,v)$ and a bounded parameter box. A smooth dependence of the
coordinate chart on $p$ is allowed, fixed for all iterates.
For a point $(u_0,v_0)$ fixed by $P_{p_0}^n$ consider a smooth
pair $H,K$ on a product cube of radius $r\le1$ about
$(u_0,v_0,p_0)$ in the variables $(u,V,p)$ such that
\[
 P_p^n(u,H(u,V,p))=(K(u,V,p),V),\qquad
 (K,H)(u_0,v_0,p_0)=(u_0,v_0).
\]
Both endpoints must belong to the coordinate box, with the
same coordinates at the two ends. Require the identities on a
neighborhood of the closed cube. Call this a sheet. The equality
in the second coordinate implies $H_V\ne0$ everywhere.

At a sink, set $L=-\log|H_V(u_0,v_0,p_0)|$. For $L>1$,
$u=K(u,V,p)$ has a unique local solution $u=U(V,p)$ through
the marked point, since
\[
 K_u=H_V\det DP_{p_0}^n,\qquad |K_u|<e^{-L}
\]
there, by taking determinants of the sheet identity. Define
\[
 R(V,p)=H(U(V,p),V,p)-V .
\]

\begin{theorem}[Periodic returns of finite order]
\label{thm:periodic-sheet-bound}
Fix an integer $m\ge2$. Consider parameters admitting a sequence
of distinct periodic sinks with marked points and sheets as above.
One may take any positive return time $n$ fixing the marked point.
Require along this sequence
\[
 \begin{gathered}
 L\longrightarrow\infty,\qquad \log(n/r)=o(L),\\
 \log(1+\|H\|_{C^j}+\|K\|_{C^j})=o(L)
                 \quad\text{for every fixed }j,\\
 \min\left\{|\nabla_p R|,\ \max_{2\le j\le m}
                 |\partial_V^j R|\right\}\ge e^{-o(L)} .
 \end{gathered}
\]
The norms are joint on the cubes and the last line is evaluated at
the marked point. The Hausdorff dimension of this parameter set
is at most $d-1/m$. The bound permits a countable union of choices
of the fixed charts, with one choice along each sequence.
\end{theorem}

\begin{proof}
The derivative at the periodic point of the difference of the
two endpoint maps in $(u,V)$ has determinant
\[
 (1-K_u)R_V
   =(K_u-1)(1-H_V)+K_VH_u
   =H_V\det(I-DP_{p_0}^n).
\]
The sink condition bounds the last determinant in modulus by
four. In particular $|R_V|\le8e^{-L}$.

\paragraph{Counting sheets without an itinerary.}
Fix an integer $q\ge2$ and a small $\epsilon>0$. Bin
$k\le L<k+1$ and put $M=e^{\epsilon k}$. For all sufficiently
late members of each sequence, $n,r^{-1}$ and the norms through
order $\max(q+1,m+1)$ are at most $M$, and both quantities in
the minimum are at least $M^{-1}$. These inequalities define
the witnesses to be covered at level $k$.

Use a grid of cubes of side $a=M^{-2}$ in $(u,V,p)$ and for
each cube restrict the sheets of witnesses in it to the concentric
cube of side $3a$, contained in all their domains for large $k$.
Fix $n$ and this enlarged cube. At each fixed $(u,p)$ the
intervals of values $H(u,V,p)$ of distinct sheets have disjoint
interiors. Indeed a common value determines the same input to
$P_p^n$, so that the two terminal values $V$ agree. The implicit
equation for $H$ has nonzero derivative in the input $v$ since
that derivative times $H_V$ is one. Equality of the sheets
therefore propagates by openness and closedness throughout the
cube, and $K$ is determined as well. Count coincident restrictions
only once. Boundedness of the input box now gives
\[
             \sum_{\rm sheets}\int |H_V|\le C a^{d+1},
\]
integrating over the enlarged cube. The inequality already
holds for every finite subcollection.

Write $B=\sup|H_V|\ge e^{-k-1}$ on such a cube. Along each
coordinate direction the one-sided interpolation bound gives
\[
 \|\nabla H_V\|_\infty
 \le C_{q,d}\big(B/a+B^{1-1/q}M^{1/q}\big).
\]
Indeed at any point take the direction with at least half the
side available. Interpolating from $q$ equally spaced samples
starting there gives a derivative bound $C_q(B/h+Mh^{q-1})$
by Taylor's formula with step
$h=\min(a,(B/M)^{1/q})/(2q)$. It follows by integrating near
a maximizer that each sheet contributes at least
\[
             c_{q,d} B\min(a,(B/M)^{1/q})^{d+2}.
\]
Including all grid cubes and at most $M$ return times, there are
at most
\[
       C\exp\big((1+(d+2)/q+C_{q,m,d}\epsilon)k\big)
\]
sheet restrictions to consider. In particular a bound on the
distortion of $\log|H_V|$ is unnecessary.

\paragraph{Projecting the periodic points.}
Further subdivisions by fixed powers of $M$ cost only a factor
$M^{C_{m,d}}$. We detail why such subdivisions suffice.
At each witness solve $u=K$ and then $R(V,p)=0$ for the
parameter $s$ corresponding to a largest component of
$\nabla_pR$, writing $p=(s,t)$ and $s=g(V,t)$. Both implicit
solves hold on product neighborhoods with radii bounded below
by inverse powers of $M$, with norms through order $m+1$
bounded by powers of $M$. Indeed for either scalar equation,
if the reciprocal pivot and $C^{m+1}$ norm are bounded by $B_1\ge2$,
restrict first to radius at most $c_d B_1^{-2}$ to retain
half the pivot bound. At that radius in the solved variable
the two ends have opposite signs for free variables within
$c'_d B_1^{-2}$ times the radius. The implicit derivatives
are bounded successively by polynomial expressions in $B_1$.
The first pivot is at least $1-e^{-1}$, and the second at least
$1/(\sqrt d M)$. In both steps use a smaller radius as needed
to stay inside the preceding box, still an inverse power of $M$.

At the witness $|g_V|\le C_d M e^{-k}$. Some derivative
$|\partial_V^j g|$, $2\le j\le m$, is at least $M^{-C_{m,d}}$.
Indeed differentiating $R(V,g(V,t),t)=0$ at an order attaining
the maximum in the hypothesis expresses the pure $V$ derivative of $R$ as a
sum of terms each containing at least one derivative of $g$
of positive order, with all other factors polynomially bounded.
The first derivative alone is too small for sufficiently small
$\epsilon$. The higher derivative lower bound persists, with
half its value, on a smaller product box of inverse polynomial
radius by the next derivative bound. Thus by a fine enough grid
of inverse polynomial mesh, each occupied subcube can use the
solves from a single witness throughout its projection onto
$(V,t)$. All its witnesses lie on those same graphs by local
uniqueness. At each of them
\[
                      |g_V|\le M^C e^{-k}
\]
by the determinant identity and the persistent parameter pivot.
Here and below the exponents $C$ may increase a fixed number
of times, independently of $k$ and $\epsilon$.

Grid the $t$ variables at scale $\rho=e^{-mk/(m-1)}$. At one
representative $t$ in each cell the relevant $V$ values still
have $|g_V|\le T=M^C e^{-k}$, since moving $t$ costs at most
$M^C\rho$ in both $g$ and $g_V$. On that slice $|\partial_V^j g|$
is bounded below by $M^{-C}$. The set $|g_V|\le T$ consists
of at most $2j+1$ intervals by Rolle's theorem at the two boundary
values. Each has length at most $C_j(M^C T)^{1/(j-1)}$ by taking
the $(j-1)$st finite difference of $g_V$ on equally spaced
points of the interval. Its $g$-image has diameter at most
$C_j T(M^C T)^{1/(j-1)}\le M^{C'}\rho$ since $j\le m$.
Restoring the variation in $t$, each sheet restriction costs
at most $M^{C''}\rho^{-(d-1)}$ balls of radius $\rho$.

For any $s_*>d-1/m$ choose $q$ large and then $\epsilon$
small so that
\[
 1+(d+2)/q+C_{q,m,d}\epsilon
              <\frac{m}{m-1}(s_*-d+1).
\]
The $s_*$-costs are summable over $k$. Each parameter in the
statement is covered for infinitely many $k$, giving the claim.
\end{proof}

\paragraph{Sharpness for quadratic returns.}
In Theorem~\ref{thm:surface-infinite-dimension} the
coexistence set restricted by Theorem~\ref{thm:periodic-sheet-bound}
with $m=2$ has dimension exactly $3/2$ for a suitable countable
choice of fixed charts. We check the lower bound in the original
fixed-secondary-saddle construction. The chart scales stay fixed as the sink windows shrink.

Fix one outer return, alphabet and secondary saddle chart from
that proof, with parameters $p=(s,t)$. At a sink stage mark the
point immediately after the current finite excursion $(W,Z)$.
The full circuit from it consists of the word of length $N$,
the $n_{\rm loc}$ local steps and then $(W,Z)$. The number of
original iterates in this circuit is $O_{\rm parent}(1+N)$.
The contraction on the sink rectangle gives a fixed point of
the circuit. Write the word and local passage together as
\[
       (u,H_0(u,z,p))\longmapsto(K_0(u,z,p),z).
\]
Here $z$ is the next exit, in the unscaled saddle chart.
In the notation of Lemma~\ref{lem:orbit-fold}, suppressing parameters, solve
\[
 \begin{aligned}
 B&=\sigma^{-n_{\rm loc}}H_{n_{\rm loc}}(K_\omega(u,B),z),\\
 H_0&=H_\omega(u,B),\\
 K_0&=\lambda^{n_{\rm loc}}K_{n_{\rm loc}}(K_\omega(u,B),z).
 \end{aligned}
\]
The crossed equations and their product bounds give
$H_0-b_\omega\to0$ and $K_0\to0$ with each fixed number of
joint derivatives at a fixed parent, uniformly over words.
Indeed the equation for $B$ contracts and its small factor
and the factor in $K_0$ decay exponentially, with at most
polynomial losses under fixed-order differentiation.
Moreover $|(H_0)_z|$ is between $e^{-C N}$ and $e^{-cN}$
for large $N$. Upon differentiating the first equation in $z$
the implicit denominator tends to one, the normalized local
exit derivative tends to one, and $(H_\omega)_B$ has the
two exponential bounds of the alphabet lemma.

Use one of the two fixed shears $(u,v)\mapsto(u,v+\alpha u)$,
$\alpha=0,1$, at both ends. Solve for $z$ from
\[
 V=(Z+\alpha W)(K_0(u,z,p),z,p).
\]
At the parent contact the larger of $|Z_z|,|Z_z+W_z|$
on the unstable arc is bounded away from zero by invertibility
of the finite excursion and compactness at this parent.
Choose the corresponding shear. By the centering and trapping
estimates the exit of the sink approaches the critical departure
in the unscaled variables, so the marked point approaches its
image under the excursion. Thus the solve is regular on a neighborhood
of radius bounded below at this parent, uniformly over words
for all large $N$. The full sheet is
\[
 H=H_0(u,z,p)+\alpha u,\qquad K=W(K_0(u,z,p),z,p).
\]
It has $L$ comparable to $N$. The available neighborhoods here
use the crossed equations with free endpoints and parameters.
They do not require persistence of the sink on those neighborhoods.

In the limit $K_0=0$, $H_0=b_\omega$, the equation for $z$
is independent of $u$ and the scalar residual becomes
\[
              b_\omega(W(0,z,p),p)-Z(0,z,p).
\]
At its critical zero its $s$ derivative is the negative of
the transverse derivative of the parent critical value, and
its second $V$ derivative is $-R_{b_\omega,zz}z_V^2$ in
the notation for the parent defect.
Both have positive lower bounds in modulus at this parent.
The first $z$ derivative vanishes there, so differentiating
the change of variable introduces no other terms at these
orders. The same strict bounds with smaller constants hold
at the actual marked points by joint convergence. Protect
them under subsequent parameter changes in the sink budgets.

At stage $i$ there are only finitely many parents. Choose $N_i$
large enough to absorb all their constants, including the inverse
radii and inverse lower bounds and the norms through order $i$,
into $e^{L/i}$ at the sink steps. This only increases existing
lower thresholds. One of the two shears works along an infinite
subsequence of sinks. The outer return has fixed length, so
the sheet identities hold also for the indicated powers of the
original map. The original parameter coordinates and $(s,t)$
are related by a smooth local diffeomorphism fixed for this
outer choice. On smaller compact boxes the change and its
inverse have bounded derivatives at each fixed order, preserving
the hypotheses including the gradient lower bound. Taking a
countable sequence of outer choices with the dimension
exponents tending to $3/2$ proves sharpness.

For 27a use the first upward section in Corollary~\ref{thm:27-infinite-dimension}.
Its two scaling coordinates only conjugate the return by
concentration scaling or change the flow clock. Pull back
the same charts by these fixed smooth coordinate formulas.
In the resulting product coordinates the sheets are independent
of the scaling parameters. The lower bound therefore increases
by two by taking the product with area on two small intervals,
and the local rate change has bounded derivative and inverse
derivative on compact boxes. Theorem~\ref{thm:periodic-sheet-bound}
with $d=4$ gives the matching upper bound $7/2$ for the
restricted coexistence set. The argument gives no upper bound
for parameters whose accumulating sinks admit no such sequence
of regular sheets.

\subsection{Common limits of the attracting laws}
\label{sec:common-chaotic-limits}

In the construction of Theorem~\ref{thm:surface-infinite-dimension}
the long local passage takes a positive fraction of the time.
If its saddle stays fixed and the old excursion is negligible,
every weak limit has an atom there. Indeed all but a bounded
number of the local iterates lie in any prescribed neighborhood
of the saddle, and $n/N$ is bounded below. We change the saddle
at each depth, making both long parts of the return approximate
the same probability.

\begin{theorem}[Prescribing common limits]\label{thm:common-chaotic-limits}
In the infinite conclusion of Theorem~\ref{thm:surface-infinite-dimension}
retain the same dimension bounds, localization and choice of side.
One can require the following property at each successful parameter.

For every finite list of real H\"older observables there is a
nondegenerate compact interval $I\subset(0,\infty)$ such that,
for every nonempty compact metric space $K$ and every continuous
$g:K\to I$, one can choose two sequences of probabilities.
The first consists of sink laws and the second of ergodic
physical SRB laws of positive entropy. All their supports are
compact and pairwise disjoint, and the entropies of both sequences
tend to zero. Their sets of weak subsequential limits coincide
and are the image of a homeomorphism $x\mapsto\nu_x$ from $K$,
with
\[
 h_{\nu_x}(f)=g(x).
\]
Here $f$ denotes the surface map. All $\nu_x$ are nonatomic and
ergodic, have the same support and give the same integral to
each listed observable. Each has a basin of zero area.

For the flows of Corollaries~\ref{thm:27-infinite-dimension}
and~\ref{cor:other-dimensions} the same statement holds with the
rate dimension bounds there. Use periodic orbit laws and ergodic
physical laws for the flow, time-one entropy and basin volume
relative to the phase space under consideration.
\end{theorem}

For example, one can take $K$ to be an interval with $g$ strictly
increasing, or a Cantor set with $g$ constant. The observables
can include all species concentrations. The parameters are chosen
before the list of observables, $K$ and $g$.

\begin{proof}
Write $f$ for the original map and $F$ for the fixed outer
return of length $b_{\rm out}$ in
Section~\ref{sec:orbit-tree}. Write $q$ for its
secondary saddle and use the alphabet of
Lemma~\ref{lem:chebyshev-alphabet}. We give details of the
change of saddle since the expansion of a long periodic orbit
can be much larger than two.

\paragraph{Recovering the block phase.}
In Lemma~\ref{lem:chebyshev-alphabet} we could allow overlaps
between phases. Here we want to recover an entire symbolic
probability from its phase average. At the tent map choose a
binary cylinder with word $w$ of fixed length $s_w$ whose closure
lies in the interior of $I_r$. For large $m$ put
$\ell_{\rm mark}=\lceil 3\log_2 m\rceil>s_w$ and retain the
branches with names
\[
                    w\,1\,0^{\ell_{\rm mark}}\,1\,B\,1,
\]
where the $m-s_w-\ell_{\rm mark}-3$ letters of $B$ contain no
run of $\ell_{\rm mark}$ zeros. The union bound leaves at least
$2^{m-s_w-\ell_{\rm mark}-3}(1-m2^{-\ell_{\rm mark}})$ choices.
Both orientations occur, by taking all ones in $B$ or changing
one interior letter to zero. Write $D\ge5$ for this new alphabet
size. The sine-ratio estimates are unchanged, and
$\log D=m\log 2-O(\log m)$ still gives both strict exponent
bounds for sufficiently large $m$. Only then choose the simple
contact close to $\eta=2$ and the outer passage long.

In any concatenation the run $0^{\ell_{\rm mark}}$ starts at
exactly one residue class modulo $m$. The terminal and flanking
ones prevent extra runs across joins. The finite itineraries
persist under continuation since for fixed $m$ all inputs on
the restricted branches have positive distance from the turn.
Thus a coded orbit determines the block boundaries.

\paragraph{The coding and uniform index variation.}
Use the preliminary crossed equations in the proof of the
alphabet lemma, before the fixed local
padding. They contract simultaneously in the weighted supremum
norm, with factor $\nu<1$, also on a two-sided string. Thus
there is a continuous coding $\pi$ of the full two-sided
$D$-shift $\Sigma$ for $F^m$. It is injective by the symbol
gaps and injectivity of $F$. Two solutions on a common string
of $N$ letters, with possibly different ends, differ at position
$j$ by at most
\[
 C\nu^{\min(j,N-1-j)},\qquad 0\le j<N .
\]
Indeed a substitution propagates boundary data by at most one
position, and the initial differences are bounded. The same
estimate with a larger constant holds at intermediate phases
by smoothness of the fixed finite branches. Denote the union
of the $m$ phases of $\pi\Sigma$ by $\Lambda$. It avoids an
open disk about the fold point, uniformly on a parameter slab.

For a periodic string of $r$ symbols use the period map
$F^a$, $a=mr$, even if the least period is smaller. Denote
its unstable and stable multipliers by $\sigma_a,\lambda_a$,
and set $L_a=\log|\sigma_a|$, $A_a=-\log|\lambda_a|$,
$R_a=A_a/L_a$. With $0<\delta<1/20$ as before, we can arrange
simultaneously for all periodic strings
\[
 \tfrac12<L_a/a<1,\qquad A_a/a>2+1/\delta,\qquad
 |\partial_t R_a|\ge 2r_0,\qquad |\partial_s R_a|\le M_0
 \tag{*}\label{eq:moving-index}
\]
for finite $M_0$ and positive $r_0$ on a common slab. Here
$s$ is the splitting at $q$ and $t$ is the original tangential
parameter.

To see this, fix the large symbol length $m$ and the simple
critical itinerary near the Chebyshev parameter, then increase
the outer passage length $b$. On the simple contact the maps
converge jointly with derivatives to a family independent of
$t$. The periodic strings and their tangent lines in the
expanding direction converge with one derivative uniformly in
$r$. For the points this follows by the same contraction and
bounded inverse series as on finite strings, now with cyclic
indices. For the lines write a tangent as $(du,dv)=(z,1)$ in
the preliminary coordinates and write a symbol as
$v=h(u,v'),\ u'=k(u,v')$. The forward slope is
\[
 z'=k_{v'}+k_u h_{v'}z/(1-h_u z),\qquad
 dv'/dv=(1-h_u z)/h_{v'}.
\]
The first formula contracts a small fixed interval into
itself since $k$ tends to zero in $C^2$. The second has
modulus between fixed multiples of $2^m$ by the alphabet
estimates. Thus $L_a/a$ is an average of bounded smooth
logarithms divided by $m$, lies strictly between $1/2$ and
one for large $m$, and has $t$ derivative tending uniformly
to zero on the contact. By the relative normalization in
Section~\ref{sec:surface-curve},
\[
 \frac{A_a-L_a}{ab}
 =-\frac1{ab}\sum_{j=0}^{a-1}\log\det DF(F^j z_0)
 =\mathcal L(t)+o_{C^1}(1)
\]
on that curve, where $z_0$ is the periodic point and
$\mathcal L$ is the negative log primary Jacobian. Indeed
each determinant divided by
$-C_0(t)D_0(t)e^{-b\mathcal L(t)}$ in the relative
normalization tends to one with one derivative, uniformly
on the box. Since $\mathcal L'(0)\ne0$, differentiating
$R_a/b=1/b+[(A_a-L_a)/(ab)]/(L_a/a)$ gives a common strict
lower bound in modulus for its derivative after shortening
the interval. Fix $b$. The same cyclic solves have bounded
derivatives through order two uniformly in $r$, as do the
averages for $L_a/a,A_a/a$ since the fixed determinant is
bounded away from zero. This proves \eqref{eq:moving-index}
after shrinking the slab. Choose the graph budget $b_0$ as
before so that $|dR_a/dt|\ge r_0$ on every allowed graph.

\paragraph{Preparing the saddles and the words.}
For an invariant probability $\xi$ on $\Sigma$ define
\[
 \mathcal P(\xi)=
 \frac1{b_{\rm out}}\sum_{l=0}^{b_{\rm out}-1}(f^l)_*
 \left(\frac1m\sum_{j=0}^{m-1}(F^j)_*\pi_*\xi\right).
\]
All these maps are evaluated at the eventual fixed parameter.
The map on probabilities is continuous, preserves ergodicity
and gives entropy $h_{\rm shift}(\xi)/(mb_{\rm out})$ by
the averaging and power argument of
Theorem~\ref{thm:surface-infinite-dimension}. The marker separates
the $m$ phases and first return separates the $b_{\rm out}$ outer
levels. Thus restricting $\mathcal P(\xi)$ to $\pi\Sigma$ and
multiplying by $mb_{\rm out}$ recovers $\pi_*\xi$. In particular
$\mathcal P$ is injective.

In fact let $\mathcal K$ be any nonempty compact collection of
invariant shift probabilities satisfying, for every cylinder
of $j$ consecutive letters,
\[
                    \xi([w])\le e^{-Hj},\qquad 0\le H\le\log D .
\]
Choose $\xi_i\in\mathcal K$ with cluster set $\mathcal K$
separately at sink and statistical depths, by successively
listing finite nets. Choose a periodic word at depth $i$ whose
cyclic frequencies agree with $\xi_i$ to within $1/i$ on
cylinders of length at most $i$, and whose unstable multiplier
is negative. Such words exist even for nonergodic $\xi_i$.
Concatenate many independent long blocks with the block marginal
of $\xi_i$. For each of the finitely many tests the average
internal frequency converges to the desired value by the law
of large numbers, and the proportion crossing joins is at most
$i$ divided by the block length. Take both errors below $1/(4i)$.
Both signs of inverse derivative occur among the retained
tent branches. They persist
by continuation, and the slope formula shows that their signs
multiply along the word. Appending one negative letter if
necessary costs less than $1/(2i)$ for sufficiently many blocks.
Orientation gives negative stable multiplier as well. Call the
marked periodic saddle $p_i$ and its period length $a_i$ in
$F$ steps. Fix the whole sequence before choosing any renewal
length. In this proof $a_i$ denotes a period, not a perturbation
budget.

\paragraph{Changing the endpoints of a renewal.}
At depth $i$ the parent finite excursion starts at the exit
of $p_i$ and ends in the fixed chart of $q$. Its targets
are graphs in that latter chart. The free word starts there
and ends at the entrance of $p_i$. After it we take $n$
local steps of $F^{a_i}$, closing the return at the original
exit of $p_i$. The incoming arc used to create the successor
is taken from $p_{i+1}$, not from the saddle of the current
return. We verify the required graph and transition estimates.

Use the same fixed initial local padding at $q$ for every
word. Take as targets all the graphs obtained by following
this padding with an arbitrary infinite future of symbols.
They form a compact smooth family on a smaller endpoint box.
Indeed the half-string contraction bounds all derivatives by
implicit differentiation, and convergence for common long
prefixes in value implies convergence of each fixed derivative
on smaller boxes by compactness and the next derivative bound.
The first-letter ranges and initial padding give the same
fixed sign away from zero as in the alphabet lemma. The
suffix slope bound and pointwise gap argument there apply
also to infinite suffixes. Thus a first difference after $j$
letters gives gap at least $c e^{-\chi_+j}$, with $c$ independent
of the tails.

For the word $\omega$ of length $N$ at depth $i$, complete
the future by the periodic string of $p_i$. The resulting
target is exactly $H_{i,\omega}(U,0)$ for a finite cross
passage $(H_{i,\omega},K_{i,\omega})$ from $q$ to $p_i$.
To construct it append sufficiently many whole copies of the
period and then prescribe the unstable coordinate $V$ in the
straightened chart of $p_i$. Here are details of this endpoint
change. With an arbitrary incoming stable coordinate in the
preliminary box, the infinite periodic future is a graph
with bounded slope. After many periods its points are uniformly
close to $p_i$ by contraction from the left end, so the
terminal graph there is the local stable manifold. In
preliminary coordinates the level curves of the straightened
unstable coordinate are $v=B(u,V)$ near that point, with
$B_V$ bounded away from zero and $B_u$ within the suffix
slope bound, enlarged slightly if necessary. This follows at
$V=0$ from the stable graph and then by continuity. The
endpoint solve is regular uniformly in the initial stable
coordinate. Indeed the derivative of the final stable output
in the prescribed preliminary terminal $v$ is a small slope
by the forward slope formula starting with $z=0$, so
$1-B_u\,du_{\rm end}/dv_{\rm end}$ stays away from zero.
The solve at $V=0$ therefore continues on a common small
interval by compactness for this fixed suffix. Its horizontal
derivative is nonzero by the product of the suffix factors.
The initial conversion at $q$ is precisely the initial padding
solve of the alphabet lemma. This proves, with constants now
allowed to depend on $i$,
\[
 c_i e^{-\chi_+ N}\le |\partial_V H_{i,\omega}|
 \le C_i e^{-\chi_- N},\qquad
 \|\log|\partial_V H_{i,\omega}|\|_{C^j}\le C_{i,j}(1+N).
\]
All fixed derivatives of the cross maps themselves are bounded
independently of $N$. The fixed terminal suffix contributes
only bounded factors at this depth. These estimates include
the parameters. No uniform chart size at the varying periodic
saddles is required.

We also have transverse connections $p_i\to q$ and
$p_{i+1}\to p_i$. Use the indicated past and future strings,
using the local branch for the constant orbit $q$, and a
finite intervening string chosen to avoid the trivial orbit.
Indeed the full string contraction gives such an orbit,
converging to the two tails by the common-string estimate.
The two half-string graphs are transverse since the forward
unstable slope is small and the stable slope bounded. These
constructions hold on the entire slab. The ends can be taken
arbitrarily deep in their local charts. At each fixed depth
the nonzero departure and arrival coordinates are separated
from zero by compactness. One may use the same phase at each
periodic end by extending the finite connecting segment.

For the first parent prepend $p_1\to q$ and a long fixed
local passage at $q$ to the initial contact construction.
Its incoming unstable graph converges smoothly to the unstable
axis of $q$ by the local product equations and transversality.
Thus the quadratic critical zeros and the arbitrarily small
graph budget persist. The gap proof compares extrema on this
same incoming graph, so still gives a fixed positive multiple
of each target gap.

At a general parent use $p_{i+1}\to p_i$ followed by $k$
local steps at $p_i$ for the incoming arc. Its stable coordinate
is $\lambda_{a_i}^k(u_r+o(1))$ with $u_r\ne0$, by the same
transverse graph solve as before. For the terminal passage
of the reverse connection, pull the next target at $q$ back
through $p_i\to q$ and sufficiently many fixed local steps
at $q$. These pulled-back graphs in the exit chart of $p_i$
are close to the transverse departure graph, hence have
one sign and are bounded away from zero on a small box.
Their pointwise gaps are at least a fixed depth-dependent
multiple of the original gaps. Indeed in the equation
$Z-b(W)=0$ for this fixed transition the derivative in the
exit variable is nonzero by transversality after local
pullback, and bounded above by compactness. Evaluating the
second equation at the first root gives residual at least
the target gap. This also explains why no transition has to
be chosen after seeing the next free word. Stop the new
excursion just before that word, in the fixed chart of $q$.
It now starts on the required exit of $p_{i+1}$.

\paragraph{Time scales and renewal estimates.}
Retain $\theta=5\delta\log D$, $u_*=\delta\log D$, and use
\[
 (\theta+u_*)N\le a_i n\le(\theta+4u_*)N,\qquad
 E'=\chi_++\theta+4u_* .
\]
Apply the packing proof of Lemma~\ref{lem:statistical-packing}
in both windows of Section~\ref{sec:orbit-tree},
with $L=L_{a_i}$, $R=R_{a_i}$ and the inner range for
$\Phi_k$ divided by $a_i$. For each fixed $i$ the real
$k$ interval still has length at least $c_i N$ and lies
between positive multiples of $N$. The derivative in $k$
of $\partial_t\Phi_k$ is still $R'/2$, bounded away from
zero, and the allowed parity increments give rotation by
$R$. All derivative bounds, distortion and collar constants
may depend on $i$ before $N$ is chosen. Thus arbitrarily
small relative losses are still possible. In particular the packing argument needs no upper bound of two on $|\sigma_{a_i}|$.

With $\rho=\sigma_{a_i}^{-n}D_0$ and $h=|\rho|$,
\eqref{eq:moving-index} gives
\[
 c_i e^{-E'N}\le h\le C_i e^{-(\chi_-+\theta/2)N},
 \qquad |\lambda_{a_i}|^n/h^2
 \le C_i e^{-(\theta/\delta-2\chi_+)N}.
\]
The last exponent is positive and $\chi_-+\theta/2>\chi_+$.
These are exactly the smallness estimates for the centering
and inverse graphs. More explicitly, the matching equation
uses the local cross maps of $F^{a_i}$ at $p_i$ with entry
$K_{i,\omega}(W,V)$, and
$\mathcal T=H_{i,\omega}(W,V)-H_{i,\omega}(W,0)$. Thus $\mathcal T/\rho$
has the same leading term $v'$ and polynomial derivative
bounds as in Lemma~\ref{lem:orbit-fold}. The shifted incoming
arc gives $B=QC u_r\lambda_{a_i}^k/\rho^2=P(\tau)^2$.
The terminal target is now the pulled-back graph just
constructed, so the sign choice of the bounded adjustment
in $n-d$ works by negativity of $\sigma_{a_i}$. Its bound
may depend on $i$. The exact inverse comparisons therefore
give the same successor gap with
$\beta_i=\exp(-(2E'+\zeta)N_i)$, absorbing all fixed transition
losses before choosing $N_i$. The increment and tail estimates
use $\chi_-+\theta/2$ in place of $\chi_-+\theta L_-$.
The graph construction, finite budgets and selection on each
limiting graph of Section~\ref{sec:orbit-tree}
now apply verbatim with these exponents.

For separation use $\Lambda$ in place of a single saddle.
Every current trapping rectangle has a fixed intermediate
iterate inside the disk avoided by $\Lambda$. Initially this
is the visit to the simple fold. At renewal the incoming arc
passes through the parent excursion near its critical orbit,
and thus inherits this visit. Indeed the unscaled displacements
tend uniformly to zero at each fixed parent, even on the
extended branch, and the old visit is interior. Keep the
strict margins in the tail budgets. Consequently the entire
forward trapping union misses $\Lambda$, since any of its
points eventually visits the disk and $\Lambda$ is invariant.
For each fixed earlier stage this exclusion has positive
distance by compactness and continuous coding. The middle of
the new local stay is arbitrarily close to $p_i\in\Lambda$
uniformly on the rectangle for large $N_i$. This separates
all the laws by the forward trapping argument above. In
particular the sink cycles are distinct. All added transitions
use the regular branches and local charts of the same outer
box, preserving localization.

\paragraph{The two empirical averages.}
At depth $i$ choose the word of length $N_i$ as a concatenation
of independent blocks of length $\lfloor\sqrt{N_i}\rfloor$
with law the corresponding marginal of $\xi_i$, truncating
the final block. Use independent choices across depths.
Each specified prefix of $j$ letters costs at most $e^{-Hj}$.
For a fixed cylinder the fraction of occurrences crossing
joins or in the last block is $O(N_i^{-1/2})$, and the
variance of the average of internal frequencies is
$O(N_i^{-1/2})$ by independence. Require
$\sum_i N_i^{-1/2}<\infty$. Chebyshev's inequality and
Borel--Cantelli, applied to all cylinders and rational
tolerances, give a full probability set on which all
frequencies differ from the corresponding $\xi_i$ values by
$o(1)$. This event is independent of the base coordinate
and retains the positive product mass of the successful set.

Fix any resulting successful parameter. A return block in
$F$ steps has length
\[
                       M_i=mN_i+a_i n+o(N_i).
\]
Indeed the parent excursion, padding and terminal periodic
suffix have fixed lengths before $N_i$ is chosen. Require
their sum below $N_i/i$ at every current node. The $k$
steps creating the next contact belong to the next parent,
not the current trapping return. For every continuous
observable, the average over the $mN_i$ free steps differs
by $o(1)$ from its integral under the $m$-phase average of
$\pi_*\xi_i$, uniformly on the trapping rectangle. To see
this, extend the word arbitrarily to a two-sided string, use
the common-string bound away from its ends and approximate
the continuous phase-averaged observable on $\Sigma$ by a
finite-cylinder function. The same conclusion holds over
the $a_i n$ local steps. For fixed $i$ the local product
estimates put all but a bounded number of whole periods
arbitrarily close to $p_i$ at the marked phase. By continuity
of the finitely many intermediate maps, choose this tolerance
so every phase is within $1/i$ of its periodic counterpart,
then require the exceptional proportion below $1/i$ by
increasing $N_i$. The periodic frequencies approximate
$\xi_i$ by construction. These requirements can all be made
uniform at the fixed depth by compactness. Thus both long
parts have the same limiting statistics regardless of their
relative sizes.

Integrating these uniform estimates against any selected
block probability and averaging also over the outer phases
shows that the resulting $f$-law differs weakly from
$\mathcal P(\xi_i)$ by $o(1)$. Hence the two sequences have
exactly the common cluster set $\mathcal P(\mathcal K)$.
The statistical block maps have uniformly bounded derivatives
in their normalized coordinates, so their entropies are
bounded by the entropy formula and the bound on the positive
exponent. Averaging gives $O(1/(b_{\rm out}M_i))$ for the
original entropies. Sink entropies vanish.

\paragraph{Size and choice of the limit set.}
The prefix and packing estimates of
Theorem~\ref{thm:surface-infinite-dimension} use only the upper
bound on prefix probabilities. Replacing $\log D$ there by
$H$ in the probability exponents gives Hausdorff and packing
lower bounds, respectively,
\[
               1+\frac{H}{2E'+\zeta},\qquad
               1+\frac{H}{\chi_+}.
\]
For $H=0$ the base projection alone suffices. For example, taking
all invariant shift laws as $\mathcal K$ gives the image of the
entire invariant simplex as the common cluster set on parameters
projecting onto a set of positive length.

To obtain the stated dimensions we use a cube of ergodic laws.
Choose $0<e<\min(1,D^\delta-1)$ and write
$\mathbf t=(t_k)_{k\ge0}\in[0,e]^{\mathbb N_0}$.
If $J$ is the number of consecutive ones immediately before
the current letter, prescribe the conditional probabilities
given the past to be
\[
             D^{-1}(1,1+t_J,1-t_J,1,\ldots,1).
\]
Choose occurrences of the letter $1$ at all integer times by
independent trials of probability $1/D$. Thus $J$ is finite
almost surely. At each remaining time use an independent uniform
random variable to choose among the other letters with the
displayed probabilities divided by $1-1/D$. This defines a
stationary ergodic law $\xi_{\mathbf t}$ since it is a factor
of a sequence of independent identically distributed pairs.
Every cylinder of length $j$ has positive mass at most
$((1+e)/D)^j$ by successive conditioning. Cylinder
probabilities are continuous in $\mathbf t$ by conditioning on
the trials and applying bounded convergence. The probability of
letter $2$ given $J=k$ recovers $t_k$ for every $k$.

Use the entire compact family of these laws as $\mathcal K$ with
$H=(1-\delta)\log D$. Since $E'<(1+10\delta)\log D$ and
$\chi_+<(1+\delta)\log D$, letting $\zeta$ and then $\delta$
tend to zero gives the stated dimensions. By injectivity of
$\mathcal P$ the two sequences have a common cluster set homeomorphic
to the cube. All its laws are ergodic and have the same support,
the union of the phases of $\pi\Sigma$.

\paragraph{Entropy and observables at a fixed successful parameter.}
Set $A(x)=(1+x)\log(1+x)+(1-x)\log(1-x)$. The shift entropy is
\[
 h(\mathbf t)=\log D-\frac1D
                \sum_{k\ge0}(1-1/D)D^{-k}A(t_k)>0 .
\]
Indeed $\Pr(J=k)=(1-1/D)D^{-k}$. The conditional entropy given
the last $n$ letters differs from that given the entire past by
at most $D^{-n}\log D$, since $J$ is determined unless all $n$
letters are ones. The entropy chain rule now gives the formula.

We treat the map and its flow applications together. For a map
put $R(\mathbf t)=1$. For a suspension let $R(\mathbf t)$ be the
mean of the positive smooth roof under $\mathcal P(\xi_{\mathbf t})$.
In both cases the entropy after transfer is
\[
                         \frac{h(\mathbf t)}{mb_{\rm out}R(\mathbf t)}.
\]
For CS6 the base map $f$ is $P^4$ and the roof sums four flights.
The intervening phases miss the outer box by the separation in
Theorem~\ref{thm:cs6-double-physical}. Thus successive returns to
the marked outer box recover the full orbit of the outer return,
also in this case. Equivalently one may suspend directly over that
box with the sum of the $b_{\rm out}$ roofs. The suspension
keeps distinct compact invariant supports disjoint by uniqueness
of successive returns. It is continuous and injective on the
laws under consideration by the
normalized flight integral and recovery of the base law in a short
flow box. It preserves ergodicity for the flow and gives the
displayed time-one entropy by Lemma~\ref{lem:fold-suspension}.
The same lemma transfers physicality of the approximating
statistical laws. The roof bounds on the fixed compact tubes
preserve convergence of their entropies to zero. The limiting
laws are nonatomic by positive entropy.

Fix any finite list of H\"older observables. For maps let $M$
be the vector of their means. For flows include in $M$ the mean
roof $R$ and the means of the integrals of the observables over
one flight of this roof, before dividing by $R$. Thus fixing $M$
fixes all the requested means. In either case the
entries of $M$ are integrals against $\xi_{\mathbf t}$ of
functions on $\Sigma$ whose oscillations on cylinders $[-n,n]$
are $O(\rho^n)$ for some $0<\rho<1$. This follows by the
common-string estimate, smoothness of the finitely many phase
maps and, for flows, integration over bounded smooth flights.

\paragraph{Varying entropy at fixed means.}
Each entry of $M$ extends analytically in any finite collection
of the coordinates through their closed intervals $[0,1]$.
Its partial derivatives are continuous in all the real coordinates
in the product topology. To see this, fix the symbols outside
$[-n,n]$ and telescope these approximations. The $n$th difference
is $O(\rho^n)$. Conditional on the trials choosing the ones, each
word probability is a product of at most $2n+1$ linear factors.
If the varied coordinates are complex within distance $\eta$ of
$[0,1]$, the sum of absolute weights at each remaining site
is at most $1+2\eta/(D-1)$. Thus the integral of the difference is a
polynomial in the varied coordinates bounded by
\[
             C\rho^n(1+2\eta/(D-1))^{2n+1}.
\]
Its coefficients depend continuously on the remaining coordinates
by bounded convergence. Taking $\eta$ small proves the assertions
by uniform convergence and Cauchy's estimates.

Let $r$ be the largest order of a nonzero minor of the partial
derivatives of $M$ anywhere on the cube, allowing the empty
minor of value one. Choose such a minor at a point with all
coordinates in $(0,e)$ by continuity. Append a row for $h$
and a column for a new coordinate $x=t_k$. This enlarged
minor is nonzero somewhere arbitrarily near that point.
Otherwise fix all coordinates except $x$ and expand along the
last row. This gives on an open interval
\[
       B(x)\log\frac{1+x}{1-x}+C(x)=0
\]
where $B,C$ are analytic through $[0,1]$ and $B$ is a nonzero
constant times the original minor. Indeed only $h_x$ among
the last-row entries varies with $x$. The identity would hold
on $(0,1)$. Near $1$ the quotient $-C/B$ is either bounded or
has a pole, whereas the logarithm is unbounded and grows more
slowly than every pole.

At a point where both minors are nonzero, fix the $r$ selected
means at their current values and prescribe $h$ in a small
nondegenerate closed interval about its current value. Solve for
the $r+1$ selected coordinates, leaving the remaining coordinates
free in a compact product of nondegenerate intervals. The
solution depends continuously on these additional parameters.
Multiplying the residual by the inverse of the initial Jacobian
and subtracting from the unknown gives a contraction on a small
closed ball, uniformly after shrinking the entropy interval and
a product neighborhood of the free coordinates. Keep the original
minor nonzero there.

Every other entry of $M$ remains constant on the resulting graph.
Vary the prescribed entropy or one free coordinate along a
line segment. The solution along it is differentiable by the
finite-dimensional implicit function theorem. On the finitely many
coordinates involved, the differential of each remaining entry
is in the span of the $r$ selected differentials by maximality
of $r$. It therefore vanishes along the path. Finite changes of
coordinates give a dense subset of the product, so continuity
suffices. In particular $R$ is fixed. Dividing the shift entropy
interval by $mb_{\rm out}R$ gives a nondegenerate compact interval
$I\subset(0,\infty)$. We have embedded the product of $I$ and
a Hilbert cube into the common cluster set, with the first
coordinate equal to entropy and all observable means fixed.

\paragraph{Selecting the two subsequences.}
At most countably many laws have basins of positive volume, since
these basins are measurable and disjoint in a $\sigma$-finite space.
Fix one free coordinate outside the countably many values used
by such laws in the entire product. The remaining cube still
embeds any nonempty compact metric space $K$, using distances
to a countable dense sequence rescaled into the coordinate
intervals. For any continuous $g:K\to I$, combine this
embedding with $g$ as the first coordinate. Its image is a
compact set of ergodic laws with the prescribed entropies and
zero-volume basins.

Any nonempty compact subset of a cluster set is exactly the
cluster set of a subsequence. Visit successive finite $1/n$-nets
of that subset within distance $1/n$ in a metric for weak
convergence, always taking later indices. Do this separately
for the sink and statistical sequences. Neither the observables
nor $K$ nor $g$ entered the parameter selection.

For the flows of Corollaries~\ref{thm:27-infinite-dimension}
and~\ref{cor:other-dimensions} this gives the same conclusions
with the four-rate bounds there. The slice and dilation arguments
apply with the same growth requirements at each finite depth.
Under conservation one makes the choices of observables and
subsequences on the mass class in question.
\end{proof}

\subsection{Physical common limits from wandering disks}
\label{sec:physical-common-limits}

Theorem~\ref{thm:common-chaotic-limits} discards the countably
many possible physical laws. Can physical laws occur as
common limits in a different construction? We give an example for smooth
surface maps.
The same hyperbolic set carries all the limiting laws. A separate
sequence of excursions feeds an open basin to each of a prescribed
countable dense set of these laws.

Kiriki and Soma \cite[Theorem~A]{KirikiSoma} proved that in any
Newhouse open set of surface diffeomorphisms of class $C^r$,
$2\le r<\infty$, a dense set of maps has a contracting wandering
domain on which every orbit has divergent empirical measures.
Kiriki, Nakano and Soma \cite[Theorem~A$'$]{KirikiNakanoSoma}
also obtained convergence to a saddle periodic measure on a
contracting wandering domain in dimension three. Here the
empirical measures on each disk converge to a law of positive
entropy. The same surface map realizes countably many such laws,
each approached by both sinks and SRB measures.

\begin{theorem}[Physical limits in a smooth family]\label{thm:physical-common-limits}
There is a smooth two-parameter family of orientation-preserving
surface diffeomorphisms having a transversely unfolded quadratic
homoclinic tangency to a fixed saddle at the origin of parameter
space, with $|\lambda||\sigma|^2<1$ and nonzero derivative of
$\log|\lambda\sigma|$ along the contact curve. Throughout an open
parameter neighborhood of the origin there are two sequences
of ergodic probabilities, one on periodic sinks and one of
positive-entropy physical SRB laws. Their compact supports are
pairwise disjoint and their entropies tend to zero.

The two weak cluster sets coincide and form an arc of ergodic
positive-entropy laws supported on the same horseshoe. Their
entropies fill a nondegenerate interval. A countable dense subset
of the arc consists of physical laws with open wandering disks
in their basins. None of the laws on the arc is SRB.
\end{theorem}

\begin{proof}
Two affine branches give a horseshoe. A third branch returns
selected long words to small disjoint intervals, where we can
arrange either a recurrent orbit or a wandering disk.

\paragraph{Three rectangles.}
Use coordinates $(s,u)$, parameters $(t,\mu)$ near $(0,0)$ and
$a=10^{-3}$, $a_i=a\exp((-1)^it)$ for $i=0,1$. On
$R_i=\{|s|\le1,\ |u-i/3|\le1/10\}$ use the map
\[
        f(s,u)=(a_i s+i/3,10(u-i/3)).
\]
On the exit rectangle
$E=\{|s|\le1/10,\ 0.55\le u\le0.85\}$ use
\[
        f(s,u)=(u,-s+\phi(u,t,\mu)).
\]
The rectangles are disjoint, and the three image ranges in $s$
are disjoint. The formulas will hold on neighborhoods of the closed
rectangles. Take $\phi=\mu+(u-0.8)^2$ near $0.8$, cut off smoothly
in $(0.77,0.83)$. The rest of $\phi$ will be supported in
$[0.6,0.63]$. The origin in state space is a saddle with
$\lambda=a_0$, $\sigma=10$. The arc $s=0$ near $u=0.8$ lies on
its unstable manifold by backward division by ten. Its image has
quadratic contact at $\mu=0$ with the stable axis $u=0$ in $R_0$,
with critical value $\mu$. Along that curve
$\partial_t\log|\lambda\sigma|=1$ and $100a_0<1$.

The affine branches code the full two-sided binary shift. In
fact past symbols determine $s$ by repeated contractions
$s\mapsto a_i s+i/3$ and future symbols determine $u$ by
$u\mapsto i/3+u/10$. The ranges are separated and the coded set
lies in the interiors of the rectangles. This is a hyperbolic
horseshoe with unstable direction parallel to the $u$ axis.
For $1/2\le p\le3/4$ let $\xi_p$ be the stationary symmetric
binary Markov law with probability $p$ of keeping the current
letter, and let $\nu_p$ be its coded image. These laws are
ergodic with full support on the horseshoe. Their continuous
dependence on $p$ and recovery of $p$ from two consecutive
letters give an arc. Their entropies
$-p\log p-(1-p)\log(1-p)$ strictly decrease on this interval.
The possible $u$ values lie in a Cantor set covered by $2^h$
intervals of length $O(10^{-h})$ for each $h$, so unstable
conditionals are singular in arc length.

\paragraph{Balanced words.}
For each sufficiently large $n$ put $M_n=2n^3$. For each $p$
choose a word of length $M_n$ with equally many zeros and ones,
starting and ending with $0^n$, whose frequency of each fixed
cylinder differs from its $\xi_p$ probability by $o(1)$ uniformly
in $p$. To do this reserve both end strings and $2n$ ones.
Put $k=\lfloor\log_2 n\rfloor$. Use each binary $k$-block $w$
with multiplicity
$\lfloor (M_n-4n)\xi_p([w])/k\rfloor$. Complementary blocks
occur equally often, so fill the remaining even number of slots
with pairs $01$. The rounding and filling cost $O(k2^k)$
letters. For a test of length $h$ the joins cost a fraction
$O(h/k)$, and each internal offset has the desired frequency
before rounding by stationarity. This proves the assertion.

Write $A_n=a^{M_n}$ and $B_n=10^{M_n}$. Along any such word
$w$ the map from $E$ through the $M_n$ affine steps is
\begin{equation}\label{eq:physical-limit-return}
   (s,u)\longmapsto
   \big(C_w(t)+A_n u,\ B_n[\phi(u,t,\mu)-s-D_w]\big).
\end{equation}
Here $C_w$ is the stable composition applied to zero and
$D_w$ the composition of the unstable inverse branches applied
to zero, in reverse time. Balance makes the stable product
independent of $t$. The end strings give
$D_w=O(10^{-n})$ and $\|C_w\|_{C^r}=O_r(e^{-cn})$ for some
$c>0$ at every fixed order. Indeed each product of $j$ stable
factors has derivatives bounded by $(1+j)^r(\max_i a_i)^j$,
and all contributions to $C_w$ contain at least $n$ factors.
Whenever the displayed output lies in $E$, the itinerary is
valid and the passage is a first return to $E$. Backward
substitution from the final $u$ stays in $|u|<1$ and puts
each input strictly inside the specified strip. Forward
substitution from the initial exit value puts all stable
coordinates strictly in $(-1,1)$. The intermediate strips
miss $E$.

For any continuous test function, the average over the passage
differs by $o(1)$ from its integral under $\nu_p$, uniformly
over these starts. Indeed extend the word to a two-sided
string. At least $h$ steps from either end the two orbit
coordinates differ from the coded ones by at most
$2((\max_i a_i)^h+10^{-h})$. Approximate the test on the
shift by a finite-cylinder function and then use the frequency
estimate. The single extra exit step has vanishing weight.

\paragraph{Separate exit intervals.}
For each $n\ge n_0$ place $n+1$ centers at the interior division
points of $n+2$ equal parts of
\[
     (0.6+0.02/(n+1),\,0.6+0.02/n).
\]
Call them $U_n,V_{n,1},\ldots,V_{n,n}$. Use core intervals
of radius $r_n=c_0 n^{-4}$ with $c_0>0$ small enough that
the doubled intervals are disjoint and stay in the indicated
open intervals. On each core prescribe $\phi$ below, multiplying
the formula by a smooth cutoff equal to one on the core and
supported inside its double. A fixed rescaled cutoff costs
$O_j(r_n^{-j})$ at order $j$.

\paragraph{Returns carrying the two sequences.}
Choose $p_n$ whose cluster set along each parity is the entire
interval, for instance by listing successive finite nets on
each parity. Use the word for $p_n$ at $U_n$. Set
$S_n=C_w(t)+A_n U_n$ and $\rho_n=e^n/B_n$. Prescribe
\[
 \phi=S_n+D_w+B_n^{-1}(U_n+\rho_n\eta_n)-e^{-n}(u-U_n)^2 .
\]
Fix a sufficiently small $\kappa>0$ as in Proposition~\ref{prop:uniform-selection}. In coordinates
\[
 x=(u-U_n)/\rho_n,\qquad
 y=-B_n(s-S_n)/(\kappa\rho_n)
\]
equation~\eqref{eq:physical-limit-return} becomes exactly
\[
           (x,y)\longmapsto
           (\eta_n-x^2+\kappa y,-A_nB_nx/\kappa).
\]
Both inputs and outputs on any fixed bounded normalized box
with bounded $\eta_n$ lie in the interior of $E$ over the core
for $n_0$ sufficiently large. On even indices take $\eta_n=0$.
The origin of this chart is fixed with eigenvalues of modulus
$\sqrt{A_nB_n}<1$, giving a periodic sink.
On odd indices first vary $\eta_n$ on the fixed interval of
the uniform selection proposition for loss $1/2$. These
embeddings have determinant $A_nB_n>0$ and converge jointly
in $C^3$ to the family there. Select one successful $\eta_n$
at each such index. These choices work simultaneously for
all $(t,\mu)$ since the normalized map is independent of them.

The selected return probabilities give ergodic physical laws
for $f$ by averaging over the $M_n+1$ levels. The return
basin has positive area in the chart, and averaging a continuous
test over one block transfers convergence to the original map.
Unstable absolute continuity for the odd indices persists under
the finitely many level diffeomorphisms. The levels over a support
are disjoint by first return, and different towers have disjoint
supports since their only visits to $E$ have disjoint exit
intervals. Each tower also misses the horseshoe. Entropy per
iterate is return entropy divided by $M_n+1$, hence tends to
zero by the uniform upper bound for the selected laws.
The passage average proves that each sequence has precisely
the stated arc as its weak cluster set.

\paragraph{A wandering disk for each prescribed limit.}
Take distinct $p^{(j)}$ dense in $[1/2,3/4]$. For fixed $j$,
start at $n_j=\max(n_0,j)$ with $S_{n_j,j}=0$.
At $V_{n,j}$ use the word $w$ for $p^{(j)}$ and put
\[
 S_{n+1,j}=C_w(t)+A_n V_{n,j},\qquad
 \phi=S_{n,j}+D_w+B_n^{-1}V_{n+1,j}.
\]
The center $(S_{n,j},V_{n,j})$ goes to the next center.
On the core, deviations satisfy
\[
 \delta s_{n+1}=A_n\delta u_n,\qquad
 \delta u_{n+1}=-B_n\delta s_n,\qquad
 \delta u_{n+2}=-B_{n+1}A_n\delta u_n .
\]
Since $B_{n+1}A_n=10^{M_{n+1}-3M_n}$, increase $n_0$ so
that this factor is below $r_{n+2}/(2r_n)$ for all $n\ge n_0$.
Take an open disk at the first center small enough that
$|\delta u_{n_j}|<r_{n_j}/2$ and
$B_{n_j}|\delta s_{n_j}|<r_{n_j+1}/2$. The recurrence keeps
each predicted output inside $E$ over the next core, proving
the itinerary inductively by the backward test above. The
disk never returns to itself, and injectivity makes its
forward images pairwise disjoint. The passage averages converge
to the prescribed integral. Their weighted averages do too,
and the final incomplete passage is negligible since
\[
 (M_n+1)\Big/\sum_{i=n_j}^{n-1}(M_i+1)\longrightarrow0 .
\]
The whole disk is therefore in the basin of $\nu_{p^{(j)}}$.

\paragraph{Smoothness and extension.}
All prescribed core formulas and their derivatives of each fixed
order on the doubled intervals are exponentially small in $n$,
uniformly on a small closed parameter box, by the end-string
estimates and boundedness of the chosen $\eta_n$. The polynomial
cutoff costs leave every derivative smaller than every power
of the distance to $0.6$. Thus extension by zero there is
jointly smooth, with all jets zero.

For completeness first extend the three affine prescriptions
at $t=0$ with $\phi=0$ to a compactly supported plane
diffeomorphism. Use slightly enlarged rectangles, still disjoint
both at the source and at the target. Isotropically shrink the
sources about their centers. Move the small copies to the
target centers and perform the required rotation and positive
axis scalings at small size. One may use distinct temporary
centers and move one center at a time along paths missing the
other centers. Choose the initial shrinking factor after choosing
the finitely many paths, so the moving copies stay disjoint.
Expand each target copy homothetically inside its enlarged
target. The prescribed affine motions are realized by the
time-dependent affine velocity on each moving copy, cut off in
its disjoint moving neighborhood and integrated for finite time.
Smooth reparametrization constant near the ends joins the stages.
The enlargement gives agreement on neighborhoods of the original
rectangles. Next apply horizontal dilations by $e^{(-1)^it}$
about $s=i/3$ on the first two images using cutoffs in their
separate strips. On the third image use the vertical shear
$(s,u)\mapsto(s,u+\phi(s,t,\mu))$, realized by its vertical
velocity cut off outside a compact neighborhood of its swept
strip. These operations are jointly smooth and preserve
orientation. The maps extend by identity near infinity to the
sphere.
\end{proof}

The exit intervals accumulate at a flat germ, so this construction
loses real analyticity in the state variables. The quadratic
contact and the extra excursions concern the same saddle and
ambient family, but the excursions near $u=0.6$ lie away from
the contact near $u=0.8$. There is no assertion of localization
inside every neighborhood of the closed tangency orbit. This
leaves open physicality for limits produced by the preceding
renewal construction and for the real analytic chemical families.

\clearpage
\addtocontents{toc}{\protect\newpage}
\part{Global dynamics at explicit rates}
\label{part:global}
\section{Completeness and the equilibrium of CS6}
\label{sec:cs6-completeness}

We return to the CS6 system \eqref{eq:fourrate} with parameters
$\alpha=b/c,\ \beta=a/c$ in \eqref{eq:normal}. Our aim is to
determine the basins at $(a,b,c,d)=(2,1,1/2,1)$, corresponding to
$(\alpha,\beta)=(2,4)$. A proof of global attraction must first
exclude finite-time escape. We treat that question for the full
two-parameter family before constructing the trapping region.

The normalized family admits an exact analytical classification of finite-time
escape. A solution is forward complete if it exists at every finite forward
time.

\begin{theorem}[Sharp forward-completeness threshold]
\label{thm:forward-completeness}
For $\alpha,\beta>0$, define
\[
 r_\alpha=\frac{3-\alpha+\sqrt{(\alpha+1)(\alpha+9)}}4,\qquad
 \beta_\infty(\alpha)
 =\frac{r_\alpha^2(\alpha+r_\alpha)}{\alpha(r_\alpha-1)}.
\]
All positive solutions of \eqref{eq:normal} are forward complete if and
only if $\beta<\beta_\infty(\alpha)$.
For every $\beta\ge\beta_\infty(\alpha)$, including equality, an open set
of positive initial conditions has finite-time blowup with
$u,v,w\to+\infty$.
\end{theorem}

The complete proof is in Appendix~\ref{app:forward-completeness}.
A projective chart turns the dynamics at infinity into a weighted gradient
flow. Below threshold, its potential and a second clock rule out finite
escape; at and above threshold, an invariant box forces finite-time blowup.

\begin{corollary}[Uniform guarantee and global existence for CS6]
\label{cor:cs6-forward-complete}
For every $\alpha>0$ and $0<\beta\le4$, all positive solutions of
\eqref{eq:normal} are forward complete. The constant $4$ cannot be increased
uniformly in $\alpha$. In particular every positive CS6 solution exists
for all forward time.
\end{corollary}
\begin{proof}
The proof of Theorem~\ref{thm:forward-completeness} identifies
$\beta_\infty(\alpha)$ as the attained minimum, over $r>1$, of
\[
 b_\alpha(r)=\frac{r^2}{r-1}\left(1+\frac r\alpha\right)>4,
\]
where $r^2/(r-1)\ge4$. Hence
$4<\beta_\infty(\alpha)\le b_\alpha(2)=4+8/\alpha$, so
$\beta_\infty(\alpha)\to4$ as $\alpha\to\infty$.
For CS6, $\beta_\infty(2)=(59+11\sqrt{33})/16>4$.
The positive linear coordinate scaling and $\tau=dt$, with $d>0$,
preserve forward completeness.
\end{proof}

For CS6, Section~\ref{sec:positive-basin} proves boundedness and
identifies the basin in the open orthant.

At the normalized equilibrium, the characteristic polynomial is
\begin{equation}\label{eq:charpoly}
 p(\lambda)=\lambda^3+(\alpha+1)\lambda^2
 +(\alpha+\beta-\alpha\beta)\lambda+\alpha\beta.
\end{equation}
The Routh--Hurwitz Hopf condition is
$(\alpha+1)(\alpha+\beta-\alpha\beta)=\alpha\beta$, hence
\begin{equation}\label{eq:hopf}
 \beta_H(\alpha)=
 \frac{\alpha(\alpha+1)}{\alpha^2+\alpha-1},
 \qquad \alpha>\frac{\sqrt5-1}{2}.
\end{equation}
For $\alpha=2$, the Hopf value is $\beta_H=6/5$; the bifurcation there is
nondegenerate and supercritical, with crossing speed $25/98>0$ and a negative
first Lyapunov coefficient. That computation is exact but plays no role below,
so it is recorded separately, together with the eigenvector normalization it
depends on; it is checked by
\path{code/sage/check_exact_hopf.py}.

CS6 lies at $\beta=4$. At its positive equilibrium, the exact eigenvalues are
\[
 -4,\qquad \frac12\pm\frac{\sqrt7}{2}i,
\]
so the equilibrium is an index-two saddle-focus.

An exact identity explains the extreme thinness of the computed return
set. For \eqref{eq:normal},
\[
 \nabla\!\cdot f=-\alpha v+\beta(u-w)-1
 =\frac{v'}{v}-\alpha v-1.
\]
Therefore every positive periodic orbit of period $T$ satisfies
\begin{equation}\label{eq:liouville-normal}
 \det DP=\exp\!\left[-\int_0^T(\alpha v+1)\dd\tau\right],
\end{equation}
where $P$ is a transverse Poincar\'e map and the determinant is the product of
its two nontrivial Floquet multipliers. In the original CS6 variables this is
\begin{equation}\label{eq:liouville}
 \det DP=\exp\!\left[-\int_0^T(y+1)\dd t\right].
\end{equation}

There is a stronger identity away from periodic points. On the upward section
$\Sigma$ in \eqref{eq:section}, let $(x_1,z_1)=P(x_0,z_0)$ and let
$I_0=\int_0^{T(x_0,z_0)}(y+1)\dd t$. Liouville's formula and the standard ratio
of initial and terminal section speeds give
\begin{equation}\label{eq:liouville-return}
 \det DP(x_0,z_0)
 =e^{-I_0}\frac{2x_0-z_0}{2x_1-z_1}.
\end{equation}
Thus every regular upward return is orientation preserving and the weighted
area form $\omega=(2x-z)\,dx\wedge dz$ obeys $P^*\omega=e^{-I_0}\omega$.
For consecutive returns the speed ratios telescope. This identity should be
used for each interval leg instead of forming the determinant of a long
floating-point product.

\begin{lemma}[Trace-only saddle criterion]\label{lem:trace}
At a periodic point, if $\operatorname{tr}DP<-2$, then the two section
multipliers satisfy $\lambda_u<-1<\lambda_s<0$.
\end{lemma}

\begin{proof}
Equation~\eqref{eq:liouville} gives $0<\delta=\det DP<1$. For
$\chi(\lambda)=\lambda^2-(\operatorname{tr}DP)\lambda+\delta$, one has
$\chi(0)>0$ and $\chi(-1)<0$, while $\chi(\lambda)\to+\infty$ as
$\lambda\to-\infty$.
\end{proof}

\section{A validated period-four saddle}

Take the upward section
\begin{equation}\label{eq:section}
 \Sigma=\{y=2,\ \dot y=2x-z>0\},
\end{equation}
with coordinates $(x,z)$, and let $P$ be the first-return map and $F=P^4$. A
floating-point four-leg multiple-shooting solve on $\Sigma$ locates a
four-cycle with approximate base point
\[
 q_*\approx(2.765458229129,3.129093605041).
\]
Its total period is $T\approx15.1492815095$, with residual
$2.7\times10^{-14}$; the
corresponding $\det DF(q_*)\approx2.94\times10^{-18}$ makes the fourth return
effectively rank one. This search, the forty-return near-homoclinic chain that
seeds Section~\ref{sec:homoclinic}, and the associated conditioning and
curvature diagnostics only guide the search. The proof uses the
following interval statement.

\begin{theorem}[Validated period-four saddle]\label{thm:validated-period-four}
The map $P$ has a least-period-four orbit whose base point $q$ satisfies
\[
\begin{aligned}
 2.7654582290934719&\le x(q)\le2.7654582291625683,\\
 3.1290936050326942&\le z(q)\le3.1290936050429661.
\end{aligned}
\]
The fourth-return multipliers obey
\[
\begin{aligned}
 -3.4115894016368174&\le\lambda_u\le-3.4115793067973019,\\
 -8.6205587639952321\!\times10^{-19}
 &\le\lambda_s\le-8.6205332522417279\!\times10^{-19}.
\end{aligned}
\]
In particular, this orbit is a hyperbolic saddle.
\end{theorem}

\begin{proof}[Computer-assisted proof]
The checked CAPD 6.1.0 calculation uses outward-rounded interval integration.
Its interval-Newton image is strictly inside a radius-$5\times10^{-10}$
candidate box. The enclosures of $P(q)$ and $P^2(q)$ are disjoint from the
fixed-point enclosure, proving least period four, and the section speed is
bounded below by $2.4018228531$. The interval trace, \eqref{eq:liouville} and
Lemma~\ref{lem:trace} then give the displayed multiplier intervals; forming
$\det DF$ directly from the interval derivative instead returns an interval
straddling zero, so the Liouville route is not a convenience. The source hash,
CAPD commit, compiler flags, interval backend, full enclosures, and all five
PASS guards are recorded in the companion machine-readable certificate.
\end{proof}

\begin{figure}[ht]
\centering
\begin{minipage}[t]{0.37\textwidth}
\centering
\includegraphics[width=\linewidth]{CS6_3D_attractor_recomputed.png}
\small (a) Long numerical trajectory.
\end{minipage}\hfill
\begin{minipage}[t]{0.37\textwidth}
\centering
\includegraphics[width=\linewidth]{CS6_poincare_recomputed.png}
\small (b) Upward section $y=2$.
\end{minipage}
\caption{Discovery plots only; neither panel is a chaos certificate.}
\label{fig:attractor-section}
\end{figure}

\section{Validated local invariant curves}\label{sec:local-curves}

The computer-assisted parts use CAPD::DynSys for outward-rounded integration
of the ODE, Poincar\'e maps, and their first two derivatives
\cite{KapelaEtAl2021,KapelaWilczakZgliczynski2022}. We first isolate the only
local input needed by the global solve.

Let $q$ be the exact fixed point of $F=P^4$ from
Theorem~\ref{thm:validated-period-four}, and fix the numerical coordinate
matrix
\[
 B=\begin{pmatrix}
 0.3557128757210604&0.9937386822037308\\
 0.9345952867665519&0.1117292776849136
 \end{pmatrix}.
\]
The columns are the numerically computed unstable and stable eigendirections of
$DF(q_*)$; they need not be exact eigenvectors, and in any case the eigenspaces
are only tangent to the invariant curves, which is precisely why the curves
themselves have to be validated. Define
\[
 \Phi(a,b)=B^{-1}\bigl(F(q+B(a,b)^\top)-q\bigr)=(f(a,b),g(a,b)).
\]

\begin{lemma}[Validated core invariant curves]\label{lem:core-graphs}
On $|a|,|b|\le\rho=10^{-8}$ there are unique regular injective $C^1$
parameterizations
\[
 U(a)=q+B(a,h_u(a))^\top\in W^u_{\rm loc}(q;F),\qquad
 S(b)=q+B(h_s(b),b)^\top\in W^s_{\rm loc}(q;F),
\]
where
\[
 h_u(0)=h_s(0)=0,\qquad
 |h_u'|,|h_s'|\le0.0019,\qquad
 |h_u|,|h_s|\le1.9\times10^{-11}.
\]
\end{lemma}

\begin{proof}[Computer-assisted proof]
The Newton image from Theorem~\ref{thm:validated-period-four} lies strictly
inside the candidate box used here, and interval Newton proves that this box
contains a unique fixed point; thus both calculations isolate the same $q$.
Its tighter interval-Newton enclosure is recentered inside a CAPD
\texttt{C2Rect2Set}, so the represented set contains
$q+B[-\rho,\rho]^2$ for the exact, unknown $q$. In these fixed coordinates,
the outward-rounded fourth-return derivative satisfies
\[
 D\Phi\in
 \begin{pmatrix}
 [-3.416989887,-3.406178822]&[-0.001852227,0.001852227]\\
 [-0.006318422,0.006318421]&[-0.002216302,0.002216302]
 \end{pmatrix}.
\]
The four-return time is in
$[15.1492814978,15.1492815211]$, and the initial and terminal section speeds
are respectively greater than $2.4018228156$ and $2.4018227248$.

Put $A=3.4061788224$, $B_0=0.0018522270$,
$C_0=0.0063184217$, $D_0=0.0022163013$, $L=0.0019$,
$\mu_u=A-B_0L\ge3.4061753031$ and $\mu_s=A-LC_0\ge3.4061668173$. The validated
rate inequalities are
\[
 \frac{C_0+D_0L}{\mu_u}\le0.001856227<L,\qquad
 D_0+\frac{B_0(C_0+D_0L)}{\mu_u}\le0.002219740<1,
\]
\[
 \mu_u^{-1}\le0.293584421<1,
\]
\[
 \frac{B_0+LD_0}{\mu_s}\le0.000545023<L,\quad
 \mu_s^{-1}\le0.293585152<1,\quad
 C_0L+D_0\le0.002228307<1.
\]
The horizontal graph transform solves
$f(x,h(x))=a$ and sets $(T_uh)(a)=g(x,h(x))$. The first line gives boundary
coverage and preserves the $L$-Lipschitz cone; the second makes $T_u$ a
contraction. The vertical graph transform solves
$f(x,b)=h(g(x,b))$; the last two lines give existence, uniqueness,
self-mapping, and contraction. The noncancelling projective-tangent bounds are
below $6.54\times10^{-4}$ for both transforms.

For $C^1$ regularity, apply \cite[Thm.~82]{CapinskiZgliczynski2015} with
$k=1$ and the auxiliary cone parameter $\ell=1/2$, distinct from the sharp
graph slope $L$. Its center manifold is one point, both bundles are trivial
and one-dimensional, and its domain is $[-\rho,\rho]^2$. There is one identity
chart; choosing center-chart radius $R_\Lambda=1$ gives
$2\rho/R_\Lambda<\ell<1$. The map $\Phi$ is $C^2$ on a neighborhood of this
domain. Conservative bounds for the rates in Definition~3 of that reference
are
\[
\begin{array}{ll}
 \mu_{s,1}=D_0+C_0/\ell<0.015,
 &\mu_{s,2}=D_0+\ell B_0<0.0032,\\
 \mu_{cs,1}=D_0+\ell C_0<0.0054,
 &\mu_{cs,2}=D_0+B_0/\ell<0.006,\\
 \xi_{u,1}=\xi_{u,1,P}=A-B_0/\ell>3.4,
 &\xi_{u,2}=A-\ell C_0>3.4,\\
 \xi_{cu,1}=\xi_{cu,1,P}=A-\ell B_0>3.4,
 &\xi_{cu,2}=A-C_0/\ell>3.39.
\end{array}
\]
All expansion bounds are positive, and all order-one conditions of its
Definition~5 hold:
\[
\begin{gathered}
 \mu_{s,1}<1<\xi_{u,1,P},\qquad
 \mu_{cs,1}<\xi_{u,1,P},\qquad
 \mu_{s,1}<\xi_{cu,1,P},\\
 \mu_{cs,1}^{2}<\xi_{u,2},\qquad
 \mu_{s,2}<\xi_{cu,1}^{2},\qquad
 \mu_{cs,2}<\xi_{u,1},\qquad
 \mu_{s,1}<\xi_{cu,2}.
\end{gathered}
\]
The distinction between $\ell$ and $L$ is necessary: the imported expression
$D_0+C_0/L$ exceeds $3.32$.

The remaining hypotheses can be checked directly on the whole core.
Since $\Phi(0)=0$ and $f_a<0$,
\[
 f(\rho,b)\le-(A-B_0)\rho<-\rho,\qquad
 f(-\rho,b)\ge(A-B_0)\rho>\rho,\qquad
 |g(a,b)|\le(C_0+D_0)\rho<\rho.
\]
Thus the homotopy $(1-t)\Phi+t(-Aa,0)$ keeps the unstable boundary outside
the core and avoids its stable boundary. Its restriction to every
cone-restricted domain verifies Definition~77. For backward cones, if
$|\Delta a|>2|\Delta b|$, then
\[
 |\Delta f|\ge(A-B_0/2)|\Delta a|,
 \qquad
 |\Delta g|<(C_0+D_0/2)|\Delta a|.
\]
Because $A-B_0/2>2(C_0+D_0/2)$, the image also satisfies
$|\Delta f|>2|\Delta g|$. The contrapositive is Definition~80. The theorem
therefore supplies $C^1$ center-stable and center-unstable graphs on the whole
core.

The narrower fixed stable graph is forward invariant and its base contracts
by $C_0L+D_0<1$, so it lies in the theorem's center-stable set. The narrower
unstable graph has a full backward orbit on that graph with base contraction
$(A-B_0L)^{-1}<1$, so it lies in the center-unstable set. Each narrow graph
and the corresponding theorem graph covers the whole base interval and is
single-valued; containment therefore gives equality. This transfers $C^1$
regularity while retaining the sharper slope bound $L$. The exact identity
\eqref{eq:liouville-return} and positive section speeds make the local return
a diffeomorphism, and the base contractions identify the graphs with the
local unstable and stable manifolds of $q$. The Lipschitz bounds and
normalization give the displayed value bounds. The independent checker
\path{code/sage/check_component_algebra.py} reconstructs these imported
hypotheses from the recorded derivative endpoints in exact rational
arithmetic, including a regression rejecting the substitution $\ell=L$.
\end{proof}

\section{A validated core-to-core homoclinic orbit}
\label{sec:homoclinic}

The forty-return discovery target starts outside the tiny core of
Lemma~\ref{lem:core-graphs}. Rather than extrapolate either local graph, we
prepend twenty first returns and append four. Let
$z_0,\ldots,z_{64}\in\Sigma$ be free section nodes and write
\[
 (a_i,b_i)^\top=B^{-1}(z_i-q).
\]
For the exact functions $h_u,h_s$ in Lemma~\ref{lem:core-graphs}, define the
130-component residual
\begin{equation}\label{eq:core-bvp}
 \begin{aligned}
  P(z_i)-z_{i+1}&=0 &&(0\le i\le63),\\
  b_0-h_u(a_0)&=0,\\
  a_{64}-h_s(b_{64})&=0.
 \end{aligned}
\end{equation}
Each interval map evaluation spans only one first return. The local graphs are
not numerically sampled: throughout the Krawczyk calculation their exact
values and derivatives are enclosed using
\[
 |h(\xi)|\le0.002|\xi|,\qquad |h'(\xi)|\le0.002,
\]
which strictly contain the bounds in Lemma~\ref{lem:core-graphs}.

\begin{theorem}[Validated transverse homoclinic orbit]
\label{thm:validated-homoclinic}
The fixed point $q$ of $F=P^4$ has a nontrivial transverse homoclinic point.
More precisely, \eqref{eq:core-bvp} has a zero for which all 64 first upward
returns are regular, $0<a_0<10^{-8}$, and
$P^{64}(z_0)=F^{16}(z_0)=z_{64}$.
\end{theorem}

\begin{proof}[Computer-assisted proof]
This computation is paired with Lemma~\ref{lem:core-graphs}. Both verifiers
include the same fixed-coordinate constants and independently repeat the
interval-Newton isolation of $q$. The global component enforces
$\rho\le10^{-8}$ and uses the larger slope enclosure $0.002\ge0.0019$; these
are exactly the assumptions discharged by the local component.

Let $c$ be the recorded 130-component floating-point center, let
$X=c+[-r,r]$ be the componentwise interval box, and let $C$ be the fixed real
dense preconditioner constructed by block-bidiagonal elimination. CAPD
encloses $H(c)$ and $[DH(X)]$ with
outward rounding. The graph-value uncertainty, graph-slope uncertainty, and
the full interval-Newton enclosure of $q$ are included in these two interval
objects. The checked Krawczyk image is
\[
 K(X)-c=-CH(c)+(I-C[DH(X)])(X-c).
\]
After scaling by $D_r=\operatorname{diag}(r)$, the maximum componentwise
image/radius ratio and the regularity bound are
\[
 \max_i\frac{|K_i(X)-c_i|}{r_i}\le0.101687,\qquad
 \bigl\|D_r^{-1}(I-C[DH(X)])D_r\bigr\|_\infty
 \le0.001687.
\]
The minimum strict face margin is greater than $5.10\times10^{-11}$. Hence
$K(X)\subset\interior X$, so \eqref{eq:core-bvp} has a zero, and every matrix
in $[DH(X)]$ is nonsingular.

The initial core coordinate is enclosed by
\[
 a_0\in[8.2168\times10^{-9},\,8.8275\times10^{-9}],
\]
so it lies in the graph domain and excludes zero; the terminal $b_{64}$ box
also lies strictly inside $[-10^{-8},10^{-8}]$. Node $20$ is independently
disjoint from the fixed-point enclosure. The source coordinates obey
$x>2.7462$, $z>3.0818$, while the minimum source and terminal section speeds
over all legs exceed $1.91189369$. All return times are positive, and the
per-leg Liouville determinants have lower bound $3.8086\times10^{-6}$.

It remains to identify Jacobian regularity geometrically. A kernel vector
satisfies
\[
 \delta z_{i+1}=DP(z_i)\delta z_i.
\]
The first boundary row says that $\delta z_0$ is tangent to $W^u(q;F)$, and
the last says that $\delta z_{64}$ is tangent to $W^s(q;F)$. Eliminating the
interior variations therefore shows
\[
 DH\text{ singular}
 \quad\Longleftrightarrow\quad
 DP^{64}(z_0)T_{z_0}W^u(q;F)=T_{z_{64}}W^s(q;F).
\]
The validated regularity is exactly transversality. Because $a_0\ne0$, the
intersection is nontrivial.
\end{proof}

\subsection{A uniform rate box for the horseshoe}
Let
\[
 \Theta_j=\{(\alpha,\beta):|\alpha-2|\le2^{-j},\
                              |\beta-4|\le2^{-j}\}.
\]
\begin{theorem}[An explicit parameter box with transverse homoclinics]
\label{thm:rate-box-horseshoe}
For every $\theta=(\alpha,\beta)\in\Theta_{46}$, the normalized positive
CS6 flow has a period-four saddle whose stable and unstable manifolds
intersect transversely at a nonperiodic point. For each such parameter,
some iterate of the first upward return has a compact uniformly hyperbolic
horseshoe conjugate to the full two-sided shift on two symbols.
Consequently the flow has a compact positive-entropy invariant set.

For the original four rates $(a,b,c,d)$, the same conclusion holds on
the explicit closed cube
\[
 \left\|(a,b,c,d)-(2,1,\tfrac12,1)\right\|_\infty\le2^{-50}.
\]
In particular the minimum number of directed reactions permitting a
Smale horseshoe is four. No trapping region, attracting horseshoe,
uniform symbolic iterate, or
numerical entropy lower bound is asserted on these boxes.
\end{theorem}
\begin{proof}[Parameter-inclusive shooting and certificate composition]
Fix $\theta\in\Theta_{46}$ and write $P_\theta$ for the upward return
on the fixed section $y=2$. The periodic-point certificate identifies
for $F_\theta=P_\theta^4$ a saddle $q_\theta$ of least return period
four. We first verify this over $\Theta_{32}$, then validate the
local graphs and their intersection over $\Theta_{46}$.

\paragraph{Periodic point.}
The fixed coordinate scaling, independent of $\theta$, gives
\[
 x'=\alpha(y^2-xy/2),\qquad
 y'=\beta y(2x-z)/8,\qquad z'=xy-z.
\]
The producer \path{code/capd/rate_box_period4.cpp} treats $\alpha,\beta$
as interval parameters on the entire closed box. Its interval-Newton
image lies strictly inside the candidate box, uniformly in every
constant parameter choice. The first and second return images are
disjoint from that Newton image, establishing least return period four.
In these coordinates the point lies in
\[
 [2.765456,2.765461]\times[3.129091,3.129096]
 \quad\hbox{on }y=2.
\]
It is unique in the interval-Newton candidate recorded in
\path{data/rate_box_period4.json}; uniqueness is not asserted throughout
the larger displayed rational rectangle. Its return multipliers satisfy
\[
 -3.437<\lambda_u<-3.386,\qquad
 -9\cdot10^{-19}<\lambda_s<-8\cdot10^{-19}.
\]
On a periodic orbit the flux factor cancels, while
\[
 \operatorname{div}f=\frac{y'}y-\left(1+\frac{\alpha y}{2}\right),
 \qquad
 \det D(P_\theta^4)(q_\theta)
 =\exp\left[-\int\left(1+\frac{\alpha y}{2}\right)dt\right]>0.
\]
The determinant and trace enclosure make the characteristic polynomial
positive at zero and negative at $-1$, proving the saddle independently
of the printed multiplier labels. The auditor
\path{code/sage/check_rate_box_period4.py} verifies the inclusions,
least-period exclusions, positive section flux, a $200$-bit outward
enclosure of the exponential, and the multiplier bounds from the
recorded flow enclosures.

\paragraph{Invariant graphs.}
Use $(x,y,z)=(4u,2v,8w)$ and put
$\delta_\alpha=\alpha-2$, $\delta_\beta=\beta-4$. The exact identity
\[
 f_\theta=f_{(2,4)}
 +\delta_\alpha\begin{pmatrix}y^2-xy/2\\0\\0\end{pmatrix}
 +\delta_\beta\begin{pmatrix}0\\y(2x-z)/8\\0\end{pmatrix}
\]
retains the original field evaluation and confines parameter uncertainty
to centered increments. This changes only the validated enclosure,
not the differential equation. Both increments range over the full closed
interval $[-2^{-46},2^{-46}]$ in
\path{code/capd/rate_box_centered_core.cpp}.

Let $B$ be the fixed basis of \path{code/capd/core_coordinates.hpp}.
Interval Newton again encloses the parameter-dependent fixed point.
The complete Newton uncertainty is included in the C2 derivative domain
$q_\theta+B[-10^{-8},10^{-8}]^2$, and the recentered map fixes zero
exactly for each $\theta$. The source enclosure is contained in the
period-four candidate above, identifying the same saddle.
For $D(B^{-1}F_\theta B)$ in recentered coordinates let $A$
bound the absolute value of the negative first diagonal entry from
below and $B_0,C_0,D_0$ bound the remaining absolute entries from
above in row order. The record in
\path{data/rate_box_centered_core.json} gives, with $L=0.0019$,
\[
 A-B_0L>1,\qquad
 \frac{C_0+D_0L}{A-B_0L}<L,\qquad
 \frac{B_0+LD_0}{A-LC_0}<L.
\]
The two C0 graph contractions, the appropriate base contractions, and
the projective tangent contractions are strictly below one. Positive
section speeds and finite C2 bounds give the regular local return.
The imported $C^1$ theorem's covering, backward-cone, and order-one rate
conditions hold with auxiliary cone $\ell=1/2$, separately from $L$.
The proof of Lemma~\ref{lem:core-graphs} thus gives the exact $C^1$ invariant graphs
in the fixed frame $B$, with slope
at most $0.0019$ on the exact domains $|a|,|b|\le10^{-8}$.
The checker \path{code/sage/check_rate_box_centered_core.py} independently
checks the centered polynomial identity and every recorded algebraic
gate. It binds the producer, coordinate header, periodic-point parent,
parameter normalization, graph radius, and claim; altered parameter,
derivative, frame, sharp-slope, and provenance controls fail closed.

\paragraph{Transverse intersection.}
The separate producer \path{code/capd/rate_box_homoclinic.cpp} encloses
the full square of independent centered parameter increments in the same
field. It validates all $64$ first returns of the $65$-node shooting
chain, with genuine endpoint equations
$b_0=h_{u,\theta}(a_0)$ and $a_{64}=h_{s,\theta}(b_{64})$.
The global slope enclosure $0.002$ and its graph-value enclosure contain
the certified local ones. The frozen record
\path{data/rate_box_homoclinic.json} verifies the strict inequalities
\[
\begin{aligned}
 0&<a_0<10^{-8},& |b_{64}|&<10^{-8},\\
 \text{Krawczyk image ratio}&<1,&
 \|I-C\,DG_\theta\|_{\infty,\mathrm{scaled}}&<1,\\
 \text{minimum face margin}&>0,&\min\det DP_\theta&>0.
\end{aligned}
\]
The endpoint intervals lie strictly inside the exact rational graph
domains, independently of binary64 rounding of the producer's radius.
All source concentrations, source and target section speeds, and return
times are strictly positive. In particular the map is a local
diffeomorphism on each validated leg.

At $y=2$ the section speed is $\beta(2x-z)/4$. Its common
$\beta/4$ factor cancels from the source-to-target flux ratio for each
fixed parameter. Thus the augmented integrand is
$1+\alpha y/2$, not its parameter-frozen value.

The strict Krawczyk inclusion proves a zero of the complete shooting
system for every fixed $\theta$ and its actual local graphs. The
scaled norm below one proves that every enclosed square Jacobian
$DG_\theta$ is nonsingular. Eliminating the interior-node components of
a hypothetical kernel leaves exactly a common stable/unstable tangent,
so nonsingularity gives transversality. Since $a_0>0$, the intersection
is not the saddle. Since $64=4\cdot16$, the endpoint belongs to the same
$F_\theta$ saddle phase. Birkhoff--Smale gives the stated horseshoe;
the positive bounded roof on its compact suspension gives positive flow
entropy \cite[Thm.~5.5]{Smale1967}. Corollary~\ref{cor:four} supplies
the lower bound on reaction count.

The independent checker \path{code/sage/check_rate_box_homoclinic.py}
binds the normalized claim, producers, frame, input chain, local and
periodic certificates, native build, and transcripts. It verifies the
exact endpoint domains and graph containment, all numerical inequalities,
the polynomial divergence identity, and altered-claim controls. The native
transcript deliberately remains conditional until this composition step.
The native producer remains trusted for its CAPD ODE enclosures and
interval-matrix aggregation; the ordinary audit checks the recorded
bounds and interfaces rather than independently reintegrating the flow
or reconstructing every shooting-matrix entry.

Finally put $\epsilon=2^{-50}$. Positivity of the original rates and
$\alpha=b/c$, $\beta=a/c$ give
\[
 |\alpha-2|\le\frac{3\epsilon}{1/2-\epsilon},\qquad
 |\beta-4|\le\frac{5\epsilon}{1/2-\epsilon}<2^{-46}.
\]
The positive invertible state scaling and $\tau=dt$ return the conclusion
to every rate vector in the asserted cube.
\end{proof}

\section{Exact regularity of a trapping return}
\label{sec:return-regularity}

The homoclinic theorem does not imply attraction. We now isolate the
additional global issue on the section. Define the rational pentagon
\begin{equation}\label{eq:trapping-pentagon}
 D=\left\{(x,z):
 \frac{27}{10}\le x\le17,\quad z\ge3,\quad
 z\ge\frac{19}{20}x,\quad z\le\frac{37}{20}x\right\}\subset\Sigma.
\end{equation}
Its vertices, in positive boundary order, are
\begin{equation}\label{eq:trapping-vertices}
 \left(\frac{27}{10},3\right),\
 \left(\frac{60}{19},3\right),\
 \left(17,\frac{323}{20}\right),\
 \left(17,\frac{629}{20}\right),\
 \left(\frac{27}{10},\frac{999}{200}\right).
\end{equation}
Every point of $D$ lies uniformly in the upward section, since
\[
 2x-z\ge\frac3{20}x\ge\frac{81}{200}>0.
\]
Before checking its boundary image, one must prove that the \emph{first}
upward return exists and remains transverse throughout its interior.

\begin{lemma}[Exact first-return reduction]\label{lem:first-return-reduction}
Start \eqref{eq:cs6} at $(x,2,z)$ with $(x,z)\in D$. The orbit reaches a
strict maximum of $y$ above the section and then crosses $y=2$ strictly
downward in finite time. Failure of a later regular upward return can occur
only in one of the following two ways:
\begin{enumerate}
\item the source is the preceding upward section point on the below-section
branch of $W^s(E)$, where $E=(4,2,8)$; or
\item after the downward crossing, the first contact from below is on the
grazing half-line
\[
 \mathcal G=\{(x,2,2x):x>4\}.
\]
\end{enumerate}
\end{lemma}

\begin{proof}
Put $Q=z-2x$ and $W=z-y$. Initially $Q<0$ and $W\ge1$. As long as
$Q<0$, one has $y>2$, $W'>0$, and $y'>0$. With the increasing time
$\dd s=y\,\dd t$ and
\[
 a=\frac{x}{y},\qquad r=\frac{W}{y},\qquad
 H=\frac{2x-z}{2y}=a-\frac{1+r}{2}>0,
\]
direct calculation gives
\begin{align}
 (\log y)_s&=H,&
 a_s&=2-a-aH,\label{eq:return-phase-a}\\
 r_s&=(1+r)\left(\frac12-\frac1y\right)-rH,&
 H_s&=-H^2-\frac32H+\frac54-\frac34r+\frac{r+1}{2y}.
 \label{eq:return-phase-rh}
\end{align}
If $A=\max\{a(0),2\}$, then
$0<a\le A$, $0<r<2A-1$, and $0<H<A$.

Suppose $Q$ never vanished. If the increasing function $y$ were bounded,
then $H$ would be integrable with bounded derivative, hence $H\to0$.
Because $y$ is eventually bounded away from $2$, the equation for $r_s$
would then force $r$ to increase at a uniform positive rate, contradicting
its bound. Thus $y\to\infty$. Since $(\log y)_s=H$ and $H$ is bounded, this
also forces $s\to\infty$. Because $y\to\infty$ monotonically, the
$(r,H)$ subsystem \eqref{eq:return-phase-rh} is asymptotically autonomous,
with limiting planar system
\begin{equation}\label{eq:return-limiting-system}
 r_s=\frac{1+r}{2}-rH,\qquad
 H_s=-H^2-\frac32H+\frac54-\frac34r.
\end{equation}
The uniform bounds in \eqref{eq:return-phase-a}--\eqref{eq:return-phase-rh}
confine $(r,H)$ to the compact rectangle
$[0,2A-1]\times[0,A]$ and bound its derivative there, so the translates
$s\mapsto(r,H)(s+s_k)$ with $s_k\to\infty$ are equicontinuous; by
Arzel\`a--Ascoli a subsequence converges, locally uniformly, to a complete orbit
of \eqref{eq:return-limiting-system} inside that rectangle.

No complete orbit of \eqref{eq:return-limiting-system} in the closed positive
quadrant can meet its boundary: at $r=0$ the first component is $1/2$, while
two-sided viability at $H=0$ would require $r=5/3$, where $H_{ss}=-1$. In
particular \eqref{eq:return-limiting-system} has no boundary equilibrium; an
interior one would require
\[
 H^3+H^2-2H+1=0,
\]
whose left side has minimum $(47-14\sqrt7)/27>0$ on $H\ge0$. So the
limiting system has no equilibrium at all in the closed quadrant. Finally, its
divergence is $-1-3H<0$, so Bendixson excludes a periodic orbit. The
omega-limit set of the complete orbit is a nonempty compact invariant subset of
the rectangle, and Poincar\'e--Bendixson in the absence of equilibria forces it
to be a periodic orbit -- a contradiction. Hence $Q$ reaches zero in finite
time.

At a point with $Q=0$, define
\[
 \mathcal W(y)=\frac{y(5y+2)}{3y-2}.
\]
One computes
\begin{equation}\label{eq:return-q-contact}
 Q'=\frac{3y-2}{2}\bigl(W-\mathcal W(y)\bigr).
\end{equation}
At the first zero, $Q'\ge0$. Equality would imply
$p=x-2y<0$ and $Q''=(3y-2)(-yp)>0$, contradicting $Q<0$ immediately
before the contact. Thus this contact is a strict maximum of $y$.
While $y>2$ subsequently decreases, $W$ increases and
$\mathcal W(y)$ decreases, so \eqref{eq:return-q-contact} prevents a second
zero of $Q$. The descent reaches $y=2$ in finite time. Indeed, $x$ is
bounded by $x'=y(2y-x)$; a limiting value $y_\infty>2$ would make $W$
grow and force $y'$ uniformly negative. If $y\to2$, then $x\to4$, whereas
$W>\mathcal W(y_{\max})>6$, again forcing $y'$ uniformly negative.
The section crossing is therefore strict and downward.

If no later upward crossing occurs, then $y\le2$ and
$W'=z(y-2)/2\le0$. Here $W=z-y\ge-2$, the equation
$x'=y(2y-x)$ bounds $x$, and $z=W+y$ is bounded; hence the orbit is
precompact. LaSalle's principle puts its
omega-limit set in the maximal invariant subset of $\{z(y-2)=0\}$, namely
\[
 \{E\}\cup\{(x,0,0):x\ge0\}.
\]
The second alternative would give $y,z\to0$. For every small
$\varepsilon>0$, eventually $x'/x\ge-\varepsilon$; variation of constants
in $z'=xy-z$ then gives
\[
 \frac{z(t)}{x(t)}
 \le \frac{z(T)}{x(T)}e^{-(1-\varepsilon)(t-T)}
     +\frac{\sup_{s\ge T}y(s)}{1-\varepsilon},
\]
so $z/x\to0$. Consequently $y'>xy/2>0$ eventually, contradicting
$y\to0$. The orbit therefore converges to $E$. Since
\[
 \operatorname{spec}Df(E)
 =\left\{-4,\frac{1+i\sqrt7}{2},\frac{1-i\sqrt7}{2}\right\},
\]
it approaches on the one-dimensional below-section branch of $W^s(E)$.

It remains to classify a nontransverse first contact from below. On $y=2$,
tangency is equivalent to $z=2x$, and there
\[
 \frac{\dd^2}{\dd t^2}(y-2)=4(4-x).
\]
A contact from below is a local maximum, hence has $x>4$; $x=4$ is the
equilibrium and cannot be reached in finite time by a nonconstant orbit.
Every other first contact has positive section speed. This proves the two
alternatives.
\end{proof}

\begin{proposition}[Validated exclusion of both discriminants]
\label{prop:return-discriminants}
The stable-manifold source and every preceding source generated by
$\mathcal G$ lie in $\{x>17\}$. In particular, neither discriminant meets
$D$.
\end{proposition}

\begin{proof}[Analytic and computer-assisted proof]
For the stable branch, use the exact parameterization
\[
 K(a)=E+\sum_{n\ge1}k_na^n,\qquad
 f(K(a))=-4aK'(a),\qquad k_1=(2,-1,0).
\]
At $a=1/16$, an order-$40$ rational polynomial and a
weighted-$\ell^1$ contraction enclose the omitted tail by
$3.482\times10^{-60}$. The rational coefficient norm at $1/16$,
including this tail, is less than $13/100$, with linear contribution
$1/8$ (\texttt{make basin}). Thus for $0<a\le1/16$
the nonlinear correction to the second coordinate is bounded by
$(16a)^2/200<a$, so $y(a)<2$ up to the seed. From the seed a
$500$-bit MPFI Taylor
calculation in reverse time closes $775$ strict Picard inclusions at order
$20$ and step $1/256$. Whole-step tubes prove positivity, exclude every
unlisted section contact, and give the physical contact order downward then
upward. At the terminal upward source,
\begin{equation}\label{eq:stable-terminal-source}
 21.06017<x<21.22151,\qquad
 11.2574<\dot y<11.9849.
\end{equation}

The grazing family is divided without a gap. Near its endpoint, exact
reverse-flow coordinates split the eigenvalue $4$ direction from the
$-1/2\pm i\sqrt7/2$ plane. Writing
\[
 (X,U,Z)=\xi(2,-1,0)
 +\begin{pmatrix}3&1\\4&0\\0&4\end{pmatrix}\eta ,
\]
the reverse-unstable graph has the form $\eta=\xi^2k(\xi)$ with
\[
 k(\xi)\in[-1/500,0]\times[3/50,3/40],
 \qquad 0\le\xi\le1/10.
\]
Here $(X,U,Z)=(x-4,y-2,z-8)$, $\eta=(a,b)$ and the reverse
field is $\xi_s=4\xi+N_0$, $\eta_s=A_s\eta+(N_1,N_2)^T$ with
\[
\begin{aligned}
 A_s&=\tfrac12\begin{pmatrix}-3&1\\-11&1\end{pmatrix},
 &N_0&=(-\xi+4a)(24\xi-8a+2b)/11,\\
 N_1&=(-\xi+4a)(2\xi-41a+13b)/44,
 &N_2&=(\xi-4a)(2\xi+3a+b)/4 .
\end{aligned}
\]
To verify the graph enclosure, insert $\eta=\xi^2 k$ into
$d\eta/d\log\xi=\xi\eta_s/\xi_s$ and cancel $\xi^2$.
The resulting equation for $k$ has initial limit
$(-1/814,5/74)$ by coefficient comparison. On the displayed box
$\xi_s/\xi>15/4$ and the four faces point strictly inward.

For $\zeta=\eta-\xi^2k$ use $W=\zeta^TH_0\zeta$ with
$H_0=\left(\begin{smallmatrix}11&-2\\-2&1\end{smallmatrix}\right)$.
At $x_g=4+\delta$ with $0<\delta\le.01$, one has
$\xi_0=2\delta/11$, $\eta_0=\xi_0(1/4,11/4)$ and $W_0<6\xi_0^2$.
Subtract the graph equation from the orbit equation in $\log\xi$
and factor the difference as $M\zeta$, where $M$ averages the
transverse derivative along the segment from the graph to the
orbit. The matrix inequality below is affine in $M$, so it
suffices to check this derivative pointwise. The rational audit
\texttt{make grazing} checks positive denominators
and $M^TH_0+H_0M+(3/20)H_0\prec0$ in two stages.
Up to $\xi=.01$ the cone $W\le6\xi^2$ gives
$|\zeta_1|\le\xi$ and $|\zeta_2|\le3.1\xi$ by $H_0^{-1}$.
On $5\cdot20\cdot62$ boxes in $\xi,\zeta_1/\xi,\zeta_2/\xi$ the
inequality gives decay of $W$, closing this cone. Hence at $.01$
we have $W\le6/550^2$, which implies
$|\zeta_1|<1/500$, $|\zeta_2|<3/500$. The same decay on
$18\cdot8\cdot16$ boxes continues these bounds to $\xi=.1$.
In particular $y=2-\xi+4a>1$ throughout, so the contact argument
below applies.
A bivariate Taylor--Picard enclosure then carries the entire exit tube
through its two reverse-time contacts and proves
\begin{equation}\label{eq:grazing-endpoint-source}
 x_{\rm source}>20.48.
\end{equation}

Write $s$ for reverse time.
On the grazing ray $x=x_g>4$, $y=2$, $q=z-2x=0$ we have
$q_s=4(4-x_g)<0$. While $1\le y\le2$, $x>4$, any subsequent
first zero from below would have
\[
 q_s=4y^2-(3y-2)x<4(y-1)(y-2)\le0 .
\]
This is impossible. Indeed $x_s=y(x-2y)>0$ and $y_s=yq/2<0$
until such a zero or exit from the strip. This excludes hidden
contacts as long as $y\ge1$. The local enclosure stays above
$y=1$ through its exit. For each finite $x_g\ge17$ this argument
also applies up to the first descending crossing of $y=16/15$.
The tail calculation below verifies that the orbit then stays below
that level until its ascending checkpoint.

For $4.01\le x_g\le17$, a degree-$6$ one-parameter Taylor model preserves
the initial correlation $(x,y,z)=(x_g,2,2x_g)$. Eighty-three contiguous
rational cells, $220$-bit MPFI, time order $9$, and step $1/40$ prove the
complete two-contact state machine and the uniform bound
\begin{equation}\label{eq:grazing-middle-source}
 x_{\rm source}>19.752460619738.
\end{equation}

It remains to cover the unbounded tail. In reverse time put
\[
 p=x-2y,\qquad u=y-2,\qquad q=z-2x,\qquad d=p-q.
\]
On the first below-section lobe, $p>0$. If $d>0$ at the next section event,
then on the following above-section lobe
\[
 d_\tau=(y+1)d+3(y-1)p+2y(y-2)
\]
cannot have a first zero; hence $p_\tau=yd>0$ and $x_\tau=yp>0$. The
preceding source then has $x_{\rm source}>x_g$.
Indeed, initially $p=x_g-4>0$; before a hypothetical first zero,
$x_\tau=yp>0$ and $y\le2$, which would give
$p=x-2y\ge x_g-4>0$. The displayed equation similarly excludes the first
zero of $d$ when $y>2$.

The hypothesis $d>0$ is certified uniformly after compactifying
$h=x_g^{-1/2}\in[0,1/4]$ and using
\[
 P_*=h^2p,\qquad Q_*=hq,\qquad
 \Delta=P_*-hQ_*=h^2d,\qquad \sigma=\tau/h.
\]
The exact compactified equations used below include
\begin{align*}
 (P_*)_\sigma&=h(u+2)\Delta,\\
 (Q_*)_\sigma&=-(3u+4)P_*+hQ_*-2h^2u(u+2),\\
 u_\sigma&=\frac{u+2}{2}Q_*,\\
 \Delta_\sigma&=h\bigl((u+3)\Delta+3(u+1)P_*\bigr)
                 +2h^3u(u+2).
\end{align*}
At the first ascending checkpoint $u=-14/15$, sixteen degree-$4$
Taylor-model cells prove
\[
 \frac34<P_*<\frac95,\quad
 \frac{12}{5}<Q_*<5,\quad
 \Delta>\frac25,\quad M>0,\quad J>29.362583\quad(h>0).
\]
Here
\[
 \mathcal E=\frac{Q_*^2}{P_*}
 +12u-8\log(1+u/2)=hJ,\qquad M=P_*(J-29),
\]
and a five-state polynomial lift verifies the last identity without interval
division or a logarithm, including the limiting face $h=0$. From the
checkpoint to $u=0$, one has $P_*\ge3/4$. At a hypothetical first zero of
$\Delta$, its differential equation gives
\[
 \Delta_\sigma
 \ge h\left(3\frac1{15}\frac34-\frac2{16}\right)
 =\frac h{40}>0,
\]
a contradiction for every finite $x_g$. While $Q_*,\Delta>0$, direct
differentiation of $\mathcal E$ gives
\[
 \mathcal E_\sigma=h\left[
 \frac{Q_*^2}{P_*}\left(2-(u+2)\frac{\Delta}{P_*}\right)
 -4hu(u+2)\frac{Q_*}{P_*}\right]>0,
\]
where positivity uses $u\le0<u+2$ for the second term and, for the first,
$0<\Delta=P_*-hQ_*\le P_*$ together with $u+2\le2$; both are consequences of
$Q_*>0$, so this is a first-violation argument on the interval where
$Q_*,\Delta>0$. Since $12u-8\log(1+u/2)<0$ for $u<0$, while
$\mathcal E=Q_*^2/P_*+12u-8\log(1+u/2)$ starts positive and increases, $Q_*$
cannot vanish. Moreover,
\[
 \frac{\dd P_*}{\dd u}=\frac{2h\Delta}{Q_*}
 <2\sqrt{\frac{hP_*}{29}},
\]
so $P_*$ stays bounded on the finite $u$-interval, whereas
$Q_*^2>29hP_*\ge87h/4$. Thus $u_\sigma=(u+2)Q_*/2$ stays bounded away
from zero for each $h>0$, and the orbit reaches $u=0$. The next event is
transverse with $d>0$.
It follows that $x_{\rm source}>x_g\ge17$. \end{proof}

\begin{corollary}[Regular return on the pentagon]
\label{cor:regular-pentagon-return}
Every source in $D$ has a finite transverse first upward return. The return
map $P$ and return time are smooth on a neighborhood of $D$; after shrinking
that neighborhood, the return time has positive lower and finite upper
bounds and the terminal section speed has a positive lower bound.
\end{corollary}

\begin{proof}
Lemma~\ref{lem:first-return-reduction} lists all failures, and
Proposition~\ref{prop:return-discriminants} excludes them. Smooth dependence
and the implicit-function theorem give a local first-return sheet at every
point. A finite subcover of the compact set $D$ gives the neighborhood and
uniform bounds; the first-return ordering persists because both possible
discriminants have been excluded.
\end{proof}

\begin{figure}[ht]
\centering
\includegraphics[width=0.92\textwidth]{CS6_discriminant_exclusion.png}
\caption{Proposition~\ref{prop:return-discriminants} at a glance.
Lemma~\ref{lem:first-return-reduction} leaves exactly two ways a first upward
return can fail, each a one-parameter family of sources. Each bar begins at the
certified lower bound for that family's sources and extends right; the true
sources lie somewhere beyond it. Every bound clears $x=17$, where the pentagon
$D$ ends, so neither family meets $D$.}
\label{fig:discriminants}
\end{figure}

\section{A trapping region and a chaotic attractor}
\label{sec:chaotic-attractor}

Write the five facet slacks of $D$ as
\begin{equation}\label{eq:facet-slacks}
 (\ell_0,\ldots,\ell_4)
 =\left(x-\frac{27}{10},\ 17-x,\ z-3,\
 z-\frac{19}{20}x,\ \frac{37}{20}x-z\right).
\end{equation}
Thus $D=\{\ell_j\ge0:0\le j\le4\}$. Denote the vertices in
\eqref{eq:trapping-vertices} by $v_0,\ldots,v_4$, in the displayed order.
Number the boundary edges by joining consecutive vertices cyclically, and use
the exact affine parameterization
\[
 \gamma_i(s)=(1-s)v_i+sv_{i+1},\qquad 0\le s\le1.
\]

\begin{proposition}[Validated boundary trapping]
\label{prop:boundary-trapping}
Every point of every boundary edge has a first upward return strictly inside
$D$; equivalently,
\[
 P(\partial D)\subset\interior D.
\]
The independently replayed finite cover has the following strict lower
bounds. Each displayed number is smaller than the exact rational bound stored
in the coverage report.
\begin{center}
\begin{tabular}{@{}lrrc@{}}
\toprule
source edge(s) & rational cells & replay shards
 & $\min_{s,j}\ell_j(P(\gamma_i(s)))$ \\
\midrule
$0$   &  64 &  31 & $>3.63381\times10^{-2}$ \\
$1$   & 293 & 147 & $>9.03350\times10^{-2}$ \\
$2,3$ & 123 &  13 & $>4.06408\times10^{-3}$ \\
$4$   & 175 &  88 & $>4.51033\times10^{-1}$ \\
\midrule
all   & 655 & 279 & $>4.06408\times10^{-3}$ \\
\bottomrule
\end{tabular}
\end{center}
\end{proposition}

\begin{proof}[Computer-assisted proof]
The parameter interval $[0,1]$ on each source edge is partitioned into the
exact rational cells counted above. On every cell the producer propagates a
polynomial model of the CS6 flow and proves a strict Picard inclusion with
outward-rounded interval arithmetic. It then proves the complete contact
itinerary: one transverse downward crossing of $y=2$, no intervening contact,
and a transverse upward contact. All five expressions in
\eqref{eq:facet-slacks} are bounded below by a strictly positive number on the
\emph{whole} upward-contact tube, not merely at an approximate event time.

The time Taylor order is $15$. Edges $0,1,4$ use parameter degree $10$ and
base step $1/200$; edges $2,3$ use parameter degree $6$ and the rational steps
$1/40$, $1/100$, and $1/1000$. The producer forms coefficients in 160-bit
MPFR arithmetic and validates residual and Picard boxes with 220-bit MPFI
arithmetic. On edges $0,1,4$, the replay does not reuse the producer's
correlated event-root construction; on edges $2,3$, it replaces the
producer's dictionary-based bivariate engine. In both cases it rebuilds the
models as exact dyadic coefficient lists, uses MPFI only for outward
evaluation and Picard boxes, obtains the contacts from endpoint signs and a
strict speed sign across each entire event band, and recomputes all five facet
bounds across that band.

Every replay shard records canonical exact rational results and hashes of its
source payload and checker. The edge-$0,1,4$ shards also record the arithmetic
engine hash. For edges $2,3$, the payload identifies both arithmetic
engines. The final
coverage audits validate these bindings and cell identities. They prove that
every scheduled cell has exactly one report owner, with no omitted or
duplicated cell, while payload validation proves that consecutive exact
rational endpoints cover every edge without a gap. The audits report
$64/64$, $293/293$, $123/123$, and $175/175$ successful cells for source
edges $0$, $1$, $2$--$3$, and $4$, respectively. The exact minima and hashes
are in the machine-readable files listed in the appendix. Since the five
closed parameterizations cover $\partial D$, the asserted strict inclusion
follows.
\end{proof}

\begin{theorem}[Chaotic attractor at the four-reaction frontier]
\label{thm:chaotic-attractor}
The first-return map satisfies
\[
 P(D)\subset\interior D.
\]
Consequently,
\begin{equation}\label{eq:section-attractor}
 A_\Sigma=\bigcap_{n\ge0}P^n(D)
\end{equation}
is a nonempty compact invariant set attracting $D$ uniformly.
Its suspension $\mathcal A$ attracts every orbit with a future
hit of $D$ and contains a suspension of a two-symbol Smale horseshoe. In
particular, the restricted flow has positive topological entropy and
infinitely many periodic orbits.

Four directed reactions are therefore necessary for a mass-action flow to have
a compact attractor containing a Smale horseshoe, and the bound is attained.
(Four reactions are of course not by themselves sufficient: the assertion is
that the minimum is realized, here by CS6 and, by
Corollary~\ref{cor:robust-attractors}, by an open set of its rate vectors.)
\end{theorem}

\begin{proof}
Corollary~\ref{cor:regular-pentagon-return} makes $P$ smooth on a neighborhood
of $D$, with positive initial and terminal section speeds. Hence
\eqref{eq:liouville-return} gives $\det DP>0$ throughout that neighborhood.
For every nonconstant affine facet slack $\ell_j$,
\[
 \nabla(\ell_j\circ P)=DP^\top\nabla\ell_j\ne0.
\]
The continuous function $\ell_j\circ P$ attains its minimum on compact $D$,
and the displayed inequality prevents that minimum from occurring in the
interior. Proposition~\ref{prop:boundary-trapping} makes its boundary minimum
strictly positive. This holds for all five facets, proving
$P(D)\subset\interior D$.

The sets $P^n(D)$ are nonempty, compact, and nested, so their intersection
$A_\Sigma$ is nonempty and compact. Continuity gives forward invariance. For
$a\in A_\Sigma$, the sets
\[
 E_n=P^{-1}(\{a\})\cap P^{n-1}(D),\qquad n\ge1,
\]
are nonempty, compact, and nested. Their intersection contains a preimage of
$a$ in $A_\Sigma$, proving the reverse inclusion and hence
$P(A_\Sigma)=A_\Sigma$. Moreover, nested compact sets converge to their
intersection in one-sided Hausdorff distance, so $A_\Sigma$ attracts $D$
uniformly. Since $P(D)$ is a compact subset of $\interior D$, continuity gives
an open neighborhood $U_\Sigma\supset D$ with
$P(U_\Sigma)\subset\interior D$.

Let $T$ be the return time. The compact suspension
\[
 \mathcal A=
 \{\phi_t(x,2,z):(x,z)\in A_\Sigma,\ 0\le t\le T(x,z)\},
\]
with terminal points identified with their returns, is invariant. The uniform
positive lower and finite upper bounds on $T$ from
Corollary~\ref{cor:regular-pentagon-return}, together with a transverse flow
box over $U_\Sigma$, give convergence to $\mathcal A$ at all
intervening times by uniform continuity on the compact return tube.
Any orbit hitting $D$ later hits its interior. That transverse
interior hit persists on a neighborhood of the initial point.
This proves attraction on an open neighborhood of $\mathcal A$.
Theorem~\ref{thm:cs6-full-basin} identifies all attracted points.

The certified period-four base point lies strictly inside $D$: by
Theorem~\ref{thm:validated-period-four} its facet slacks
\eqref{eq:facet-slacks} are at least
$0.0654,\ 14.23,\ 0.1290,\ 0.5019,\ 1.9870$,
the tightest being $x-\tfrac{27}{10}$. The negative
tail of the genuine bi-infinite transverse homoclinic orbit converges to that
point, and strict forward trapping then places its entire orbit and closure in
$\interior D$. Let $K\subset\interior D$ be a Birkhoff--Smale horseshoe for
$P^m$, where $m$ is a multiple of $4$, chosen in a sufficiently small
neighborhood of that orbit and its closure. Then
\[
 \widehat K=\bigcup_{r=0}^{m-1}P^r(K)
\]
is $P$-invariant, has full $P$-orbits in $D$, and hence lies in $A_\Sigma$.
The flow saturation of $\widehat K$ lies in $\mathcal A$. Since
$P^m|_K$ is conjugate to the full two-shift, its entropy is $\log2$. If
$T_{\max}$ is the return-time upper bound, the corresponding flow suspension
has entropy at least $(\log2)/(mT_{\max})>0$, and its periodic symbolic
sequences suspend to periodic flow orbits. Finally,
Corollary~\ref{cor:four} excludes a mass-action horseshoe with fewer than four
directed reactions, whereas CS6 has exactly four.
\end{proof}

\begin{corollary}[Zero volume and a Hausdorff-dimension bound]
\label{cor:attractor-dimension}
For the section attractor $A_\Sigma$ and flow attractor $\mathcal A$
of Theorem~\ref{thm:chaotic-attractor}, set
\[
 I_{\min}=\min_{\xi\in D}\int_0^{T(\xi)}(y(t)+1)\dd t>0,\qquad
 M_1=\max_{\xi\in A_\Sigma}\|DP(\xi)\|_2.
\]
Then $\operatorname{Leb}_2(A_\Sigma)=\operatorname{Leb}_3(\mathcal A)=0$,
$M_1>1$, and
\[
 \dim_H A_\Sigma
 \le 1+\frac{\log M_1}{\log M_1+I_{\min}}<2,\qquad
 \dim_H\mathcal A=\dim_H A_\Sigma+1<3.
\]
This is an analytical consequence of the certified premises; the
constants in the dimension bound are not numerically evaluated.
\end{corollary}

\begin{proof}
Put $w=2x-z$ and $\omega=w\,\dd x\wedge\dd z$.
On $D$, $81/200\le w\le31$, and the continuous positive return
time has a positive minimum. Uniqueness of the flow makes the
first return injective: two distinct preceding upward contacts of
the same target would put an intervening upward contact before one
alleged first return.
Equation~\eqref{eq:liouville-return} gives
$P^*\omega=e^{-I_0}\omega$, where
$I_0(\xi)=\int_0^{T(\xi)}(y(t)+1)\dd t$.
Therefore
\[
 \frac{81}{200}\operatorname{Leb}_2(P^n(D))
 \le e^{-nI_{\min}}\int_D\omega\longrightarrow0.
\]
Nested compactness proves zero area. The bounded-time suspension
map is Lipschitz on a compact neighborhood of its domain;
the product of a zero-area set with a bounded interval has zero
three-dimensional volume. Thus $\operatorname{Leb}_3(\mathcal A)=0$.

The certified saddle lies in $A_\Sigma$, and its expanding multiplier
satisfies $1<|\lambda_u|\le M_1^4$, so $M_1>1$.
For the singular values $\sigma_1\ge\sigma_2>0$ of $DP^n$ on
$A_\Sigma$, telescoping the determinant and multiplying operator
norm bounds gives
\[
 \sigma_1\sigma_2\le C_w e^{-nI_{\min}},\qquad
 \sigma_1\le M_1^n,\qquad C_w=6200/81.
\]
For $d=1+s$, $0<s<1$,
\[
 \sigma_1\sigma_2^s
 \le C_w^s\exp\{n[(1-s)\log M_1-sI_{\min}]\}.
\]
If $s>\log M_1/(\log M_1+I_{\min})$, the right side tends
uniformly to zero. Choose $n$ large enough that $F=P^n$ satisfies
$\sigma_2<1/12$ and
$2\,6^d\sigma_1\sigma_2^{d-1}<1/2$ on $A_\Sigma$.
The first inequality follows from $\sigma_2^2\le\sigma_1\sigma_2$.
Continuity and invertibility give a positive minimum singular value
for this fixed iterate. Uniform differentiability then puts the
image of any sufficiently small radius-$r$ ball centered on
$A_\Sigma$ in a rectangle, in singular coordinates, with half-sides
$2\sigma_1r,2\sigma_2r$.
Partition it into at most $2\sigma_1/\sigma_2$ squares of side at
most $4\sigma_2r$, and recenter those meeting the image of
$A_\Sigma$ at points of that set. Balls of radius $6\sigma_2r$
cover these pieces. Their radii are less than $r/2$ and their
total $d$th-power radius is less than $r^d/2$.
Iterate this construction from a finite small-ball cover, using
$F(A_\Sigma)=A_\Sigma$. The resulting covers have arbitrarily
small diameter and $d$-content, so $\dim_H A_\Sigma\le d$.
Let $s$ decrease to the stated threshold.

For completeness, $\dim_H(E\times[0,1])=\dim_H E+1$ for nonempty
compact $E\subset\R^2$. The upper bound follows by covering $E$
with balls and subdividing the interval at each ball's radius.
For the lower bound, slice a ball cover by interval height.
Every slice covers $E$, while the integral of its $d$-content is
at most twice the sum of the original radii to power $d+1$.
This gives the lower bound for each $d<\dim_H E$; if $\dim_H E=0$,
a point of $E$ already supplies an interval.
The bounded-roof suspension map gives
$\dim_H\mathcal A\le\dim_H A_\Sigma+1$.
Conversely, uniform transversality and an interval shorter than the
minimum return time give finitely many bi-Lipschitz flow boxes over
$A_\Sigma$. One section piece has dimension $\dim_H A_\Sigma$,
proving the opposite inequality.
\end{proof}

Section~\ref{sec:cs6-inner} locates the entropy within the
attractor. We first continue the trapping return and determine the
basin of the whole set.

\begin{corollary}[Continuation of the trapping return]
\label{cor:robust-attractors}
Near $(2,1,\tfrac12,1)$ the first upward return for
\eqref{eq:fourrate} on the fixed pentagon is jointly smooth in
state and rates, traps strictly, and its nested images contain
the continuation of the phased horseshoe.
\end{corollary}

\begin{proof}
For a rate vector $\kappa$ near
$\kappa_0=(2,1,\tfrac12,1)$, let $P_\kappa$ be the first upward return of the
original four-rate family on the fixed section $y=2$ and fixed pentagon $D$.
At $\kappa_0$ every point of $D$ has a transverse first upward return with
positive section speed and finite return time, and by
Corollary~\ref{cor:regular-pentagon-return} those bounds are uniform on the
compact $D$. The flow of \eqref{eq:fourrate} depends smoothly on rate vector and
initial condition jointly, so the implicit-function theorem gives a return time
smooth in both near each $(\kappa_0,\xi)$, and the uniform positive lower bound
on the section speed separates the endpoint windows. Intermediate
downward crossings persist by transversality. The remaining closed
middle arcs have positive distance from $y=2$ by the discriminant
exclusions. Thus these are still first upward returns. A finite
subcover of $D$ gives one rate neighborhood on which $P_\kappa$ is
a jointly smooth return map on a common neighbourhood of $D$. Since
$P_{\kappa_0}(D)$ is a compact subset of $\interior D$, uniform continuity
gives $P_\kappa(D)\subset\interior D$ after shrinking the rate neighborhood.

Choose the compact phased horseshoe $\widehat K_0\subset\interior D$ from the
proof of Theorem~\ref{thm:chaotic-attractor}. Its hyperbolic continuation for
$P_\kappa$ stays inside $D$ after another shrinking. The nested-image and
bounded-roof suspension construction then applies to every such $\kappa$ and
contains that continued horseshoe.
\end{proof}

\section{The positive basin and the equilibrium}
\label{sec:positive-basin}

We work in the normalized coordinates of \eqref{eq:normal} and use
$O=(0,\infty)^3$, $E=(1,1,1)$ and $\phi_t$ for the flow in normalized
physical time. A fully invariant set consists of complete orbits.
An entire past is called compact in $O$ if its closure is a compact
subset of $O$. All basins below are taken relative to $O$.

We will show that every positive orbit outside $W^s(E)$ approaches
the trapping attractor. The first step is to bound complete orbits
and separate the equilibrium from the other compact invariant sets.
Two winding numbers then reduce the global question to six closed
line segments. A crossing of the unstable manifold prevents uniform
backward escape on those segments. We identify the crossing and
prove the required exclusions by two separate interval computations.

\subsection{Persistence and attraction on the open orthant}

\begin{theorem}[Uniform bounds for nearby rates and a compact attracting set]
\label{thm:cs6-positive-attractor}
For the normalized equations
\[
 u'=\alpha v(v-u),\qquad v'=\beta v(u-w),\qquad w'=uv-w
\]
take the closed parameter rectangle
\[
 \Theta=[1.99,2.01]\times[3.99,4.01].
\]
For every parameter in $\Theta$ and every initial point in $O$,
\[
 \sup_{\tau\ge0}(u+v+w)(\tau)\le
 4\cdot10^{16}\bigl(1+u(0)+v(0)+w(0)\bigr).
\]
On every compact fully invariant set in $O$, $u\le10^{16}$. Set
\[
 M_*=10^{16},\qquad b=e^{-45M_*}/20,\qquad
 l=b^2/(2\cdot2.53),\qquad L=3M_* .
\]
Every nonempty compact set of initial
conditions in $O=(0,\infty)^3$ enters $[l,L]^3$ in a common finite time
and stays there, uniformly over $\Theta$. The entry time may depend on
the initial set. For each fixed parameter in $\Theta$ there is a compact
connected fully invariant set $\mathcal G\subset O$ attracting every
compact subset of $O$ uniformly. It contains every compact fully
invariant subset of $O$. It is cellular and has zero volume.
At CS6 it strictly contains the certified
trapping attractor in normalized coordinates.
\end{theorem}
\begin{proof}
Put $a=253/100$ and use the clock $d\sigma=v\,d\tau$.
Forward completeness follows from Theorem~\ref{thm:forward-completeness}
since $r^2(1+r/\alpha)/(r-1)\ge4(1+1/\alpha)>\beta$ for $r>1$.
For $F=a u-v-w$,
\[
 F_\sigma=-\beta F+
 [(\beta-\alpha)a-\beta-1]u+(\alpha a-\beta)v+w/v .
\]
The coefficients of $u,v$ are at least
$1.98a-4.99>0$ and $1.99a-4.01>0$, respectively, since the first
coefficient increases with $\beta$.
Integration gives $v+w\le au+C$ with $C=1+u(0)+v(0)+w(0)$.
We also treat a trajectory on $(-\infty,0]$ with $v+w\le au$,
$\int_{-\infty}^0 v\,d\tau=\infty$ and a maximum of $u$ at zero,
taking $C=1$ in this case. Suppose a first passage from the initial
point or such a past maximum has height $u=M\ge10^{16}C$.
Then $v\ge M$ at that point.

\paragraph{Duration of the final large excursion.}
Let $\lambda>0$ solve $\lambda+\lambda^2/\alpha=\beta$, so
$1.99<\lambda<2.01$ by substitution. Set
\[
 k=\lambda/\alpha,\qquad A=v+ku,\qquad Z=w/A,\qquad
 A_\sigma=\lambda A-\beta w .
\]
Follow the final interval up to the record on which
$A\ge4\cdot10^9 C$ and $v\ge20000$. There
$3.55u\ge A+w-C$ since $k<1.02$, so $u\ge10^9 C$ and
$w_\sigma=u-w/v\ge0.9998u$. Consequently
\[
\begin{aligned}
 Z_\sigma
 &\ge\frac{0.9998}{3.55}(1+Z-C/A)-2.01Z+3.99Z^2\\
 &\ge0.28-1.73Z+3.99Z^2
 \ge0.09+3.99(Z-1.73/7.98)^2 .
\end{aligned}
\]
Integration of the reciprocal of the last quadratic over the real
line bounds the $\sigma$-length by $\pi/\sqrt{0.09\cdot3.99}<6$.
Hence this interval has a left endpoint even for the infinite past
in the theorem. A forward initial point has $A<4\cdot10^9 C$.
Since $A_\sigma\le\lambda A$, starting at $A=4\cdot10^9 C$ would
give $A\le4\cdot10^9 C e^{12.06}<10^{16}C$ at the record
(use $e^{12.06}<3^{13}$). Thus the interval starts at $v=20000$.

\paragraph{A quantitative entrance ratio.}
Let $u_i,w_i$ be the other entrance values, $s$ the elapsed
$\sigma$-time, and $\epsilon=20000/u_i\le0.00002$. Define
\[
 r_*=\frac{\lambda-1}{\lambda+\alpha},\qquad
 H=r_*+1/\alpha=\frac{\lambda(\alpha+1)}{\alpha(\lambda+\alpha)}<1 .
\]
Here $r_*\le1.01/4=0.2525$ by monotonicity and $H<0.76$.
If $w_i/u_i\ge0.2527$, integrating $w_\sigma\ge0.9998u$
with $u/u_i\ge e^{-\alpha s}$ gives
\[
 w/u_i\ge r_*+\epsilon+(1-e^{-\alpha s})/\alpha ,
\]
since $\epsilon+0.0002/\alpha<0.0002$. The first two equations
are cooperative with forcing $-\beta w$ in the second. An upper
solution for $(u,v)/u_i$ is $(\overline U+\epsilon,\overline V+\epsilon)$
where
\[
 \overline U=H\left(1+\frac{\alpha}{\lambda}
     e^{-(\lambda+\alpha)s}\right)-\frac{e^{-\alpha s}}{\alpha},
 \qquad
 \overline V=H(1-e^{-(\lambda+\alpha)s}).
\]
Indeed this pair starts at $(1+\epsilon,\epsilon)$ and solves
the equations with $w/u_i$ replaced by the lower bound above,
using $\lambda(\lambda+\alpha)=\alpha\beta$. At the record this
would give $M\le v\le(H+\epsilon)u_i<u_i\le M$.
Therefore $w_i/u_i<0.2527$.

\paragraph{Reverse flight and contradiction.}
From this entrance go backwards in physical time $t$. With $R=w/u$,
\[
 u_t=\alpha v(u-v),\quad (\log v)_t=\beta u(R-1),\quad
 R_t=R-v[1+\alpha R(1-v/u)] .
\]
Until $R=w/u$ reaches $d=0.253$, $u\ge u_i$ increases and
$v(t)\le20000 e^{-2u_it}$. Failure to reach $d$ contradicts either
$u(0)\le C$ at the original initial state or infinite past
$\sigma$-length. Since $R_t\le R$, the crossing requires at least
$\log(0.253/0.2527)>0.001$ time units, so its values satisfy
$u_0\ge10^9C$ and $v_0<10^{-16}$.

Reset time at the crossing. Choose $T=\log(10.01)<3$.
Then $e^{3T\sqrt{v_0}}<1.001$ and
\[
 T>\log10=3\log2+\log(5/4)>6(1/3+1/81)+2/9
 >1.001d(e^T-1)
\]
by the positive series for the inverse hyperbolic tangent.
Until $T$ or $v=\sqrt{v_0}$ one has
$1\le u/u_0\le e^{3T\sqrt{v_0}}$ and $R\le de^t$ as before.
The original initial state cannot be reached with $u\ge u_0$.
Integrate $(\log v)_t$ and use convexity of the resulting upper
bound in $t$, which vanishes at zero and is negative at $T$.
Together with the equation for $R$ this gives
\[
 \frac{\log(v(t)/v_0)}{\beta u_0}
 \le e^{3T\sqrt{v_0}}d(e^t-1)-t\le0,\qquad
 R_t\ge R-10\sqrt{v_0},
\]
using $R\le a+C/u_0<3$. Thus $v$ stays below $\sqrt{v_0}$ and
\[
 a+10^{-9}\ge R(T)\ge de^T-10^{-7}(e^T-1)>a+0.002 ,
\]
a contradiction. Hence $u\le10^{16}C$, giving the stated sum bound
by the slack estimate.

\paragraph{Persistence.}
Every positive orbit enters $F>0$. Indeed $\sigma\to\infty$.
Otherwise $u\ge u(0)e^{-\alpha\sigma}$ stays bounded below and
$v$ is integrable in physical time. The upper bounds imply bounded
$v'$, hence $v\to0$, and $w'+w=uv$ gives $w\to0$. Then
$(\log v)'=\beta(u-w)$ is eventually uniformly positive, impossible.
In the slack equation the forcing dominates $\epsilon u$ for
some $\epsilon>0$. Since $\beta>\alpha$, integration against
$e^{\beta\sigma}$ proves entry. Strict entry, forward invariance
and compactness give a common time $t_0$ for any nonempty compact
$B\subset O$ and all parameters in $\Theta$.

Take a common upper bound $M\ge1$ on $u$. In forward physical
time, $R=w/u$ satisfies after entry
\[
 R'=v-R+\alpha v R(1-v/u)\le 10v-R,\qquad
 (\log v)'=\beta u(1-R)\ge-15M .
\]
On any interval with $v\le1/20$ starting at $s\ge t_0$,
$R(t)\le1/2+a e^{-(t-s)}$. After three time units this is below
$3/4$, so $v'>0$ for the rest of the interval. Thus
\[
 v(t)\ge e^{-45M}\min\{1/20,\min_{\xi\in B,\ \theta\in\Theta}
 v(t_0;\xi,\theta)\}\qquad(t\ge t_0).
\]
Indeed an excursion starts at $t_0$ or on $v=1/20$.
Then $u\ge v/a$ and $w'=uv-w$ give positive lower bounds as
well, using compactness of the initial finite tube.

The entire forward saturation of $B\times\Theta$ therefore has
compact closure in $O\times\Theta$ for the semiflow $\Psi_t$ holding
the parameter fixed. Its limiting set
\[
 K_B=\bigcap_{t\ge0}\overline{\bigcup_{s\ge t}\Psi_s(B\times\Theta)}
\]
attracts $B\times\Theta$ uniformly by nested compactness.
It is fully invariant. For any time $h>0$ take endpoints
at times tending to infinity converging to a given point of $K_B$.
Endpoints $h$ earlier have a convergent subsequence in the same compact
closure, giving a preimage in $K_B$. Forward invariance follows by
continuity.

Let $K$ be any nonempty compact fully invariant set in $O\times\Theta$.
Uniform cone entry and invariance put $K$ in the cone. At a maximum
of $u$ on $K$ the complete past has infinite $\sigma$-length because
$\min_K v>0$. The uniform past maximum bound therefore gives
$u\le M_*$ on every such $K$, using the component bound
$u\le10^{16}C$ proved above with $C=1$.
Every point of $K$ with $v<1/20$ has a past crossing of $v=1/20$.
Otherwise the three-unit estimate applies from arbitrarily early times,
giving $(\log v)'\ge(3/4)\min_K u>0$ throughout its past, contrary
to $\min_K v>0$. From the last crossing we obtain
\[
 v\ge b:=e^{-45M_*}/20,\qquad u\ge b/a,\qquad w\ge b^2/a .
\]
The last bound follows by integrating $w'+w=uv$ from the infinite
past. All coordinates are at most $aM_*$. Take
$l=b^2/(2a)$ and $L=3M_*$. Every $K_B$ lies strictly inside the
state box $Q=[l,L]^3$ times $\Theta$, proving eventual inclusion.

For each fixed parameter repeat the limiting-set construction for
$Q$ with that parameter alone to obtain $\mathcal G$. Each closed
tail is connected, being the closure of the continuous image of
$[t,\infty)\times Q$. Nested compactness gives connectedness.
Every compact fully invariant set at that parameter lies in $Q$
and hence in $\mathcal G$ by full invariance. Applying this to the
limiting set of each compact initial set gives attraction.

In fact, choose $T>0$ with $\phi_T Q\subset\operatorname{int}Q$
by attraction to $\mathcal G\subset\operatorname{int}Q$. The images
$\phi_{nT}Q$ are nested embedded closed balls, each in the interior
of its predecessor. Their intersection contains $\mathcal G$ by full
invariance and is contained in it by attraction. This proves cellularity.
For the volume density $1/v$ the logarithmic Jacobian rate is
$\operatorname{div}f-v'/v=-1-\alpha v$ where $f$ is the normalized
field. The weighted volume of $\mathcal G$ is finite and shrinks by a
factor at most $e^{-T}$ under $\phi_T$. Invariance forces it to vanish,
hence ordinary volume vanishes as well.

The equilibrium $(1,1,1)$ belongs to $\mathcal G$ and cannot lie on
a transverse return tube of the trapping attractor, giving strict
inclusion. Only this last comparison uses computer-assisted trapping.
\end{proof}

Uniform attraction of all bounded positive sets is impossible. A bounded
sequence of positive initial states tending to a boundary equilibrium
stays arbitrarily close to it at any fixed finite time by continuity.
A compact subset of $O$ has positive distance from that equilibrium.

\subsection{Excluding a positive loop to the CS6 equilibrium}

\begin{theorem}[Escape of the lower stable branch, computer-assisted]
\label{thm:cs6-stable-escape}
At $(\alpha,\beta)=(2,4)$ the lower-$v$ branch of $W^s(E)$,
$E=(1,1,1)$, stays positive for all backward time and has
$u\to\infty$ in that direction. The upper branch leaves the positive
orthant in finite backward time. For CS6 and all sufficiently nearby
normalized parameters, the only point of the stable manifold lying
in a compact fully invariant positive set is $E$. In particular there
is no positive homoclinic orbit to $E$ at these parameters.
\end{theorem}
\begin{proof}
In reverse physical time $t$ put $r=w/u$, $s=v/u$. Then
\[
 u_t=2uv(1-s),\qquad v_t=4uv(r-1),\qquad
 r_t=r-v[1+2r(1-s)] .
\]
We first show that each point in the entrance region
\[
 u\ge170,\qquad 1/1000<v<2,\qquad 2/3<r<7/10
\]
has a positive backward orbit with $u\to\infty$.
Set $a=55/100$, $b=168/100$ and $\psi(r)=r-1-\log r$.

\paragraph{Low excursions.}
Start with the entrance region or with $v=2$, $a\le r\le1$,
$u\ge170$ on a decreasing leg. As long as $v\le2$, $u$ increases.
We claim $r>1/2$. Indeed, on any segment falling from $a$ toward
$1/2$ with $r\le a$, $r_t\ge-3v$ and
$v_t\le-4\cdot170(1-a)v$. The loss of $r$ is at most
$6/(4\cdot170(1-a))<a-1/2$. Define
\[
 J=\psi(r)+\frac{\log(2/v)}{4u},\qquad
 J_t=-v(r-1)(1/r+2(1-s))-\frac{u_t}{4u^2}\log(2/v).
\]
On each interval with $r<1$, $J_t\le -v_t/170$, so $J$ gains at
most $1/85$. For $r\ge1$ it cannot increase. Each fresh interval
with $r<1$ starts with $J\le\psi(a)$. This is immediate at $v=2$,
and in the entrance region it follows from
$\psi(2/3)+\log(2000)/680<\psi(a)$
(use $\log(40/33)\ge14/73$ and $\log(2000)<8$).
At a crossing from $r\ge1$ into $r<1$, the inequality
$r_t=1-3v+2v^2/u\le0$ forces $v\ge1/3$, giving
$J\le\log(6)/680<\psi(a)$. Therefore throughout the low excursion
\[
 \psi(r)\le J\le\psi(a)+1/85<\psi(b).
\]
The last strict gap is checked by enclosing $\log(168/55)$ in the
replay. In particular $r<b$ whenever $r\ge1$. An exit to $v>2$
has $1<r<b$, since at $v=2$, $r=1$ the sign $r_t<0$ gives a
strict maximum of $v$.

\paragraph{High excursions.}
Let $z=(r-a)/(b-a)$, and define the polynomial
\[
 f(r)=(b-a)z(1-z)\sum_{j=0}^6 c_j z^j/10^5,\qquad
\]
\[
 (c_0,\ldots,c_6)=(85288,-4762,27709,-223839,517820,-574635,250826).
\]
Use $S=(v-2)/u$. We show $0\le S\le f(r)$ and $a\le r\le b$
until the next descent to $v=2$. On the zero face of $S-f$,
dividing its reverse-time derivative by $v$ gives
\[
 4(r-1)-2f(1-f-2/u)
 +m[1+2r(1-f)-r(4/u+1/v)],\qquad m=f'(r).
\]
Set $h=2+170f$ and
$B=4(r-1)-2f(1-f-2/170)+m(1+2r(1-f))$.
Since $v\ge h$ there, the derivative is bounded above by
$\max\{B,B-mr(4/170+1/h)\}$. The exact rational tests are
\[
 \sum c_j z^j>0,\quad 1/2-f-2/170>0,\quad
 -B>0,\quad -hB+mr(4h/170+1)>0 .
\]
For each polynomial in $z$ substitute $z=(i+t)/64$ for
$0\le i<64$. If the result is $\sum_{j=0}^n d_j t^j$, every
Bernstein coefficient $\sum_{j=0}^k d_j\binom{k}{j}/\binom{n}{j}$
is strictly positive for $0\le k\le n$. The replay checks every
one. Thus the upper face points inward. At the two ratio endpoints
$f=0$, so no exit there is possible with $v>2$. Throughout,
$s<1/2$, so $u$ increases and $r_t/v<-1$. Hence the high excursion
ends in finite time with $a\le r<1$ and the low argument repeats.

These estimates maintain $v/u<1/2$ and $1/2<r<b$.
There is no finite reverse explosion, since successively
$w_t\le w$, $v_t\le4wv$, $u_t\le2vu$. Analyticity precludes
accumulating crossings at a finite time. If $u$ were bounded then
$(\log u)_t\ge v$ would give $\int_0^\infty v\,dt<\infty$.
But the bounded solution of $w_t=w-uv$ would satisfy
$w(t)=\int_t^\infty e^{t-\xi}u(\xi)v(\xi)\,d\xi\to0$,
contrary to $w>u/2$. This proves the claimed backward growth.

\paragraph{Validated entry.}
Use the lower stable parameterization of Proposition~\ref{prop:return-discriminants} in original
coordinates at parameter $1/16$, with its rational order-40 tail
argument. The 500-bit interval replay in
\path{code/sage/check_stable_escape.py} rebuilds this seed from
\path{data/stable_terminal_source_certificate.json} and follows
the reversed original field. The consecutive pairs of step count
and step denominator are
\[
 (1500,256),\quad (500,512),\quad (1000,1024),\quad (1600,2048).
\]
Every step verifies strict Picard inclusion and positivity of $x,z$
on the tube. The existing normalized Taylor recurrence uses order
20 with the order-21 coefficient on the tube as remainder. After
the first 775 steps, the $y$ endpoint instead uses the positive
factor $\exp(\int_0^h(z/2-x)\,dt)$, enclosing the integral by
integrating the degree-19 Taylor polynomial and the order-20 tube
remainder. Positivity between endpoints follows from the same
scalar equation. At the final endpoint the strict inequalities are
\[
 717<x<719,\qquad 2/1000<y<5/1000,\qquad 980<z<990 .
\]
Thus $(u,v,w)=(x/4,y/2,z/8)$ is in the entrance region.
The numerical barrier search has no role in the verification.
The frozen input hashes, inequalities and exact minima are in
\path{data/stable_escape.json}, replayed by
\texttt{make basin}.

The independent replay in \path{code/sage/check_stable_escape_independent.py}
starts directly from the normalized reverse field $f$.
Solve $4tK'=f(K)$ with $K(0)=E$, $K'(0)=(1,-1,0)$.
The linearization and the bilinear part both have sup norm at
most eight. For $n\ge3$ the inverse linear coefficient has norm
at most $1/(4n-8)$ by a geometric series. Hence
$\|K_n\|_\infty\le4^{n-1}$ by convolution, since
$8(n-1)4^{n-2}/(4n-8)\le4^{n-1}$, with the first two
coefficients checked directly. The convergent series at $t=1/32$
gives a lower-branch seed with geometric tail after degree 96.
In $(u,\log v,w)$, 6432 strict Picard tubes and order-24 steps
with order-25 tube remainders at 320 bits reach the same strict
entrance inequalities after reverse time $275/32$. This calculation
reconstructs the branch without the original certificate and uses
Sturm variation for the polynomial signs.

The upper stable branch is tangent at $E$ to $(-1,1,0)$ and
enters $u<1$, $v>u$, $w>u$. These strict tangent signs persist
nearby. For $\alpha\ge1$ throughout that chamber, $u$ decreases
and $v$ increases backwards. On $w=u$ the reverse derivative is
\[
 (w-u)_t=\alpha v^2-(\alpha+1)uv+u\ge u(1-u)>0
 \qquad(v\ge u).
\]
Thus $u_t\le-\alpha v(0)(v(0)-u(0))<0$ until $u=0$.
There is no earlier explosion since $w_t\le w$, $v_t\le\beta wv$,
and $u$ is decreasing. This proves finite exit.
For the lower branch choose a finite positive backward segment
ending above $u=10^{16}$. Continuous dependence of the local stable
manifold and of this finite segment preserves the strict inequality
for sufficiently nearby rates. Every compact fully invariant set
in $O$ has $u\le10^{16}$ by Theorem~\ref{thm:cs6-positive-attractor}.
Each stable branch is a single orbit, proving the exclusion. A
positive homoclinic orbit together with $E$ would be such a compact
set. No explicit radius is inferred for this final continuation.
\end{proof}

\subsection{Bounds on compact invariant sets at CS6}

If an orbit violates one of the following inequalities at any time,
it cannot belong to a compact fully invariant set in $O$.
The basin test will use this observation in reverse time. The
bounds also control the mass needed for the conservative lift.

\begin{theorem}[Amplitude and persistence bounds]
\label{thm:cs6-compact-amplitude}
At CS6 every nonempty compact fully invariant set $K\subset O$ satisfies
\[
 \begin{gathered}
 u+v<37,\qquad u<18.5,\qquad w<27,\qquad 464u>215v+200w,\\
 u>1/10,\qquad v>e^{-25},\qquad w>e^{-25}/10.
 \end{gathered}
\]
\end{theorem}

The main step is to bound the height of a large excursion of $A=u+v$.
On the last part of the climb, the ratio $Z=w/A$ increases strictly.
This lets us compare $A$ to a scalar function of $Z$. Two entrance
estimates put the orbit below that function at the start of the
comparison. The lower bounds on the concentrations then follow by
tracing minima backwards.

Throughout the next four lemmas fix a nonempty compact fully invariant
set $K\subset O$ at $(\alpha,\beta)=(2,4)$ in \eqref{eq:normal}.
All terminating decimals denote exact rationals. Since $\min_K v>0$,
the complete orbits in $K$ extend infinitely in both directions in
normalized physical time $\tau$ and in the clock $d\sigma=v\,d\tau$.
We use
\[
 \begin{gathered}
 A=u+v,\quad S=u/A,\quad Z=w/A,\quad R=w/u,\quad s=v/u,\\
 M=\max_K u,\qquad A_*=\max_K A.
 \end{gathered}
\]

\begin{lemma}[The last climb to a maximum]\label{lem:cs6-last-climb}
On $K$ we have $2.32u>1.075v+w$, $s<2$ and $2M\le A_*$.
If $A_*\ge37$, each point attaining $A_*$ ends a finite orbit segment
on which $A\ge5$, $v\ge1$ and $Z$ increases to $1/2$ with
$Z_\sigma>.045$. At the initial point either $A=5$ or $v=1$.
\end{lemma}
\begin{proof}
For $F=2.32u-1.075v-w$ the identity
\[
 F_\sigma=-4.3F+.036u+.0175v+w/v
\]
gives $F>0$ by integration from the bounded past. In particular
$R<2.32$. At a maximum of $s$ the identity
$s_\sigma=4(1-R)+2s(1-s)$ rules out $s\ge2$.
At a maximum of $u$ we have $v=u=M$, so $A_*=\max_K A\ge2M$.
Suppose $A_*\ge37$. Choose a point attaining $A_*$, where
$v\ge A_*/2$ and $Z=1/2$
since $u\le M\le A_*/2$ and $A_\sigma=0$. Follow the final interval up to this
point on which $A\ge5$ and $v\ge1$. On this interval
\[
 (\log A)_\sigma=2-4Z,\qquad
 Z_\sigma=S-\frac{Z}{A(1-S)}-2Z+4Z^2,\qquad
 s_0:=\frac{1.075+Z}{3.395}\le S\le1-1/A.
\]
For $0\le Z\le.5$ we have $.316+.294 Z\le s_0\le.464$ and
$(1-s_0)^{-1}\le1.87$. The right side for $Z_\sigma$ is concave
in $S$. Evaluating at the two endpoints gives, whenever $A\ge L\ge5$,
\[
 \begin{aligned}
 Z_\sigma&\ge\min\{q_{1,L}(Z),q_{2,L}(Z)\}>.045,\\
 q_{1,L}(z)&=.316-(1.706+1.87/L)z+4z^2,\\
 q_{2,L}(z)&=1-1/L-3z+4z^2 .
 \end{aligned}
\]
The strict bound follows by minimizing the quadratics at $L=5$.
The terminal value $Z=.5$ and the strict direction at $Z=.5$
give $Z\le.5$ throughout. Thus $A$ is nondecreasing, and the interval
has a finite left endpoint, denoted by subscript $i$, with $A_i=5$
or $v_i=1$.
\end{proof}

We treat the two possible entrances separately. For $v=1$ we
need to rule out small $w/u$. Such a ratio would force $v$ to
decrease in reverse time until it entered a region from which
the orbit could escape only by violating the linear inequality
of Lemma~\ref{lem:cs6-last-climb}.

\begin{lemma}[Lower bounds for the ratio $w/u$]\label{lem:cs6-ratio-floor}
On $K$ we have $R>.30$ if $u\ge4/3$ and either $v\le1/50$
or $1\le v\le u$. We also have $R>1/4$ if $u\ge1$ and
either $v\le1/50$ or $v=1$.
\end{lemma}
\begin{proof}
In reverse physical time $t$ we have
\[
 u_t=2v(u-v),\quad (\log v)_t=4u(R-1),\quad
 R_t=R-v[1+2R(1-s)] .
\]
Write $c=1/50$ and $\psi(r)=r-1-\log r$.
For the first bound suppose $u\ge4/3$, $v\le c$ and $R\le.30$.
Up to the first $R=.30$,
$u$ increases and $v$ decreases at least exponentially, so this
level must be reached by compact positivity. Reset time there.
Until $v$ leaves $v\le c$ or $R$ reaches $2.32$, we have
$R_t\ge(1-16c/3)R$ and $u\ge4/3$. Thus the duration is less than
$5/2$ since $2.04<\log(116/15)<2.1$. These log bounds follow from
$3\log 2-\log(30/29)$ using $.693<\log2<.7$.
The quantity $J=\psi(R)+\log(c/v)/(4u)$ satisfies
\[
 J_t=-v(R-1)(1/R+2(1-s))-\frac{v(1-s)}{2u}\log(c/v)
 \ge-\frac{3}{4u}(v_t)_+-\frac{c}{2eu}.
\]
The positive variation of $v$ is at most $c$ since $R$ increases.
The total loss is at most
$\frac34(3c/4+5c/(4e))<.02<\psi(.30)-\psi(2.32)$.
An exit through $v=c$ requires $1\le R\le2.32$, so would have
$J\le\psi(2.32)$, impossible. The other exit violates the cone.

Now start at $u_0\ge4/3$, $1\le v_0\le u_0$ with $R\le.30$.
While $R\le.30$ let $q=\log(v_0/v)$. Then $u$ increases weakly,
$s\le e^{-q}$ and
\[
 \frac{d\psi(R)}{dq}
 =\frac{v/R+2v(1-s)-1}{4u}
 \ge\frac{v_0 e^{-q}(10/3+2-2e^{-q})-1}{4u}.
\]
The numerator on the right has positive integral from zero to
every $0<q\le\log(50v_0)$. Its primitive vanishing at zero is
$v_0[(10/3)(1-e^{-q})+(1-e^{-q})^2]-q$, concave and positive
at the right endpoint by $4v_0>\log(50v_0)$.
Integration by parts with the nonincreasing weight $1/(4u)$
therefore gives $\psi(R)>\psi(R(0))$ for $q>0$.
This prevents upward passage through $.30$ (the derivative is
strict initially), so the orbit reaches $v=c$ in finite reverse
time, contradicting the first part.

For the second bound take $u\ge1$, $v\le c$ and $R\le1/4$.
In reverse physical time $R$ reaches $1/4$ by
compact positivity, with $u$ increasing and $v$ decreasing.
Thereafter $R_t\ge(1-6c)R$ until $v=c$ on exit or $R=2.32$,
in less than three units of time since $\log(9.28)<2.4$.
The same $J$ loses at most
\[
 c\bigl(3/4+3/(2e)\bigr)<.03<\psi(1/4)-\psi(2.32),
\]
again precluding either exit. The logarithm estimates follow from
$2.1<\log(9.28)<2.4$, using the exponential series.
Starting instead at $v=1$, $u\ge1$ with $R\le1/4$, the lower bound for
$4u\,d\psi/dq$ has primitive
$4(1-e^{-q})+(1-e^{-q})^2-q$, positive for $0<q\le\log50$
by concavity and $\log50<4$. Integration against $1/(4u)$ as
before forces $R<1/4$ up to $v=c$, a contradiction.
\end{proof}

The other entrance, $A=5$, calls for a bound on $w$ over a
whole range of $v$. We first bound $w$ at $v=1$, then carry
that bound to $A=5$ using a second polynomial barrier.

\begin{lemma}[Height at the entrance $A=5$]\label{lem:cs6-entrance-height}
At every point of $K$ with $A=5$ and $v\ge1$ we have $Z>.141$.
\end{lemma}
\begin{proof}
For $.15\le v\le1$ put $x=(20v-3)/17$ and
$T=.11x+.05x^2$. Then $T\le.16v$ by convexity and $4T_v<1$.
At $w=T$, the forward $\sigma$ derivative of $w-T$ multiplied by
$v$ is
\[
 vu-T-4vT_v(u-T)>P(x):=v^2/2-T-4vT_v(v/2-T)>0 .
\]
The two polynomial sign checks in this proof are detailed below.
Thus $w\le T$ would persist backwards until $v=.15$, reached in
finite time since $v_\sigma=4(u-w)>1.36v$. This contradicts
positivity at $T=0$, so $w>.16$ at $v=1$.
When $v=1$ and $u\ge1$, Lemma~\ref{lem:cs6-ratio-floor}
gives $w>u/4$. Thus $w>.21u-.05$ at $v=1$, using $w>.16$
when $u<1$.

For $1\le v\le10/3$ set $x=v-1$, $a=.21$ and
$b=.023x^2+.122x-.05$. We claim $w>au+b$. At equality the
forward $\sigma$ derivative of the slack multiplied by $v$ is
\[
 D(u,x)=\bigl((1+2a)v-a\bigr)u-2av^2-b
              -4v b_x\bigl((1-a)u-b\bigr).
\]
This increases strictly in $u$ since $b_x<.23$.
The strict cone gives $u>(1.075v+b)/(2.32-a)$ there, and
\[
 Q(x):=D\bigl((1.075v+b)/(2.32-a),x\bigr)>0 .
\]
Indeed, for each quartic $P,Q$ divide its interval
$[0,1]$, respectively $[0,7/3]$, into four equal parts.
The least degree-four Bernstein coefficients over these parts are
$3773/10880000$ and $5619481/22788000000$, respectively.
The rational replay reconstructs the coefficients from the five
equally spaced samples on each part and checks interpolation at
all five nodes. Thus a violation would persist backwards.
Since $b<.36$ and $u>v/2$, we would have
$u-w\ge.79u-b>.035$ until reaching $v=1$, contrary to the
section estimate. This proves the claim. At $A=5$, $v\ge1$,
we have $v<10/3$ and hence
\[
 w>.79-.088x+.023x^2>.705,\qquad Z>.141 .
\]
\end{proof}

The two entrances need different initial heights for the
comparison. One increasing barrier and its positive multiples
will cover both.

\begin{lemma}[A rational upper barrier]\label{lem:cs6-amplitude-barrier}
There is a strictly increasing piecewise linear function
$B\colon[.141,.5]\to\mathbb R$ with $B(.141)=5$ and
\[
 15<B(.24)<16,\qquad 21<B(.28)<22,\qquad 36<B(.5)<37 .
\]
On any interval of Lemma~\ref{lem:cs6-last-climb} starting at
$Z_i\ge.141$, if $A_i<\lambda B(Z_i)$ for some $\lambda\ge1$,
then $A<\lambda B(Z)$ throughout the interval.
\end{lemma}
\begin{proof}[Proof with rational arithmetic checks]
In the bound for $Z_\sigma$ use the exact lower endpoint
from concavity in place of its quadratic minorant,
\[
 \widetilde q_{1,L}(z)=s_0-\frac{z}{L(1-s_0)}-2z+4z^2,
 \qquad s_0=(1.075+z)/3.395 .
\]
Its derivative is greater than $-2.2$ for $L\ge5$ and
$0\le z\le.5$, since $s_0<.464$ and $s_0'=1/3.395$.
Let $h=1/5000$, $B(.141)=5$ and interpolate linearly up to $.5$.
For each successive left endpoint $x=jh$, $705\le j<2500$,
write $b_0=B(x)$ and set
\[
 d=\min\{\widetilde q_{1,b_0}(x)-2.2h,\ q_{2,b_0}(x)-3h\},\qquad
 B(x+h)=10^{-9}\left(1+
 \left\lceil\frac{10^9 b_0}{1-h(2-4x)/d}\right\rceil\right).
\]
The two subtractions use lower derivative bounds in $z$.
Exact rational iteration in \path{code/check_compact_amplitude.py}
(\texttt{make basin}) verifies $d>h(2-4x)>0$,
the strict slope inequality on every segment and the three stated
bounds on $B$.
Indeed $B' d>(2-4x)B(x+h)$ by rounding upwards.
For every $\lambda\ge1$ the graph $\lambda B$ is an upper barrier
for $A$ as a function of $Z$. At contact in this segment
$A=\lambda B(Z)\ge b_0$, so $Z_\sigma\ge d$ and
\[
 \frac{dA}{dZ}\le\frac{(2-4x)\lambda B(x+h)}d<\lambda B'.
\]
This comparison holds one segment at a time, including their ends.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:cs6-compact-amplitude}]
\emph{Upper bounds.}
The linear inequality follows from Lemma~\ref{lem:cs6-last-climb}.
Assume $A_*\ge37$ and use the interval from that lemma.
Take $\lambda=A_*/37\ge1$. At an entrance with $A_i=5$
Lemma~\ref{lem:cs6-entrance-height} gives $Z_i>.141$, hence
$A_i<\lambda B(Z_i)$. At $v_i=1$ we have $u_i=A_i-1\ge4$.
Lemma~\ref{lem:cs6-ratio-floor} gives
$Z_i=R_i(1-1/A_i)>.24$, sufficient when $A_i\le15$.
Otherwise $Z_i>.28$ and
$A_i\le A_*/2+1<21\lambda$. In every case
Lemma~\ref{lem:cs6-amplitude-barrier} gives
$A_*\le\lambda B(.5)<A_*$, a contradiction. Hence
$\max u\le A_*/2<18.5$. For a point at $\sigma=0$ put $w_0=w(0)$.
Since $w_\sigma\le u$, $w(-r)\ge w_0-18.5r$ for $r\ge0$.
Using $A(0)>w_0/2.32$ and integrating $A_\sigma$ backwards gives
\[
\begin{aligned}
 37>A(-1)&=e^{-2}A(0)+4\int_0^1e^{-2r}w(-r)\,dr\\
 &\ge 2w_0-18.5+\bigl[55.5-(2-1/2.32)w_0\bigr]e^{-2}.
\end{aligned}
\]
The right side increases in $w_0$ and exceeds $37$ at $w_0=27$
since $e^2<8$.

\emph{Lower bound on $v$.}
Recall $\psi(r)=r-1-\log r$ from the proof of
Lemma~\ref{lem:cs6-ratio-floor}.
If the minimum $m$ of $v$ is below $1/3$, start there with $R=1$
and follow reverse physical time to $v=1/3$.
Until then $R_t\ge(R-1)/3$ with strict inequality at departure.
Hence $R>1$ and the crossing is finite by the cone bound. Along this arc
\[
 \frac{d}{dt}\left(u\psi(R)+\frac{\log(1/v)+3v}{4}\right)
 =uv\left[\frac{(R-1)^2}R+2\psi(R)+2(v/u)\log R\right]\ge0 .
\]
Since $\psi(r)/r$ increases above one,
\[
 \log(1/m)\le 4(27)\psi(2.32)/2.32+\log3+1<25.
\]
Here $\psi(2.32)/2.32<.207$ follows by bounding $\log(2.32)$
below by $2(x+x^3/3+x^5/5+x^7/7)$ at $x=1.32/3.32$.

\emph{Lower bounds on $u$ and $w$.}
Suppose the minimum $n$ of $u$ is at most $.1$. There $v=n$
and $R=w/u\le1$ by the second derivative test. In reverse physical time,
\[
 u_t=2v(u-v)\le u^2/2,\quad
 (\log v)_t=4u(R-1),\quad R_t\ge(1-2v)R-v.
\]
If initially $R<1/2$, until reaching $1/2$ we have $v\le n\le u$
and $du/d(-v)=(1-v/u)/(2(1-R))\le1$. This stage is finite by
compact positivity since otherwise $v$ decays exponentially.
Thus we start the next stage with $u\le.2$. For $1/2\le R\le1$
we have $v\le n$ and $R_t\ge.6R$. This stage takes less than
$7/6$, so $u\le.2/(1-.2\cdot7/12)<.227$.

From $R=1$ until $v=.15$ or $R=2.32$ we have $R_t\ge.55R$.
The time is less than $.85/.55$, so $u<.276$ by the same scalar
comparison. The cone forbids the second exit. At the first exit
it gives $R<2.32-1.075\cdot.15/.276<1.74$. Integration in $R$
from one gives
\[
 \log(.15/n)\le\frac{4\cdot.276}{.55}(1.74-1-\log1.74)
 <.38<\log(1.5),
\]
impossible. The logarithm lower bounds follow from the first three
terms of $2\operatorname{arctanh}((x-1)/(x+1))$, and
$e^{.85}>2.32$ from its fourth Taylor polynomial. At a minimum
of $w$ use $w=uv$ and the bounds on $u,v$.
\end{proof}

\subsection{The equilibrium and the basin question}

\begin{corollary}[Repulsion relative to the compact invariant set]
\label{cor:relative-repulsion}
At CS6 and sufficiently nearby rates the equilibrium is a repeller
relative to $\mathcal G$. There is a compact invariant set
$\mathcal B\subset\mathcal G\setminus\{E\}$ attracting every compact
subset of $O\setminus W^s(E)$. It contains the certified trapping
attractor $\mathcal A$ wherever the latter persists in this neighborhood.
\end{corollary}
\begin{proof}
Choose a small closed ball $N$ about $E$ in $O$ such that a full
forward orbit staying in $N$ belongs to the local stable manifold,
and a full backward orbit there belongs to the local unstable
manifold. These intersect locally only at $E$ by hyperbolicity.
By Theorem~\ref{thm:cs6-stable-escape} no point of
$\mathcal G\cap\partial N$ can remain in $N$ for all forward time.
Compactness gives a uniform bound on the time until first exit
for this set. Consequently forward segments from that boundary
staying in $N$ miss some smaller ball around $E$, by uniqueness
and compactness over the bounded time interval. Every point of
$\mathcal G$ in the smaller ball has its entire past in $N$ and
therefore converges to $E$ backwards. This is relative repulsion.

Let $\mathcal B$ be the maximal fully invariant subset of $\mathcal G$
outside the open smaller ball. It is compact, and contains every
compact fully invariant positive set disjoint from $E$, by the
backward convergence just proved. For any compact
$K\subset O\setminus W^s(E)$ its limiting set is compact and fully
invariant by the absorption argument. If it contains $E$, take
endpoints approaching $E$ at times tending to infinity. Their
final segments in $N$ have lengths tending to infinity by finite-time
continuous dependence backwards at $E$. If the starting times of
these segments stay bounded on a subsequence, a limit of initial
points in $K$ eventually stays in $N$, impossible. Otherwise the
last entries have a limit on $\partial N$ in the limiting set,
hence in $\mathcal G$, staying in $N$ forever. This too is impossible.
Thus the limiting set is contained in $\mathcal B$, giving uniform
attraction of $K$. In particular $W^s(E)$ is precisely the exceptional
set for attraction to $\mathcal B$.
\end{proof}

\begin{theorem}[A strict low excursion at CS6]
\label{thm:cs6-measure-excursion}
Every compactly supported invariant probability in $O$ other than
$\delta_E$ gives positive mass to $\{v<11/25\}$. In particular
every positive trajectory outside $W^s(E)$ satisfies
\[
 \liminf_{\tau\to\infty}v(\tau)<11/25<1<\limsup_{\tau\to\infty}v(\tau).
\]
The only nonempty compact fully invariant set contained in
$\{v\ge11/25\}$ is $\{E\}$.
\end{theorem}
\begin{proof}
Use the clock $d\sigma=v\,d\tau$. For an invariant probability
$\mu$ in physical time write $\langle\cdot\rangle$ for expectation
under $v\,d\mu/\int v\,d\mu$. The support is unchanged and the
expectation of every smooth $\sigma$ derivative vanishes.
Put
\[
 d=v-u,\qquad q=u-w,\qquad
 D_2=\langle d^2\rangle,\quad Q_2=\langle q^2\rangle,\quad
 L=\langle d\log(v/u)\rangle .
\]
The equations are $u'=2d$, $v'=4q$, $w'=u-w/v$.
If $D_2=0$, the invariant support lies on $v=u$, forcing $u$
constant along each orbit, then $w=u$ and $u=1$. Thus
$D_2>0$ and $L>0$. Testing $u,v,w,\log u,\log v$ gives
\[
 \langle u\rangle=\langle v\rangle=\langle w\rangle=M,\qquad
 \langle v/u\rangle=1,\qquad
 \langle u/v\rangle=\langle w/v\rangle=M,\qquad
 M-1=\left\langle\frac{d^2}{uv}\right\rangle .
\]

\paragraph{Unweighted moments.}
Testing $u^2,v^2$ gives $\langle ud\rangle=\langle vq\rangle=0$.
Testing $uv$ then gives $\langle uq\rangle=-D_2/2$, so
$\langle dq\rangle=D_2/2$. From $vw$ we obtain
\[
 0=4\langle wq\rangle+\langle uv\rangle-M,\qquad
 \langle u^2\rangle-M=2D_2+4Q_2 .
\]
Project $q$ onto the orthogonal variables $u-M$ and $d$. Both have
positive variance since $\langle uq\rangle\ne0$ and $D_2>0$.
Consequently
\[
 Q_2\ge\frac{D_2^2}{4\operatorname{Var}(u)}+\frac{D_2}{4}.
\]
Set $x=4Q_2/D_2-1>0$ and $y=L/D_2>0$. By Cauchy--Schwarz and
$(\log t)^2\le(t-1)^2/t$ for $t>0$ (use $|\sinh z|\ge |z|$
at $z=(\log t)/2$),
\[
 y^2\le\frac{M-1}{D_2}
 \le 3+x-\frac1x
 \le \frac{(x+2)^2}{3}.
\]
Indeed $\langle(u-1)^2\rangle=(3+x)D_2-(M-1)$ is at least
$D_2/x$, and the last difference is $(x-1)^2(x+3)/(3x)$.
In particular $y<26(x+2)/45$.

\paragraph{Moments weighted by $1/v$.}
Testing $w^2,uw$ yields
\[
 \left\langle\frac{w^2}{v}\right\rangle
 =\langle uw\rangle=\langle u^2\rangle+D_2/2,\qquad
 \left\langle\frac{uw}{v}\right\rangle
 =\langle u^2\rangle+2\langle dw\rangle
 =\langle u^2\rangle-D_2 .
\]
Since $\langle d\log u\rangle=0$ by testing $u\log u-u$,
the derivative of $u\log v$ gives $\langle uq/v\rangle=-L/2$.
Expanding the products now gives
\[
 \left\langle\frac{d^2}v\right\rangle=D_2+4Q_2-L/2,\qquad
 \left\langle\frac{dq}v\right\rangle=L/2,\qquad
 \left\langle\frac{q^2}v\right\rangle=(3D_2-L)/2 .
\]
If $v\ge11/25$ almost surely, the following matrix must be
positive semidefinite:
\[
 \frac{44}{D_2}
 \left\langle\left(\frac{25}{11}-\frac1v\right)
 \begin{pmatrix}d^2&dq\\dq&q^2\end{pmatrix}\right\rangle
 =
 \begin{pmatrix}
  12-44x+22y&50-22y\\
  50-22y&25x-41+22y
 \end{pmatrix}.
\]
Its determinant requires
\[
 22(71-19x)y\ge1100x^2-2104x+2992>0.
\]
Thus $71-19x>0$. Substituting the upper bound on $y$ forces
$15092x^2-28389x+13354<0$, impossible since the discriminant
is $-218951$. This proves the probability assertion.

By Corollary~\ref{cor:relative-repulsion} the omega-limit set of
each stated trajectory is compact and contained in $\mathcal B$.
A weak limit of time averages along a subsequence is an invariant
probability supported there, hence distinct from $\delta_E$.
Its support contains a point with $v<11/25$, proving the strict
excursion bound. On a compact invariant set with $v\le1$,
the derivative of $w-v/4$ is $w(v-1)\le0$ in physical time.
Its maximum and minimum are attained on backward and forward
half-orbits, respectively, where it stays constant. Thus $v=1$
and then $u=w=1$ on those half-orbits. The extrema agree,
so this holds on the entire set. This proves the upper excursion
by applying the argument to the omega-limit set. Finally every
point of $\mathcal G$ other than $E$ lies off $W^s(E)$ by
Theorem~\ref{thm:cs6-stable-escape}, which proves the last assertion.
\end{proof}

\subsection{Two winding numbers reduce the test to curves}
\label{sec:cs6-curve-test}

Work at CS6 in normalized coordinates and physical normalized time.
Write $\phi_t$ for the flow, $\Sigma=\{v=1,\ u>w\}$ and
\[
 D=\left\{(u,1,w):\frac{27}{40}\le u\le\frac{17}{4},\quad
       \max(3/8,19u/40)\le w\le37u/40\right\}.
\]
This is the pentagon of \eqref{eq:trapping-pentagon} under $(x,y,z)=(4u,2v,8w)$.
Interiors of section sets are taken in $\Sigma$. Let $P$ denote the
first upward return and $A_\Sigma=\bigcap_{n\ge0}P^n(D)$.

The full pentagon can be replaced by its boundary and a segment of
the tangency line. The key constraint comes from carrying a homology
relation forward with the attracting flow.

\begin{theorem}[A one-dimensional basin test at CS6]
\label{thm:cs6-curve-test}
Set
\[
 L=\{(a,1,a):a>0\},\qquad
 C=\partial D\ \cup\ \{(a,1,a):1\le a\le27\}.
\]
Then
\[
 \mathcal B=\mathcal A
 \quad\Longleftrightarrow\quad \mathcal B\cap C=\varnothing .
\]
\end{theorem}
\begin{proof}
The exact first-return reduction and validated exclusion
of both discriminants give a strict downward crossing on each flight
from $D$, followed by a transverse first contact from below, with no
other intervening contact with $v=1$. Thus $\mathcal A$ misses $L$,
and $\mathcal A\cap\Sigma=A_\Sigma\subset\interior D$. This proves
necessity.

Conversely suppose $\mathcal B$ misses $C$. It misses all of $L$.
Indeed $u<18.5$ by Theorem~\ref{thm:cs6-compact-amplitude}. For $a<1$
the point $(a,1,a)$ enters $u<1$, $v>u$, $w>u$ immediately in reverse
time $s$, since $(w-u)_s=2(1-a)>0$ there. In this chamber $u$ decreases
and $v$ increases, and on $w=u$ we have
$(w-u)_s=2v^2-3uv+u\ge u(1-u)>0$ for $v\ge u$.
Hence $u_s=2v(u-v)$ stays bounded above by a strictly negative
constant, impossible on a complete orbit in $\mathcal B$.

\paragraph{A restriction on loops near the attractor.}
Put $Y=O\setminus W^s(E)$. The stable set in $O$ is a properly
embedded smooth line. Locally at $E$ the two branches join along
the smooth stable manifold. Their other ends escape every compact
subset of $O$ by Theorem~\ref{thm:cs6-stable-escape}, and uniqueness
precludes self-intersections.
The open orthant minus $W^s(E)$ is path connected. Indeed the stable
set in the orthant consists of $E$ and two smooth orbit branches.
Given two points of the complement, the possible intermediate
vertices of a broken line whose first or second segment hits this
set lie in a null set. For either endpoint $x$ they are contained
in the union of the ray through $E$ and the images
\[
 (s,r)\longmapsto x+r(\gamma(s)-x),\qquad r\ge1,
\]
where $\gamma$ parametrizes a branch. Each parameter domain is a
countable union of compact rectangles, on which a smooth map into
$\R^3$ is Lipschitz and has image of zero volume by subdivision
into small squares. Choose a vertex outside these null sets in the
convex open orthant.

We claim that $H_1(Y;\mathbb Z)$ is
generated by one meridian, a small circle around this line in a
normal disk.

Indeed it suffices to treat smooth loops, by path connectedness and
smooth approximation in the open set $Y$. Fill a loop by a smooth
disk map $F$ in the convex orthant, using a radial cutoff to make the
map constant near the centre. An arbitrarily small translation makes
the disk transverse to the line while moving its boundary by a homotopy
in $Y$. To see this, for a smooth regular parametrization $\gamma$
of the line, apply Sard's theorem to
$(z,s)\mapsto\gamma(s)-F(z)$ on the open disk times $\R$.
The critical values have measure zero, and a regular value gives
the desired translation. The preimage of the line is then discrete
and compact, hence finite. Removing small disks about its points
expresses the boundary class as a sum of signed meridians, since
the normal projection in a local straightening chart is invertible
to first order at each puncture. Meridians along any compact subarc
are homologous up to sign by a thin normal cylinder. This proves
the claim.

Let $U=Y\setminus(\partial D\cup L)$, an open neighborhood of
$\mathcal B$. There is an open neighborhood $V$ of $\mathcal B$
with $\phi_t(V)\subset U$ for every $t\ge0$. Indeed a compact
neighborhood in $U$ is attracted uniformly by $\mathcal B$ by
Corollary~\ref{cor:relative-repulsion}, and finite-time continuity
and invariance allow shrinking it for the initial time interval.
Any two loops in $V$ have an integer homology relation in $Y$ with
coefficients not both zero. Its bounding singular chain has compact
support, hence flows into $U$ at some common positive time. The loops
move by homotopies in $U$ up to that time. Consequently the same
relation holds in $H_1(U;\mathbb Z)$.

\paragraph{Two counts of section crossings.}
On $U$ consider the two nonzero complex functions
\[
 f=d(u,w)+i(v-1),\qquad g=u-w+i(v-1),
\]
where
\[
 d(u,w)=\min\{u-27/40,\ 17/4-u,\ w-3/8,\ w-19u/40,\ 37u/40-w\}.
\]
Their winding numbers on loops give homomorphisms on
$H_1(U;\mathbb Z)$. Along a forward orbit arc with endpoints off
$v=1$, crossings of the positive real ray for $f$ count visits to
$\interior D$ and those for $g$ count visits to $\Sigma$. Each
crossing contributes $+1$, since $\dot v=4v(u-w)>0$ there.
The count uses only the sign change of the imaginary part, so the
corners in the minimum cause no ambiguity. A closing chord entirely
off $v=1$ contributes no ray crossing.

A periodic orbit in $\mathcal A$, based off $v=1$, gives a loop in
$V$ with winding pair $(k,k)$ for $k>0$. Such an orbit exists already
by the fixed point theorem for the continuous self-map $P$ of the
compact convex pentagon.
If $\mathcal B\ne\mathcal A$, some $x\in\mathcal B$ is outside the
basin of $\mathcal A$. Otherwise entry into the open trapping
neighborhood and compactness give uniform attraction of $\mathcal B$,
forcing equality by full invariance. This orbit never visits $D$,
since every point of $D$ returns to its interior and is attracted
to $\mathcal A$. By Theorem~\ref{thm:cs6-measure-excursion} it visits
both sides of $v=1$ arbitrarily late. All its contacts are transverse
because $\mathcal B$ misses $L$, so it has infinitely many upward
crossings, finitely many on each bounded time interval. Choose an
omega-limit point with $v<1$ and a small ball about it in
$V\cap\{v<1\}$. Two visits to this ball enclosing at least one
upward crossing give an orbit arc that closes by a chord in the
ball. Its winding pair is $(0,m)$ with $m>0$. The two pairs are
linearly independent, contradicting the homology relation in $U$.
This proves sufficiency.
\end{proof}

\begin{corollary}[A necessary boundary intersection]
\label{cor:cs6-boundary-history}
At CS6, $\mathcal G\cap\partial D\ne\varnothing$.
\end{corollary}
\begin{proof}
Suppose $\mathcal G$ misses $\partial D$. The first complex
function $d(u,w)+i(v-1)$ in the curve proof is then nonzero on
an open neighborhood of $\mathcal G$. A periodic orbit from a
fixed point of $P$ has winding one for this function. Fill the
orbit by a continuous disk in the convex orthant and flow the whole
disk forward for a common large time. By compact attraction its image
lies in that neighborhood. Its boundary is the same periodic orbit
with shifted phase, yet its winding must be zero since the nonzero
function extends over the disk. This contradiction proves
$\mathcal G\cap\partial D\ne\varnothing$.
\end{proof}

\subsection{The unstable manifold at the upper edge}

\paragraph{Coordinates for validation.}
We enclose sets by zonotopes $c+\sum_j[-1,1]g_j$ and integrate
backwards in normalized physical time in coordinates $(u,y,w)$,
where $y=\log v$. The field is
\[
 (2v(u-v),\ 4(w-u),\ w-uv),\qquad v=e^y .
\]
In the $(u,w)$ plane use the ordered vertices
\[
 (27/40,3/8),\ (15/19,3/8),\ (17/4,323/160),\
 (17/4,629/160),\ (27/40,999/1600).
\]
Number the edges from 0 to 4, starting each at its listed vertex
and ending at the next, cyclically. Use $v=1$ throughout the section.
Each binary address of length $n$ and value $j$ denotes the
closed affine parameter interval $[j,j+1]/2^n$. Initialize it by
its midpoint and one generator, the half difference of its endpoints.

\begin{lemma}[Localization and transversality]
\label{thm:cs6-slanted-crossing}
On edge $3$ put
\[
 X(p)=(u,1,37u/40),\qquad u=17/4-143p/40,\qquad 0\le p\le1.
\]
There exists a parameter
\[
 .9288110397081367<p_*<.9288110397081368
\]
such that $X(p_*)\in W^u(E)$, transversely to the edge. For every
$p_*<p\le1$, $X(p)$ has no complete positive past.
The orbit of $X(p_*)$ approaches
$\mathcal A$ forward in time and first meets $D$ at $X(p_*)$.
\end{lemma}
\begin{proof}[Computer-assisted proof]
Time $t$ runs backwards in normalized physical units. Put $x=u-1$,
$V=v-1$, $b=w-1$, $a=x+V$ and define
\[
 z=(8x-3V-4b)/11,\qquad R^2=2a^2-6ab+8b^2.
\]
Here $R$ denotes a norm, unrelated to the ratio used in the
amplitude estimate. We shall use the closed block
$|z|\le.004$, $R\le.02$ and the open region
\[
 \mathcal U=\{.87<u<1.08,\quad v>.85,\quad |w-u|<.11\}.
\]

\paragraph{Local exit directions.}
By inversion, $x=z+(3a+4b)/11$ and $V=-z+(8a-4b)/11$.
The dual norm bounds the two linear corrections by $.46R$ and
$.65R$, and $|b|\le.535R$. Thus the block lies in $\mathcal U$
and $|V|\le.017$. Direct differentiation gives
\[
\begin{aligned}
 z'&=4z+\frac{V}{11}\left(48z+\frac{-32a+60b}{11}\right),\\
 (R^2)'/2&=-R^2/2+
 V\left(-\frac{35a^2-142ab+164b^2}{11}+z(3a-8b)\right).
\end{aligned}
\]
The two linear forms $(-32a+60b)/11$ and $3a-8b$ have dual
norms below $2.2$ and $2.83$. The quadratic fraction is between
zero and $2R^2$, by positive definiteness of its numerator and of
$9a^2+10ab+12b^2$. Consequently $|z'-4z|<.0004$, and on $R=.02$
the radial derivative is at most
$-.01+.017(2\cdot.02+2.83\cdot.004)<0$.
The only exits are the two transverse $z$ faces. A trajectory
starting with $|z|>.002$ exits in finite time with that sign.
An orbit staying forever has a compact alpha-limit set in $v>11/25$,
which equals $\{E\}$ by Theorem~\ref{thm:cs6-measure-excursion}.

\paragraph{Transport of the full interval.}
Denote the two printed endpoints by $p_-,p_+$. The replay
\texttt{make basin} uses the logarithmic coordinates
and mean-value Taylor enclosure of Theorem~\ref{thm:cs6-full-basin}
below without signed shifts,
with 100-bit intervals, order 19 and coefficient 20 on the Picard
tube. For $p\in[p_-,p_+]$ a single generator in direction
$(1,0,37/40)$ represents the uncertainty in $u$.
All 256 tubes of length $1/32$ lie in $\mathcal U$ and the
time-eight endpoint is strictly inside the block. The two
singleton replays give $z>.002$ at $p_-$ and $z<-.002$ at $p_+$.
See \path{code/sage/check_slanted_crossing.py} and
\path{data/slanted_crossing.json}. The two first-exit classes are
disjoint and relatively open by strict transversality and inward
pointing on the radial face. They cannot cover the connected interval.
Choose a nonexiting $p_*$. Its past tends to $E$ and stays in
$\mathcal U$ throughout. Its forward orbit is precompact in the
positive orthant by absorption. Thus $X(p_*)\in\mathcal G$,
whereas compact invariance and $E\notin\mathcal B$ rule out
$X(p_*)\in\mathcal B$.

\paragraph{Comparison along the entire past.}
Use subscript $*$ for this reference trajectory and take $p>p_*$.
Let $U,V_m,W$ be the coordinatewise midpoints of the two states,
and set
\[
 d=u_*-u,\quad L=(v-v_*)/d,\quad M=(w_*-w)/d.
\]
Initially $d>0$ and $(L,M)=(0,37/40)$. Exact midpoint differencing
of the quadratic field gives
\[
\begin{aligned}
 d'/d&=H=2V_m+(4V_m-2U)L,\\
 L'&=4V_m(1-M)+4(W-U)L-LH,\\
 M'&=-V_m+UL+M(1-H).
\end{aligned}
\]
While both states are positive the rectangle $0\le L\le4$,
$-1.3\le M\le1$ is invariant. Indeed $V_m>.85$, $U<1.08$,
$W-U<.11+1.15d$, $0<d<1.08$ there. On the two $M$ faces
in descending order the derivatives are
\[
 1-3V_m+(3U-4V_m)L<0,\qquad
 1.6V_m-1.3+(5.2V_m-1.6U)L>0 .
\]
At $L=0$ the derivative is nonnegative, with equality only at
$M=1$ where $M'<0$. At $L=4$, using $U=u_*-d/2$ gives
\[
 L'\le-62.8V_m+32U+16(W-U)
 <-62.8\cdot.85+32\cdot1.08+1.76+2.4d<0.
\]
Since $H\ge1.7$, $d$ stays positive and must eventually exceed
the bound on $u_*$ if the second past is complete and positive.
This proves the exclusion and uniqueness of the nonexiting parameter.

The variational equation along the reference has the same formulas
with midpoints replaced by the reference state, $d=-\delta u$,
$L=\delta v/d$ and $M=-\delta w/d$. The edge tangent therefore
grows exponentially in reverse time. A vector tangent to $W^u(E)$
decays in that direction, by local hyperbolicity after the orbit
enters the local unstable disk for good. This proves transversality.
Finally $P(D)\subset\interior D$ and each flight from $D$ has
only the prescribed upward return. An earlier hit of $D$ would
therefore put $X(p_*)$ in its interior, a contradiction. Iteration
of the trapping return gives forward attraction to $\mathcal A$.
\end{proof}

\begin{proposition}[A transverse disk beyond the positive exit]
\label{prop:cs6-transverse-disk}
In the coordinates of Lemma~\ref{thm:cs6-slanted-crossing}, put
$y=(a,b)^T$ and use the norm $R(y)$ there. Define
\[
 \begin{aligned}
 K_0&=\{|z|\le.04,\ R(y)\le.06\},\\
 \Delta&=\{z=.476,\ R(y-y_*)\le.079\},\qquad
 y_*=(.0184609142,.0525017180)^T.
 \end{aligned}
\]
Every point on the positive face $z=.04$ of $K_0$ reaches $\Delta$
in finite reverse time, with $z$ strictly increasing.
If $\mathcal B\cap\Delta=\varnothing$, then
$\mathcal B\cap K_0=\varnothing$.
\end{proposition}
\begin{proof}[Computer-assisted proof]
On $K_0$ we have $|V|\le.079$. The physical reverse time
derivatives in Lemma~\ref{thm:cs6-slanted-crossing} give
\[\begin{gathered}
 |z'-4z|\le .079(48\cdot.04+2.2\cdot.06)/11<.015,\\
 R'\le-.03+.079(.12+2.83\cdot.04)<0
 \quad\text{on }R=.06.
\end{gathered}\]
Thus only the two axial faces allow exit. On the negative face
$u<1$, $v>u$ and $w>u$, since the dual norm bounds
$|x-z|$, $|V-x+2z|$ and $|b-x+z|$ by $.46R$, $.33R$ and
$.23R$, respectively. These inequalities exclude a complete
positive past by the reverse ordering argument of
Theorem~\ref{thm:cs6-stable-escape}. A past confined to $K_0$
has alpha-limit $\{E\}$ by Theorem~\ref{thm:cs6-measure-excursion}
since $v>11/25$.
Neither possibility occurs on the compact invariant set
$\mathcal B$, which omits $E$.

\paragraph{Passage with $z$ as independent variable.}
For the positive face use reverse time $d\sigma=v\,dt$ and dots
for $d/d\sigma$. With $e_2=(0,1)^T$ we obtain
\[
 B=\begin{pmatrix}-2&4\\-1&1\end{pmatrix},\qquad
 N=\frac{V(V-b)}{v},\qquad
 \dot y=By+e_2N,\qquad \dot z=Z=4z-4N/11.
\]
Choose a polynomial center $H=(H_1,H_2)^T$ in $z$. With primes
now denoting $z$ derivatives, put
\[
 \begin{aligned}
 V_0&=-z+(8H_1-4H_2)/11,\qquad v_0=1+V_0,\qquad
 q=e_2+4H'/11,\\
 C&=v_0(BH-4zH')+qV_0(V_0-H_2).
 \end{aligned}
\]
Starting from $H=0$, successively add
$z^i(4iI-B)^{-1}[z^i]C$ for $i=2,\ldots,16$, recomputing $C$
at each stage. Exact polynomial arithmetic checks that the
resulting $C$ vanishes through degree 16.

For $h=y-H(z)$, subtract the nonlinearities at $y$ and $H$
using $N=v-2-b+(1+b)/v$. The exact equation is
\[
 \dot h=Bh+qmh+C/v_0,\qquad
 k=1-\frac{1+H_2}{v_0v},\qquad
 m=(8k/11,-4k/11+1/v-1).
\]
In the inner product of $R$, the symmetric part of $B$ is
$-I/2$. For the rank-one term $qm$, take orthonormal coordinates
in this inner product. The two eigenvalues of its symmetric part
are $(mq\pm R(q)R^*(m))/2$, by trace and determinant, where
\[
 R^*(m)^2=m_1^2/2+2(m_2+3m_1/2)^2/7 .
\]
Consequently, wherever $R(h)>0$ and $Z,v_0>0$,
\[
 \frac{dR(h)}{dz}\le\frac{\lambda R(h)+R(C)/v_0}{Z},
 \qquad \lambda=\frac{mq+R(q)R^*(m)-1}{2}.
\]
At fixed $z$ this $\lambda$ is convex in $1/v$, since $m$ is
affine in that variable. Hence its maximum on a positive
$v$ interval is attained at an endpoint.

\paragraph{A piecewise linear bound.}
The replay \texttt{make basin} in
\path{code/sage/check_transverse_disk.py} uses 100-bit intervals
after expanding the polynomial defects exactly. Initialize
$r=.06055>.06+R(H(.04))$. For each $j=40,\ldots,475$ set
\[
 z\in[j,j+1]/1000,\qquad Y=r[.995,1.005].
\]
Enclose the solid tube of radius $\sup Y$ about $H$ using the
dual norm bounds $.46,.65,.535$ for the three coordinate
changes in $u,v,w$. Check positivity of all three coordinates
and $Z$. Bound $\lambda$ above by $\Lambda$ using both endpoint
expressions $v_0\pm.65Y$. Let $S$ be the interval upper bound for
$(\Lambda Y+R(C)/v_0)/Z$ and put
\[
 r_{\rm next}=10^{-10}
 \left(1+\left\lceil10^{10}(r+S/1000)\right\rceil\right)
\]
with upward rounding before the ceiling.
The replay verifies $|r_{\rm next}-r|<r/200$ and
$1000(r_{\rm next}-r)>S$ at every step. Thus the linear
interpolant stays in $Y$ and has strictly greater slope than
$R(h)$ at any contact. Induction excludes a first contact.
The tube is compact in the positive orthant and $Z$ is bounded
away from zero, so passage takes finite reverse time. At $z=.476$
the final radius plus $R(H(.476)-y_*)$ is below $.079$.

Full invariance now proves the conditional exclusion of $K_0$.
\end{proof}

\subsection{The basin in the open orthant}
\label{sec:cs6-full-basin}

\begin{theorem}[Positive basin of the CS6 trapping attractor]
\label{thm:cs6-full-basin}
At $(\alpha,\beta)=(2,4)$ the attractor obtained by suspending
$\bigcap_{n\ge0}P^n(D)$ satisfies $\mathcal A=\mathcal B$ and
\[
 \{x\in O:\operatorname{dist}(\phi_t x,\mathcal A)\to0
                  \text{ as }t\to+\infty\}=O\setminus W^s(E).
\]
Attraction is uniform on every compact subset of this complement.
The maximal compact fully invariant set in $O$ is the disjoint union
$\mathcal G=\mathcal A\mathbin{\dot\cup} W^u(E)$, where $W^u(E)$ consists of
points in $O$ admitting an entire positive past tending to $E$.
In particular every nonconstant trajectory from this unstable
manifold is attracted to $\mathcal A$.
\end{theorem}
\begin{proof}[Computer-assisted proof]
We verify $\mathcal B\cap C=\varnothing$ in
Theorem~\ref{thm:cs6-curve-test}. We use all five closed edges
and the full closed tangency segment from that theorem.

\paragraph{Order of the exclusions.}
Work in $(u,y,w)$ with $y=\log v$. For a terminal enclosure,
the following tests have the indicated numbers.
\begin{enumerate}
\item $464u-215v-200w<0$.
\item At least one of $u\ge18.5$, $y<-35$, $w\ge27$, $w\le0$.
\item $u<1$, $u<v$ and $u<w$.
\item The point lies in the interior of $K_0$ of
Proposition~\ref{prop:cs6-transverse-disk}.
\end{enumerate}
Tests 1 and 2 exclude membership in $\mathcal G$ by
Theorem~\ref{thm:cs6-compact-amplitude}, since $y<-35$ implies
$v<e^{-25}$. Test 3 also excludes
$\mathcal G$ by the reverse ordering argument of
Theorem~\ref{thm:cs6-curve-test}. We first use only tests 1--3
on a rectangle containing $\Delta$. This proves
$\mathcal G\cap\Delta=\varnothing$, so the transverse passage
proves $\mathcal B\cap K_0=\varnothing$. Only now do we use test 4
on the six segments. The distinction matters because $E\in
\mathcal G\cap K_0$.

\paragraph{The quantity preserved by transport.}
Let $S$ denote either fully invariant set. A step takes a set $X$
to an enclosure $X'$ that contains, for every $x\in X$, a point
of the same orbit. Then $X\cap S\ne\varnothing$ implies
$X'\cap S\ne\varnothing$. We can therefore adjust time differently
for different points, in either direction. No inference about a
common time of flight is needed. This removes much of the growing
uncertainty along the flow direction near a sharp pulse.

Use the zonotope representation and the reverse physical field
$f$ defined above. For each ordinary step
$h=2^{-k}$, $5\le k\le11$, verify a tube by strict Picard inclusion.
If $X$ is the initial interval hull, find positive widths $b_i$
with $Y=X+\prod_i[-b_i,b_i]$ and $h\sup_Y|f_i|<b_i$.
This works for both signs of time. For the ordinary step use
the degree-15 Taylor polynomial $P_h$ in scaled time evaluated
at one, its interval derivative on $X$, and coefficient 16 on
$Y$ for the remainder. For center $c$ and generators $g_j$ the
result is enclosed by
\[
 P_h(c)+\sum_j [DP_h(X)]g_j[-1,1]+T_{16}(Y).
\]
The auxiliary $v$ recurrence starts with $e^y$ and its first
variation with $e^y\delta y$. The logarithmic coordinate uses
$\dot y=4(w-u)$ throughout. Replace each interval coefficient by
its midpoint and accumulate all coordinate errors into three
axis generators. When there are more than 18 old generators, keep
the 12 of largest sup norm and add the absolute coordinate bounds
for the others to those same errors.

After each fifth step consider the following additional operation.
Choose real coefficients $\lambda_j$ to reduce the sizes of
$g_j+\lambda_j f(c)$. The implementation uses the negative
projection coefficients onto $f(c)$ after scaling the first and
third coordinates by $1/\max(1,|c_i|)$. Only the resulting finite
binary numbers matter. For $x=c+\sum_j g_j e_j$, $|e_j|\le1$,
choose $\theta=\sum_j\lambda_j e_j$. Verify a symmetric Picard
tube $Y$ with time bound at least $\sum_j|\lambda_j|$, skipping
this operation if it fails or the bound exceeds the binary64
approximation to $.2$ used by the program. Integration
along that point's orbit gives
\[
 \phi_{-\theta}x\ \in\
 c+\sum_j\bigl(g_j+\lambda_j[f(Y)]\bigr)e_j .
\]
Indeed the average of $f$ along the oriented segment lies in
the interval vector $[f(Y)]$ for either sign of $\theta$.
The zero shift is immediate. The preceding midpoint and error
rule gives a zonotope containing these points. Thus even a
noninjective choice of the shifts preserves the required implication.

\paragraph{Complete inputs and replay.}
For edges $0$ through $4$ use the vertex order given above,
with one shared generator
along each affine edge. Source 5 is $(a,1,a)$ for $1\le a\le27$.
For source 6 write $(\delta a,\delta b)=y-y_*$ in the transverse
coordinates of Proposition~\ref{prop:cs6-transverse-disk}, distinct
from the logarithmic coordinate used for integration. At $z=.476$
take
\[
 |c_1|=|\delta a-3\delta b/2|\le1/16,\qquad
 |c_2|=|\delta b|\le3/64.
\]
Since $R^2=2c_1^2+7c_2^2/2$, the rectangle contains the entire
radius $.079$ disk. The two affine directions in $(u,v,w)$ are
$(3,8,0)/11$ and $(8.5,8,11)/11$. For $\log v$ divide each
$v$ increment by the interval enclosing $v$ on the cell, by the
mean value theorem. The denominator is checked positive.

The binary addresses in \path{data/basin_transport.json} bisect
closed intervals, first coordinate then second alternately for
source 6. At depth $n$ an address with integer value $j$ occupies
$[j/2^n,(j+1)/2^n]$ in the ordered binary tree. Exact adjacency
from zero to one proves completeness, including both endpoints
of each cut. For rectangles this verifies a full tree of alternating
cuts. The recorded terminal counts and ordinary steps are
\[
\begin{array}{c|rrrr|r|r}
 \text{source}&1&2&3&4&\text{cells}&\text{steps}\\ \hline
 0&73&0&0&0&73&7889\\
 1&64&0&0&0&64&7773\\
 2&443&437&5&0&885&353610\\
 3&13&1728&43&53&1837&667026\\
 4&34&0&6&0&40&650\\
 5&0&675&0&6&681&144798\\
 6&0&9921&0&0&9921&3402707\\ \hline
 \text{total}&627&12761&54&59&13501&4584453
\end{array}
\]
Run \texttt{make basin}. The driver
\path{code/check_basin_transport.py} checks exact coverage, input
hashes and the restriction of test 4 to sources 3 and 5.
\path{code/reverse_transport.cpp} checks the partition again,
recomputes every shot from the address alone and must reproduce
the terminal and step counts. The implementation uses IEEE binary64
with gradual underflow, round to nearest, no contraction or
reassociation, rounding arithmetic endpoints outwards by one
representable step. MPFR evaluates exponentials and logarithms
with directed rounding at 64 bits and converts outwards.
The longest shot has 655 ordinary steps. All cells pass, so
the winding theorem gives $\mathcal B=\mathcal A$.

Corollary~\ref{cor:relative-repulsion} now gives the basin and
compact-uniform attraction. Every point of $\mathcal G\setminus
\mathcal B$ visits the smaller open ball of that proof at some
time by maximality of $\mathcal B$, hence tends backwards to $E$.
Conversely any such past, joined to its forward orbit,
has compact closure in $O$ by absorption, hence belongs to
$\mathcal G$. It cannot belong to $\mathcal B$ by compactness
and invariance. Finally $W^s(E)\cap\mathcal G=\{E\}$, proving the
last assertion.
\end{proof}

\begin{corollary}[Uniqueness of the compact boundary history]
\label{cor:cs6-unique-history}
At CS6, with $p_*$ as in Lemma~\ref{thm:cs6-slanted-crossing},
\[
 \mathcal G\cap\partial D=\{X(p_*)\},\qquad
 \mathcal G\cap L=\{E\}.
\]
Thus on either side of the crossing no other point of that edge
has a complete past contained in a compact subset of $O$.
\end{corollary}
\begin{proof}[Computer-assisted proof]
Only test 4 can leave a point of $\mathcal G$. On every one of
these 59 cells the verifier repeats the shot, requiring every
ordinary Picard tube and every accepted signed shift tube to lie in
\[
 \mathcal U=\{.87<u<1.08,\quad v>.85,\quad |w-u|<.11\}.
\]
There are 53 such cells on the upper edge and six on $L$.
The resulting segments of each actual orbit concatenate from
the initial point to a point of $K_0$. Their elapsed times may
reverse direction, but their union covers the interval between
the initial and final times by continuity.

Every point of $\mathcal G$ in $K_0$ stays there for its whole
past. The negative exit contradicts positive continuation, and
the positive exit leads to $\Delta$, which misses $\mathcal G$.
Also $K_0\subset\mathcal U$ since $|u-1|\le.0676$,
$|v-1|\le.079$ and $|w-u|\le.0538$ by the coordinate bounds in
Proposition~\ref{prop:cs6-transverse-disk}. Thus the whole past
of each candidate lies in $\mathcal U$, even if the net shift
from the initial point to $K_0$ were forward in time.

Compare two such pasts on the same segment, labelling the one
with larger initial $u$ by a star. In the midpoint equations of
Lemma~\ref{thm:cs6-slanted-crossing} we start with $d>0$, $L=0$
and $M=37/40$ on the upper edge or $M=1$ on the tangency line.
Here $L$ in the equations denotes the difference quotient.
Both pasts stay in $\mathcal U$, so $U<1.08$, $V_m>.85$ and
$W-U<.11$ throughout. These bounds give the same inward signs
on the comparison rectangle. In particular at $L=4$ we have
$L'<-62.8\cdot.85+32\cdot1.08+16\cdot.11<0$.
At $(L,M)=(0,1)$ we have $L'=0$, $M'=1-3V_m<0$ and
$L''=-4V_mM'>0$. Hence $d'/d\ge1.7$, impossible since $d<.21$.
The known crossing and the equilibrium supply the two representatives.
The rest of $L$ is excluded by the amplitude and ordering
arguments in Theorem~\ref{thm:cs6-curve-test}. A compact positive
past joined to its forward orbit has compact positive closure by
absorption, so the last assertion follows.
\end{proof}

\subsubsection{Independent verification by covering the exit face}
\label{sec:cs6-independent-basin}

There is a second computer-assisted proof of the exclusions in
Theorem~\ref{thm:cs6-full-basin} and
Corollary~\ref{cor:cs6-unique-history}. It bypasses the polynomial
passage, the disk $\Delta$ and the original partition. It uses
the same analytical bounds, local block, winding argument and
invariance under motion along each orbit.

\paragraph{Direct initial set.}
On the positive face $z=1/25$ put $c=a-3b/2$. Since
$R^2=2c^2+7b^2/2$, the whole face $R\le.06$ is contained in
\[
 |c|\le43/1000,\qquad |b|\le33/1000 .
\]
Substitute $a=c+3b/2$ in $u=1+z+(3a+4b)/11$,
$v=2+a-u$, $w=1+b$. Use the two half-widths as independent
generators and bound the slopes of $\log v$ by the reciprocal
of the positive range of $v$ on each rectangle. The other six
sources are the original segments of $C$.

\paragraph{A separate computation.}
The program \path{code/independent_basin.cpp} has no input files.
It trisects each segment four times and each rectangle coordinate
four times, then trisects any inconclusive cell, alternating the
rectangle coordinates. Each cut of $[i,i+1]/n$ uses all three
closed intervals $[3i+j,3i+j+1]/(3n)$ for $j=0,1,2$.
A branch unresolved at depth 30 aborts. The largest integer
needed for a midpoint at an accepted depth is below $2^{53}$
since $2\cdot3^{30}<2^{53}$. This establishes coverage by induction.

Write $\ell=\log v$. With coefficients in time scaled by the
step $h$, the new recurrence for $i\ge1$ is
\[
\begin{aligned}
 i\ell_i&=4h(w_{i-1}-u_{i-1}),&
 iv_i&=\sum_{j=1}^i j\ell_jv_{i-j},\\
 iu_i&=2h[v(u-v)]_{i-1},&
 iw_i&=h(w_{i-1}-[vu]_{i-1}).
\end{aligned}
\]
The second identity follows by differentiating $v=\exp\ell$.
First-order automatic differentiation over the initial box
evaluates the derivative of the degree-12 sum in $(u,\ell,w)$.
The sum at the center, its interval derivative on the box and
coefficient 13 on the strict Picard tube give the mean-value
enclosure as before. We keep at most 14 midpoint generators by
one-norm and box all discarded directions and coefficient errors.
Every fourth step the verifier tries to cancel the linear spread
in one coordinate $i$ by choosing time coefficients approximating
$-g_{j,i}/f_i$ at the center. Only a verified symmetric tube
justifies the shift. All decisions about step size, generator
ordering and the choice of coordinate are auxiliary.

To round outwards the program stores $[l,r]$ as $(-l,r)$,
rounds both components upward and forms all four products for
each extremum with signs applied before multiplication. Clang
uses strict binary64 arithmetic with contraction disabled. Each
worker checks directed rounding, including negated inexact
products and subnormal values. MPFI at 96 bits encloses
exponentials and logarithms with directed conversion to binary64.

\paragraph{Return to the claim.}
All 51043 face cells violate a compact bound after transport.
Consequently no orbit in $\mathcal G$ can leave $K_0$ through
that face. The opposite exit and radial boundary are handled by
the local inequalities of Proposition~\ref{prop:cs6-transverse-disk}.
The confined past tends to $E$, so $\mathcal B$ misses $K_0$.
Of the 5024 segment cells, 4976 exclude $\mathcal G$ directly.
The remaining 38 on the upper edge and 10 on the tangency segment
reach $K_0$ with all intervening tubes in $\mathcal U$. Thus
$\mathcal B\cap C=\varnothing$, and the comparison proves the
same uniqueness. Even without the narrow crossing bracket,
Corollary~\ref{cor:cs6-boundary-history} supplies existence on
the boundary. The bracket is needed to locate the point precisely.

Run \texttt{make basin} to repeat the whole
calculation and compare the per-source counts with
\path{data/independent_basin.json}. The 21517277 ordinary steps
count successful leaves only. The summary records the outcome,
and verification recomputes every enclosure from the source domains.

\subsubsection{Variation of the rates}
\begin{corollary}[Qualitative persistence of the basin description]
\label{cor:cs6-open-basin}
For all sufficiently nearby rates in the four-rate CS6 family,
the continued trapping attractor attracts precisely the positive
orthant minus the continued equilibrium's stable manifold, uniformly
on compact subsets of this complement. No numerical radius of this
neighborhood is asserted.
\end{corollary}
\begin{proof}
Work in normalized coordinates with parameters tending to $(2,4)$.
The positive coordinate scaling and time change depend continuously
on the four rates. The strict regular trapping return persists on
the fixed original section by Corollary~\ref{cor:robust-attractors}.
Transform this section and its pentagon with the rates.
Every transverse interior hit at the central
rates persists under joint small changes of initial state and rates.

Suppose equality fails along a sequence of nearby parameters.
For each choose a point in the corresponding $\mathcal B$ outside
the basin of the continued trapping attractor. Such a point exists
by compactness and full invariance as in the winding proof. Its
omega-limit set is a nonempty compact invariant subset of $\mathcal B$
avoiding the open basin. In particular it has no interior pentagon hit.
Fix a small closed ball about $E$ whose maximal invariant subset at
the central rates is $\{E\}$ and which has the same property for
all nearby rates. For example, in the coordinates $(z,y)$ of the
local block the derivative of $z^2-R(y)^2$ in reverse physical
time has quadratic part $8z^2+R(y)^2$. Uniform positive definiteness
persists by continuity, and the cubic remainder is uniformly smaller
on a sufficiently small ball. Extrema on a compact invariant subset
then force that subset to consist solely of $E$.

Choose a point outside the ball in each of these omega-limit sets.
By Theorem~\ref{thm:cs6-positive-attractor} their entire orbits
lie in a common compact box in $O$. Passing to a subsequence and
using continuous dependence on each fixed finite interval gives
a limiting complete orbit in $\mathcal G$ at the central rates
whose initial point is distinct from $E$. By
Theorem~\ref{thm:cs6-stable-escape} and Theorem~\ref{thm:cs6-full-basin}
it approaches $\mathcal A$, hence eventually crosses the pentagon
interior transversely. Indeed an open neighborhood of $\mathcal A$
has this future-hit property. This contradicts persistence of the
hit along the sequence. Apply Corollary~\ref{cor:relative-repulsion}
at the nearby rates to conclude.
\end{proof}

\subsection{The positive basin in a conservative mass class}

\begin{corollary}[A conservative cubic CS6 attractor]
\label{cor:conservative-cs6}
The ordinary mass-action network
\[
\begin{array}{rcll}
 2Y+S&\longrightarrow&X+2Y&\kappa=2,\\
 X+Y+S&\longrightarrow&2Y+Z&\kappa=1,\\
 Y+Z+S&\longrightarrow&Z+2S&\kappa=1/2,\\
 Z+S&\longrightarrow&2S&\kappa=1
\end{array}
\]
has four species, four reactions, rank three, conserved total
concentration, and reactant and product molecularity at most three.
For every $M\ge327$ the set $L_M(\mathcal A)$ is a compact
attractor relative to the mass class with a hyperbolic return
horseshoe and positive flow entropy. In the strictly positive part
of the class its basin is exactly
\[
 \left\{L_M(X): X\in O\setminus W^s(E),\
          \one^\top\phi_t X<M\ \text{for every }t\ge0\right\},
\]
where $X=(x,y,z)$, $E=(4,2,8)$ and $\phi_t$ refer to the original
three-species coordinates. The mass bound is sufficient.
\end{corollary}

\begin{proof}
The CS6 column sums are $(1,1,-1,-1)$, so this is exactly the
$q=1$ lift of Proposition~\ref{prop:exact-conservative-lift}.
On $s=M-x-y-z$, its reduced field is
$s(2y^2-xy,xy-yz/2,xy-z)$.
The rank is three, so the mass class is the entire mass simplex.
By Theorem~\ref{thm:cs6-compact-amplitude}, everywhere on
$\mathcal G$ we have
\[
 x+y+z=2(u+v)+2u+8w<2\cdot37+2\cdot18.5+8\cdot27=327.
\]
Compactness gives a positive slack even at $M=327$. On the compact
suspension over $A_\Sigma$ the change of clock therefore preserves
the return, its hyperbolic horseshoe and positive entropy.
The same strict slack holds on a neighborhood of $\mathcal A$.
There is a smaller neighborhood whose entire forward image stays
there. Indeed take a compact neighborhood in the original basin,
use uniform attraction from Theorem~\ref{thm:cs6-full-basin}
for large times and continuity on the remaining finite interval.

In lifted time $r$ the projected solution is $\phi_{t(r)}X$ with
$t(0)=0$ and $t'(r)=M-\one^\top\phi_{t(r)}X$. The fourth
concentration remains positive for every finite $r$ since its
derivative has that concentration as a factor. If the original
orbit first touches the mass plane at finite time $t_*$, then
$t(r)$ increases to $t_*$, since a smaller limit would give a
strictly positive limiting speed. The lifted orbit then approaches
the face $s=0$, disjoint from $L_M(\mathcal A)$. Otherwise the same
argument gives $t(r)\to\infty$, and attraction is equivalent to
attraction in the original coordinates by the affine graph map.
Theorem~\ref{thm:cs6-full-basin} gives exactly the stated set.
\end{proof}

Different total masses cannot approach this same lifted attractor.
The conserved-mass direction supplies no additional hyperbolicity.

\section{Structure of the trapping attractor}
\label{sec:structure}

\begin{theorem}[An obstruction from the signs of both multipliers]
\label{thm:cs6-no-line}
Let $P$ be the CS6 upward first return on the trapping pentagon $D$,
$A_\Sigma=\bigcap_{n\ge0}P^n(D)$ and $\mathcal A$ its flow suspension.
The section attractor is connected and cellular, meaning that it is the
intersection of nested closed topological disks, each in the interior
of its predecessor. There is no continuous field of unoriented lines
$E_x\subset T_x\Sigma$ on $A_\Sigma$ with $DP(x)E_x=E_{P(x)}$.
In particular $P$ has no nontrivial dominated splitting on $A_\Sigma$.
The derivative flow on the ambient tangent bundle modulo the flow
direction over $\mathcal A$ has no continuous invariant line either.
Even the full tangent flow has no nontrivial dominated splitting.
The full attractor is neither uniformly hyperbolic nor singular
hyperbolic with a nonzero strong bundle, in either time direction.
These conclusions persist for all sufficiently close positive rate
vectors. At CS6 they transfer to the cubic lift on each fixed
mass class $M\ge327$.
\end{theorem}

\begin{proof}
By Theorem~\ref{thm:chaotic-attractor} the return $P$ is regular,
injective and strictly trapping on $D$. Theorem~\ref{thm:validated-period-four}
locates a period-four saddle $q\in\interior D$ with both
multipliers of $DP^4(q)$ strictly negative. These are computer-assisted
premises. Each $D_n=P^n(D)$ is a closed disk since $P^n$ embeds $D$.
Local invertibility and strict trapping give $D_{n+1}\subset\interior D_n$.
Their intersection is connected by nested compactness, contains the
periodic orbit, and every open neighborhood of it contains some $D_n$.

We first show that each continuous map $z:A_\Sigma\to S^1$ has a continuous
real argument. Cover $A_\Sigma$ by finitely many open balls $B_i$ centered
at $x_i\in A_\Sigma$ such that $|z(x)-z(x_i)|<1/2$ on $A_\Sigma\cap B_i$.
On their union average the complex numbers $z(x_i)$ with weights
$\operatorname{dist}(x,\R^2\setminus B_i)$ divided by the sum of those
weights. The resulting continuous function $g$ satisfies $|g-z|<1/2$
on $A_\Sigma$, so $g$ is nonzero on some $D_n$.
On this disk $g/|g|$ has a continuous argument. Indeed, contract the disk
to a point and run the contraction backwards, starting with a constant
argument. Uniform continuity allows a finite subdivision of time such that
the successive unit complex ratios all have positive real part, so one
can add their principal arguments continuously. On $A_\Sigma$ the ratio
$z/(g/|g|)$ also has positive real part. Adding its principal argument
gives the claimed lift.

Identify the section plane with $\mathbb C$. For each line $E_x$ let
$z(x)=v^2$ for either unit vector $v$ along it. This is continuous
independently of the sign choice. Halving its continuous argument gives
a continuous unit vector $e(x)$ along $E_x$. Invariance would imply
\[
 DP(x)e(x)=c(x)e(Px)
\]
with $c$ continuous and nowhere zero. Connectedness makes its sign
constant. Thus $\prod_{j=0}^3 c(P^jq)>0$ would be an eigenvalue of
$DP^4(q)$, contrary to the two negative multipliers. A nontrivial
dominated splitting on this surface would provide such a line.

The field $f$ never vanishes on the compact suspension. Along the
section, $T\Sigma$ identifies with the quotient by $\R f$. The derivative
of the event map differs from the derivative at fixed flight time by
a vector parallel to $f$ at the target. An invariant normal line would
therefore induce the excluded line on the section. A uniformly contracted
or expanded invariant tangent line projects to a normal line, since
$D\phi_t f(x)=f(\phi_t x)$ has norm bounded above and away from zero.
Uniform hyperbolicity would give such a line by the saddle dimensions.
In dimension three a singular hyperbolic splitting with a one-dimensional
strong direction would also give one, for either time orientation.
Even a two-dimensional uniformly contracting bundle is impossible at
the saddle, which has only one contracting multiplier in either direction.

A nontrivial dominated splitting of the ambient three-dimensional
tangent flow would have a one-dimensional extremal summand, combining
adjacent summands if necessary. On $A_\Sigma$ its line is orientable.
Indeed, repeat the averaging construction with the orthogonal projectors
onto the lines, using operator norm error less than $1/4$. The average
has a simple top eigenvalue separated from the others by a positive
gap on some $D_n$, by the Rayleigh bounds and compactness. Its top
line has a continuous unit lift over this disk. To see this, subdivide
a contraction from a point as above so consecutive projectors differ
by less than $1/2$, and successively project and normalize. Finally
project onto the given line on $A_\Sigma$ and normalize, which is
possible since the average has Rayleigh quotient below $1/4$ on
the orthogonal complement of that line and above $3/4$ along it.
The scalar transport under the derivative at each return time has
constant sign as before. After four returns the eigenvalue on the
line must be positive. The three eigenvalues there are the two
negative multipliers and the flow eigenvalue $1$. A dominated
extremal line must have strictly smallest or largest modulus by
iteration around the orbit, excluding $1$.

Corollary~\ref{cor:robust-attractors} preserves the disk construction.
The period-four saddle continues in the interior and its distinct negative
multipliers stay negative after shrinking the rate neighborhood.
For the conservative lift the return is affinely conjugate on the fixed
mass class and the new clock stays bounded positively on the tube.
The same section and quotient arguments apply within that class.
\end{proof}

\begin{theorem}[An indecomposable continuum in the section]
\label{thm:cs6-indecomposable}
The closure $H$ of the global unstable curve of $q$ for $F=P^4$
is a nondegenerate compact connected subset of $A_\Sigma$ which
cannot be written as a union of two proper compact connected subsets.
Local connectedness of $A_\Sigma$ fails at every point of
$\bigcup_{j=0}^3P^jH$, and likewise along the corresponding flow
orbits. These conclusions persist for sufficiently close positive
rates. At CS6 they transfer to the cubic lift on each class $M\ge327$.
In fact $H$ is a proper subset of $A_\Sigma$ by
Theorem~\ref{thm:cs6-trapping-cycles} below.
\end{theorem}
\begin{proof}
By Corollary~\ref{cor:attractor-dimension}, $A_\Sigma$ has zero area.
First, a compact connected subset $C$ of $A_\Sigma$ containing
the endpoints of a smooth regular embedded arc in $A_\Sigma$ must
contain the whole arc. Otherwise choose a small rectangle around
an omitted interior point, disjoint from $C$, meeting the arc in
one graph. Choose two points off $A_\Sigma$ on opposite sides in
the rectangle, possible by zero area. Join them by a segment
in the rectangle crossing the graph once transversely, shrinking
the two open choices around a short normal segment if necessary.
The difference of continuous arguments of the two displacement
vectors on $A_\Sigma$ is a continuous argument of their complex
ratio. On $C$ the ratio avoids the negative real ray since that
ray corresponds to the joining segment. Hence the difference
agrees with the principal argument up to a single multiple of
$2\pi$ on $C$. Along the arc the ratio crosses the negative ray
exactly once transversely, changing this multiple between the
endpoints. This contradiction proves the assertion.

Use $F=P^4$ and the certified transverse homoclinic orbit of $q$.
A small closed local unstable arc $J$ about $q$ is contained in $A_\Sigma$.
Indeed, all its backward $F$-iterates stay on $J\subset D$, and forward
trapping supplies every intermediate $P$-phase. The arcs $F^m(J)$
are embedded, nested and contained in $A_\Sigma$.
Write $W=\bigcup_{j\ge0}F^jJ$.
The nested embedded arcs make $\overline W=H$ a continuum. On each
of the two intrinsic arms from $q$, every tail is dense in $H$.
Here are details. In local coordinates straightening the stable
and unstable axes, $F(a,b)=(aA(a,b),bB(a,b))$ with
$A<-\lambda<-1$ and $|B|<\theta<1$. Choose a small rectangle
whose image stays in the chart. A sufficiently late transverse
homoclinic iterate on its stable axis supplies a compact subarc
$L\subset W$ crossing that axis in the rectangle, disjoint from
$J$. This subarc spans some horizontal interval $[-e,e]$.
Successive images contain subarcs spanning the horizontal interval
with half-width multiplied by $\lambda$ until the rectangle width
is reached, then spanning that full width at each later step.
Indeed the two endpoints map to opposite sides, the vertical
coordinate contracts, and one retains the portion between the last
and first hits of the two target sides within the image. Thus these
subarcs have vertical size and distance to the horizontal axis
bounded by a constant times $\theta^n$ at step $n$.

For $y\in W$ choose $N$ with $F^{-N}y$ in the interior of the local
horizontal segment. For every sufficiently large $n$, $F^{n+N}L$
has a point approaching $y$, by matching that horizontal coordinate
and applying $F^N$. These images miss any fixed $F^jJ$ eventually,
since $F^{-1}J\subset J$ on $W$. Their arms alternate because
the unstable multiplier is negative. This proves tail density.

Any compact connected $C\subset A_\Sigma$ containing a relatively
open piece of $H$ therefore contains points arbitrarily far along
both intrinsic arms. The arc assertion forces $W\subset C$, hence
$H\subset C$. Two proper subcontinua cannot cover $H$, since the
complement in $H$ of either would give the other nonempty interior.
At each point of $H$ choose a neighborhood with closure missing
another point of $H$. A connected relative neighborhood inside it
would contradict the same assertion upon taking its closure.
The section homeomorphism and local flow products give the other
phases and the flow claim.

Strict trapping, the transverse homoclinic and the negative unstable
multiplier persist. Zero section area also persists. In original
rates $(a,b,c,d)$, the divergence equals $(\log y)^{\boldsymbol\cdot}
-by-d$. The flux density $2(bx-cz)$ on $y=2$ stays positive
on $D$, and the weighted area factor over a return is
$\exp(-\int(by+d)\,dt)$ by Liouville's formula. It is uniformly
below one on the compact section. The fixed-mass conjugacy and
positive change of time preserve the topological conclusions.
\end{proof}

\section{Entropy and recurrence inside the CS6 attractor}
\label{sec:cs6-inner}
The basin theorem concerns the entire suspension $\mathcal A$.
To locate the entropy within it we separate two outer periodic
orbits from four cyclically permuted components. In this section
$B$ denotes the union of those components.

\subsection{Two nested trapping cycles disprove transitivity}
\label{sec:cs6-trapping-cycles}

Write $P$ for the upward return to $y=2$ in the original coordinates,
$D$ for the trapping pentagon and
$A_\Sigma=\bigcap_{j\ge0}P^jD$. We use the regular
first return on a neighborhood of $D$ and its period-four saddle $q$.

\begin{theorem}[Nested trapping cycles]\label{thm:cs6-trapping-cycles}
There are four pairwise disjoint closed convex polygons $K_i$
and two disjoint closed convex polygons $J_j$ inside $\interior D$ with
\[
 P(K_i)\subset\interior K_{i+1},\quad
 P(J_j)\subset\interior J_{j+1},\quad
 K_i\subset J_{i\bmod 2},\qquad q\in\interior K_0
\]
(indices modulo four and two, respectively). In particular, setting
\[
 B_i=\bigcap_{n\ge0}P^{4n}K_i,\qquad
 C_j=\bigcap_{n\ge0}P^{2n}J_j,\qquad
 B=\bigcup_i B_i,\qquad C=\bigcup_j C_j,
\]
we have $B\subsetneq C\subsetneq \mathcal A_\Sigma$. Both $A_\Sigma$ and $C$
have relatively open wandering subsets. Neither they nor their
suspensions are topologically transitive or support a full-support
invariant probability. The four translates $P^iH$, $0\le i<4$, of
the unstable closure in Theorem~\ref{thm:cs6-indecomposable} are
pairwise disjoint, with $P^iH\subset B_i$.
\end{theorem}

\begin{proof}[Computer-assisted proof of the inclusions]
The exact definitions are the six lists in the field
\path{replay.polygons} of \path{data/cyclic_trap.json}, in order
$K_0,K_1,K_2,K_3,J_0,J_1$. Each integer triple $(a,b,c)$ means
$ax+bz\le c$. The lists give the boundary lines in cyclic order.
The target \texttt{cycles} runs
\path{code/cyclic_trap.cpp} and \path{code/check_cyclic_trap.py}.
Successive line intersections have positive determinant and satisfy
every nonincident inequality strictly. Exact rational checks place
the vertices inside $D$, separate each pair within a cycle by a
facet, and verify nesting, allowing equalities on shared edges.
They place the full candidate box of $q$ and the two initial
symbol rectangles of the covering paths below strictly inside $K_0$.

On each edge the parameter interval $[0,1]$ is divided into 32 closed
equal pieces. An inconclusive piece is bisected, both children
are required, and failure at denominator $2^{30}$ stops the proof.
For each piece a single shared interval parameter multiplies its
half-edge vector. We use $u=x/4$, $l=\log(y/2)$ and $w=z/8$.
With $v=\exp l$ the reverse field is
\[
 R=(2v(u-v),4(w-u),w-uv).
\]
The integrator is the interval arithmetic and Taylor code of
\path{code/independent_basin.cpp} through its bundle implementation.
It uses upward-rounded binary64 operations on pairs of negated lower
and ordinary upper endpoints, with outward MPFI exponential bounds.
For a bundle $b+\sum_i\alpha_i d_i$, $|\alpha_i|\le1$, its box $X$
is inflated to a tube $U$ with
$X+[-h,h]R(U)\subset\interior U$. This bounds the solution in both
directions by the first-exit argument.

Forward steps use signed reverse time $-h$. The recurrence computes
the degree-twelve time Taylor polynomial by equating coefficients in
the three equations and $v'=vl'$. It evaluates the polynomial at
the base and transports the directions by its interval derivative on
$X$, valid by the mean value formula. The degree-thirteen coefficient
on $U$ bounds the Taylor remainder after multiplication by the signed
step to that power. When recentring coefficients at floating-point
midpoints, all residuals and discarded directions are added as
independent coordinate intervals.

The forward section speed in $l$ is $g=4(u-w)$. Any tube that can
meet $l=0$ with $g\ge0$ must have $\inf g>0$ or the piece is retried
after subdivision. The initial step leaves upwards. Subsequently a
strictly increasing step starting above zero is harmless. One starting
below can be continued if its endpoint is strictly below. A start
straddling zero on such a step is rejected. For the possible return
from below choose a time within the step and enclose a two-sided
tube about that time with radius $r$, $\inf g>0$ and
$\sup |l/g|<r$ using the centred bundle's $l$ and the tube's $g$.
The unique zero on this tube is after the step start, since both
the step and the tube are increasing and the start is below zero.
Thus this is the first subsequent upward crossing.

For $j=u,w$, with $m_j=R_j(U_{\rm event})/g(U_{\rm event})$, the
event coordinate lies in
\[
 b_j+b_l m_j+\sum_i[-1,1](d_{ij}+d_{il}m_j).
\]
Indeed the signed reverse flight to the section is $l$ divided by
the mean forward speed there, and the change is this time times
the mean reverse velocity. Testing every target inequality strictly
on the resulting $(4u,8w)$ intervals proves the boundary inclusions.
Each nonconstant affine target functional composed with $P$ has
nonvanishing gradient by local invertibility. Its extrema on the
source polygon lie on the boundary, proving the full inclusions.
\end{proof}

\begin{proof}[Dynamical consequences]
Each nested intersection is a nonempty cellular continuum.
The map $P$ permutes the four $B_i$ and the two $C_j$ in order.
They attract their respective closed polygons under the appropriate
iterates, by nested compactness. Brouwer applied to $P$ on $D$
and $P^2$ on $J_0$ gives orbits of least period one and two.
The former avoids both $J_j$, and the latter lies in $C$ and
avoids every $K_i$. These prove both strict inclusions.
Every point of the unstable curve of $q$ has sufficiently deep
$P^4$-preimages in $K_0$, so forward trapping and closure give
$H\subset B_0$. The entire transverse homoclinic orbit is there
in the corresponding phases. The horseshoe construction can be
made inside this open trapping neighborhood by taking sufficiently
small local rectangles along that orbit and the saddle.

For $X=A_\Sigma$ take $V=J_0\cup J_1$, and for $X=C$ take
$V=\bigcup_i K_i$. In the first case connectedness of $A_\Sigma$,
and in the second connectedness of $C_0$ containing both $q$ and a
period-two point, show that $X$ meets $\partial V$ and its interior.
Since $P(V)\subset\interior V$, the relatively open set
\[
 U=X\cap(\interior V\setminus P(V))
\]
is nonempty by connectedness of the same continuum. It is wandering
since every positive iterate lies in $P(V)$. Recurrence rules out
full support. The suspension has a wandering open flow box over $U$
for all sufficiently large times, by the bounded return time.
For nontransitivity directly, choose a small open box over the
interior of $V$ and another over its exterior, both away from the
roof seam. No forward orbit from the first reaches the second.
Indeed, no orbit can be dense even in both time directions together.
It meets the section subset $U$ at most once, while $U$ contains
disjoint nonempty relatively open pieces since the relevant
continua are nondegenerate. A dense orbit would have to meet both
corresponding short boxes. The two section systems obey the same
argument.
\end{proof}

The strict mapping inclusions and saddle location persist for
sufficiently close rates by uniform continuity of the regular return
and hyperbolic continuation. The same nontransitivity conclusions
follow there. No numerical radius is asserted. To pass from the
outer basin to the inner one we will classify the orbits that
avoid the smaller polygons.

\subsection{A shorter covering path and the period spectrum in the four bands}
\label{subsec:cs6-short-loop}

Write $F=P^4$, $B_i=\bigcap_{j\ge0}F^j(K_i)$ and
$B=\bigcup_{i=0}^3B_i$ for the four cyclic disks above. Let $\mathcal A_{\rm in}$
be the suspension of $B$ with the original CS6 return times.
A shorter path through the existing covering data increases the entropy
bound and determines every possible least section period in $B$.

\begin{theorem}\label{thm:cs6-short-loop}
On a compact invariant subset of $B_0$, $F$ has the two-sided path shift
of the following graph as a continuous factor.
\[
 a\longrightarrow a,b,\qquad
 b\longrightarrow c,\qquad c\longrightarrow d,\qquad
 d\longrightarrow a,b.
\]
Every periodic path admits a periodic realization of the same least
$F$-period. The least $P$-periods in $B$ are exactly $4,8,12,16,\ldots$.
In the original clock,
\[
 h_{\rm top}(\phi_1|_{\mathcal A_{\rm in}})\ge s_0>0.025426.
\]
Here $s_0$ solves $\exp(-s_0R_a)+\exp(-s_0R_b)=1$ with $R_a,R_b$
the upper time sums over the short and long loops below. This gives
no physicality conclusion for the invariant measure used in the proof.
\end{theorem}

\begin{proof}
\emph{The four states.}
Here an h-set is a closed parallelogram with specified affine
coordinates and positive radii. Its two unstable edges are the
faces at the extreme values of the first coordinate, its entry
edges those at the extremes of the second.
The recorded h-set $N$ has radii $0.03,0.006$, a centre near $q$, and a
fixed frame near the eigendirections of $DP^4(q)$. All centres, frame columns, and radii mean the
exact binary64 numbers read by the verifier; they do not presume an exact
eigenframe or the exact location of $q$. Two disjoint source h-sets $S_A,S_B$
have the same frame and stable radius as $N$. Their unstable coordinate
intervals lie strictly inside that of $N$ and are separated by more than
$0.01364$. The small stable offsets of their centres are retained.

For $a\in\{A,B\}$ (path labels only) the certificate supplies twelve one-return coverings
\[
 N_{a,0}=S_a\Longrightarrow_P N_{a,1}
 \Longrightarrow_P\cdots\Longrightarrow_P N_{a,11}
 \Longrightarrow_P N.
\]
Every source h-set is inside $D$, every image is strictly inside $D$, and
each map is a regular first upward return. Each covering is verified by
opposite exits of the unstable edges and strict stable containment of the
whole source image.

Denote the sets along the two paths by
$A_j$ and $D_j$ for $0\le j\le12$, with $A_{12}=D_{12}=N$.
Here $D_j$ denotes a node of the second path only.
Let
\[
 a=A_4,\quad b=D_0,\quad c=D_4,\quad d=D_8.
\]
Keep legs $4$ through $7$ of the first path and all twelve legs
of the second. Each state begins four successive first returns.
The exact audit in \path{code/check_short_loop.py} checks the corners
of all four parallelograms against the defining half-planes of $K_0$.
All are strictly inside $K_0$. The respective open intervals for
$1000z$ are
\[
 (3120,3137),\quad (3144,3156),\quad
 (3077,3090),\quad (3390,3500).
\]
Thus the four states are pairwise disjoint.

\emph{Changing the terminal sets.}
Only the targets of legs $A_7\to A_8$ and $D_{11}\to N$ need to change.
For either old target $T$ and either new target $S=a,b$, the two frames
are identical. Write $(u_0,v_0)$ for the displacement of the centre
of $S$ from that of $T$, in the common unstable and stable coordinates.
Write $r_u,r_s$ for the two radii. The requisite strict inequalities are
\[
 |u_0|+r_u(S)<r_u(T),\qquad |v_0|+M_T<r_s(S).
\]
Here $M_T$ bounds the absolute stable image coordinate in the old frame
whenever the absolute unstable image coordinate is at most $r_u(T)$.
The original opposite exits therefore still hold. Over the horizontal
interval of $S$, the stable image coordinate in its own frame is strictly
internal. First contract the vertical image coordinate to zero at fixed
horizontal coordinate in this frame, then interpolate horizontally to
a signed linear expansion with the same opposite exits. This homotopy
misses the entry faces and keeps both exit edges outside the target.

For $A_8$ take the whole-image bound $M_{A_8}<0.000277$.
For $N$ the recorded whole-image bound on the second path exceeds
$0.00329$, too large to justify the change to $a$.
Instead use the recorded
\path{max_abs_stable_entry_set_only}, which gives $M_N<0.002130$.
Indeed, in \path{code/capd/verify_covering_chain.cpp} each accepted
cell whose unstable image interval meets $[-r_u(N),r_u(N)]$ contributes
both absolute stable endpoints to this maximum. The contact test
includes equality. Recursive subdivision retains the accepted leaves,
and the worker reports combine by maxima. Every point over the new
horizontal interval is covered by one of the counted cells.

The verifier first checks the original chain certificate and its
frozen certificate hash. It solves the two-coordinate systems for
the offsets and checks both inequalities for all four pairs with exact
binary rationals. The margins and dependencies are recorded in
\path{data/short_loop.json}. This deduction uses the original CAPD
enclosures and the separate cyclic trapping certificate.

\emph{Coding.}
Replace each symbol in a path by its four successive source h-sets,
using the retargeted last leg when necessary. The covering theorem
\cite[Cor.~12]{ZgliczynskiGidea2004}
provides a full orbit for every bi-infinite path and a periodic orbit
for every periodic path. All four-step nodes are in $K_0$, including
those at negative times, hence in $B_0$. The set of realizing pairs
of orbits and paths is closed in the compact product of $B_0$ and the
path space, with the orbit represented by its time-zero point.
The disjointness of the states makes the projection to the points
one-to-one. The other projection therefore gives the claimed continuous
factor on the compact set of realizing points. In particular a shorter
period of a realizing point would shorten its path.

Every period in $B$ is a multiple of four by the disjoint cyclic disks.
For each $n\ge3$ the repeated block $bcd\,a^{n-3}$ has least path
period $n$ since $b$ occurs once per block. The orbit of $q$ supplies
least $P$-period four. We prove the remaining least period eight by
fixed point index.

\emph{The missing doubling.}
For $G=F,F^2$, the fixed points in $K_0$ are interior and finite.
Indeed, $G$ is analytic near $K_0$ by analytic dependence and transverse
return. At each fixed point $0<\det DG<1$ by the telescoping flux
formula, so $I-DG$ has rank at least one. At any accumulation point
one component of $I-G$ cuts out a regular analytic arc. The other
component vanishes identically along the arc by one-variable analyticity.
The nonisolated locus, if nonempty, is consequently a compact
one-manifold without boundary. A circle in it bounds a Jordan disk
in the convex $K_0$. Since $G$ embeds $K_0$ and fixes the circle
pointwise, it maps the disk onto itself. This contradicts strict
contraction of the positive weighted area $(2x-z)\,dx\,dz$.

Every local fixed point index is in $\{-1,0,1\}$. In the singular case,
use a regular component of $I-G$ as a coordinate, giving locally
$(u,v)\mapsto(u,h(u,v))$ up to coordinate changes. Replacing the
second component by $h(tu,v)$ for $1\ge t\ge0$ preserves the isolated
zero, reducing the degree up to sign to that of a scalar function.
The sum of indices is one for each $G$, by straight homotopy inside
$K_0$ to a constant in its interior.

At a fixed point $x$ of $F$, if $I+DF(x)$ is invertible, the index
for $F^2$ equals the index for $F$ times
$\operatorname{sign}\det(I+DF(x))$. Indeed, near $x$,
\[
 y-F^2y=\left[I+\int_0^1DF\big(Fy+t(y-Fy)\big)\,dt\right](y-Fy).
\]
The bracket can be deformed to its invertible value at $x$ on a small
neighborhood. If the sign is negative then the two multipliers of
$F$ are negative since their product is positive, and the original index
is $+1$. If $I+DF(x)$ is singular, both multipliers are again negative
and the original index is $+1$. Thus none of the old indices increases.
At the certified flip saddle $q$ the index drops from $+1$ to $-1$.
Equality of the two totals forces a new fixed point of $F^2$ of least
$F$-period two. Its whole periodic orbit lies in $B$.

\emph{Entropy in flow time.}
For $R_a$ sum the four upper flight bounds on $A_4,\ldots,A_7$.
For $R_b$ sum those on $D_0,\ldots,D_{11}$. The exact sums are
\[
 R_a=\frac{34179835717861321}{2251799813685248},\qquad
 R_b=\frac{100856296029927071}{2251799813685248}.
\]
For $s=0.025426,0.025427$ and $x=sR_i$, bound $e^x$ below by
its degree-32 Taylor sum and above by adding $x^{33}/(33!(1-x/34))$.
Reciprocation and summation in rational arithmetic give values
strictly above and below one, respectively. The sum is strictly
decreasing in $s$.

Set $p=e^{-s_0R_a}$, $t=e^{-s_0R_b}$, so $p+t=1$.
At either branching state choose $a,b$ with probabilities $p,t$.
The remaining transitions are deterministic. The stationary law in
the order $a,b,c,d$ is $(p,t,t,t)/(p+3t)$. Lift this stationary
Markov measure through the factor to an $F$-invariant probability
$\mu$ by lifting finite atomic approximations, passing to a weak
limit and averaging the iterates. With $T_4=\sum_{j=0}^3T\circ P^j$,
\[
 h_\mu(F)\ge\frac{-p\log p-t\log t}{p+3t},\qquad
 \int T_4\,d\mu\le\frac{pR_a+tR_b}{p+3t}.
\]
The three equal weights on $b,c,d$ account for all twelve flights of
the long loop. Average $\mu$ over the four $P$-phases. By conjugacy
on the phase images, entropy affinity and the power rule, the entropy
of this average for $P$ is $h_\mu(F)/4$ and its mean roof is
$\int T_4\,d\mu/4$. The suspension entropy formula \cite[Thm.~4.1.4]{FisherHasselblatt2019} gives an invariant flow probability
on $\mathcal A_{\rm in}$ with time-one entropy at least $s_0$.
The variational principle completes the proof.
\end{proof}

\subsection{The period-eight saddles and the cyclic interval test}

\begin{theorem}\label{thm:eight-flip}
In $B$ there is exactly one least-period-four orbit of $P$
and there are exactly three least-period-eight orbits. All are
hyperbolic saddles. On the latter three the respective traces of
$DP^8$ belong to $(-6,-5)$, $(3,5)$ and $(-4,-2)$.
\end{theorem}
\begin{proof}[Computer-assisted proof]
We give the cyclic interval test for the first of the three
period-eight orbits. We then enclose every possible itinerary
and apply the test to the remaining boxes.

Use eight closed squares $X_i$ in the original $(x,z)$ section,
indexed modulo eight. Their centres $c_i$ are the integer pairs
\texttt{center\_1e12} in the first eight legs of \path{data/eight_cycle.json}
divided by $10^{12}$. Their radii in the maximum norm are $2^{-23}$,
except for $2^{-21}$ at $i=7$. The checker verifies
$X_i\subset\interior K_{i\bmod 4}$ and separates $X_0$ and $X_4$
in height. It encloses
\[
             e_i=P(c_i)-c_{i+1},\qquad DP(X_i)\subset D_i
\]
where $D_i$ is an interval matrix. Containment of the entire image
$P(X_i)$ in $X_{i+1}$ is unnecessary.

\emph{Tangent enclosure.}
The target \texttt{cycles} uses
\path{code/check_eight_cycle.cpp} to extend the interval return
calculation in $(u,\ell,w)=(x/4,\log(y/2),z/8)$.
Write $V$ for the reverse velocity and $g=4(u-w)$ for the forward
speed of $\ell$. As before, only a two-sided tube with $g>0$ and
a strict bracket certifies the first upward crossing. For an
integration step let $L$ bound the maximum row sum of absolute
Jacobian entries on the full tube. If $|h|L<1/2$, the variational
integral equation bounds the fundamental matrices $Y(s)$ throughout
that step by $2$ in the induced maximum norm.

Differentiate the Taylor coefficients of the fixed-time flow through
degree twelve by automatic differentiation. To bound the remainder
apply Taylor's theorem to $Y$ itself. If $C_{13}$ denotes the
order-thirteen state coefficient including the factor $h^{13}$,
each entry of the remainder lies in the corresponding enclosure
of
\[
                    DC_{13}(\phi_s x)\,Y(s)
\]
for intermediate times, with the time direction chosen for the step.
Indeed the order-thirteen time derivative at an intermediate state
must be differentiated through the flow to that state. Thus twice
the absolute row sum bound for $DC_{13}$ on the tube suffices for
each entry in that row. Propagate both initial section columns by
these fixed-time derivative matrices. On the final event tube of
time radius $r$ the remaining evolution differs from the identity by
at most $2rL$ with $rL<1/2$. For the resulting column $b$ at fixed
time, implicit differentiation of $\ell=0$ gives the section column
\[
      \bigl(4(b_u+b_\ell V_u/g),\,8(b_w+b_\ell V_w/g)\bigr).
\]
The centres use separate first returns. Integer endpoints round
residuals and derivatives outwards on grids of steps $10^{-14}$
and $10^{-8}$ respectively.

\emph{The cyclic solve.}
For any choice of real matrices $A_i\in D_i$, solve
$h_{i+1}=A_i h_i+e_i$ cyclically. Starting at $i$, eight substitutions
give $(I-M_i)h_i=v_i$, where $M_i$ and $v_i$ are the linear and
constant parts of the composed affine maps. The rational interval
calculation in \path{code/check_eight_cycle.py} checks for every $i$
\[
 \det(I-M_i)>0,\qquad
 \|(I-M_i)^{-1}v_i\|_\infty<\operatorname{rad}(X_i),\qquad
 -6<\operatorname{tr}M_i<-5 .
\]
The cyclic solution is unique and continuous in the matrices.

For $t_i\in X_i-c_i$ take
$A_i=\int_0^1 DP(c_i+s t_i)\,ds$.
The resulting map $t\mapsto h$ sends the closed product of the
centred squares strictly inside itself. Brouwer's theorem gives
a fixed point and the integral formula gives
$P(c_i+t_i)=c_{i+1}+t_{i+1}$. Two such solutions would give a
nonzero solution of the homogeneous cyclic equations with the
derivatives averaged between corresponding points, contradicting
invertibility. The separated phases force least period eight.
At this orbit use the actual derivatives as $A_i$. The trace bound
and the positive determinant below one from the flux identity
prove the multiplier assertion.

\emph{Exhaustion at period four.}
A four-cycle visits $K_0,K_1,K_2,K_3$ in order. With subscripts modulo
four, its phase $i$ belongs to $P(K_{i-1})$. To enclose this disk,
take horizontal slices. At every height $z$ with a nonempty
slice the two extreme $x$ values lie on $P(\partial K_{i-1})$, since
$P$ is open on the interior. This remains true for disconnected slices.
Subdivide the polygon edges and enclose their returns by the
interval method of Section~\ref{sec:cs6-outer-index}. For each closed height bin in the range of $K_i$,
take the interval hull of the $x$ projections of all returned boxes
whose $z$ projections meet the bin. The resulting rectangles cover
every possible phase-$i$ point. Only bins with no such boxes can be
discarded.

Now subdivide the remaining rectangles in each phase and enclose the
first return on each entire child. The initial interval bundle takes
separate generators in the two coordinate directions. Four Newton
updates refine only the trial contact time, clipped to the current
step. The same two-sided tube test still proves the crossing. An
inconclusive enclosure requires further subdivision or failure.
Draw an arrow from each child to every next-phase child meeting its
return enclosure, including contacts at the boundary. Keep precisely
the vertices on closed walks of length four. Every actual four-cycle
remains covered, by choosing a child containing each of its four
points. False arrows may enlarge this cover.

The target \texttt{cycles} runs
\path{code/check_four_cycle.cpp}, which repeats this operation
for subdivision scales $2^{-5}$ through $2^{-34}$ and records the
counts in \path{data/four_cycle.json}. It checks that all surviving
phase-zero rectangles lie strictly inside
\[
 10^{-10}\bigl([27654582289,27654582294]\times
                 [31290936048,31290936053]\bigr).
\]
This rectangle lies in the original candidate box of
\path{code/capd/period4_certificate.json}. The interval Gaussian
elimination in \path{code/capd/verify_period4.cpp} succeeds on the
interval matrix enclosing $DF-I$ throughout that box. In particular
every matrix in this enclosure is nonsingular. Two distinct fixed
points would give a singular mean of $DF-I$ on their joining segment,
which belongs to the same enclosure. Thus the already validated
fixed point $q$ is unique. The four disjoint bands therefore contain just one four-cycle.

\emph{Exhaustion at period eight.}
The target \texttt{cycles} runs \path{code/check_eight_complete.cpp}, which starts with the
horizontal slice cover just constructed.
In band $i$ change the coordinates of each initial rectangle to
$(v,z)=(x-k_i z,z)$ by interval operations, with $k_i$ given
by the binary64 literals $.4,1.35,.43,1$ in band order.
The oblique coordinates keep the narrow images resolved.
In the variables $(u,\ell,w)$ of the tangent calculation,
a generator in $z$ of radius $d$ now starts as
$(k_i d/4,0,d/8)$. At the terminal event let $k$ be the
\emph{next} slope. For the first coordinate use the linear
functional $L(u,\ell,w)=4u-8kw$. With $V$ and $g$ as in
the cyclic test above, the terminal projection encloses
\[
 L(\xi)+\ell(\xi)L(V)/g
\]
using the full terminal tube for the velocity and speed.
Indeed signed reverse time to the root is $\ell(\xi)$ divided
by the mean forward speed. Apply the functional with this
interval coefficient to the base and to every generator before
bounding the sum. The second coordinate remains $8w$ with its
usual event correction.

At each scale $2^{-j}$ for $5\le j\le28$ bisect the surviving
rectangles until the width tests and first-return enclosures
succeed. Include every edge to a next-band rectangle meeting the
image enclosure. To keep exactly those edges lying on some
closed walk of length eight, start separately at each vertex in
band zero. Compute its reachable vertices in layers zero through
seven, and in layer eight mark just this starting vertex. In
descending layer order mark a reachable vertex whenever an edge
from it reaches a marked vertex of the next layer. Retain all
such edges, taking the union over starts. Forward reachability
and the backward test give both directions of this criterion.
Discard vertices with no retained incoming edge. Intersect every
remaining rectangle with the coordinate hull of the image
enclosures on its retained incoming edges. Each actual cycle
with period dividing eight remains covered, since it supplies
a closed walk at each subdivision, including for points on split
edges.

Convert survivors back to $(x,z)$, order by lower $z$ endpoint
within each band, and group consecutive rectangles by extending
the current hull whenever the next height interval meets its
height interval enlarged by the binary64 literal $.001$ on each
side. There are seven hulls per band. On each hull enclose one
more first return. It meets only one possible successor hull.
The successor function has eighth power the identity, and on
the band-zero labels $0,\ldots,6$ in height order its fourth
power is $i\mapsto6-i$. This supplies an upper bound on possible
itineraries.

For existence and uniqueness enlarge to disjoint squares inside
the respective bands, checking containment of every hull in its
corresponding square. The radii by band are
$2^{-24},2^{-22},2^{-24},2^{-21}$. The checker chooses centers
by one auxiliary cyclic linear solve at the hull midpoints, using
midpoints of derivative and residual bounds. Only the subsequent
interval solve at these new centers is used for proof.
Apply the cyclic solve above to each
ordered string of eight squares. In forming the inverse use
\[
 \det(I-M)=1-\operatorname{tr}M+\prod_{j=0}^7\det A_j,
 \qquad M=A_7\cdots A_0 .
\]
This avoids the cancellation from computing the determinant
of the enclosed product. Every denominator excludes zero and
every correction has maximum norm strictly smaller than the
corresponding radius. The same Brouwer and mean derivative
arguments therefore give exactly one orbit point per label.
The three exchanged pairs have least period eight. Label three
returns to itself after four steps, so uniqueness for the repeated
string gives period four. The verified trace intervals in order
of the three pairs starting at $0,1,2$ give the claimed types
by the positive determinant below one. The period-four cycle
is already known to be a saddle. Every periodic sink in $B$
must therefore have least section period divisible by four
and at least twelve.
\end{proof}

\subsection{The outer saddles and almost sure entry into the inner trap}
\label{sec:cs6-outer-index}

Set $J=J_0\cup J_1$ and $K=\bigcup_iK_i$ as in
Theorem~\ref{thm:cs6-trapping-cycles}. On $A_\Sigma$ the return
is a homeomorphism. Define
\[
 R_1=\{x\in A_\Sigma:P^nx\notin\interior J\ \forall n\in\mathbb Z\},
 \quad
 R_2=\{x\in C:P^nx\notin\interior K\ \forall n\in\mathbb Z\},
 \quad R_4=B .
\]

\begin{theorem}\label{thm:cs6-outer-index}
The union of the three disjoint compact invariant sets $R_j$ contains
all chain recurrent points of $P$ on $A_\Sigma$. Every full orbit in $A_\Sigma$ outside their union goes from
a lower subscript to a higher one, in the sense of its alpha and
omega limits. Each $R_j$ contains a hyperbolic flip saddle of least
period $j$. For $j=1,2$ the certified saddles satisfy, respectively,
\[
 -4<\operatorname{tr}DP<-3,\qquad
 -2<\operatorname{tr}DP^2<-3/2,\quad 0<\det DP^2<1/2 .
\]
In either outer set $R_1,R_2$ the certified orbit alone accounts
for the full fixed point index of every iterate.
\end{theorem}

\begin{proof}
Membership in each of $J,K$ can change only from outside to inside.
A point meeting the boundary enters the interior at the next step.
Full orbits confined to $J$ are precisely those in $C$, and those
confined to $K$ are precisely those in $B$. Thus the three constant
membership patterns give exactly the three stated sets. The limiting
patterns at either end of a switching orbit place its limit sets in
the corresponding sets, by closedness of the traps and of the
complements of their interiors, and invariance of the limit sets.

For a switch into $V=J$ or $K$ take a point $z$ on the orbit outside
$V$ with a forward iterate in $\interior V$. By continuity every
sufficiently accurate pseudo-orbit from $z$ enters $V$ by that iterate
and then stays there by the positive trapping margin. A returning
chain could be repeated indefinitely, a contradiction. Chain recurrence
is invariant under this homeomorphism by uniform continuity of its
iterates, so the entire switching orbit is excluded. The same margin
prevents a chain class from meeting different pieces.

For the computer-assisted part apply the cyclic solve of
Theorem~\ref{thm:eight-flip} separately to the last three legs
of the same replay, numbered from zero. Leg $8$ closes on itself
in $\interior D$, while legs $9,10$ close in order in
$\interior J_0,\interior J_1$. All three radii are $2^{-23}$.
The same strict inverse and correction tests give uniqueness in
these boxes. The checker verifies the stated traces and the upper
bound on the two-leg determinant by rational interval arithmetic.
The periodic flux bound gives $0<\det DP^j<1$. In each case the
characteristic polynomial is negative at $-1$ and positive at zero,
giving a flip saddle. Disjoint phases force the indicated least
periods and exclude the next trap. The saddle $q$ supplies $j=4$.

For $P^n$ the index sums in $D,J,K$ are respectively
$1,2\mathbf{1}_{2\mid n},4\mathbf{1}_{4\mid n}$. Indeed each
returning polygon contributes one by straight homotopy to a constant
and the other phases have no fixed points. Every fixed point is
interior to any trap it meets. Finiteness and local indices in
$\{-1,0,1\}$ follow by the analytic arc and weighted area argument
of Theorem~\ref{thm:cs6-short-loop} on $D$. Subtracting consecutive
totals gives the index sums in $R_1,R_2$. For $j=1,2$ these equal
\[
 j\mathbf{1}_{j\mid n}-2j\mathbf{1}_{2j\mid n},
\]
exactly the contribution of the certified period-$j$ flip.
\end{proof}
This separates at least three chain classes. We now determine
the outer sets by interval exclusion.

\begin{theorem}\label{thm:cs6-outer-two-complete}
The full survivor set $R_2$ consists of the certified period-two
orbit. Every point in $J$ either enters $\interior K$ or converges to
that orbit. The second alternative has zero section area.
\end{theorem}
\begin{proof}
Use coordinates $(z,h)=(z,x-2z/5)$ on phase zero and
$(x,l)=(x,z-3x/4)$ on phase one. All the polygon image bounds
below are checked by \path{code/check_outer_two.cpp} using the same
interval first returns as the cyclic trapping proof. Only edges need
checking. Indeed each source polygon is contained in $\interior D$
by vertex tests and a nonconstant affine functional composed with
the local diffeomorphism $P$ has no interior extremum. Edges are
bisected until every required strict inequality holds on each piece.

On $P(J_1)$ the replay gives $10000z-1100x>27705$. Together with
strict membership in $J_0$, the sides of $K_0,K_2$ therefore confine
phase zero of $R_2$ to $1.45<h<1.53$ and
\[
 z\in I=[3.633,3.789]\quad\text{or}\quad z\in I_+=[5.220,5.320].
\]
Indeed $z\le3.633$ implies $z<3.257+.13x$, placing the point in
$\interior K_0$, and $3.789\le z\le5.220$ implies
$3.346+.145x<z<4.446+.22x$, giving $\interior K_2$.

For $h\in[1.45,1.53]$ the rectangle with $z\in I_+$ maps to
$4.04<x<4.35$, $6.03<z<6.49$, hence $2.75<l<3.47$.
The closed $(x,l)$ rectangle with those bounds maps to $z<5.220$.
The rectangle with $z\in I$ maps to
$10.80<x<12.10$, $4.23<l<4.31$. This latter closed rectangle
maps to $1.474<h<1.500$, $z<5.220$. Every survivor has predecessors
of both phases, so $I_+$ disappears and the latter bounds apply throughout.

Write $(Z,U)$ and $(X,V)$ for the deviations in these respective
coordinate systems from the centers on legs $9,10$ of the cycle
replay. For precision, use the binary midpoints computed by the
checker after transforming the centers. The preceding bounds give
\[
 |Z|<.1,\qquad |U|<.018,\qquad |X|<.71,\qquad |V|<.043.
\]
The two outer strips $|X|\ge .5$ in this last rectangle map to
$|Z|>.1$, so $|X|<.5$ on survivors.

Start with $r=.1$ and put $r'=.85r$ at each step. The replay uses
the binary64 literals and upward-rounded products as exact cutoffs
in this iteration. Assume $|Z|\le r$, $|U|\le .18r$,
$|X|\le5r$. On the first rectangle the replay gives
\[
 |V\circ P|<.25r<.31r',\qquad
 |Z|\ge r'\ \Longrightarrow\ |X\circ P|>5r .
\]
Thus $|Z|<r'$ and $|V|<.31r$ on survivors. On the rectangle
$|X|\le5r$, $|V|\le.31r$ it gives
\[
 |U\circ P|<.025(5r)<.18r',\qquad
 |X|\ge 5r'\ \Longrightarrow\ |Z\circ P|>r' .
\]
Both implications use separate closed strips of opposite signs,
with a fixed sign of the outgoing coordinate on each strip.
This proves the induction. Once $r\le2^{-19}$, the checker verifies
containment in the two original $(x,z)$ boxes of radius $2^{-16}$
about the rational centers.

Apply the tangent enclosure of the eight-cycle proof on those boxes.
For any two surviving orbits, integrate the derivative along their
joining segment separately in each phase. In coordinates $(x-3z/8,z)$
the product of the two resulting mean matrices has entries
$\left(\begin{smallmatrix}a&b\\c&d\end{smallmatrix}\right)$ with
$|a|+|b|<1/4$ and $-d-|c|>11/10$ by the interval product check.
Let $M$ be the supremum of the maximum norm of their phase-zero
differences over all integer times for $P^2$. The first components
are bounded by $M/4$ because every difference has a predecessor.
If $M>0$, a sequence of second components approaches $M$ in absolute
value, and the next differences exceed $M$ by the second row bound
and uniform boundedness of the matrices. Thus $M=0$. The certified
orbit supplies existence.

Finally every forward orbit in $J$ avoiding $\interior K$ has its
omega limit in $R_2$ by compactness and strict trapping. The stable
set of the flip saddle has area zero, being covered by countably many
inverse images of its one-dimensional local stable manifolds under
local diffeomorphisms.
\end{proof}

\begin{theorem}\label{thm:cs6-outer-one-complete}
The full survivor set $R_1$ consists of the certified fixed saddle.
The points of $D$ which never enter $\interior K$ are exactly the
stable sets in $D$ of the period-one and period-two saddles. They
have zero planar area. Every other orbit has distance to $B$ tending
to zero.
\end{theorem}

\begin{proof}[Computer-assisted proof]
Subdivide the polygon edges and enclose the first return on
each piece by the interval method of Section~\ref{sec:cs6-trapping-cycles}.
For the outer pentagon
a step meeting the section with ambiguous speed sign is halved
before trying the event test. The enclosures of $P(\partial D)$
cover the extremes in $x$ of every horizontal slice of $P(D)$,
even for disconnected slices, since $P$ is open on the interior.
For each closed height bin of width $1/8$ from $3$ to $32$,
take the hull of the horizontal projections of the returned boxes
meeting that bin. Keep the resulting rectangle unless the hull is
empty or the whole rectangle lies in $\interior J_i$ for some $i$.
The resulting cover contains $R_1$ since $R_1\subset P(D)$.

Refine by the following rule. For each rectangle $X$ check
$X\subset D$ and enclose $P(\partial X)$ by subdivision of its
four edges, or enclose $P(X)$ in one return. For every current
target rectangle $Y$, take the horizontal hull of all returned
boxes meeting its height range and intersect it with the horizontal
projection of $Y$. This interval times the height range covers
$P(X)\cap Y$. If for every $Y$ the intersection rectangle is empty
or wholly in the interior of a single $J_i$, discard $X$ since
it cannot contain a point of $R_1$. Previously discarded targets
can be omitted. For every surviving target halve its height range
and intersect its horizontal range on each half with the new
horizontal hull from all surviving sources meeting that half.
Again remove empty rectangles and those strictly trapped in a
$J_i$. The induction uses $P(R_1)=R_1$ in both directions. All
interval contacts count, including contacts on bin boundaries.

The directed-rounding replay in \path{code/check_outer_one.cpp}
checks eventual containment in the
square of radius $2^{-14}$ about the rational fixed-point centre
of Theorem~\ref{thm:cs6-outer-index}. The tangent enclosure on
that whole square, after the shear $(x,z)\mapsto(x-z/2,z)$,
gives for its matrix entries
$\left(\begin{smallmatrix}a&b\\c&d\end{smallmatrix}\right)$
the strict inequalities
\[
 |a|+|b|<3/4,\qquad -d-|c|>3/2 .
\]
These hold also for each mean matrix on a segment between two
survivors by convexity. Take the supremum $M$ of the maximum norm
of the differences between their two full orbits in these coordinates.
Every first coordinate difference is bounded by $3M/4$ by using
its predecessor. If $M>0$ the second differences approach $M$ in
absolute value on some sequence. Their successors then exceed $M$
in absolute value by the second row inequality and uniform boundedness
of the matrices, a contradiction. This proves uniqueness.

A forward orbit avoiding $\interior J$ has omega limit contained
in $R_1$ and thus converges to the fixed saddle. Theorem~\ref{thm:cs6-outer-two-complete}
applies after entry into $J$. Conversely neither outer saddle can be
approached by an orbit entering $K$, since $K$ is compact and forward
invariant and excludes both orbits. The two stable sets have zero area
by the local stable manifold theorem and nonsingularity of every
finite return. The last assertion follows by nested compactness.
\end{proof}

\begin{corollary}\label{cor:cs6-entrance-tail}
Write $\mathcal O_1,\mathcal O_2$ for the two outer saddle orbits.
Then
\[
 A_\Sigma=B\,\dot\cup\, W^u(\mathcal O_1)\,\dot\cup\,W^u(\mathcal O_2).
\]
There are constants $c,C_*>0$ such that the first entry time
$\tau(x)=\inf\{j\ge0:P^jx\in\interior K\}$ satisfies
\[
        \operatorname{area}\{x\in D:\tau(x)\ge n\}\le C_* e^{-cn}.
\]
\end{corollary}
\begin{proof}
Every point of $A_\Sigma\setminus B$ has alpha limit one of the
outer orbits by Theorem~\ref{thm:cs6-outer-index} and the two
survivor calculations. Conversely the global unstable curves lie
in $A_\Sigma$ by forward trapping, and their alpha limits exclude $B$.

Take disjoint small open boxes about the three outer saddle points,
with closures in $\interior D\setminus K$, so that any transition
between boxes follows the prescribed orbit in order. For an orbit
of period $j$, take affine eigenvector coordinates $(u,s)$ for
$P^j$ at each phase, with $u$ unstable. On a sufficiently small
convex box the derivative maps $|\Delta s|\le|\Delta u|$ into
itself and expands $|\Delta u|$ by a factor $\lambda>1$. The same
holds for means of these matrices along segments in the box,
since all are close to the same diagonal matrix. Use the smallest
of the three expansion factors. For two starting points in a
common box with the same $s$ and staying in the union for $L$
successive observations, apply this estimate every $j$ steps.
Their initial $u$ separation is at most the box width times
$\lambda^{-\lfloor(L-1)/j\rfloor}$. Integration in $s$ and summation
over the three boxes bound the area of all such starts by
$C_0 e^{-aL}$ for some $a>0$.

Every point of $D$ outside $\interior K$ and the three boxes has
a wandering neighborhood relative to $D$. Outside $A_\Sigma$ a
neighborhood misses $P^kD$ for some $k$, and can be shrunk to avoid
its first $k$ positive images by nonperiodicity. Inside $A_\Sigma$
the point switches into $V=J$ or $K$. At an earlier or equal
iterate it was outside $V$, so its present position misses $P^m V$
for some $m\ge0$ by injectivity. Some later iterate is in
$\interior V$, and all sufficiently late images of a small neighborhood
therefore lie in $P^m V$. Again shrink for the finitely many earlier
images. A finite cover of the compact remainder by such neighborhoods
bounds the number of visits to it by a constant $N$.

Thus a segment of length $n$ avoiding $\interior K$ has at most
$N+1$ runs in the boxes. If their start times and lengths are
$t_i,L_i$, then $t_i\le N+\sum_{j<i}L_j$. Choose $b\ge0$ with
$(\det DP)^{-1}\le e^b$ on $D$. For $n>N$, set
$H=\max_i(aL_i-bt_i)$ and $S_i=N+\sum_{j\le i}L_j$. Then
\[
 S_i\le(1+b/a)S_{i-1}+H/a,\qquad S_0=N .
\]
Since $n\le S_{\rm last}$, some run has $aL_i-bt_i\ge c_0n-C_1$
for constants $c_0>0,C_1$. For each possible such pair $(t_i,L_i)$,
pullback by the embedding $P^{t_i}$ bounds its starting area at
time zero by $C_0e^{bt_i-aL_i}$. Summing over at most $(n+1)^2$
pairs and decreasing the exponent gives the stated estimate.
\end{proof}
The conclusion locates almost all forward orbits asymptotically in
$B$. It leaves the distribution of their visits within $B$ open.

\begin{corollary}\label{cor:cs6-entropy-location}
The least section periods in $A_\Sigma$ are $1,2$ and all
positive multiples of four. Moreover
\[
 h_{\rm top}(\phi_1|_{\mathcal A})
 =h_{\rm top}(\phi_1|_{\mathcal A_{\rm in}})\ge s_0>0.025426 .
\]
\end{corollary}
\begin{proof}
A periodic orbit cannot switch traps, so the survivor calculations
and Theorem~\ref{thm:cs6-short-loop} give the period list.
Each point outside $B$ and the two outer cycles has a wandering
section neighborhood as in Corollary~\ref{cor:cs6-entrance-tail}.
A short flow box over it cannot return at arbitrarily large times.
By recurrence, every ergodic time-one probability therefore gives
full mass to $\mathcal A_{\rm in}$ or to one of the two outer flow orbits.
On a periodic orbit the time-one map is a circle rotation of zero
entropy. The variational principle gives the equality.
\end{proof}

\begin{corollary}[Positive basin of the inner CS6 attractor]
\label{cor:cs6-inner-basin}
Let $\Gamma_j$ be the flow orbit through $\mathcal O_j$ for $j=1,2$.
The basin in $O$ of the inner suspension $\mathcal A_{\rm in}$ is
\[
 O\setminus\bigl(W^s(E)\cup W^s(\Gamma_1)\cup W^s(\Gamma_2)\bigr).
\]
It is open and of full volume in $O$, with uniform attraction on
compact subsets. This description holds for all sufficiently close
positive rates, using the same polygons and the continued saddles.
\end{corollary}
\begin{proof}
Each orbit in the outer basin eventually crosses $\interior D$.
Indeed its omega limit is nonempty, compact and invariant in
$\mathcal A$, so contains a section point of
$A_\Sigma\subset\interior D$. A short flow box about that point
is visited at arbitrarily late times, giving a transverse crossing.
Theorem~\ref{thm:cs6-outer-one-complete} now gives either entry
into $\interior K$ or convergence on the section to one of the
two saddle orbits. The bounded continuous return time and continuous
dependence on the compact flight tube transfer both alternatives
to the flow. The three exceptional invariant sets are compact and
disjoint from $\mathcal A_{\rm in}$, which excludes their stable
sets from the inner basin. Theorem~\ref{thm:cs6-full-basin} exhausts
the remaining possibilities. Entry into $\interior K$ persists on
a neighborhood of each initial condition. Nested compactness gives
uniform convergence from $K$ under iteration, hence uniform attraction
on compact subsets of the basin by a finite cover of transverse
entry neighborhoods. The exceptional manifolds have dimensions one,
two and two by hyperbolicity, hence zero volume.

For nearby rates use Corollaries~\ref{cor:robust-attractors}
and~\ref{cor:cs6-open-basin} and the strict polygon inclusions.
In the fixed compact regions $D\setminus\interior J$ and
$J\setminus\interior K$ the maximal full invariant sets at the
original rates are exactly $\mathcal O_1$ and $\mathcal O_2$.
For either region, every full orbit at nearby rates must lie in
any prescribed neighborhood of the corresponding saddle orbit
once the perturbation is sufficiently small. Otherwise shift
violating orbits to put an outside point at time zero and extract
a diagonal limit in the compact region over all integer times.
Uniform convergence of the returns gives a forbidden full orbit
at the original rates. Choose disjoint small phase neighborhoods
where only the continued saddle can stay for all time. Such
neighborhoods follow from the local stable and unstable manifold
theorem for the first and second iterates, respectively, with
transverse local intersection persisting under $C^1$ perturbation.
The same forward limit and entry argument now applies. This proof
gives no explicit radius.
\end{proof}

For quadratic CS6, Theorem~\ref{thm:cs6-full-basin} identifies the
basin in the open orthant, including uniform attraction on compact
subsets of that basin. The closed orthant contains an unbounded
equilibrium ray $\{(x,0,0):x\ge0\}$, which precludes a compact
global attractor there. The radius $2^{-50}$ in
Theorem~\ref{thm:rate-box-horseshoe} applies to the horseshoe.
Corollary~\ref{cor:cs6-open-basin} supplies no numerical radius
for the basin description. The entropy estimate uses the original
CS6 clock and does not transfer numerically to the conservative lift.

\clearpage
\part{Analytical realization and open questions}
\label{part:general}
\section{Analytical attainment with four reactions}
\label{sec:analytic-attainment}

Plesa~\cite[Thm.~4.2 and App.~G]{Plesa2025mapping} controls
dimension and degree in chemical embeddings of robust dynamics.
His subsequent work~\cite[Thm.~4.1 and Cor.~4.1]{Plesa2025chaos}
gives a conditional quadratic embedding for one quadratic monomial
and a cubic construction from the Lorenz attractor.

Here the reaction count is fixed. Theorem~\ref{thm:sparse-realization}
uses $d+1$ reactions for approximation in rank $d$, allowing extra
species, high orders and a change of clock. We next keep three
species and obtain uniformly hyperbolic shifts. Finally the pulse in
Section~\ref{sec:27a-analytical-pulse} keeps both sides bimolecular
for 27a and also gives the counterexamples to Problems 5.5 and 5.6
in a related system.

\paragraph{How a fixed reaction budget carries complicated dynamics.}
Choose a constant $C$ large enough that every $C+f_i$ is positive.
Then $f_i=(C+f_i)-C$: $d$ coordinate directions and one common
opposing direction express the field using $d+1$ positive fluxes.
The difficulty is making those fluxes mass-action monomials without adding
reactions. We approximate their logarithms by integer sums of logarithms
of positive affine functions. Each affine function becomes a species
concentration, so the products become monomials. A common monomial factor
clears negative exponents and makes every product complex nonnegative;
it multiplies the entire field and changes only the clock.
After completing the affine rank, one slack species enforces conservation.
Thus additional species and
higher molecularity carry the approximation complexity, while the number
of reaction channels stays fixed.

This construction preserves the geometry of robust returns on compact
positive flow tubes. It does not preserve the original time scale, provide
a bound on molecularity independent of the requested accuracy, or impose
detailed balance. Conservation below is a stoichiometric property, not a
claim of thermodynamic or experimental realizability.

\begin{lemma}[Positive affine-product approximation]
\label{lem:affine-product-density}
Let $Q=[-R,R]^d$, where $R>0$, and let $g>0$ be $C^1$ on a neighborhood of
$Q$. For every $\varepsilon>0$ there are finitely many rational affine
functions $L_j>0$ on a neighborhood of $Q$, integers $e_j$, and $\kappa>0$
such that
\[
 \left\|g-\kappa\prod_jL_j^{e_j}\right\|_{C^1(Q)}<\varepsilon.
\]
The scalar $\kappa$ may also be chosen rational.
\end{lemma}

\begin{proof}
Polynomials are dense in $C^1(Q)$ for functions defined near $Q$. One direct
proof rescales to $[0,1]^d$ and uses tensor Bernstein polynomials: their
$i$th derivatives have coefficients
$n[f((k+e_i)/n)-f(k/n)]$, in degree $n-1$ in coordinate $i$ and degree $n$
in the other coordinates. These finite differences are averages of
$\partial_i f$ over segments of length $1/n$; uniform continuity gives
uniform convergence of the derivatives as well as the functions.
For a fixed polynomial, rational approximation of its finitely many
coefficients preserves any prescribed $C^1$ error.

Every homogeneous polynomial is a linear combination of powers of integer
linear forms. Indeed, for $m\ge1$ the polarization identity
\[
 m!\prod_{i=1}^m z_i
 =\sum_{S\subset\{1,\ldots,m\}}(-1)^{m-|S|}
       \left(\sum_{i\in S}z_i\right)^m
\]
allows repeated variables. It therefore suffices to approximate
$c\ell^m$ by integer combinations of logarithms of positive rational affine
functions, where $\ell$ is an integer linear form.

For integers $M>2m\sup_Q|\ell|$, put
\[
 F_{m,M}=\sum_{j=0}^m(-1)^{m-j}\binom mj
                 \log(1+j\ell/M),\qquad
 a_m=(-1)^{m+1}(m-1)!.
\]
The Taylor expansion of $\log(1+t)$ and the finite-difference identities
$\sum_j(-1)^{m-j}\binom mj j^k=0$ for $k<m$ and $=m!$ for $k=m$
give
\[
 F_{m,M}=a_mM^{-m}\ell^m+O_{C^1(Q)}(M^{-m-1}).
\]
Differentiating the Taylor remainder is legitimate uniformly because all
arguments have absolute value at most $1/2$.
Choose an integer $N_M$ nearest to $cM^m/a_m$. Then
\[
 N_MF_{m,M}=c\ell^m+O_{C^1(Q)}(M^{-1})+O_{C^1(Q)}(M^{-m}).
\]
Every logarithm still has an integer coefficient, including when $N_M<0$.
Approximate $\log g$ by a polynomial, apply this construction to its
nonconstant terms, and absorb its constant term into $\log\kappa$.
Exponentiation is continuous in $C^1$ on bounded ranges. This proves the
claim, and a sufficiently close positive rational replacement of $\kappa$
preserves the strict error bound.
\end{proof}

\begin{theorem}[Realization with one more reaction than dimension]
\label{thm:sparse-realization}
Let $d\ge1$ be an integer and $f$ a $C^1$ vector field near
$Q=[-R,R]^d$. For every
$\varepsilon>0$, there is an ordinary mass-action system with exactly $d+1$
directed reactions, finitely many species, nonnegative integer source and
product complexes, and stoichiometric rank $d$ with the following property.
On one stoichiometric class there is an affine coordinate embedding
$X=b+Ay$, positive near $Q$, in which its field near $Q$ is
\[
 \dot y=h(y)\widetilde f(y),\qquad
 h>0,\qquad \|\widetilde f-f\|_{C^1(Q)}<\varepsilon.
\]
Here $h$ is a product of nonnegative integer powers of positive affine
functions. The reactions may be chosen to conserve total concentration and
to have positive rational rate constants.
If the chosen affine-product approximants use $N_0$ distinct factors
whose linear coefficient rows have rank $r_0$, the construction uses
$N_0+d-r_0+1$ species, hence at most $N_0+d+1$.
\end{theorem}

\begin{proof}
Write $B=[I_d\mid-\one_d]$ and choose a positive rational $C$ so large that
$g_i=C+f_i>0$ on $Q$ for $1\le i\le d$; put $g_{d+1}=C$. Then $Bg=f$.
Apply Lemma~\ref{lem:affine-product-density} to the first $d$ functions,
choosing positive rational prefactors and keeping $r_{d+1}=C$ exactly.
Take errors small enough that $Br=\widetilde f$ has the stated error.
Take the union of their
affine factors, allowing zero exponents in channels that do not use a
factor. Thus
\[
 r_i(y)=\kappa_i\prod_{j=1}^{N_0} L_j(y)^{e_{ji}},
 \qquad e_{ji}\in\mathbb Z,\quad 1\le i\le d+1.
\]

Multiply each rational affine factor by a positive integer to write its
concentration as $X_j=b_j+a_j\cdot y$ with $a_j\in\mathbb Z^d$; absorb the
constant scaling into the corresponding $\kappa_i$.
Let $r_0$ be the rank of the rows $a_j$, excluding affine constants.
Complete their rank to $d$ with $d-r_0$ coordinate forms $M+y_k$,
positive near $Q$ and initially having zero exponents in every channel.
For these $N'=N_0+d-r_0$ concentrations choose an integer
$B_0>\sup_Q\sum_{j=1}^{N'}X_j$ and add one slack species
$X_{N'+1}=B_0-\sum_{j=1}^{N'}X_j$, also with zero initial exponents.
All species are positive on a neighborhood of $Q$.
Relabel the resulting $N=N'+1$ species as $X=b+Ay$.
The final row of $A$ is minus the sum of the preceding rows, so
$\rank A=d$ and $\one_N^\top A=0$.
The rational constants $\kappa_i$ remain positive after these scalings.

Set $\Gamma=AB$. Its entries are integers, its rank is $d$, and
$\Gamma\one_{d+1}=0$. Each column is nonzero and the columns are distinct,
because $A$ is injective. For each species choose the common integer
\[
 c_j=\max_{1\le i\le d+1}\{0,-e_{ji},-e_{ji}-\Gamma_{ji}\}.
\]
Write $e_i=(e_{1i},\ldots,e_{Ni})^\top$.
The $i$th reaction has source vector $p_i=e_i+c$ and product vector
$p_i+\Gamma_i$. Both are nonnegative integer vectors by construction.
If a listed species would otherwise occur in no complex, increase
its common exponent $c_j$ by one, introducing it catalytically.
These are exactly $d+1$ directed reactions, with rate constants $\kappa_i$.
On the affine class their rates are
\[
 \kappa_iX^{p_i}=h(y)r_i(y),\qquad
 h(y)=\prod_j(b_j+a_j\cdot y)^{c_j}>0.
\]
Consequently $\dot X=AB\,h r=A\,h\widetilde f$. Injectivity of $A$ proves
the claimed equation for $y$.

Since $\im\Gamma=\im A$, this affine space is a stoichiometric class,
intersected with the nonnegative orthant. The identity $\one_N^\top A=0$
implies conservation of total concentration. All nonnegative classes
are bounded, and the polynomial
mass-action flow is forward complete there. Only species and molecularity
have been added; the reaction count has stayed fixed.
\end{proof}

\subsection{A hyperbolic attractor in a stoichiometric class}
\label{sec:class-hyperbolic-attractor}

We first allow additional species. The aim here is to make the
hyperbolic set itself attract a neighborhood. We construct a
planar return by modifying a torus automorphism and taking its
quotient by negation. The four branch points become repelling
periodic points outside the trapping section.

\begin{theorem}[Hyperbolic attraction at four reactions]
\label{thm:four-reaction-plykin}
There is a total-concentration conserving mass-action network of
rank three with exactly four directed reactions and positive rational
rate constants admitting a nonsingular uniformly hyperbolic attracting
basic set of positive entropy in a positive stoichiometric class.
A trapping section is a sphere with four disjoint disks removed.
Capping the four boundary circles gives four disks. Each disk
lies in a complementary disk of the image, and this correspondence
has cycles of lengths one and three. The conclusion persists for nearby rates and nearby parallel
classes. Attraction and hyperbolicity here are relative to the class.
The number of species and the molecularities are unrestricted.
\end{theorem}

\begin{proof}
\emph{A torus map with four sources.}
Let $A=\left(\begin{smallmatrix}2&1\\1&1\end{smallmatrix}\right)$
act on $\R^2/\mathbb Z^2$. Use orthonormal expanding and contracting
coordinates $(u,s)$ with eigenvalues $\lambda=(3+\sqrt5)/2$ and
$\mu=1/\lambda$. The four half-lattice points are permuted in a
fixed point and a three-cycle. In disjoint small charts centered at
these points, mapping to charts centered at their respective images,
modify $A$ to
\[
 f(u,s)=\bigl(\lambda u,\ \mu s+
               \beta(u)(H(s)-\mu s)\bigr).
\]
Here $0\le\beta\le1$ is even, smooth, one for $|u|\le a/\lambda$
and zero for $|u|\ge a$. Choose a smooth odd increasing $H$ equal
to $\lambda s$ for $|s|\le b$, with $0<H'\le\mu$ for $|s|\ge2b$
and $H(s)=\mu s$ outside a small interval. To do so put
$H'(s)=\mu+(\lambda-\mu)\phi(s/b)-c\psi(s/b)$, where $\phi,\psi$
are smooth even cutoffs in $[0,1]$, $\phi=1$ on $[-1,1]$ and zero
outside $(-2,2)$, and $\psi$ has compact support in
$\{t:|t|>2\}$. Take its integral large enough that
$c=(\lambda-\mu)\int\phi/\int\psi<\mu$, then take $a,b$ sufficiently
small. The perturbation is periodic in the lift and only in the
stable direction. Positive determinant and degree one give a
diffeomorphism, commuting with negation.

Remove the interiors of the rectangles
$R_q=\{|u|\le a,\ |s|\le2b\}$ about the four centers $q$ to form
$D$. Since $H(s)>s$ for $0<s\le2b$ by $\lambda>2$, the inverse
maps $R_{Aq}$ strictly inside $R_q$ and backward orbits there
converge to the center cycle. In particular $fD\subset\operatorname{int}D$.
On $D$ the derivative in the fixed frame is
\[
                 \begin{pmatrix}\lambda&0\\ B&d\end{pmatrix},
       \qquad |B|\le M,\quad 0<d\le\mu .
\]
Thus $K=\bigcap_{n\ge0} f^nD$ is uniformly hyperbolic. The vertical
line contracts and the invariant unstable slope is obtained by
iterating $t\mapsto(B+dt)/\lambda$ from the infinite past, a uniform
contraction on a bounded invariant slope interval. Corners may be
rounded by shrinking the removed rectangles slightly. Strict trapping
persists, and $d\le\mu'$ with $\mu<\mu'<1$ on the enlarged $D$
by continuity. The maximal invariant set is unchanged since the
enlarged $D$ maps into the original $D$.

\emph{Transitivity and entropy.}
Write the lift as $\widetilde f(x)=Ax+\eta(x)e_s$ with $e_s$ the
stable unit vector. The map
\[
 \widetilde J(x)=\lim_{n\to\infty}A^n\widetilde f^{-n}(x)
       =x-e_s\sum_{j\ge1}\mu^{j-1}\eta(\widetilde f^{-j}x)
\]
commutes with lattice translations and induces $Jf=AJ$. The series
converges uniformly. On each vertical line the limit preserves the
$u$ coordinate and is nondecreasing and onto in $s$, with bounded
displacement. Its fibers are compact intervals of uniformly bounded
length. No nondegenerate interval in a fiber can lie wholly in the
lift of $K$, since its backward images are fiber intervals and their
lengths grow at least as $\mu^{-n}$.

For clarity, the part of each lifted fiber outside the lift of $K$
is a single open interval if nonempty. Indeed the complement of the
lift of $K$ is the union, over $q\in\frac12\mathbb Z^2$, of
\[
      V_q=\bigcup_{n\ge0}\widetilde f^{\,n}
                     (\operatorname{int}R_{A^{-n}q}).
\]
The rectangles here are the original ones. The images are nested,
with interval sections on each vertical line by the triangular
formula. For $x\in V_q$ the difference
$\widetilde f^{-n}x-A^{-n}q$ stays bounded as $n\to\infty$, so
$\widetilde J(x)$ lies on the expanding line through $q$.
These lines are pairwise disjoint by irrational slope. Thus only
one $V_q$ can meet a given fiber, proving the assertion.
Every nontrivial fiber consequently meets the lift of $K$ exactly
at its two endpoints. Indeed the open complement interval must be
dense in the fiber, and it cannot contain an endpoint since the
whole vertical slice of $V_q$ maps to a single point.

Off the countable union of expanding lines each fiber is a singleton
in the lift of $K$. Such singletons are dense in that lift, by
approaching any target vertically from either side and using
monotonicity to reach both endpoints. It follows that $J(K)$ is
the full torus and $f|_K$ is mixing. Indeed each nonempty relatively
open subset of $K$ contains the full preimage in $K$ of a nonempty
open set by compactness and the singleton property. The linear map
$A$ mixes Haar measure, as seen on Fourier characters since every
nonzero integer frequency escapes under $(A^t)^n$, and hence is
topologically mixing. Rational target points other than the four
centers avoid the expanding lines modulo the lattice and are periodic.
Their unique lifts under $J$ are therefore dense periodic points in
$K$. The factor gives entropy at least $\log\lambda$: on a short
expanding segment of $A$, points spaced $\epsilon\lambda^{1-n}$
are separated within $n$ iterates, by taking the first separation
of size at least $\epsilon$ with $\lambda\epsilon$ below the
injectivity radius.

\emph{A planar return.}
Quotient the torus by negation. This is an oriented sphere, since
the four simple branch points give Euler characteristic two.
In the local complex quotient coordinate $w=(u+is)^2$ the map is
$w\mapsto\lambda^2w$ near the centers. Hence it induces a smooth
orientation-preserving sphere diffeomorphism $P$. The image $Q$
of the symmetrically rounded $D$ is a sphere with four holes,
permuted as asserted in the sense of cap containment. The projected
attractor is hyperbolic, mixing and has dense periodic points.
It retains the entropy bound. In the quotient metric, two orbit
segments sufficiently close downstairs lift to close segments with
one consistent choice of sign, by uniform continuity of $f$ and
the positive minimum distance between $x$ and $-x$ on $K$.
Thus each sufficiently small spanning set downstairs lifts to
a spanning set of twice its size upstairs at the same resolution.

Remove the fixed source to identify the punctured sphere with
$\R^2$. A smooth isotopy from the identity to $P$ exists explicitly.
Join the identity to $DP(0)$ in the positive determinant group,
then use $(P(tx)-P(0))/t$ for $0<t\le1$, extended smoothly at zero,
and finally translate by $P(0)$. Reparameterize to be constant
near each seam. Its time-dependent velocity can be cut off outside
a disk containing the swept $Q$ in its interior. With the time
coordinate taken modulo one and angular speed one this gives a
smooth field in a solid torus embedded in $\R^3$, with first
return $P$ near $Q$. Cut off outside a neighborhood of this sweep
to extend to a cube.

\emph{Persistence and chemical realization.}
For any sufficiently small $C^1$ perturbation the angle still
increases on the return tube, and the return $G$ is $C^1$ close to
$P$ on $Q$ by continuous dependence. Strict trapping and the hole
assignment persist. We detail why the whole maximal invariant set
continues. In the local flat frames inherited from the torus,
the derivative of $P$ has the triangular form above up to
an overall sign, with $d\le\mu'$. These frames differ only by
sign on overlaps. After a constant rescaling of the vertical
coordinate the off-diagonal entry is arbitrarily small. For $G$
the horizontal and vertical cones of slope at most one about
their respective axes are then strictly invariant and expanding
in forward and backward time respectively, by the strict diagonal
bounds. The corresponding slope maps contract uniformly by
continuity from the diagonal case, giving hyperbolicity.

Along any full $P$-orbit in $Q$ the operator
$v\mapsto(v_{n+1}-DP(x_n)v_n)_{n\in\mathbb Z}$ on bounded
sequences has uniformly bounded inverse. For the diagonal part
sum the horizontal equation from the future and the vertical
one from the past by geometric series, then absorb the small
off-diagonal term by a Neumann series. The same holds along full
$G$-orbits. In centered local charts the equations for a nearby
$G$-orbit have this linear part along the $P$-orbit, residual
$O(\|G-P\|_{C^0})$ and remainder of arbitrarily small Lipschitz
constant on a fixed sufficiently small ball for $G$ sufficiently
close in $C^1$. Applying the inverse gives a contraction, producing
a unique nearby full orbit with displacement $O(\|G-P\|_{C^0})$.
The orbits stay in $Q$ by the uniform interior margin of $P(Q)$
and $G(Q)$. Interchanging the maps gives the inverse correspondence
by uniqueness. Compactness and uniqueness give continuity by
subsequences on every finite orbit segment. This proves conjugacy.

Apply Theorem~\ref{thm:sparse-realization} to the cube in dimension three. Its four
reactions give the perturbed field on an affine class up to a
smooth positive clock, preserving the return. The sweep of the
continued set attracts a neighborhood by strict trapping. It is
transitive with dense periodic orbits by suspension, and its
positive bounded return time gives positive entropy by the
variational principle and the suspension entropy formula.
For flow hyperbolicity, if $\tau$ is the actual roof, lift a stable
section vector $v$ by adding the flow vector times
$\sum_{j\ge0}D\tau(G^jx)DG^jv$. Differentiating the return
identity shows that the coefficient at the next hit loses its
first term, so the lifted vector contracts exponentially. Use
the reverse flow for unstable vectors. Bounded flight times and
compactness extend these estimates between hits.
Finally translating the affine chart to nearby parallel classes
and changing rates slightly are $C^1$ perturbations on this compact
positive tube, so the same argument applies. The conservation laws
preclude attraction from an open set in the full concentration space.
\end{proof}

\subsection{An analytical construction with three species}
\label{sec:three-species-analytic}

How can the approximation preserve the number of species as well as
the number of reactions? In logarithmic coordinates a three-dimensional
Lotka--Volterra field has just four terms, a constant vector and three
vectors multiplied by exponentials. We will approximate each term
by one reaction, up to a common clock change. The difficulty is
to find such a field whose return dynamics survive approximation.
Salih \cite[Ch.~6]{Salih2015} proposed
the heteroclinic mechanism in the system
\begin{equation}\label{eq:lv-seed}
\begin{aligned}
 \dot x&=x(2-x-y-z),\\
 \dot y&=y(-\tfrac12-2x+\tfrac52y+\tfrac92z),\\
 \dot z&=z(x-3y-z).
\end{aligned}
\end{equation}
We prove the required return crossings directly. The argument
uses no $C^1$ linearization of a nonlinear saddle.

\paragraph{The return mechanism.}
Two real saddles carry an orbit towards a saddle-focus, where
the time spent near the equilibrium determines how far the orbit
turns. The closer the starting point lies to the cycle, the more
turns it makes. The key is that the radius on return decays more
slowly than the initial distance $X$ from the stable manifold.
The result is an oscillation of size $X^{3/4}$, large enough to
cross an interval of size $X$ many times.

Lemma~\ref{lem:lv-cycle} identifies the three connections.
Lemma~\ref{lem:lv-passages} explains how the exponent arises.
We then control derivatives through the long passages
(Lemmas~\ref{lem:lv-focus-input} and~\ref{lem:lv-profile}).
The monotone crossings of Lemma~\ref{lem:lv-strips} give a
hyperbolic return on any prescribed finite alphabet
(Proposition~\ref{prop:lv-symbolic}). We fix the corresponding
compact strips before approximating the vector field.
Figure~\ref{fig:analytic-return} shows the sign changes during one
cycle of the phase.

\begin{figure}[htbp]
\centering
\includegraphics[width=\textwidth]{analytical_return_crossings.png}
\caption{Geometry of the analytical return in
\eqref{eq:lv-oscillatory-return}. The horizontal coordinate is
$\varphi=\Theta-\tfrac34\log X$ modulo $2\pi$, which decreases as $X$
increases. The blue curve is the exact leading profile $\cos\varphi$.
The shaded envelope allows $|E|\le\pi/8$ and
$|e|\le\tfrac12\sin(\pi/8)$ in
$X'/(A X^{3/4})=\cos(\varphi+E)+e$.
At the four strip edges, the entire envelope has the signs $(-,+,+,-)$,
with distance at least $\tfrac12\sin(\pi/8)$ from zero.
For $\Theta-\tfrac34\log\eta=2\pi k$ and $X$ comparable to $\eta$,
$X^{3/4}/\eta\to\infty$ as $k\to\infty$. The proof uses narrower
strips of half-width $\pi/12$ about the cosine zeros in successive
cycles to control derivatives as well as signs. The figure plots
the analytical envelope.}
\label{fig:analytic-return}
\end{figure}

\begin{lemma}[The three connections and their normal coordinates]
\label{lem:lv-cycle}
System \eqref{eq:lv-seed} has a heteroclinic cycle
$A_1\to A_2\to A_3\to A_1$, where
\[
 A_1=(1,0,1),\qquad A_2=(1,1,0),\qquad A_3=(2,0,0).
\]
Their spectra are respectively
\[
 \{-1+i,-1-i,2\},\qquad \{3,-3/2,-2\},\qquad
 \{-2,-9/2,2\}.
\]
The first connection approaches $A_2$ along the $-2$ strong stable
direction. The second approaches $A_3$ along its $-2$ weak stable
direction. The normal coordinates used by the cycle are $z$ near
$A_2$ and $y$ near $A_3$, with contraction rates $2$ and $9/2$.
\end{lemma}
\begin{proof}
The line $(x,y,z)=(1,t,1-t)$ is invariant and has
$\dot t=2t(1-t)$, proving the first connection. The spectra follow
by differentiating \eqref{eq:lv-seed}. Its tangent at $A_2$ is the
$-2$ eigenvector $(0,1,-1)$.

In $z=0$, the outgoing $3$-eigenvector $(1,-4,0)$ at $A_2$ enters
\[
 \mathcal T=\{1<x<2,\quad 0<y<2-x\}.
\]
On $x=1$ the vector field points to $x>1$. On $x+y=2$ one has
$\dot x=0$ and $\dot y=(9/2)(1-x)y<0$.
The axis $y=0$ is invariant. Thus this triangle is forward invariant.
Within it $\dot x>0$ and
$\dot y<(9/2)(1-x)y<0$. Their monotone limits must form an equilibrium,
and the strict increase of $x$ excludes $A_2$, leaving $A_3$.
For the approach direction put $q=2-x>0$. Along this connection,
\[
 (e^{2t}q)'=e^{2t}[q^2+(2-q)y]>0.
\]
It cannot approach along the $-9/2$ strong stable eigenvector,
which has $(x-2,y)$ proportional to $(4/5,1)$. Its positive-$y$
branch would have $x>2$. The strong-stable manifold theorem says that
a convergent orbit without a weak stable component lies in that
strong stable manifold. Hence the weak component here is nonzero.

In $y=0$ the proper function
\[
 V=x-1-\log x+z-1-\log z
\]
has $\dot V=-(x-1)^2-(z-1)^2$.
Its sublevel sets are compact in $x,z>0$, and the only invariant
set where $\dot V=0$ is $A_1$. The positive branch of $W^u(A_3)$
therefore converges to $A_1$, proving the third connection.

Choose finite transverse sections on each connection, outside small
equilibrium neighborhoods. Their flow maps are smooth local
diffeomorphisms. On the second connection the derivative in the normal
$z$ direction is $\exp\int(x-3y)\,dt>0$. On the third the normal
$y$ derivative is $\exp\int(-1/2-2x+9z/2)\,dt>0$.
The event-time correction contributes zero in these normal coordinates
because their derivatives vanish on the invariant coordinate plane.
Thus the normal coordinates are multiplied by positive, nonvanishing
factors in both global passages.
\end{proof}

\begin{lemma}[Uniform local passage estimates]\label{lem:lv-passages}
Take sufficiently small local sections near the three equilibria.
At $A_2$, let $X>0$ be the unstable coordinate on the side leading to
$A_3$, measured on an incoming section $z=\delta_2$.
The weak stable coordinate on that section may range over a fixed
sufficiently small interval. Uniformly over that interval as $X\to0$,
the complete passage $A_2\to A_3\to A_1$ enters a fixed incoming
section at $A_1$ with
\begin{equation}\label{eq:lv-incoming-power}
 \log h=\tfrac32\log X+C_0+E_0,\qquad h=y>0,
\end{equation}
where the local-section sizes can make $|E_0|$ arbitrarily small
apart from a uniform $o(1)$ as $X\to0$. Its incoming angular
coordinate tends uniformly to the angle of the connection $A_3\to A_1$.

Writing $r,\theta$ for polar coordinates transverse to $W^u(A_1)$,
the passage from $r=\delta_1$ to $h=\delta_1$ obeys
\begin{equation}\label{eq:lv-focus-passage}
 r_{\rm out}=\sqrt{\delta_1h_{\rm in}}\exp(O(\delta_1)),\qquad
 \theta_{\rm out}=\theta_{\rm in}
       +\tfrac12\log(\delta_1/h_{\rm in})+O(\delta_1).
\end{equation}
All constants in the error bounds are independent of the small
incoming unstable coordinates.
\end{lemma}
\begin{proof}
We first justify why local errors do not accumulate as a small constant
times the unbounded flight time. Near a real saddle, straighten its
stable and unstable manifolds. In coordinates $(U,W)$, with $U>0$
the one-dimensional unstable coordinate, the equations have the form
\[
 \dot U=U(\lambda+O(U+\|W\|)),\qquad
 \dot W=(B+O(U+\|W\|))W,
\]
where $\lambda>0$ and $B$ is stable. A fixed Lyapunov norm for $B$
and sufficiently small neighborhood give
$\dot U\ge\lambda U/2$ and
$\|W(t)\|\le C\|W(0)\|e^{-ct}$.
Choose the incoming section with $\|W(0)\|\le C_0\delta$.
Until the exit $U=\delta$,
\begin{equation}\label{eq:lv-integrable-remainder}
 \int_0^T(U+\|W\|)\,dt\le C'\delta.
\end{equation}
Consequently $T=\lambda^{-1}\log(\delta/U_{\rm in})+O(\delta)$.
If a retained physical normal coordinate $q>0$ satisfies
$\dot q=q[-\mu+O(U+\|W\|)]$, then
\[
 q_{\rm out}=q_{\rm in}(U_{\rm in}/\delta)^{\mu/\lambda}
                  \exp(O(\delta)).
\]
The constants are uniform for incoming stable coordinates in the
chosen small section.

These straightening coordinates can retain $z$ at $A_2$.
Indeed, $z=0$ is invariant and contains its unstable manifold.
We can flatten the stable manifold by changing the unstable
coordinate and then flatten the unstable curve by changing the
other stable coordinate, leaving $z$ fixed. The stable block has
eigenvalues $-3/2,-2$, while $\dot z/z=-2+O(\text{distance})$.
Thus $z_{\rm out}$ is a fixed positive constant times
$X^{2/3}\exp(O(\delta_2))$.
The finite next passage multiplies $z$ by a positive constant times
$1+o(1)$, by Lemma~\ref{lem:lv-cycle}.

Near $A_3$ retain its unstable coordinate $z$ and normal stable
coordinate $y$, and straighten the remaining stable coordinate around
the unstable curve. The section $x=2-\delta_3$ cuts the connection
transversely because it approaches along the weak stable direction.
Its incoming $y$ tends to the fixed positive value of the connecting
orbit on this section. Now $\lambda=2$ and $\mu=9/2$, so
$y_{\rm out}$ is a positive constant times
$z_{\rm in}^{9/4}\exp(O(\delta_3)+o(1))$.
Both stable coordinates tend to zero at the exit, so the exit
tends uniformly to the outgoing connection. The next finite passage
multiplies $y$ by a positive constant times $1+o(1)$ and converges
to the fixed incoming angle at $A_1$. Since
$(2/3)(9/4)=3/2$, this proves \eqref{eq:lv-incoming-power}.
The weak stable input at $A_2$ contributes a uniformly small
integrated remainder after shrinking its interval if necessary.

At $A_1$ no linearization theorem is required. Put
$h=y$, $a=x-1$, $b=z+y-1$. Direct calculation gives
\[
 \begin{aligned}
 \dot a&=-a-b-a^2-ab,\\
 \dot b&=a-b-3ha+\tfrac72hb+ab-b^2,\\
 \dot h&=h(2-2h-2a+\tfrac92b).
 \end{aligned}
\]
The unstable line is exactly $a=b=0$. With
$a=r\cos\theta$, $b=r\sin\theta$ these equations imply
\[
 \dot r/r=-1+O(r+h),\qquad
 \dot\theta=1+O(r+h),\qquad
 \dot h/h=2+O(r+h).
 \]
For small $\delta_1$, $r$ decreases and $h$ increases, giving
$\int_0^T(r+h)\,dt=O(\delta_1)$ uniformly.
Integration gives \eqref{eq:lv-focus-passage}. In particular the
phase error is uniformly small even though the phase itself winds
without bound.
\end{proof}

\paragraph{Differentiating a long passage.}
A bound on the phase error controls the signs at the two ends of
a strip. To prove monotonicity between the ends we must also control
its derivative. The logarithm of the unstable coordinate provides
a time variable in which nearby solutions exit at a common time.

Use the incoming section $z=\delta_2$ near $A_2$ as the base.
Center the weak stable coordinate $s$ and unstable coordinate $X$
at the connection $A_1\to A_2$, with $X>0$ on the returning side.
For $|s|\le\varepsilon$ and small $X>0$ these points follow
the cycle once, producing a smooth return $P$. The local
neighborhoods and connecting tubes can be chosen disjoint away
from their prescribed junctions, so the base is not met earlier.
The return is defined even when the output has $X'<0$.
Such an output need not follow the cycle a second time.

Put $p=\log X$. Write $o_1(1)$ for a quantity tending to zero
together with its $p,s$ derivatives as $p\to-\infty$, uniformly
for $|s|\le\varepsilon$ with all sections fixed.

\begin{lemma}[Differentiated entrance data at the focus]
\label{lem:lv-focus-input}
On the incoming cylinder $r=\delta_1$ at $A_1$, the height
$h=y$ and a local choice of angle satisfy
\[
 \begin{gathered}
 \log h_{\rm in}=\tfrac32p+C_0+E_0,\qquad
 \theta_{\rm in}=\theta_*+o_1(1),\\
 |E_0|+|\partial_p E_0|\le C(\delta_2+\delta_3)+o(1),\qquad
 |\partial_s E_0|=O(1).
 \end{gathered}
\]
Here $\theta_*$ is the angle of the incoming connection and $C_0$
is constant for the chosen sections.
The $o(1)$ bounds may depend on the fixed sections, in particular on
the reciprocal of the incoming $y$ value of the connection at $A_3$.
Only the local error coefficients need be uniform as the sections shrink.
\end{lemma}
\begin{proof}
At each of $A_2,A_3$ let $U$ be the positive unstable coordinate,
$W$ the straightened stable variables, and $q$ the retained normal
coordinate ($z$ at $A_2$, $y$ at $A_3$). Use $\ell=\log U$ as time
from $\ell_0$ up to $L=\log\delta$, where $\delta$ is the local
exit coordinate. The equations in Lemma~\ref{lem:lv-passages} give
\[
 \begin{aligned}
 W_\ell&=F(\ell,W),& D_WF&=B/\lambda+O(e^\ell+\|W\|),\\
 (\log q)_\ell&=-\mu/\lambda+G(\ell,W).
 \end{aligned}
\]
Here $B$ is stable, $\lambda>0$ is the unstable rate,
$F(\ell,0)=0$, $G=O(e^\ell+\|W\|)$ and $D_WG=O(1)$.
Indeed, both original equations are divided by $\dot U/U$, smooth
and bounded away from zero. The normal equation has its factor $q$
exactly, so the resulting logarithmic rate extends smoothly to $q=0$.
In a Lyapunov norm for $B/\lambda$, the symmetric part of $D_WF$ is
uniformly negative definite for small sections. For
$\|W_0\|\le C\delta$, exponential contraction against the zero
solution and the variational equation give, with $c>0$,
\[
 \|W(\ell)\|\le C\delta e^{-c(\ell-\ell_0)},\qquad
 \|D_{W_0}W(\ell)\|\le C e^{-c(\ell-\ell_0)}.
\]
At fixed $\ell$, differentiation of the evolution composition law gives
\[
 \partial_{\ell_0}W(\ell)
 =-D_{W_0}W(\ell)F(\ell_0,W_0)
 =O(\delta e^{-c(\ell-\ell_0)}).
\]
In particular, for $E=\int_{\ell_0}^{L}G(\ell,W(\ell))\,d\ell$,
\[
 \begin{gathered}
 \log q_{\rm out}=\log q_{\rm in}+(\mu/\lambda)(\ell_0-L)+E,\\
 |E|+|\partial_{\ell_0}E|\le C\delta,\qquad \|D_{W_0}E\|\le C.
 \end{gathered}
\]
The lower-endpoint term in $\partial_{\ell_0}E$ is
$-G(\ell_0,W_0)=O(\delta)$. The integral terms obey the bounds by
the two exponential estimates. This argument requires no decay of
the sensitivity of $U$ to $W_0$ at fixed physical time.

At $A_2$ choose the other straightened stable coordinate to be
$s$ plus its connection value on $z=\delta_2$.
Then $W_{2,\rm in}$ is independent of $p$, has bounded $s$ derivative
and is $O(\delta_2)$ for $\varepsilon$ sufficiently small.
Here $\ell_0=p$, $q_{\rm in}=\delta_2$, $\mu/\lambda=2/3$.
Thus $W_{2,\rm out}=o_1(1)$. The finite transition to
$x=2-\delta_3$ multiplies $z$ by a smooth positive factor at the
connection, whose logarithm is a constant plus $o_1(1)$.
Since $U_3=z$, this gives
\[
 \ell_{3,\rm in}=\tfrac23p+C_2+E_2+o_1(1),\qquad
 |E_2|+|\partial_p E_2|\le C\delta_2,\qquad
 |\partial_s E_2|\le C.
\]
Also $W_{3,\rm in}=W_{3,*}+o_1(1)$ for the connection value
$W_{3,*}=O(\delta_3)$. In particular $y_{3,*}>0$ on this fixed
section, so $\log y_{3,\rm in}=\log y_{3,*}+o_1(1)$.

At $A_3$ the ratio is $9/4$. The preceding bounds on the two inputs
give $W_{3,\rm out}=o_1(1)$ and
$|\partial_p E_3|\le C\delta_3+o(1)$ by the chain rule.
The finite transition to $A_1=(1,0,1)$ multiplies $y$ by another
smooth positive factor and sends the exit to a fixed limiting angle.
Combining the two passages gives the coefficient $(9/4)(2/3)=3/2$
of $p$. The accumulated logarithmic error is
$E_0=(9/4)E_2+E_3+o_1(1)$, with $\partial_s E_3=O(1)$ by the
same chain rule. This proves the asserted estimates.
\end{proof}

\begin{lemma}[Oscillatory return with controlled derivatives]
\label{lem:lv-profile}
Write $(S,Y)=(s',X')=P(s,X)$. For sufficiently small fixed
sections and $s$ interval, and then for all sufficiently small
$X>0$, the return has the form
\begin{equation}\label{eq:lv-oscillatory-return}
 \begin{aligned}
 |s'|&\le C X^{3/4},\\
 X'&=A(s,X)X^{3/4}
       \left[\cos\!\left(\Theta-\tfrac34\log X+E(s,X)\right)
                    +e(s,X)\right].
 \end{aligned}
\end{equation}
Here $0<c\le A\le C$ and $e=O(X^{3/4})$, with constants
$c,C,\Theta$ fixed after choosing the sections. More precisely,
put $r_{\rm out}$ equal to the radius on exiting the focus.
Then $r_{\rm out}\asymp X^{3/4}$ and, for a constant $b>0$,
\[
 Y=b r_{\rm out}\cos\psi+O(r_{\rm out}^2),\qquad
 \psi=\Theta-\tfrac34p+E .
\]
The remainder and its $p,s$ derivatives are $O(r_{\rm out}^2)$,
and $|S|+|\partial_p S|+|\partial_s S|+|\partial_s Y|=O(r_{\rm out})$.
The phase and logarithmic derivatives obey
\[
 |E|<\pi/24,\qquad
 |\partial_p\log r_{\rm out}-3/4|<1/16,\qquad
 |\partial_p\psi+3/4|<1/16.
\]
\end{lemma}
\begin{proof}
Take $\ell=\log h$, $Z=(\log r,\theta)$ with a lifted angle, and
$v_*=(-1/2,1/2)^\top$. In the polar chart of the focus passage,
\[
 Z_\ell=v_*+R,\qquad |R|+\|D_ZR\|\le C(h+r).
\]
Indeed the nonlinear terms of the two transverse equations have a
factor $r$ times terms of order $r+h$ with smooth periodic angular
coefficients. The logarithmic $h$ rate is $2+O(r+h)$.
As $h$ increases and $r$ decays exponentially in $\ell$,
$\int(h+r)\,d\ell=O(\delta_1)$ up to $h=\delta_1$.
Integration and the variational equation give
\[
 Z_{\rm out}=Z_{\rm in}+v_*(\log\delta_1-\ell_{\rm in})+O(\delta_1),
 \qquad D_{Z_{\rm in}}Z_{\rm out}=I+O(\delta_1).
\]
The same initial-time identity as above gives
$\partial_{\ell_{\rm in}}Z_{\rm out}=-v_*+O(\delta_1)$ at fixed
$Z_{\rm in}$. Thus $r_{\rm out}\asymp X^{3/4}$, and
$\partial_s Z_{\rm out}=O(1)$ by Lemma~\ref{lem:lv-focus-input}.
In particular the exponent $3/4$ comes from $(2/3)(9/4)(1/2)$.
Differentiating in $p$ gives
\[
 \partial_p Z_{\rm out}=-\tfrac32v_*+
 O(\delta_1+\delta_2+\delta_3)+o(1).
\]
For the angle itself, substituting the entrance data into the
integrated focus equation gives
\[
 \theta_{\rm out}=\theta_*+\tfrac12(\log\delta_1-C_0)
 -\tfrac34p-\tfrac12 E_0+O(\delta_1)+o(1).
\]

The global map from the outgoing section at $A_1$ to the base
is a smooth local diffeomorphism. Its linear part on the two
transverse focus coordinates is invertible, so its $Y$ row is a
nonzero linear functional. In polar coordinates this functional
is $b r_{\rm out}\cos\psi$, where $\psi$ differs from
$\theta_{\rm out}$ by a fixed angle. This determines $\Theta$.
Taylor's theorem gives the quadratic remainder, also for the $p,s$
derivatives by the bounded derivatives of $Z_{\rm out}$. The first
row gives the bounds on $S$. Dividing the second row's remainder by
$b r_{\rm out}$ gives the error $e$ in
\eqref{eq:lv-oscillatory-return}, with $A=b r_{\rm out}/X^{3/4}$.
We obtain the stated strict bounds by first making the sections and
the $s$ interval small, then taking $p$ sufficiently negative.
\end{proof}

\begin{lemma}[Strict crossings with a large transverse derivative]
\label{lem:lv-strips}
Fix an integer $m\ge2$ and let $J=\lceil m/2\rceil-1$. Define $\eta$ by
$\Theta-\tfrac34\log\eta=2\pi k$. For all sufficiently large positive
integers $k$, the rectangle
\[
 D=[-\varepsilon,\varepsilon]\times
 [\eta e^{-4(2J+1)\pi/3},\eta e^{4\pi/3}]
\]
contains $m$ disjoint closed strips, each spanning the full
$s$ interval, on which $|S|<\varepsilon/2$. For every fixed $s$,
$Y$ is strictly monotone across each strip and its endpoint values
strictly straddle the full second interval of $D$. Uniformly on the
strips, with constants allowed to depend on $m$,
\[
 |Y_X|\asymp\eta^{-1/4},\qquad |S_X|=O(\eta^{-1/4}),\qquad
 |S_s|+|Y_s|=O(\eta^{3/4}).
\]
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:lv-profile} we can choose $k$ so large that
the phase and derivative bounds hold throughout $D$.
For the phase $\Theta-\tfrac34p-2\pi k$ take any $m$ of the disjoint
closed strips of half-width $\pi/12$ about $2\pi j\pm\pi/2$,
$0\le j\le J$. Throughout these strips $X\asymp_m\eta$ and
$|\cos\psi|\le\sin(\pi/8)$, $|\sin\psi|\ge\cos(\pi/8)$.
On the opposite edges the cosines have opposite signs and magnitude
at least $\sin(\pi/24)$. In
\[
 \partial_pY=b r_{\rm out}
 \big[(\partial_p\log r_{\rm out})\cos\psi
           -(\partial_p\psi)\sin\psi\big]+O(r_{\rm out}^2)
\]
the sine term dominates since $11\cos(\pi/8)>13\sin(\pi/8)$.
For large $k$ the derivative has constant sign on each strip and
modulus at least $c r_{\rm out}$. The edge values of $Y$ straddle
the entire target interval because $\eta^{3/4}/\eta\to\infty$.
Also $|S|<\varepsilon/2$. Since $\partial_X=X^{-1}\partial_p$
and $r_{\rm out}\asymp X^{3/4}$, the derivative estimates follow.
\end{proof}

The crossing estimates serve two purposes. They give a unique
orbit for each prescribed sequence of strips and supply a common
pair of expanding and contracting cones on the resulting invariant set.

\begin{proposition}[Hyperbolic returns on any finite alphabet]
\label{prop:lv-symbolic}
For each integer $m\ge2$ the seed \eqref{eq:lv-seed} has a compact
uniformly hyperbolic first-return set in the
positive orthant conjugate to the full two-sided shift on $m$ symbols.
This conclusion persists under sufficiently small $C^1$ perturbations
of the field near a fixed compact return tube. The resulting
suspension has positive flow entropy.
\end{proposition}
\begin{proof}
Use the strips of Lemma~\ref{lem:lv-strips}. On each strip $i$,
solve for $X$ given $(s,Y)\in D$. This defines
$G_i(s,Y)=(S,X)\in D$ by strict monotonicity and the edge bounds.
Implicit differentiation yields
\[
 DG_i=
 \begin{pmatrix}
 S_s-S_XY_s/Y_X&S_X/Y_X\\ -Y_s/Y_X&1/Y_X
 \end{pmatrix}
 =
 \begin{pmatrix}
 O(\eta^{3/4})&O(1)\\ O(\eta)&O(\eta^{1/4})
 \end{pmatrix}.
\]
In the norm $\max(\sqrt\eta\,|s|,|X|)$ the two off-diagonal entries
after scaling are $O(\sqrt\eta)$. Fix $k$ so large that all operator
norms are bounded by a common $q_0<1/2$. For a bi-infinite word
$(i_n)$ the simultaneous update
\[
 (\widetilde s_{n+1},\widetilde X_n)=G_{i_n}(s_n,X_{n+1})
 \quad(n\in\mathbb Z)
\]
contracts the complete space $D^{\mathbb Z}$ with the supremum of
these scaled norms. Its unique fixed point gives an orbit realizing
the word. The graph of this correspondence is closed in the compact
product topology by the individual update equations. Projection to
the point at time zero is injective on the graph because first
returns are injective and the strips are disjoint. Compactness
therefore gives a conjugacy onto a compact invariant set.

In scaled tangent coordinates $(a,b_1)=(\sqrt\eta\,ds,dX)$ write
\[
 \binom{a'}{b_1}=
 \begin{pmatrix}A&B\\ C&D_0\end{pmatrix}
 \binom{a}{b_1'},\qquad
 \max(|a'|,|b_1|)\le q_0\max(|a|,|b_1'|).
\]
The matrix is the scaled derivative of $G_i$. The return is a
local diffeomorphism by transversality. The inequality gives forward
expansion by at least $1/q_0$ when $|a|\le|b_1|$ and inverse expansion
by the same factor when $|b_1'|\le|a'|$. The corresponding forward
and backward slope maps on $[-1,1]$ are
\[
 t=a/b_1\longmapsto B+\frac{AD_0t}{1-Ct},\qquad
 u'=b_1'/a'\longmapsto C+\frac{AD_0u'}{1-Bu'}.
\]
Both have image in $[-q_0,q_0]$ and derivative bounded in modulus by
$q_0^2/(1-q_0)^2<1$. Iterating the first from the past and the
second from the future gives uniform limits of continuous slopes,
independent of starting slope. These define invariant transverse
lines with the stated expansion and contraction. This proves uniform
hyperbolicity in a fixed norm equivalent to the Euclidean one.

\paragraph{Persistence.}
All inequalities used for the inverse branches are strict on a fixed
finite collection of compact strips. Their one-cycle tubes stay
positive and the first returns are transverse with no intermediate
base contact. Here the base is a local patch
of $z=\delta_2$ near $A_2$. Choose its interior to contain the
fixed strips and their outputs, including signed $X'$.
Short transverse flow boxes isolate the endpoint contacts. The
remaining compact middle arcs have positive distance from the closed
patch by the disjoint cycle tubes. Continuous dependence of the
flow and its first derivative gives the same strict conditions under
small $C^1$ perturbations on a compact neighborhood of the tube.
The roof on the compact set is continuous, positive and bounded
above by some $T_{\max}$. Suspending the uniform Bernoulli measure
gives flow entropy at least $\log m/T_{\max}$ by
\cite[Thm.~4.1.4]{FisherHasselblatt2019}.
\end{proof}

\begin{theorem}[Four reactions for any prescribed finite alphabet]
\label{thm:analytic-three-species}
For every integer $m\ge2$ there is $N_0(m)$ such that for every
integer $N\ge N_0(m)$ the following three-species mass-action
network admits a compact uniformly hyperbolic first-return set
conjugate to the full two-sided $m$-shift in the positive orthant,
with a positive-entropy flow suspension.
\[
\begin{array}{rcll}
 2X_1+4X_2+6X_3&\longrightarrow&6X_1+3X_2+6X_3
       &k_0=\tfrac12,\\
 (N+2)X_1+4X_2+6X_3&\longrightarrow&NX_1+8X_3
       &k_1=(2N^N)^{-1},\\
 2X_1+(N+4)X_2+6X_3&\longrightarrow&(N+9)X_2
       &k_2=(2N^N)^{-1},\\
 2X_1+4X_2+(N+6)X_3&\longrightarrow&13X_2+(N+4)X_3
       &k_3=(2N^N)^{-1}.
\end{array}
\]
Its stoichiometric rank is three. Consequently three species and
four directed reactions suffice analytically when reaction orders
are unrestricted. Both counts are minimal for positive entropy.
\end{theorem}
\begin{proof}
Write the Lotka--Volterra system as
$\dot x_i=x_i(b_i+\sum_j A_{ij}x_j)$, where
\[
 b=(2,-1/2,0)^\top,\qquad
 A=\begin{pmatrix}-1&-1&-1\\-2&5/2&9/2\\1&-3&-1\end{pmatrix}.
\]
On its compact positive return tube, the nonsingular coordinates
$u_i=\log x_i$ give
$\dot u=b+\sum_j A_j e^{u_j}$, with $A_j$ the columns of $A$.
On every fixed compact $u$ cube,
\[
 (1+u_j/N)^N\longrightarrow e^{u_j}
 \quad\hbox{in }C^1\quad\hbox{as }N\to\infty .
\]
This follows by Taylor expansion of $N\log(1+u_j/N)$ and
differentiation, taking $N$ larger than twice the cube radius.
By Proposition~\ref{prop:lv-symbolic} the polynomial fields
$f_N(u)=b+\sum_j A_j(1+u_j/N)^N$
retain the hyperbolic $m$-shift for all sufficiently large $N$.

Set $X_j=N+u_j$ and $H(X)=X_1^2X_2^4X_3^6$.
The four stoichiometric columns are
\[
 \Gamma=2[\,b\mid A\,]
 =\begin{pmatrix}4&-2&-2&-2\\-1&-4&5&9\\0&2&-6&-2\end{pmatrix}.
\]
Their sources are $c,c+Ne_1,c+Ne_2,c+Ne_3$, with $c=(2,4,6)$.
Adding each column of $\Gamma$ gives exactly the nonnegative
integer products displayed above. The mass-action field is exactly
\[
 \dot X=H(X)\left[b+\sum_j A_j(X_j/N)^N\right]
        =H(X)f_N(X-N\mathbf1).
\]
The last three columns have determinant $-136$, and
$\Gamma(17,21,4,9)^\top=0$.
Thus these are four distinct nonzero reactions of rank three
with positive rational rates.

The common factor $H$ is positive and bounded above and away from
zero on the compact return tube. It changes only the clock,
preserving the hyperbolic return and positive flow entropy.
All three concentrations are positive for large $N$.
The lower bounds follow from Lemma~\ref{lem:planar-entropy} and
Corollary~\ref{cor:four}.
\end{proof}

\begin{remark}[Reaction order and attraction]
The construction uses exactly three species and has source
degree $N+12$. The approximation on a fixed compact return tube
proves existence for every sufficiently large integer $N$, without
giving a numerical threshold. Theorem~\ref{thm:conservative-minimum}
extends this construction to a conservative network with one more
species. The argument leaves open a purely analytical quadratic
construction and the question of attraction for this family.
For the quadratic CS6 system, Theorem~\ref{thm:chaotic-attractor}
establishes both a horseshoe and an attracting neighborhood by
validated computation.
\end{remark}

\subsection{The sharp conservative frontier}

\begin{theorem}[Simultaneous conservative minimum]
\label{thm:conservative-minimum}
Among conservative ordinary mass-action systems with unrestricted
reaction orders, four species and four directed reactions are necessary
for positive entropy on a compact invariant set, and both bounds are
attained simultaneously by an analytical construction realizing
each prescribed full $m$-shift, $m\ge2$, as a uniformly hyperbolic
first-return set relative to each sufficiently large mass class.
\end{theorem}

\begin{proof}
A strictly positive conservation vector gives $r\le n-1$.
Lemma~\ref{lem:planar-entropy} requires $r\ge3$ for positive entropy,
so $n\ge4$. Corollary~\ref{cor:four} requires at least four reactions.
For attainment use Theorem~\ref{thm:analytic-three-species}.
Its four stoichiometric column sums are $(3,-4,-3,5)$, so
Proposition~\ref{prop:exact-conservative-lift} has $q=5$.
Add $5S$ to every reactant complex and respectively
$2S,9S,8S,0S$ to the four product complexes, leaving the rates unchanged.
The resulting network has four species, four reactions, rank three
and conserved total concentration.
For each fixed $m\ge2$ and $N\ge N_0(m)$ the compact positive
return tube admits the lift for all $M>M_0(m,N)$. The affine
conjugacy preserves the hyperbolic $m$-shift in each such class.
\end{proof}

The conservative family has maximal reactant and product degree $N+17$.
No numerical sufficient $N$, mass threshold or attraction claim
is supplied for this family. Corollary~\ref{cor:conservative-cs6}
gives a cubic conservative attractor using the certified CS6 witness.

\subsection{A pulse in 27a attains the bimolecular minimum}
\label{sec:27a-analytical-pulse}

We return to the concentrations of Section~\ref{sec:square-horseshoe}.
The argument uses
the slow increase of the third species followed by a rapid conversion
to the first. The second species stores a record of the peak. Its
subsequent decay reverses the order of the return heights at large
peaks, which supplies the second branch of the return.

\begin{theorem}\label{thm:27a-analytical-pulse}
Consider either row of the following table of reactions.
\[
\begin{array}{c|cccc}
 &\multicolumn{4}{c}{\text{Directed reactions}}\\
\hline
 27\mathrm a & X\xrightarrow{2}\varnothing &
 Y\xrightarrow{1}2Z & X+Z\xrightarrow{1}2X & 2Z\xrightarrow{q/4}2Y\\
 \text{Fused} & X\xrightarrow{2}\varnothing &
 Y\xrightarrow{1}Z & X+Z\xrightarrow{1}2X & 2Z\xrightarrow{q/2}2Z+Y
\end{array}
\]
For each integer $m\ge1$ and every sufficiently small $q>0$,
the first upward return to $Z=2$ has a compact uniformly
hyperbolic invariant set in the open orthant conjugate to the
two-sided binary shift with $m+1$ consecutive ones forbidden.
The induced return at symbol zero is uniformly hyperbolic and
conjugate to the full two-sided shift on $m+1$ symbols. Both
conjugacies persist under small changes of the four rates.
The suspension has time-one entropy at least
\[
   \left(\tfrac32-o(1)\right)\frac{q\log(m+1)}{\log(1/q)} .
\]
In particular, writing $E(q)$ for the supremum of time-one
topological entropies over compact invariant subsets of the
open orthant, we have
\[
             \lim_{q\downarrow0}\frac{\log(1/q)}q E(q)=+\infty .
\]
The suspension contains a compact invariant subset with a dense
forward orbit, sensitive dependence and positive time-one entropy.
\end{theorem}

\begin{proof}
Put $u=X/2$, $y=Y/(2q)$, $z=Z/2$, $h=-(q/2)\log u$ and
$L=\log(1/q)$. Use $\omega=2$ for 27a and $\omega=1$ for the fused system.
Write $G(y,z)=\omega y+(1-\omega)z^2$ and
$c_\omega=\omega\sqrt\pi/2$. In the original time
\[
 u'=2u(z-1),\qquad y'=z^2-y,\qquad
 z'=qG(y,z)-2uz,\qquad h'=q(1-z).
\]
Write $f(P)=\log P+1/P-1$. Start on $z=1$ with $y_0\in J=[.9,1.1]$
and $h_0=f(P)$, $P>1$. Let $v(P)<1$ solve
$v-\log v=P-\log P$. Write $M_0=2L/3$ and
$M_j=\log\log M_{j-1}$ for $1\le j\le m$. In the coordinates
$(h_0,y_0)$ take the following closed rectangles of height $J$:
\[
\begin{array}{ll}
 B=A_0: & 1/(4L)\le qP^{3/2}\le 1/\sqrt{M_m},\\
 A_j: & 1/(4M_{j-1})\le v(P)\le 4/M_{j-1},\qquad 1\le j\le m.
\end{array}
\]
All $P$ tend uniformly to infinity. On $B$ we have
$h_0=M_0+O(\log L)$, while on $A_j$ for $j>0$ we have
$P\sim\log M_{j-1}$ and $h_0=M_j+O(1)$. Thus the rectangles
are disjoint. The smaller rectangles in this proof avoid the turn
between the two branches of the return.

Throughout, $D$ denotes differentiation in $(h_0,y_0)$ at fixed $q$,
with $e=(1,0)$. Constants in $O(\cdot)$ and inequalities with $C$
are independent of $q$, of the rectangle and of the initial point
for fixed $m$ and sufficiently small $q$. They may increase between
inequalities. A polynomial bound means $CL^C$ with this same
uniformity. All $o(1)$ estimates are uniform as $q\downarrow0$.
We will prove for the first upward return $(H,Y)$ that
\begin{equation}\label{eq:fixed-pulse-derivatives}
\begin{aligned}
 B:\quad &H\sim (c_\omega\,qP^{3/2})^{-1},
 & DH/H&=-\tfrac32 e+o(1),\\
 A_j,\ j>0:\quad &H\sim 1/v(P),
 & DH/(PH)&=e+o(1),\\
 \text{all}:\quad &Y=1+o(1),
 & DY&=o(1).
\end{aligned}
\end{equation}

\paragraph{Ascent and moving endpoint.}
Up to $u=q^3$ or $z=2q^{-2/3}$, let $r=y/z^2$ and
$V=1+\omega(r-1)-2u/(qz)$. The interval $J$ is invariant since
$r'=1-r-2qzrV$, $z'=qz^2V$ and $.7\le V\le1.2$ there.
We have $|r-1|\le .1e^{-t}+Cqz$. Integrate
$(h+f(z))'=q(z-1)(V-1)$, using
$\int q(z-1)\dd t\le f(z)/.7$, to obtain
$h+f(z)=f(P)+O(q^{1/3}L)$. Thus $u=q^3$ occurs first, at
$z=p$ with $p/P=1+O(q^{1/3}L)$.

In the independent variable $\xi=\log z$ we have
\[
 h_\xi=(1/z-1)/V,\qquad r_\xi=(1-r)/(qzV)-2r.
\]
For variations $a=Dh$, $b=Dr$ at fixed $\xi$,
\[
 |a_\xi|\le C(q|a|+|b|),\qquad
 b_\xi=-\lambda b+E a,\quad
 \lambda=2+\frac{1-2u/(qz)}{qzV^2},\quad
 |E|\le Cq\lambda .
\]
Indeed $V+(1-r)V_r=1-2u/(qz)$ and $V_h=4u/(q^2z)\le4q$. Since $\lambda\ge c/(qp)$
with absolute $c>0$, variation of constants bounds $|b|$ by
$e^{-c\xi/(qp)}+Cq\sup|a|$. Integrating the first inequality
over $0\le\xi\le\log p$ and absorbing $O(qL)\sup|a|$ gives
$a=e+O(qp+qL)$ and $b=o(1)$ at the endpoint. There
$h_\xi=-1+o(1)$, so $\theta=D\log p=e+o(1)$.
For the derivative of $r$ at the moving endpoint we also need
$r_\xi=o(1)$. In physical time,
\[
 (D_t+1)(r-1+2qz)=2qz(1-rV)+2qz',
\]
where $D_t$ is time differentiation. The right side is bounded
by $Cqz(e^{-t}+qz+q^2)$. The endpoint time is at least
$(1-1/p)/(1.2q)$. Convolution gives $r-1=-2qp+O((qp)^2)$
there, proving the required estimate. In particular
$D(r|_{u=q^3})=o(1)$.

\paragraph{Conversion down to one.}
Use $W=(u+z)/p$, $U=u/p$, $Z=z/p=W-U$, $R=y/p^2$
locally in this paragraph. With $\alpha=\log(u/q^3)$ as clock,
up to $U=1/2$,
\[
 W_\alpha=\frac{-2U+qpG(R,Z)}{2(pZ-1)},\qquad
 R_\alpha=\frac{Z^2-R}{2(pZ-1)} .
\]
Initially $W=1+o(1)$ and $R=1+o(1)$ with derivatives $o(1)$.
While $|W-1|\le1/8$ we have $Z\ge3/8$ and $0<R\le2$.
As $\int U\,\dd\alpha\le1/2$ and the clock length is $O(L)$,
$W=1+O(1/p+qL)$, closing the bound.
Writing $\nu=1/[2(pZ-1)]\asymp1/p$ and
$R_\alpha+\nu R=\nu Z^2$ shows $R=1+o(1)$ since
$|Z^2-1|\le C(|W-1|+U)$ and $\int \nu U\,\dd\alpha=O(1/p)$.

At fixed $\alpha$, $DU=-U\theta$. Consequently, with suprema
on this stage,
\[
\begin{aligned}
 \sup|DW|&\le o(1)+C(1/p+qL)(1+\sup|DW|+\sup|DR|),\\
 \sup|DR|&\le o(1)+C\sup|DW|.
\end{aligned}
\]
For the second inequality differentiate the damped equation.
The forcing is $2\nu Z\,DZ+(D\nu)(Z^2-R)$,
where $|D\nu|\le C\nu(1+|DW|)$ and
$|Z^2-R|\le o(1)+CU$. Use the same integral bound on $\nu U$.
These estimates give $DW,DR=o(1)$, also at the moving endpoint
since $D\alpha_{\rm end}=\theta$ and both speeds are $o(1)$.

Now put $Z=Z_{\rm in}e^{-\beta}$ with $Z_{\rm in}=W_{\rm in}-1/2$.
The same numerators in the two clock equations have denominator
\[
 \beta'=2p(W-Z)-qpG(R,Z)/Z.
\]
Until $z=1$, this is comparable to $p$ while $|W-1|\le1/8$,
because $q/Z\le qp=o(1)$ and $Z_{\rm in}=1/2+o(1)$.
The clock length is $O(\log p)$. Both speeds are $O(1/p)$
and their derivatives at fixed $\beta$ are bounded by
$C(1+|DW|+|DR|)/p$, using $|DZ|\le CZ$. Thus the same
value and derivative bounds persist by integration, including the
endpoint $\beta=\log(pZ_{\rm in})$ whose derivative is bounded.
This proves a unique transverse downward crossing. Denoting its
values by $u_b,y_b$ gives
\begin{equation}\label{eq:fixed-pulse-conversion}
 u_b/p=1+o(1),\quad y_b/p^2=1+o(1),\qquad
 D(u_b/p),D(y_b/p^2)=o(1).
\end{equation}
Taking logarithmic derivatives of the normalized quantities gives
$D\log u_b=\theta+o(1)$ and $D\log y_b=2\theta+o(1)$.
The time of the two conversion stages is $O(L/p)$.

\paragraph{Recovery at fixed time after the crossing.}
Reset time to zero at the downward crossing, and write
$T=(\log p)/2$, $d=qp^{3/2}$ and $t_*=12L$.
We always differentiate at fixed elapsed time, with $T$ used
only to split estimates. In particular $Dt_*=0$. On $[0,T]$
we have $z\le1$ by the inward speed at one, since
$y\le 5p^2e^{-t}$, $u\ge (p/3)e^{-2t}$ and $d=o(1)$.
The inequality
$z'+(2p/3)e^{-2t}z\le10qp^2e^{-t}$ gives
\[
 z(t)\le e^{-p(1-e^{-2t})/3}+15qp e^t,\qquad
 \int_0^T z(t)\dd t=O(1/p+d)=o(1).
\]
Hence $u(t)=(1+o(1))pe^{-2t}$ there. On $[T,t_*]$,
$z\le e^{-p/4}+23d+24qL=o(1)$, by integrating
$z'\le 2q+8qp^2e^{-t}$ up to a putative first hit of $1/4$.
Thus $u(T+s)\le3e^{-3s/2}$. In particular $u_*\le q^{16}$,
$|h_*|\le CqL$, where a star denotes evaluation at $t_*$.

\paragraph{Moderate peaks.}
On $A_j$, $j>0$, we have $p=O(\log L)$.
Throughout recovery $1/z$ is polynomially bounded since
$z'\ge-(2u+q)z$ and $\int_0^{t_*}u\dd t=O(p)$.
The derivatives of $z,y,\log u$ are polynomially bounded as well.
Indeed, for $N(t)=\sup_{s\le t}|Dz(s)|$,
\[
 |D\log u(t)|\le C+2tN(t),\qquad
 |Dy(t)|\le Cp^2e^{-t}+2N(t).
\]
Integrate $(Dz)'+(2u+2(\omega-1)qz)Dz=-2uzD\log u+\omega qDy$ to get
\[
 N(t)\le C(p+qp^2)+C\int_0^t(su(s)+q)N(s)\dd s .
\]
The integrated coefficient is $O(p)$ by the two bounds on $u$,
so Gronwall costs only $e^{O(p)}$.

From $u=q^3$ through conversion and recovery the exact identity
\[
            (u+z-\log z)'=q(1-1/z)G(y,z)
\]
therefore has integrated error $O(qL^C)$ in value and first
derivatives. Indeed in conversion divide the right side by
$2(pZ-1)$ and $\beta'$ respectively in the two clocks above.
All quantities after removing $q$, their derivatives, the clock
lengths and the derivatives of the endpoints have polynomial bounds,
and in recovery we just proved those bounds. As $p-P=o(1)$ here,
\[
 z_*-\log z_*=p-\log p+o(1),\qquad
 (z_*-1)D\log z_*=(p-1)\theta+o(1).
\]
It follows that $z_*\sim v(P)$ and $D\log z_*=-p(e+o(1))$.

\paragraph{Large peaks.}
On $B$, $d\ge c/L$ and $p$ grows faster than every power of $L$.
Define $K(t)=pe^{-2t}$, $I(s,t)=2\int_s^t u(w)\dd w$ and
$F(s)=\omega\int_0^s e^{w-s}z(w)^2\dd w+(1-\omega)z(s)^2$. Then
\begin{equation}\label{eq:fixed-pulse-integral}
 z(t)=e^{-I(0,t)}
     +\omega qy_b\int_0^t e^{-s-I(s,t)}\dd s
     +q\int_0^t F(s)e^{-I(s,t)}\dd s .
\end{equation}
Here $|F|\le3$, $|DF(s)|\le6N(s)$. Up to $T$ put
$D_0(t)=\sup_{w\le t}|D\log u(w)|$. We have
$|DI(s,t)|\le I(s,t)D_0(t)$ and
$I(s,t)\ge (K(s)-K(t))/3$. Differentiating
\eqref{eq:fixed-pulse-integral}, using $(1+x)e^{-x}\le C e^{-x/2}$
for $x\ge0$, yields
\[
 |Dz(t)|\le C(1+D_0(T))
 \left(e^{-(p-K(t))/6}+\frac{d}{\sqrt{K(t)}}+qL\right)
 +CqL N(T).
\]
Indeed the middle integral after $v=K(s)$ is bounded, including
its prefactor, by
\[ Cd\int_{K(t)}^p v^{-1/2}e^{-(v-K(t))/6}\dd v . \]
Taking suprema gives $N(T)\le C(1+D_0(T))$. Integrating
instead gives
\[
 \int_0^T |Dz|\,\dd t\le
 C(1+D_0(T))(1/p+d+qL^2).
\]
Since $D\log u(t)=D\log u_b+2\int_0^t Dz\,\dd s$, absorption
gives $D_0(T)=O(1)$ and $D\log u(t)=\theta+o(1)$ up to $T$.
At $T$ the pointwise estimate gives $|Dz(T)|=O(d)$, always
with the derivative taken before setting $t=T$.

For $T\le t\le t_*$ put $N_1=\sup_{[T,t_*]}|Dz|$. Then
$|D\log u(T+s)|\le C+2sN_1$ and
$\int_T^{t_*}u|D\log u|\dd t\le C(1+N_1)$.
On this interval $z=O(d)$, and
$|Dy(t)|\le Cp^2e^{-t}+C(1+N_1)$.
Integrating the equation for $Dz$ from $T$, with its nonnegative
damping, gives
$N_1\le C(d+qL)(1+N_1)$, hence $N_1=O(d)$.

We can now evaluate \eqref{eq:fixed-pulse-integral} and its
derivative at $t_*$. The first term and its derivative are
$O((1+p)e^{-cp})$ for some $c>0$. The last term and its derivative
are $O(qL)$ since $|DI(s,t_*)|\le C(1+I(s,t_*))$.
In the middle term differentiate first at fixed $s$ and then
substitute $v=K(s)$ in both integrals. For $v$ in any compact
subinterval of $(0,\infty)$,
\[
 I(s,t_*)=v+o(1),\qquad DI(s,t_*)=v\theta+o(1).
\]
Indeed $s=T-\tfrac12\log v$, and for bounded $w$ we have
$u(T+w)=e^{-2w}(1+o(1))$ and
$D\log u(T+w)=\theta+o(1)$ by the integral estimates on
both sides of $T$. The tails for $w>0$ are bounded by
$C(1+w)e^{-3w/2}$. Further,
$I(s,t_*)\ge(v-1)/3$ for $v\ge1$, so both transformed integrands
after removal of the prefactor $\omega qy_b/(2\sqrt p)$ are dominated
by $Cv^{-1/2}e^{-v/6}$. The limits of the integration endpoints
are zero and infinity. Since $D\log y_b=2\theta+o(1)$,
dominated convergence gives
\[
 \frac{z_*}{d}=c_\omega+o(1),\qquad
 \frac{Dz_*}{d}
 =\tfrac{\omega}{2}\theta\int_0^\infty (2-v)v^{-1/2}e^{-v}\dd v+o(1)
 =\tfrac32 c_\omega\,\theta+o(1).
\]
The domination and convergence on compact intervals are uniform,
so these estimates hold throughout $B$.

\paragraph{The long final ascent.}
On all rectangles $1/z_*$ and $D\log z_*$ are polynomially
bounded, $Dh_*=O(qL^C)$ and $Dy_*$ is polynomially bounded.
Also $r_*=1+O(qL^C)$ since $|z'|\le Cq$, $y\le2$ on the
last $6L$ units, and convolution of $y'+y=z^2$ there gives
$y_*=z_*^2+O(q)$. The barriers for $r$ apply again up to the
first upward crossing, as $u\le u_*$ while $z\le1$.
Thus $r=1+O(qL^C)$ by the time equation and $V=1+O(qL^C)$.
Integration in $\xi=\log z$ gives $H=f(z_*)+O(qL^C)$.

The variations at fixed $\xi$ now start at the moving lower
endpoint $\xi_*=\log z_*$ with
\[
 a(\xi_*)=Dh_*-\frac{1/z_*-1}{V_*}D\log z_*,
 \qquad b(\xi_*)=Dr_*-r_\xi(\xi_*)D\log z_* .
\]
Both are polynomially bounded by the value estimate for $r_*$.
The same variational equations hold, with
$\lambda\ge c/q$, $|E|\le Cq^{14}L^C\lambda$ and
$|a_\xi|\le CL^C(q^{14}|a|+|b|)$ since $u\le q^{16}$.
Integrating the damped equation gives
$\int|b|\dd\xi\le Cq|b(\xi_*)|+Cq^{14}L^C\sup|a|$.
Absorbing the resulting small multiple of $\sup|a|$ gives
\[
 DH=-(1/z_*-1)D\log z_*+O(qL^C),\qquad
 DY=b(0)=O(qL^C)
\]
by the exponential decay of the initial $b$ over $|\xi_*|\ge1$.
This proves \eqref{eq:fixed-pulse-derivatives}. The only intervening
section hit is the transverse downward crossing. If $\tau$ is the
whole flight time then $q\tau\le H+O(\log L)$, since the initial
ascent takes $O(1/q)$ time, conversion and recovery take $O(L)$,
and on the last ascent $\int qz\,\dd t\le\log(1/z_*)/.7$.

\paragraph{Cones and itineraries.}
In increasing order of $h_0$ the faces of $A_j$ for $j>0$
return at horizontal coordinates asymptotic to $M_{j-1}/4$
and $4M_{j-1}$. On $B$ the corresponding values are
$4L/c_\omega$ and $\sqrt{M_m}/c_\omega$ to relative error $o(1)$.
Hence the strict crossings are
\[
      B\longrightarrow A_j\ (0\le j\le m),\qquad
      A_j\longrightarrow A_{j-1}\ (1\le j\le m).
\]
Every path crossing a source horizontally contains a subpath
mapped across the target inside it, by taking a first hit of the
far side and the last preceding hit of the near side. This gives
every finite itinerary. Compactness and the closed transition
equations give every two-sided itinerary using the indicated edges.

Write the return derivative in rows $(a,b),(c,d)$ in section
coordinates. Uniformly $|a|\to\infty$, $b/a\to0$, $c,d\to0$.
The derivative is invertible by transversality. In the maximum
norm the cone $|\delta y|\le|\delta h|$ maps strictly inside itself
with expansion at least $|a|-|b|$. The inverse maps
$|\delta h|\le|\delta y|$ strictly inside itself with expansion
at least $(|a|-|c|)/|ad-bc|$, also tending uniformly to infinity.
For example, the slope derivatives on the two cones are bounded
respectively by $|ad-bc|/(|a|-|b|)^2$ and
$|ad-bc|/(|a|-|c|)^2$, both tending to zero. Iteration from
past and future thus gives continuous invariant lines with
uniform expansion and contraction. To see uniqueness directly,
two points with the same itinerary at all times lie at each time
in the same convex rectangle. Any nonzero horizontal-cone difference
stays in that cone and expands forward, by integrating along the
segment and using the constant sign of $a$ on each rectangle.
This is impossible by boundedness. If all differences lie in the
vertical cone, the second row contracts their vertical components
by a factor below $1/2$ at each step. Boundedness backwards forces
equality. Thus the coding is a conjugacy by compactness, since the
return is injective by first passage and the rectangles are separated.

Label $B$ by zero and the remaining rectangles by one. The number
of ones until the next zero recovers the index $j$ at each one.
The resulting shift forbids precisely runs of more than $m$ ones.
At visits to $B$ the $m+1$ possible gap lengths concatenate freely.
The first return to $B$ inherits the hyperbolic splitting, and its
roof multiplied by $q$ is bounded above by
$M_0+O_m(\log L)$, since each block has one destination in $B$
and at most $m$ others. Suspending the uniform Bernoulli measure
and applying Abramov's formula \cite[Theorem~4.1.4]{FisherHasselblatt2019}
gives the asserted entropy bound. As $m$ is arbitrary this also
proves the limit for $E(q)$.

All strict inequalities on the finite rectangles persist under
$C^1$ perturbations of the flow on compact positive flight tubes,
by transversality.

Choose an ergodic return probability of positive entropy by the
variational principle and ergodic decomposition. Its suspension is
flow ergodic with positive time-one entropy. On its compact support
almost every point has dense forward tails by ergodicity and a
countable base. To check sensitivity, suppose for each $\epsilon>0$
there were a nonempty relatively open set all of whose forward
images have diameter less than $\epsilon$. Choose a point there
with dense forward tails returning to this set at some integer time
$n\ge1$, by recurrence for the time-one map $T$. Comparing its
trajectory with its translate by $n$ and using density gives
$\sup_x d(T^n x,x)\le\epsilon$ on the support. For any finite
partition $\mathcal P$ with null boundaries, this forces
$H(T^{-n}\mathcal P\mid\mathcal P)\to0$ as $\epsilon\to0$.
This bounds the entropy rate of $\mathcal P$ from above by
conditioning on just one past symbol. Such partitions of arbitrarily
small mesh generate the Borel sets, contradicting positive entropy.
\end{proof}

\begin{corollary}[Two exclusions of Plesa and Sprott]\label{cor:fused-pulse}
The $(6,3)$ case of Problem~5.5 and the $(4,2)$ case of
Problem~5.6 in \cite{PlesaSprott2026} both admit chaotic sets.
For each fixed $m\ge1$ and all sufficiently small $q>0$ the
fused row gives a non-attracting horseshoe. Its return time
from symbol zero to the next zero is uniformly
$(2/3+o(1))\log(1/q)/q$ in physical time.
\end{corollary}
\begin{proof}
In the second row the concentration equations are
\[
 X'=-2X+XZ,\qquad Y'=-Y+(q/2)Z^2,\qquad Z'=Y-XZ .
\]
Counting by coordinate gives six monomials, three quadratic.
Under Definitions A.1--A.3 of \cite{PlesaSprott2026} the two
$Y$ terms fuse at rate one and the two $XZ$ terms fuse at rate
one. The other terms each give a single canonical reaction.
This gives precisely the displayed four reactions. The product
$2Z+Y$ has three molecules. The theorem supplies a transitive
sensitive set entirely in the positive orthant.
Indeed the suspension of the full shift is transitive, and the
positive-entropy argument above applies to the suspension of the
uniform Bernoulli law, which has full support.

The horseshoe is totally disconnected in the section. A local
unstable arc of a periodic point therefore contains points outside
it whose negative iterates converge to the periodic orbit. Uniform attraction
of a neighborhood would put the whole local arc in the set, since
each of these points is a forward image of points in that
neighborhood for arbitrarily large times.

For the time estimate, the upper bound was proved above. On the
last ascent of the flight ending in $B$, the height rises from
$h_*=O(qL)$ to $H=2L/3+O(\log L)$. Since $h'=q(1-z)\le q$,
this ascent alone takes at least $(H-h_*)/q$. This gives the
matching lower bound.
\end{proof}

\begin{corollary}[Analytical conservative attainment]
\label{cor:pulse-mass}
For each $m$ and sufficiently small $q>0$, the coding of 27a persists
on the mass simplex $X+Y+Z+W=M$ for all sufficiently large $M$
for the reactions
\[
 X\xrightarrow{2}W,\qquad Y+W\xrightarrow{1/M}2Z,\qquad
 X+Z\xrightarrow{1}2X,\qquad 2Z\xrightarrow{q/2}Y+Z.
\]
It also holds with $X+W\xrightarrow{2/M}2W$ replacing the first
reaction, in which case every positive mass simplex has such a set.
\end{corollary}
\begin{proof}
Replacing $2Z\to2Y$ by $2Z\to Y+Z$ at twice the rate leaves the
three-species field unchanged. Eliminating $W$ multiplies the second
flux, and in the variant also the first, by $1-(X+Y+Z)/M$.
On a compact neighborhood of the finitely many rectangle flight
tubes these fields converge in $C^1$ to the original field. Thus all
the strict crossings, cone estimates and conjugacies persist. In the variant,
homogeneity takes any solution $v(t)$ to $\rho v(\rho t)$ for
$\rho>0$, changing the mass by the factor $\rho$.
\end{proof}

\subsection{An analytical pulse tangency in the fused network}
\label{sec:fused-pulse-contact}

The fused row of Theorem~\ref{thm:27a-analytical-pulse} permits
an analytical unfolding. Its large peaks require a different
scaling from the peaks used for symbolic dynamics.

\begin{theorem}\label{thm:fused-pulse-contact}
Consider
\[
 X\xrightarrow{a}\varnothing,\qquad Y\xrightarrow{1}Z,\qquad
 X+Z\xrightarrow{1}2X,\qquad 2Z\xrightarrow{q/a}2Z+Y .
\]
For every sufficiently small $q>0$ the upward return at $Z=a$
has a strongly dissipative fixed saddle with a transversely
unfolded quadratic homoclinic tangency at
\[
 a=1+\frac{c_*+o(1)}{\log(1/q)},\qquad
 \log(1-c_*)+4c_*-3(1-e^{-c_*})=0,\quad .75<c_*<.80 .
\]
In every neighborhood of this $a$, a positive-length set of
values gives an ergodic physical probability in the open orthant
with compact support and positive time-one entropy.
\end{theorem}

Put $L=\log(1/q)$, $a=1+\epsilon=1+c/L$, $.75\le c\le .80$,
$(X,Y,Z)=a(u,v,z)$ and $h=-(q/a)\log u$. Then
\[
 u'=au(z-1),\qquad v'=qz^2-v,\qquad z'=v-auz,\qquad h'=q(1-z).
\]
At $z=1$ take coordinates $(h,\beta)$ with $\beta=v/q\in[.9,1.1]$.
Write $(H,\beta_+)$ for the upward return. Define
\[
 \Phi(t)=\frac{1-e^{-ct}}c,\qquad
 V'(p)=p^2/V(p)-1,\quad V(p)\sim p^2\quad(p\downarrow0),
\]
\[
 S(p)=\log p-1+\int_0^p (x^2/V(x)-1)\,\frac{dx}{x}.
\]
Here $p$ measures the peak of $qz$. The profile $V$ is unique.
Indeed $k p^2/(1+\sqrt p)$ and $K p^2/(1+\sqrt p)$ for
sufficiently small $k$ and large $K$ are lower and upper solutions
by substitution. Start at $p_0$ with $V(p_0)=p_0^2$ and let
$p_0\downarrow0$. Differences contract with logarithmic derivative
$-p^2/(V_1 V_2)$ in $p$. At zero,
$V=p^2-2p^3+O(p^4)$, by the barriers $p^2-2p^3\pm Kp^4$
for the limiting solution (integrate the difference inequality
from $p_0$ and let $p_0\downarrow0$). This expansion can be
continued to each fixed order by cancelling successive powers in
$VV'+V=p^2$ and using the next power with both signs as barriers.
Thus the expansions differentiate to any fixed order by the ODE.
At infinity $(V^2)'=2p^2-2V$ gives
$V=\sqrt{2/3}\,p^{3/2}(1+O(p^{-1/2}))$, also with logarithmic
derivatives. In particular $S$ increases onto $\mathbb R$ and
$S(p)=\sqrt{6p}+O(\log p)$ at infinity.

\begin{lemma}\label{lem:fused-pulse-profile}
The following four asymptotics hold with two derivatives in the
displayed local input, $\beta$ and $c$. The first two inputs
$s,x$ range over compact intervals. In the last two rows the local
inputs are $h$ and $\log h$, respectively, with differentiation
on intervals of bounded length.
\begin{align*}
 h=L+s:\quad
 H&=K_q(c)+e^{-c}J(s)+o(1),\\
 h=L-\log L-1+x:\quad
 H/L&=\Phi(1)+e^{-c-x}+o(1),\\
 .67L\le h\le .72L:\quad
 \log H&=L-h-1-ch/L+o(1),\\
 .26L\le\log h\le .34L:\quad
 H&=L\Phi(1+3\log h/L)+O(\log L).
\end{align*}
Here $J(S(p))=\log V(p)+p/V(p)$ and $K_q=L\Phi(1)+O(\log L)$ in $C^2$. In the last row
$H_{\log h}=3e^{-c(1+3\log h/L)}+o(1)$ and
$H_{\log h,\log h}=o(1)$. In all rows $\beta_+=1+O(q^{1/4})$
with two derivatives.
\end{lemma}

\begin{proof}
We detail the error estimates since the excursion uses all four
scales. Throughout, logarithmic derivatives of a positive variable
mean derivatives with respect to its logarithm.

\paragraph{Ascent.}
Stop at $u=q^{200}$ and put $p=qz$ there. Uniformly,
\[
 h=L+S(p)+O(q^{1/2}),\qquad qv=V(p)(1+O(q^{1/2})).
 \tag{A}
\]
In the first equality $h$ denotes the starting height. The errors
here are measured before inversion in $\log p$, with two derivatives
in $\log p,\beta,c$ and the local input. To see this, use
$w=qz$, $b=qv$ and a dot for $d/d\log w$. The exact equations are
\[
 \dot b=\frac{w(w^2-b)}{b-auw},\qquad
 \dot h=-\frac{w(w-q)}{b-auw},\qquad u=e^{-ah/q}.
\]
With $u=0$ the solution from $b(q)=q^2\beta$ differs from $V$
by $O(q^2)\exp(-k\int_q^w (1+x)x^{-2}\,dx)$ by the difference
equation and the same barriers. The first two $\beta$ derivatives
obey this bound with smaller $k$, by variation of constants
(the quadratic source is bounded by the damping coefficient
times the square of the first derivative divided by $b$).
Consequently replacing $b$ by $V$ in the height integral costs
$O(q)$, with the endpoint errors exponentially small for
$w\ge q^{.35}$. The term $\int_q^p q\,dw/V(w)$ is
$1+O(q/p+qL)$, accounting for the constant in $S$.

For clarity, the small $u$ perturbation is harmless even after
differentiation. Work up to the stop or $w=q^{-.70}$.
On the barrier region $b\asymp w^2/(1+\sqrt w)$, derivatives of
the two unperturbed right sides through order three in $b,\log w$
are bounded by $q^{-12}$. The extra terms through this order,
including $h,c$ derivatives, are bounded by $q^{175}$ since
$u\le q^{200}$ and $|h|=O(q^{-1})$. The unperturbed variational
system is triangular with nonpositive first diagonal and zero
second diagonal, so its propagator is bounded by $q^{-14}$ on
these intervals. The same bound with factor two holds after
adding the small terms by variation of constants. Applied first
to differences (use the averaged unperturbed Jacobian), then to
first and second variations, these bounds give errors below $q^5$.
Indeed first variations are at most $q^{-16}$ and second ones
at most $q^{-60}$, while the undifferentiated difference is
at most $q^{159}$ and its first variations at most $q^{110}$.
The equations give the endpoint derivatives as well. This closes
the barriers by taking them initially with slack. The integral
at the endpoints $q^{.35},q^{-.70}$ brackets all required
heights, so the stop is reached between them. Subtracting the
stop height $200qL/a$ gives (A). Since $pS'(p)=p^2/V(p)
\asymp 1+\sqrt p$, inversion has bounded local derivatives
through order two in $\log p$ as a function of the stated inputs.

\paragraph{Fast conversion.}
Set $A=p/q$, $B=b/q$ at the stop and $R=B/A$. Thus
$A\ge q^{-.65}$, $B\gtrsim q^{-.30}$ and
$q^{.35}\lesssim R\lesssim q^{-.35}$.
In time $At$ write $(u,z,v)=(AX,AY,BW)$. The equations are
\[
 X'=aX(Y-A^{-1}),\quad
 Y'=(R/A)W-aXY,\quad W'=(q/R)Y^2-W/A.
\]
At the end of conversion
\[
 u=A(1+O(q^{1/2})),\qquad v=B(1+O(q^{1/2})),\qquad z=O(R).
 \tag{B}
\]
These bounds hold holomorphically on fixed small complex disks
in $\log A,\log B,c$ about any real inputs. Indeed up to $X=1/2$
use $\log X$ along the straight segment from $\log(q^{200}/A)$.
The equations for $X+Y,W$ divided by $a(Y-A^{-1})$ have size
$O(q^{.65})$ while $|Y-(1-X)|,|W-1|\le1/8$, closing these
bounds in length $O(L)$. Continue for $30L$ in scaled time.
The same sums change by $O(Lq^{.65})$ as long as $X,Y,W$ are
bounded. The linear equation for $Y$ gives
$|Y|\le .6e^{-t/4}+C|R/A|$ while $\Re(aX)>1/4$, closing this
condition and proving (B). Holomorphic bounds below give derivative
bounds by Cauchy's inequalities on smaller disks.

\paragraph{Release.}
Restart the time in (B). The comparison functions are
\[
 v_0=Be^{-t},\qquad u_0=v_0 W(t),\qquad
 W(t)=R^{-1}e^{-\epsilon t}+(1-e^{-\epsilon t})/\epsilon .
\]
For real central inputs let $T$ be the late solution of $u_0(T)=1$,
$D=W(T)$, so $T=\log(BD)\asymp L$ and $D\asymp R^{-1}+L$.
Keep $T$ real and fixed on the complex disks, writing
$D=W(T)$, $\xi=Be^{-T}D$ there. All comparisons of positive
sizes below use central values. We show that at $t_f=T+20L$
\[
 z(t_f)=\frac{\xi}{D}\int_0^{e^T}
 \exp\left(-a\xi\int_0^x\frac{W(T-\log s)}D\,ds\right)dx
 +O\left(\frac1{LD^2}+q^{.15}/D\right).
 \tag{C}
\]
The integral is the final value for $z_0'=v_0-au_0z_0$,
$z_0(0)=0$, by the substitution $x=e^{T-t}$.

Here are details controlling the feedback, including its effect
on the order-one term in $1/z$. Put $g=(R^{-1}+t)^{-1}$ for
central inputs. Up to $T$, $|W|\asymp1/g$ and $\Re(au_0)$
is comparable to $|u_0|$ on small disks. Moreover
$g/|u_0|\le C/L$, since $e^t/(R^{-1}+t)^2$ is maximal at
an endpoint and $R/A=O(q^{.65})$. Bootstrap
$|u-u_0|\le |u_0|/4$. The linear equation for $z$ gives
$|z|\le Cg$ since $-g'/g=g\ll |u_0|$ and
$|v-v_0|\le Cq^{1/2}|v_0|+CqR^2$ under this bound on $z$.
Indeed $qR^2D=O(q^{.25})$, so the bound on $v$ closes the
estimate for $z$ with a fixed large constant. The exact identity
\[
 u-u_0=e^{-at}(u(0)-A)+
 \int_0^t e^{-a(t-s)}(v-v_0)(s)\,ds
 -z(t)+e^{-at}z(0)+a\int_0^t e^{-a(t-s)}z(s)\,ds
 \tag{D}
\]
gives $|u-u_0|\le C(q^{.2}|u_0|+g)$, closing the bootstrap.
Indeed $R e^{-\Re(a)t}/|u_0|=O(R/A)$.
The convolution with $g$ costs $O(g)$ for $R\le1$ since
$g(s)/g(t)\le1+t-s$ for $s\le t$. For $R>1$ split at $t/2$.
The late part costs $O(g)$ and the early part costs
$O(L e^{-\Re(a)t/2})$ by $\int_0^{t/2}g=\log(1+Rt/2)$.
This last term divided by $|u_0|$ is $O(L/A)$ up to time
one, then $O(L e^{T/2}/B)=O(L\sqrt{D/B})$.

On $[T/2,T]$ the comparison with $1/(aW)$ now gives
$z=1/(aW)+O(1/(LD))$. Indeed start at $T/3$, where
$g\asymp D^{-1}$, the comparison derivative is $O(1/(LD))$
and the forcing error is $O(|u_0|/(LD))$. The initial error
is exponentially damped. Past $T$, put $\tau=t-T$. The exact
equations give $|u|\le C e^{-.9\tau}$,
$|v-v_0|\le Cq^{.2}e^{-\tau}/D+Cq/D^2$ and $|z|\le C/D$
up to $t_f$. For the last bound apply the integral inequality
for $z$ with integrable coefficient $a|u|$, bootstrapping a
fixed large multiple of $1/D$ in the equations for $u,v$.
Equation (D) started at $T$ then gives
$|u-u_0|\le C(1/D+q^{.2})(1+\tau)e^{-.9\tau}$ by integrating
the equation for $u$ with forcing $auz-v_0$.
Comparing $z$ to $1/(aD)$ gives
$\int_T^{t_f}|z'|=O(1/(LD))$ by Gronwall, since
$|W(T+\tau)-D|\le C D\tau/L$ and $D\gtrsim L$.

Finally the last three terms of (D) annihilate constants.
On $[3T/4,T]$ replace $z(s)$ for $s\ge T/2$ by
$1/(aW(s))+O(1/(LD))$, whose leading term varies at speed
$O(1/(LD))$. The earlier part is exponentially small relative
to $1/D$ by the preceding convolution estimates at $T/2$.
Thus these terms are $O(1/(LD))$ there. On $[T,t_f]$ their
integral in absolute value is also $O(1/(LD))$, by the
total variation bound and exponential decay of the kernel.
In the difference equation for $z-z_0$ these errors are
multiplied by $O(1/D)$. Up to $T$ the damping is bounded
below, and after $T$ the kernel is bounded. The remaining
$v-v_0$ and initial errors contribute $O(q^{.15}/D)$,
including their convolution in (D), since
$qR^2D=O(q^{.25})$ and the kernel before $T$ damps
like $\exp[-k(e^{T-t}-1)]$ on $[3T/4,T]$.
This proves (C).

\paragraph{Evaluation and recovery.}
In (C),
\[
 \frac{W(T-\log s)}D=1+(D^{-1}-\epsilon)(1-s^\epsilon)/\epsilon .
\]
Hence $1/z(t_f)=aD(1+O(1/L))$. When $D=O(L)$, more precisely,
\[
 1/z(t_f)=aD+a(1-\epsilon D)(\gamma+\log(a\xi))+O(1/L),
 \tag{E}
\]
where $\gamma$ is Euler's constant. Indeed for $x\le L^2$
the inner integral is $x+(D^{-1}-\epsilon)x(1-\log x)$
with error $O(L^{-2}x(1+|\log x|^2))$ by Taylor's formula.
The integrated squared first-order error is $O(L^{-2})$
using the exponential weight. Beyond $L^2$ the real part of
the accumulated exponent stays at least $kL^2$ in modulus
with negative sign, by positivity of the real part of
$aBe^{-T}W$ for nonnegative times. Integrating the linear
term gives (E). For varying inputs one may use their own
$T=\log(BW(T))$ and set $\xi=1$ in (E). Indeed the analytic
shift is $\log\xi+O(1/L)$ since $W'/W=O(1/L)$ near $T$,
so $D$ changes by $(1-\epsilon D)\log\xi+O(1/L)$ when
$D=O(L)$, and otherwise by relative $O(1/L)$.

At $t_f$ one has $u\le q^{16}$, $h=O(qL)$ and
$v/(qz^2)=1+O(q^{1/2})$ with derivatives. These follow by
integrating $\log u$ from $T$, and convolving $qz^2$ over
the last $10L$ units where $z'=O(q/D^2+q^8/D)$.
Write $z_f=z(t_f)$. Recovery to $z=1$ gives
\[
 H=1/z_f+\log z_f-1+O(q^{1/3}(1+1/z_f)).
 \tag{F}
\]
Indeed, with $r=v/(qz^2)$ and independent variable
$l=\log(z/z_f)$,
\[
 r_l=(1-r)/(qzr-au)-2r,\qquad
 h_l=(1-z)/(zr-au/q).
\]
Here $u$ decreases, $|r-1|\le Cq^{1/2}$ by the inward
signs, and integrating the second equation gives (F).
For derivatives at fixed $l$ the first diagonal coefficient
is at most $-1/(2qz)$, and differentiating $z=z_fe^l$
costs bounded relative factors. Thus first and second variations
of $r$ are $O(q^{1/2})$ by scalar comparison, with source
$O(q^{1/2}/(qz))$ at each order. Variations of $h$ are
$O(1/z_f)$ by integration, which closes these bounds since
two derivatives of $u$ cost at most $O(q^{-4})$ relatively.
For a fixed endpoint use these estimates up to $z=1/2$.
There the moving-endpoint derivatives of $r$ are at worst
polynomial in $1/q$. On $[1/2,1]$ use fixed $z$ instead.
To see explicitly that no loss enters (F), on $[1/4,1/2]$
the same scalar damping applied to $r_l$ and then $r_{ll}$
gives $O(q^{1/2})$ at $1/2$, also for the mixed first
variation of $r_l$. Their initial polynomial bounds are
exponentially damped on successive subintervals. Thus the
endpoint chain rule preserves the estimates, and so does
continuation to one. This proves the claimed bound on $\beta_+$.

These are first upward returns. Until $X=1/2$ the conversion
has $z>1$. From there through $T$ one has $u\gtrsim1$.
After a downward crossing of one, $v/u\le a$ and while
$1/2\le z\le1$ this ratio cannot cross $a$ upwards, since
at equality $(\log(v/u))'=qz^2/v+\epsilon-az<0$.
At the first downward crossing of $1/2$ one has $v/u\le a/2$.
If this occurs during conversion then $X=1+o(1)$ there,
so $R\le a/2+o(1)$ and $v/u$ remains below $3a/4$ until
release by $X+Y=1+o(1)$ and the bound on $Y$ from its
linear equation. During release through $T$,
$v/u=(1+O(1/L))/W(t)$ and $W(t)\ge\min(W(t_0),1/\epsilon)$
for $t\ge t_0$. Taking $t_0$ at release or the later crossing
of $1/2$ therefore precludes any return to one.
The late interval has $z=O(1/D)$.

\paragraph{Substitution.}
For bounded $s$, (A) gives $p=S^{-1}(s)+o(1)$ and
$T=L+\log L+\log\Phi(1)+\log V(p)+o(1)$.
Substituting in $D=L\Phi(T/L)+R^{-1}e^{-\epsilon T}$
and (E)--(F) gives the first row. For bounded $x$,
$p\sim e^x/L$, $R\sim p$, $T/L\to1$, giving the second.
In the third row $p\sim e^{h-L+1}$, $R\sim p$,
$T=h+O(1)$ and $D\sim e^{-ch/L}/p$.
In the fourth row $p\sim h^2/6$, $B\sim C h^3/q$ for a
positive constant $C$, so $T=L+3\log h+O(\log L)$.
Implicit differentiation gives $T_{\log h}=3+o(1)$ and
$T_{\log h,\log h}=o(1)$ since $W'/W=O(1/L)$.
Equations (E)--(F) give the last row and both derivatives.
All substitutions are in the indicated local norms by (A),
the complex estimates and implicit differentiation.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:fused-pulse-contact}]
The derivative of $\log V+p/V$ is
$(p^2+p-p^3/V)/V^2$. It vanishes where $V=p^2/(1+p)$.
The difference is negative initially and positive eventually.
At equality its derivative is $p(p^2+p-1)/(1+p)^2$.
Equality at the positive zero of this derivative would be a
strict local minimum of the difference by the ODE, impossible
at a first zero from below. Hence there is precisely one crossing
and $J$ has a nondegenerate minimum at $s_0$.

The second row of Lemma~\ref{lem:fused-pulse-profile} gives a
fixed saddle near $x=-c-\log(1-\Phi(1))$. Its expanding
multiplier is $-L(1-\Phi(1)+o(1))$, the contracting multiplier
is $O(q^{1/4})$ by the determinant, and neither vanishes by
transversality of the return. Its stable curve is a graph
$h=L-\log L-1+x_s(\beta,c)$ with uniformly bounded $C^2$
norm of $x_s$. Its unstable curve extends as a graph over
$h=L+s$ near $s_0$, also with bounded $C^2$ norm. For details,
solve the second row for $x_i$ given $x_{i+1},\beta_i$ near
the saddle, permitting $x_{i+1}=\log L+1+s$ at the last
step. This inverse has derivatives $O(1/L)$ in $x_{i+1}$
and $o(1)$ in $\beta_i$
and bounded second and parameter derivatives. Substitution in
the equation for $\beta_{i+1}$ gives spatial derivatives
$O(q^{1/4})$. On bounded sequences in the small saddle box
these two updates contract in the supremum norm, with $\beta_0$
prescribed for the forward half or $x_0$ for the backward half.
The unique full sequence is constant. The half sequences tend
to it by contraction away from their endpoints. Differentiating
the fixed equations twice gives the asserted bounds.

From the extended unstable graph take three steps. The first
height is $h_1=K_q(c)+e^{-c}J(s)+o(1)$, the second satisfies
$\log h_2=L-h_1-1-ch_1/L+o(1)$. These lie strictly inside
the third and fourth ranges, respectively. Subtract the stable
height evaluated at the third output $\beta_3$. The resulting
separation $\Delta$ satisfies, with $d=4-3\Phi(1)$,
\[
 \Delta/L=\Phi(d)-1+o(1),\qquad
 \Delta_s=-3e^{-c(d+1)}J'(s)+o(1).
\]
The first estimate holds with one $c$ derivative and the second
with one $s$ derivative by the four rows and the chain rule.
There is a unique nearby critical point tending to $s_0$,
with negative second derivative. The limiting critical value
divided by $L$ changes sign simply at $c_*$. Indeed its sign
is that of $\log(1-c)+4c-3(1-e^{-c})$, strictly decreasing
on the stated interval and of opposite signs at the endpoints.
Thus the exact critical value vanishes transversely for small
$q$. The excursion leaves the saddle box, and the two smooth
curves have quadratic contact since at a critical zero the
return is an immersion and the stable graph is regular.
Proposition~\ref{prop:unfolded-physical} now gives the physical
probability assertion.
\end{proof}

\begin{corollary}[Coexistence with six coordinate terms]
\label{cor:fused-pulse-coexistence}
Write $a_*(q)$ for the contact just obtained. For each sufficiently
small $q>0$ take any neighborhood of $(a_*(q),q)$ in the
two-parameter plane. On either side of the contact the parameters
in this neighborhood admitting infinitely many
attracting periodic orbits and infinitely many ergodic physical
laws of positive time-one entropy with pairwise disjoint compact
supports have Hausdorff dimension at least $3/2$ and packing
dimension two. In the four independent rates the corresponding
bounds are $7/2$ and four. Any prescribed finite multiplicities
occur on a set of positive area in the two parameters and
positive volume in the four rates. In the infinite case the two sequences of invariant
probabilities may have the prescribed common limits of
Theorem~\ref{thm:common-chaotic-limits}.
\end{corollary}

\begin{proof}
Identify the moving section by $(h,\beta)$. The return is an
orientation-preserving embedding near the closed homoclinic orbit.
Each segment is a first upward passage with transverse ends.
At a stationary point at $z=1$ during conversion after $X=1/2$
or during release through $T$, one has $z''=q-v=q-au<0$.
Such a maximum cannot be the first hit from above. After crossing,
the ratio barrier in Lemma~\ref{lem:fused-pulse-profile} precludes
another contact before recovery. The first-hit itinerary therefore
persists in open neighborhoods. Backward uniqueness gives injectivity
and the flux formula gives the sign of the determinant.

The contact graph is locally real analytic. No uniform radius as
$q\downarrow0$ is needed. The polynomial flow and the transverse
hitting equations extend holomorphically near each of the finitely
many local passages at the fixed parameters. For the saddle and
its graphs, the sequence contractions above extend to small complex
neighborhoods of the real solutions. The entries range in compact
subsets of the branch domains and each row uses a fixed finite
number of entries. The row derivative sum remains strictly below
one in a small supremum ball. Shrink the parameter disk until the
residual at the center is smaller than the radius times one minus
the contraction bound. The iterates converge uniformly there,
giving holomorphic graph values. The equations $\Delta_s=\Delta=0$
have invertible derivative in $(s,c)$ by quadratic contact and
transverse unfolding. Apply the analytic implicit function theorem.
The local solutions agree by uniqueness of the critical point and
strict monotonicity of the critical value on the indicated interval.

Write $J_*(q)$ for the determinant at the continued fixed saddle
on this graph. The second row of the profile lemma gives
\[
        0<J_*(q)\le C\log(1/q)\,q^{1/4}\longrightarrow0 .
\]
Thus $\log J_*$ is a nonconstant real analytic function on
$(0,q_0)$ for sufficiently small $q_0$. Its derivative has
isolated zeros. Every neighborhood therefore contains a contact
where the required tangent derivative is nonzero. The expanding
multiplier is negative and strong dissipation holds. Apply Theorem~\ref{thm:surface-infinite-dimension} there on each side.
Theorem~\ref{thm:common-chaotic-limits} also permits prescribing the common
weak limits.

Use a relatively compact neighborhood of the closed section orbit
where the roof is smooth, positive and bounded above and below.
Suspending disjoint invariant supports keeps them disjoint since
successive upward hits are unique. The normalized roof integral
transfers the laws, division by the mean roof preserves positivity
of entropy, and a short flow box over a positive-area basin gives
positive volume. Finally, in reaction order the rates are
\[
 (k_1,k_2,k_3,k_4)=(ab,b,d,qd/a),\qquad b,d>0 .
\]
Dividing concentrations by $b/d$ and using time $bt$ gives
exactly the normalized equations. The inverse uses
$a=k_1/k_2$ and $q=ak_4/k_3$. Taking a product with two short
intervals in $b,d$ adds two to both dimensions and preserves
positive volume for the finite conclusions. The rate change is
locally bi-Lipschitz. The last product still has three molecules.
\end{proof}

\section{Conclusions and open questions}
\label{sec:conclusions}

The least chemical complexity that permits positive entropy also
permits that entropy to be observed in time averages from a positive
volume of initial conditions. With three species and four directed
reactions, the same reaction diagram can support infinitely many
distinct chaotic physical measures and infinitely many attracting
periodic orbits simultaneously. Adding one species
allows conservation. In the homogeneous construction a change of
total mass simply dilates concentrations and rescales time.

The distinction between topological and statistical information
remains important even at this minimum. The explicit examples tell
us where trajectories go. The parameter selection argument tells
us how time averages behave at other rates. The following questions distinguish the two problems.

\paragraph{Which additional chemical restrictions are possible?}
Problem~5.5 with six coordinate terms and two quadratic terms
reduces to the two rate families in Theorem~\ref{thm:six-two-forms}.
Neither has been shown here to carry positive entropy. Under
conservation with four species and four fully bimolecular reactions,
Corollary~\ref{cor:conservative-lists} leaves five possible pairs
of quadratic sources. Theorem~\ref{thm:conservative-square-models}
restricts the rates for one pair, and
Theorem~\ref{thm:conservative-mixed-threshold} excludes a mass
interval above the equilibrium threshold for another.
Under equal-coefficient fusion the remaining product constraint
in Problem~5.6 calls for a different construction. Even dominant
rational transport of a four-reaction bimolecular field to the
small-$q$ pulse is excluded by
Theorem~\ref{thm:fused-pulse-rational-transport}.

\paragraph{Can one specify the rates of physical chaos?}
For 27a the trapping proof uses first rate $12/5$, whereas the
contact in Theorem~\ref{thm:square-physical} lies near $2.08461$.
For CS6 the corresponding numbers are $2$ and approximately
$1.99624$. Even a successful parameter set of positive relative
length in every sufficiently small neighborhood of a contact would
not determine membership of a specified rate vector.

For 27a, Figure~\ref{fig:square-return} compares the return
enclosures with a finite-time experiment. Starting at
$(H,y)=(115,.964716)$ with unit horizontal tangent, we integrated
the field and variational equation by DOP853. At each upward
crossing we subtracted the flow vector times $\delta z/\dot z$
from the tangent and normalized it in the section. After discarding
128 returns we summed the logarithms of the next 1024 stretch
factors and divided by the return count or the elapsed physical
time. Absolute tolerances were one hundredth of the indicated
relative tolerances. Both finite-time estimates lie below the lower
bound $0.0028328521$ for topological entropy. Neither a limiting
exponent nor a positive-volume basin follows from these samples.

\paragraph{Is the inner CS6 attractor transitive?}
Almost every positive initial condition approaches
$\mathcal A_{\rm in}$. Does the unstable closure $H$ of
Theorem~\ref{thm:cs6-indecomposable} fill the phase $B_0$?
The enumeration in Theorem~\ref{thm:eight-flip} rules out
sinks of section period below twelve. It leaves open the
possibility of longer attracting cycles.

\paragraph{How large is the infinite coexistence set?}
Does infinite coexistence occur on a set of positive rate
volume in 27a? Theorem~\ref{thm:periodic-sheet-bound} shows
that any increase of the Hausdorff dimension above $7/2$
must come from rates where no sequence of sinks satisfies
its quadratic return hypotheses in the charts used here.
The set constructed in Corollary~\ref{cor:compact-endpoint}
has zero measure at the critical exponent.
Can one bound the exceptional set of parameters for which
every sequence of sinks escapes these charts?

Theorem~\ref{thm:common-chaotic-limits} selects common limits
with zero-volume basins. Can a common limit with positive
entropy have a positive-volume basin in one of the chemical
families? Theorem~\ref{thm:physical-common-limits}
modifies the return on disjoint strips by smooth functions flat at
their accumulation set. Analyticity precludes this particular
pasting argument. Wandering domains themselves can occur in
analytic systems. Berger and Biebler \cite[Theorem~B]{BergerBiebler}
obtain historic wandering components for a dense set of parameters
near the origin in suitable five-parameter unfoldings in the Newhouse
domain, including the real analytic case. In their components the
empirical measures diverge. Our question requires convergence on a
set of positive volume in the given chemical family.

\paragraph{How much entropy does the pulse carry?}
Theorem~\ref{thm:27a-analytical-pulse} gives hyperbolic returns
on arbitrarily large finite alphabets. The threshold on $q$
depends on the alphabet size, and the time between returns grows.
What is the asymptotic order of $E(q)$ as $q\downarrow0$?
The inducing construction bounds the entropy of particular
compact sets from below. An upper estimate of matching order
would have to control all recurrent trajectories.

\appendix
\section{Why one quadratic reaction cannot suffice at the minimum}
\label{app:single-mixed}

Here we prove the lower bound on the number of quadratic reactants
in Theorem~\ref{thm:bimolecular-minimum}. Throughout this appendix
a source is the reactant complex. We use $0$ for the empty complex.
The proof first reduces all choices of positive real rates to two
lists of sources. For the list without a constant input a finite
calculation selects among analytical obstructions. All inequalities
used in the calculation are identities or coefficient signs over
the integers.

\subsection{Recurrence and order}
Suppose a compact invariant set in three species has positive entropy.
By the variational principle and ergodic decomposition, take an
ergodic time-one probability of positive entropy and choose a generic
point recurrent in both directions in its support. We call its full
trajectory the chosen orbit. It can satisfy no nontrivial affine
constraint, since projecting the field restricted to such a plane
onto that plane gives a planar equation for this orbit.
Lemma~\ref{lem:planar-entropy}'s recurrence argument would give
zero entropy. In particular every coordinate varies and stays positive.
Indeed a zero at any time forces that coordinate to vanish at all
earlier times by the kinetic inequality $\dot x_i\ge-Cx_i$ on the
compact set, hence at all times by analyticity.

Write $E$ or $\langle\cdot\rangle$ for expectation after averaging
the probability over one unit of flow time. This invariant probability
has the chosen orbit in its support by continuity. Almost every
trajectory is strictly positive by the same recurrence argument and
genericity. We use stationarity to integrate total derivatives,
with bounded derivatives on the support unless separately justified.
A bounded stable linear response to the full past of a continuous
input is stationary as well, by its convolution formula.

Corollary~\ref{cor:four} requires four columns forming a positive
circuit. All sources must be distinct. Otherwise merging equal
monomials gives at most three effective columns. Rank at most two
is excluded as above. At rank three a linear functional pairing to
one with each effective column increases on the positive orbit.
Every species occurs in a source since otherwise its stoichiometric
row is nonnegative, hence zero by positive circulation.

\begin{theorem}[Signed order after a monomial clock]
\label{thm:clock-order-obstruction}
Write the polynomial mass-action field as
$F_i(x)=\sum_r\Gamma_{ir}k_rx^{\alpha_r}$ on $\R^3_{\ge0}$.
Suppose there exist $b\in\R^3$, $\tau\in\{-1,1\}$ and
$\epsilon_i\in\{-1,1\}$ such that
\begin{equation}\label{eq:clock-order-sign}
 \tau\epsilon_i\epsilon_j\Gamma_{ir}(\alpha_{jr}-b_j)\ge0
 \qquad(i\ne j,\ \text{every reaction }r).
\end{equation}
For all positive rates, every compact invariant set in the closed
orthant has zero topological entropy for the time-one map.
For fixed signs the test is just the intersection of upper and lower
bounds on each $b_j$ separately. Since all finite endpoints are source
exponents, a feasible clock can always be chosen integral.
\end{theorem}

\begin{proof}
Choose the positive orbit as above. Write
$E=\operatorname{diag}(\epsilon_1,\epsilon_2,\epsilon_3)$, orient time
by $x(t)=\phi_{\tau t}(x(0))$, set $ds/dt=x(t)^b$, and put $z=Ex$.
The new clock ranges over all of $\R$: recurrence in each direction
gives infinitely many disjoint visits of a fixed positive duration to
a compact interior neighborhood, on which $x^b$ is bounded below.
Recurrence in the new time therefore holds too. On the open signed
orthant the transformed field $G(z)=\tau E x^{-b}F(x)$ satisfies
\[
 \partial_{z_j}G_i
 =\tau\epsilon_i\epsilon_j\sum_r
 \Gamma_{ir}k_r(\alpha_{jr}-b_j)x^{\alpha_r-b}/x_j\ge0
 \qquad(i\ne j).
\]
Two solutions preserve strict coordinatewise order on any common
finite forward interval. Indeed, their difference solves a linear
equation whose matrix averages $DG$ over the intervening segment in
the convex signed orthant. Adding a sufficiently large scalar multiple
of the identity by exponential rescaling makes every entry nonnegative,
so the integral series preserves strict positivity.

Suppose two orbit points were strictly ordered in every coordinate.
Translate the first to $s=0$ and denote their time separation by $T>0$.
The sequence $z(nT)$ is strictly monotone in each coordinate and bounded,
hence converges to some $p$. Take recurrence times $n_jT+r_j$ with
$n_j\to\infty$ and, after passage to a subsequence, $r_j\to r\in[0,T]$.
Continuous dependence along the interior backward segment from $z(0)$
to $z(-r)$ gives $p=z(-r)$. In particular $p$ is interior. Continuity
of the time-$T$ map makes $p$ fixed by it, forcing the original orbit to
be $T$-periodic in the new clock, a contradiction.

Strict comparability is open, so the signed orbit closure also has no
such pair. Orthogonal projection $\Pi$ along $(1,1,1)$ is bi-Lipschitz
there: the unit directions of nonzero differences avoid both open
orthants of constant sign, and on the remaining compact part of the
unit sphere $\|\Pi v\|$ has positive minimum. Project the \emph{original}
signed field $EF(Ez)$ using this Lipschitz inverse on the projected
closure. The resulting planar field is Lipschitz and extends to the plane
componentwise, for instance by the infimum of cones of the same Lipschitz
constant. Its projected orbit is recurrent. The planar recurrence
argument applies to Lipschitz fields: uniqueness and a small transverse
segment at a regular point give ordered successive crossings by the
Jordan curve argument, excluding recurrence unless the orbit closes.
Injectivity lifts stationarity or periodicity to the original orbit.
In every case genericity puts the measure on a fixed point or periodic
flow orbit, with zero entropy. Ergodic decomposition and the variational
principle finish the proof.
\end{proof}
In particular the argument works on a convex slab containing the
orbit whenever the off-diagonal derivatives have the required signs
throughout the slab.

\subsection{Reduction to two source lists}
With at most one quadratic reaction, the absence of a mixed
reactant gives nonnegative off-diagonal derivatives, excluded
by Theorem~\ref{thm:clock-order-obstruction} with $b=0$ and all
signs positive. The remaining three sources are distinct elements
of $\{0,X,Y,Z\}$. As every species occurs, the only lists up to
permutation are
\[
  0,X,Y,X+Z \qquad\text{and}\qquad X,Y,Z,X+Y .
\]

\begin{lemma}[Constant input]\label{lem:constant-bimolecular}
The first list with both sides of degree at most two excludes
positive entropy at all positive rates.
\end{lemma}
\begin{proof}
Only $X+Z$ can consume $Z$, so it must do so by the positive circuit.
Denote its rate by $\ell$. Subtract $i/\ell$ from the concentration of
$Z$, where $i$ is the coefficient of $x$ in its equation. In translated
coordinates we have
\[
 \dot x=A+By-kx+r\ell xz,\quad
 \dot y=C-hy+bx+q\ell xz,\quad
 \dot z=D+fy-\ell xz,
\]
where $A,B,C,D,b,f,q\ge0$, $A+C+D>0$, $h>0$ and $r\in\{-1,0,1\}$.
Only $Y$ can consume $Y$. Translation adds the nonnegative input
$qi x$ to the second equation. If $D=f=0$ recurrence forces
$z=0$. Otherwise $z>0$ on the orbit since it increases strictly
when nonpositive. If $r\le0$, reverse time and use signs $(1,-1,1)$
in the order proof. Thus $r=1$, so $X+Z\to2X$ and $q=0$ by the
size bound. Mean balance gives $k>0$, and $b>0$ since $y$ varies.

The coordinates are bounded away from zero. Indeed $D+fy$ has a
positive lower bound $\delta$ if $D>0$. Otherwise $f>0$ and either
$C>0$ or $A>0$. In the latter case $\dot x\ge A-kx$ gives $x\ge A/k$
on the complete orbit. In both cases $\dot y\ge\delta_0-hy$ for
some $\delta_0>0$, giving the required input bound.
For a common upper bound $M$, $\dot z\ge\delta-\ell Mz$ gives a
positive lower bound on $z$, and
$\ell M\int_{t-T}^t x(s)\,\dd s\ge\delta T-M$. Take $T>M/\delta$
and use $\dot x\ge-kx$ to bound $x$ below. Then $b>0$ bounds $y$
below. These bounds extend to the measure support by genericity.

Put $s=b/\ell$, $N=1/z$ and $S=y+s\log z$. Stationarity applied
to primitives of continuous functions of $S$ gives
\[
 0=E[\dot S\mid S]=C-hm+s(D+fm)E[N\mid S]+sf c,
 \quad m=E[y\mid S],\quad c=\operatorname{Cov}(y,N\mid S).
\]
Here $c\ge0$ since $y=S+s\log N$ increases with $N$ at fixed $S$.
Thus with the nondecreasing function $n(m)=(hm-C)/(s(D+fm))$,
total covariance gives
\[
 \operatorname{Cov}(y,N)=\operatorname{Cov}(m,n(m))
       +E\left[c\frac{D+f E y}{D+fm}\right]\ge0 .
\]
Set $u=x/E x$, $v=y/E y$, $w=z E x/E[xz]$ and $p=uw$.
Stationarity of $z$ and $\log z$ therefore gives
\[
 1=E\left[\frac{D+fy}{E[D+fy]}\frac1w\right]\ge E[1/w].
\]
Since $z$ varies, strict Jensen gives $E\log p>E\log u$.
Divide the inputs to $x,y$ by $kE x,hE y$, respectively.
By flux balance they become convex combinations
$\alpha+\beta v+\gamma p$ and $\delta_1+\eta u$ with $\gamma>0$.
Their ratios to $u,v$ have mean one by stationarity of the logarithms.
Concavity first in expectation and then in each combination gives
\[
 E\log v\ge\eta E\log u\ge E\log u,\qquad
 E\log u\ge\beta E\log v+\gamma E\log p>E\log u,
\]
a contradiction since $E\log u\le0$.
\end{proof}

\subsection{Three linear sources and one mixed source}
\label{sec:linear-mixed-energy}

For sources $X,Y,Z,X+Y$ assume rank three and let the positive
kernel generator be $h$. Write $\Gamma_0$ for the matrix of the
first three reaction vectors, in order. With arbitrary positive
row factors $t_i$, set
\[\begin{gathered}
 A=\operatorname{diag}(t_i)\Gamma_0\operatorname{diag}(h_1,h_2,h_3),
 \qquad p=-A\mathbf1,\\
 \det(sI-A)=s^3+e s^2+f s+d,\qquad b=(A+eI)p.
\end{gathered}\]
Define
\[
 H_1=p_1(e-p_2)-b_1,\qquad
 L_1=b_1(f-b_2)-d(e-p_2),
\]
and interchange indices $1,2$ for $H_2,L_2$.

\begin{theorem}[Two moment inequalities for a single mixed source]
\label{thm:linear-mixed-energy}
At positive rates $k_i$ let $\rho>0$ satisfy
$\rho=k_1 k_2 h_4/(k_4 h_1 h_2)$ and set
$x_i^*=\rho h_i/k_i$ for $1\le i\le3$.
With $t_i=\rho/x_i^*$, positive entropy on a compact invariant
set in the closed orthant requires a common $R>0$ such that
\[
 H_1R+L_1>0,\qquad H_2R+L_2>0 .
\]
In particular, nonpositive coefficients in both $H_i,L_i$ as
polynomials in the row factors, for one fixed $i$, exclude
entropy at all rates. Products can have arbitrary molecularity.
\end{theorem}
\begin{proof}
Normalize the three concentrations by $x_i^*$ and denote the
resulting state by $\xi=(u,v,w)^\top$. With $q=uv$, all four
rates are $\rho$ times the corresponding entry of $h$ times
$u,v,w,q$, respectively. Thus $\dot\xi=A\xi+p q$. The matrix $A$
is invertible by the positive circuit, since any three columns
are independent. Stationarity on the chosen orbit gives
$\langle\xi\rangle=\mathbf1\langle q\rangle$. Therefore
\[
 \langle u(q-v)\rangle=\langle v(u-1)^2\rangle>0,\qquad
 \langle v(q-u)\rangle=\langle u(v-1)^2\rangle>0 .
\]
Equality would give a constant coordinate on the chosen orbit
by continuity and support, a planar case.

We may assume $p,Ap,A^2p$ independent. Indeed their span is
$A$-invariant and contains the input. If proper, the quotient
evolves by a homogeneous invertible linear generator of dimension
at most two. A bounded recurrent orbit in this quotient is zero
or periodic, by the real Jordan form. A zero projection leaves a
planar restriction. A nonconstant periodic projection leaves a
scalar equation over a periodic base. Its successive values after
each least period are monotone by uniqueness and bounded. Recurrence
forces their limit to be the starting value, since return times
approach integer multiples of the base period modulo that period
and the velocity is bounded. Thus the whole orbit is periodic,
again impossible.

Choose a row $\ell$ with $\ell p=\ell Ap=0$ and $\ell A^2p=1$.
Writing $\theta=\ell\xi$ and using Cayley--Hamilton gives
\[
 q=\theta'''+e\theta''+f\theta'+d\theta,\qquad
 \xi=p\theta''+b\theta'+d\mathbf1\theta .
\]
For the latter identity, apply $\ell,\ell A,\ell A^2$ to both
sides, using $A\mathbf1=-p$ and the characteristic equation.
These rows are independent by their pairings with $p,Ap,A^2p$.
Consequently
\[
 q-v=\theta'''+(e-p_2)\theta''+(f-b_2)\theta' .
\]
Pair this expression with $u$ and integrate by parts in stationary
time. All derivatives are bounded on the compact support. Terms
of odd combined order vanish and the rest give
\[
 \langle u(q-v)\rangle
  =H_1\langle(\theta'')^2\rangle+L_1\langle(\theta')^2\rangle .
\]
The other pairing gives the same formula with index two. Both
squared moments are positive, since vanishing of either would
make $\theta$ constant on the bounded chosen orbit. Division
by the second moment proves the claim with
$R=\langle(\theta'')^2\rangle/\langle(\theta')^2\rangle$.
\end{proof}

For the coefficient test each variable has degree at most two
in $H_i,L_i$. Indeed $f,d$ are sums of principal minors with
the appropriate signs and $b_i$ has no squared row factor since
the diagonal term in $Ap$ cancels the corresponding term of $ep$.
We evaluate on $\{-1,0,1\}^3$ and recover eight times each coefficient
by tensor interpolation. In one variable the rows of twice the inverse
evaluation matrix are $(0,2,0),(-1,0,1),(1,-2,1)$.
A coefficientwise nonpositive polynomial $H_i R+L_i$ is impossible.
The same applies to
\[
  a(t_j/t_k)(H_1 R+L_1)+b_0(H_2 R+L_2)
\]
for any $j,k\in\{1,2,3\}$ and $a,b_0\in\{1,\ldots,8\}$, since
all factors and $R$ are positive. Negative exponents after the
monomial shift are harmless.

\subsection{Special products for the mixed source}

\begin{corollary}[Complete exclusion of bimolecular pair annihilation]
\label{cor:linear-annihilation}
For the same sources with bimolecular products and $X+Y\to0$,
all compact invariant subsets of the closed orthant have zero
time-one entropy at all positive rates.
\end{corollary}
\begin{proof}
Assume positive entropy and use the normalization and invariant
probability of Theorem~\ref{thm:linear-mixed-energy}. Thus
$p_1,p_2<0$, $p_3=0$. Put
$m=\langle u\rangle=\langle v\rangle=\langle w\rangle=\langle uv\rangle$.

We first show $m\ge1$. The matrix $B=A+\operatorname{diag}(p)$
has zero row sums and nonnegative off-diagonal entries. Choose
$\pi\ge0$ of sum one with $\pi^\top B=0$, by applying the
stationary distribution theorem to $I+\tau B$ for small $\tau>0$.
We have $\pi_1+\pi_2>0$ since row three of $B$ is nonzero.
For $\epsilon>0$ let $r_i=\log(\xi_i+\epsilon)$. Then
\[
 \sum_i\pi_i\frac{(B\xi)_i}{\xi_i+\epsilon}
 =\sum_{i\ne j}\pi_i B_{ij}(\exp(r_j-r_i)-1)
 \ge\sum_{i\ne j}\pi_i B_{ij}(r_j-r_i)=0 .
\]
Integrate the derivative of $\pi^\top r$. Since
$\dot\xi_i=(B\xi)_i+p_i(q-\xi_i)$, bounded convergence
in the latter terms gives $0\ge(\pi_1p_1+\pi_2p_2)(m-1)$,
as required. In particular both $\langle u^2\rangle-m$ and
$\langle v^2\rangle-m$ are positive by nonconstancy.

If $Z\to X+Y$, put $\Delta=u/t_1-v/t_2$. The $w$ and $q$
coefficients cancel in $\dot\Delta$, and the constant state
$\mathbf1$ is stationary, so $\dot\Delta=c(u-v)$ with $c\ne0$
by rank. But
\[
 0=\langle\Delta\dot\Delta\rangle
 =c\left(\frac{\langle u^2\rangle-m}{t_1}
         +\frac{\langle v^2\rangle-m}{t_2}\right)\ne0 .
\]
Otherwise, after a possible interchange, the product of $Z$
contains no $X$. If $A_{11}\le0$, then
\[
 0=\langle(u-1)\dot u\rangle
 =A_{11}(\langle u^2\rangle-m)+p_1\langle v(u-1)^2\rangle<0 .
\]
Finally $A_{11}>0$ requires $X\to2X$. In original variables
$\dot x=a x+b y-k_4xy$ with $a>0$, $b\ge0$. At positive points
with $x\le b/k_4$ this is strictly positive, so recurrence
forces $x>b/k_4$. On this convex slab both cross derivatives
between $x,y$ are nonpositive and all other cross derivatives
are nonnegative. Reversed time and signs $(1,1,-1)$ give the
order obstruction of Theorem~\ref{thm:clock-order-obstruction},
whose proof uses only the intervening segments of the orbit.
\end{proof}

\begin{corollary}[Pure transfer with a two-species linear subsystem]
\label{cor:linear-transfer}
For the same sources suppose $X\to0$, $X+Y\to2X$ and
$Z\to Y$ or $Z\to2Y$. Every compact invariant subset of the
closed orthant has zero time-one entropy.
\end{corollary}
\begin{proof}
Assume positive entropy and normalize as above. Then
\[
 \dot u=D(v-u)+p_1(q-u),\qquad \dot v=B(w-v)+p_2(q-v),\qquad
 \dot w=J(v-w)
\]
with $D\ge0$, $B,J,p_1>0$, $p_2<0$. In particular $D$ includes
any production of $X$ by the reaction with source $Y$.
Write $m=\langle u\rangle=\langle v\rangle=\langle uv\rangle$.
Stationarity of $\log(u+\epsilon)$ gives in the limit
\[
 0=D(\langle v/u\rangle-1)+p_1(m-1),
\]
omitting the first term for $D=0$. Indeed monotone convergence
applies to $v/(u+\epsilon)$ and bounded convergence to the remaining
terms. Since $\langle v/u\rangle\langle uv\rangle\ge\langle v\rangle^2$
we have $m\le1$. Put $r_\epsilon=(w+\epsilon)/(v+\epsilon)$.
Integrating the derivative of
$J\log(v+\epsilon)+B\log(w+\epsilon)$ gives
\[
 0\le BJ\langle r_\epsilon+r_\epsilon^{-1}-2\rangle
 =-Jp_2\left\langle\frac{v(u-1)}{v+\epsilon}\right\rangle
 \longrightarrow -Jp_2(m-1)\le0 .
\]
Fatou's lemma gives $v=w$ almost surely, a planar constraint.
\end{proof}

\begin{lemma}[A single catalytic loss]\label{lem:catalytic-loss}
With sources $X,Y,Z,X+Y$ and product size at most two,
$X+Y\to Y$ or $X+Y\to X$ excludes positive entropy.
\end{lemma}
\begin{proof}
After exchange take $X+Y\to Y$ and write
\[
 \dot x=bx+cy+dz-kxy,\qquad
 \dot y=px-fy+gz,\qquad \dot z=qx+iy-jz.
\]
Here $k>0$, $b,f,j$ are real and the other coefficients are nonnegative.
On the chosen orbit $f,j>0$ by recurrence and nonconstancy.
Also $D=fj-gi>0$, since otherwise $jy+gz$ is nondecreasing.
Write
\[
 L=\begin{pmatrix}-f&g\\i&-j\end{pmatrix},\qquad
 (Y,Z)^\top=(-L)^{-1}(p,q)^\top .
\]
This stable subsystem gives $(y,z)^\top$ as the convolution of $x$
with the kernel $\exp(sL)(p,q)^\top$ over $s>0$. Both components
are nonnegative by the exponential series after a scalar shift.
Their masses $Y,Z$ are positive since both outputs vary, and the
first kernel is strictly positive at every $s>0$.

First, $pf<gq$. Indeed, stationarity and Jensen give
$E[(x(t-s)+\epsilon)/(x(t)+\epsilon)]\ge1$ for every $\epsilon>0$.
Convolving and integrating the derivative of $\log(x+\epsilon)$
therefore gives in the limit
$0\ge b+cY+dZ-kE y$, by bounded convergence of terms containing
$x/(x+\epsilon)$. Subtracting $E\dot x=0$ after multiplication
by $E x$ gives $\operatorname{Cov}(x,y)\le0$.
Let $r$ be the bounded full solution of
$r''+(f+j)r'+Dr=x-E x$. Then $y-E y=pr'+(jp+gq)r$.
Integration by parts in stationary time yields
\[
 \operatorname{Cov}(x,y)=(pf-gq)E[(r')^2]+D(jp+gq)E[r^2].
\]
Since $jp+gq=DY>0$ and $x$ varies, the strict inequality follows.

Next put $m=\min x$, $M=\max x$ on the compact orbit closure,
and $B=b+dZ$. The convolution bounds $y$ between $Ym$ and $YM$,
with the opposite bound strict at either extremum of $x$, and
similarly for $z$. We show $m\ge c/k$. If $0<m<c/k$, the minimum
gives $0\ge B+(c-km)Y$. At the maximum
$0\le B+(c-kM)Y$ if $kM\le c$, and
$0\le B+(c-kM)Ym/M$ otherwise. Both contradict the minimum.
If $m=0<c/k$, the maximum gives $B+cY>0$.
But $V=x+(c,d)(-L)^{-1}(y,z)^\top$ satisfies
$\dot V=(B+cY-ky)x$ and $V\ge x+cj y/D$. Thus $V$ stays bounded
away from zero forward, hence on the closure by recurrence.
At a point with $x=0$, $\dot x=0$ forces $y=0$. Strict positivity
of the first kernel forces $x$ to vanish throughout the past,
hence $z=0$, a contradiction.
Now the minimum and maximum give respectively
\[
 0\ge Bm+(c-km)YM,\qquad 0<BM+(c-kM)Ym.
\]
Subtracting yields $B>cY$.

If $p=0$, reversing time in coordinates $(x,y,-z)$ gives
nonnegative off-diagonal derivatives on the convex slab $kx\ge c$.
The order proof excludes this case. Otherwise $p,q>0$ force
$X\to Y+Z$, hence $p=q=-b$. The $Z$ reaction consumes $Z$
and supplies $Y$ since $g>0$, so $g\ge j$ and $d\le j$.
Likewise $i$ is a nonnegative integer multiple of $f$. Thus
$D>0$ forces $i=0$, giving $Z=q/j$ and $B\le0$, a contradiction.
\end{proof}

\begin{proposition}[A derivative test for return of one reactant]
\label{prop:one-reactant-return}
With sources $X,Y,Z,X+Y$, suppose $Z\to Y$, $X+Y\to Z$ and the
products of $X,Y$ contain no copies of their respective reactant.
There is no positive entropy for arbitrary degrees of the two remaining
products and arbitrary positive rates. The same holds after exchanging
$X,Y$.
\end{proposition}
\begin{proof}
Assume positive entropy and use the same recurrent orbit and invariant
expectation. Write
\[
 x'=-a x+c y-kxy,\qquad y'=p x-f y+g z-kxy,\qquad
 z'=h x+i y-g z+kxy ,
\]
where $a,f,g,k>0$ and $c,p,h,i\ge0$. Necessarily $c>0$ by mean
balance. At the maximum of $x$ on the compact support,
$(c-kx)y=ax>0$, so $x<c/k$ uniformly. Put
$P=p+h$, $F=f-i$, $d=f+c+g$. Since $(y+z)'=Px-Fy$,
balance and rank give $P,F>0$ and $Pc>aF$ by the first equation.
Eliminating $z$ by differentiating
$(y-x)'=(p+a)x-dy+g(y+z)$ gives
\[
 y''+dy'+gFy=x''+(p+a)x'+gPx .
\]
Let $r$ be the bounded full solution of $r''+dr'+gFr=x$.
Then $y=r''+(p+a)r'+gPr$ by uniqueness. Stationarity gives
\[
 \begin{aligned}
 E[(x')^2-cx'y]
 &=E[(r''')^2]+[d(f+g)-2gF+c(p+a)]E[(r'')^2]\\
 &\quad+[g^2F^2+cg(Pd-(p+a)F)]E[(r')^2]>0.
 \end{aligned}
\]
Indeed $F\le f$, $P\ge p$, $Pc>aF$ and $x$ varies.
But $y=(x'+ax)/(c-kx)$ gives
$E[x'y]=E[(x')^2/(c-kx)]$ by stationarity of a primitive, a
contradiction.
\end{proof}

\begin{remark}[An unused third coordinate]
For sources $X,Y,Z,X+Y$ with $Z\to0$, the first two equations are
autonomous. Every recurrent orbit on a compact invariant set projects
to a stationary or periodic orbit. The third equation is a scalar
linear equation with strictly negative constant diagonal, hence its
unique bounded full response has the same period or is constant.
Thus all these networks have zero entropy.
\end{remark}

\begin{proposition}[A linear chain feeding the consumed reactant]
\label{prop:feeding-chain}
Consider the sources and products
\[
 X\to0,\qquad Y\to rZ,\qquad Z\to sX,\qquad X+Y\to2Y
\]
with positive integers $r,s$. At every choice of positive rates,
every compact invariant subset of the closed orthant has zero
time-one entropy.
\end{proposition}
\begin{proof}
Assume positive entropy. Let $a,b,c,k$ be the four rates.
Mean balance on the positive orbit requires $H=rs>1$ since
$a E x=(H-1)b E y$. Normalize by the equilibrium
$x_*=b/k$, $y_*=a/(k(H-1))$, $z_*=rb y_*/c$. The ratios $u,v,w$
of the coordinates to these values satisfy
\[
 u'=a[-u+\tfrac{H w-uv}{H-1}],\quad v'=b v(u-1),\quad w'=c(v-w).
\]
Stationarity of $\log(v+\epsilon)$ followed by bounded convergence
gives $E u=1$, and the three mean equations give
$E v=E w=E[uv]=1$. For every $\epsilon>0$,
\[
 b E\left[w\frac{v}{v+\epsilon}(u-1)\right]
 =-c E[(v-w)(\log(v+\epsilon)-\log(w+\epsilon))]\le0 .
\]
Indeed integrate the derivative of $w\log(v+\epsilon)$ and use a
primitive of $\log(w+\epsilon)$ in the last term. Thus
$E[w(u-1)]\le0$. But
\[
 0=E[(u-1)u']/a=-E[(u-1)^2]+\tfrac{H}{H-1} E[w(u-1)]
                 -\tfrac{1}{H-1}E[v(u-1)^2]<0,
\]
since $u$ varies. This proves the claim without any lower bound on
the concentrations.
\end{proof}

\begin{proposition}[A ratio test with a filtered concentration]
\label{prop:filtered-ratio}
For $r\ge1$, $a,b,c>0$ and $\beta=1/(r+1)$, the equations
\[
 u'=a[-u+r\beta w+\beta uv],\qquad
 v'=b[r w-(r-1)v-uv],\qquad w'=c(v-w)
\]
have zero entropy on compact invariant sets in the closed orthant.
\end{proposition}
\begin{proof}
Assume positive entropy and take the positive recurrent generic orbit
and stationary expectation as above. Mean balance gives
$E u=E v=E w=E[uv]$. Integrating logarithmic derivatives gives
\[
 E[v/w]=1,\qquad E[w/u]+E[w/v]=2.
\]
Indeed add the first two logarithmic derivatives with weights
$1/(a\beta),1/b$. All such identities hold by first adding
$\epsilon>0$ to each logarithm argument, using bounded convergence
for terms containing the denominator variable as a factor, and
monotone convergence for positive inputs. Since $w$ varies,
$E[w/v]>1$ by strict Jensen, hence $E[w/u]<1$.

Let $W$ be the bounded full solution of $W'=a(w-W)$, positive on
positive trajectories by the exponential convolution. Put
\[\begin{gathered}
 A=a\beta/b,\quad d=a/c,\quad J=\beta d(a/b-r+1),\\
 L=1+A-J,\quad s=L+Ad=1+A+\beta d(r-1)>1 .
\end{gathered}\]
Then
\[
 u=-Av+Jw+LW.
\]
Indeed $(\partial+a)(u+Av)=a\beta[2r w+(a/b-r+1)v]$
for $\partial=\dd/\dd t$, and the displayed response follows by
uniqueness. Write $T=w/W$, $V=v/w$. As before $E T=1$.
If $L\le0$, then $E[u/w]=1+L(E[1/T]-1)\le1$ by Jensen,
omitting the last term for $L=0$. For $L<0$ integrability of
$1/T$ follows directly from $0<u/w=J-AV+L/T$.
This contradicts $E[w/u]<1$.

Suppose $L>0$. Since $T'=cT(V-1)-aT(T-1)$, stationarity gives
\[
 E[V\mid T]=1+d(T-1).
\]
To justify this, integrate the derivative of a bounded primitive of
$\psi(T)/T$ for each continuous $\psi$ supported on a compact
subinterval of $(0,\infty)$. The derivative is integrable since
$E V=E T=1$. Thus
\[
 E[u/w\mid T]=D(T)/T,\qquad D(t)=L+(1-L+Ad)t-Adt^2 .
\]
In particular $D(T)>0$ almost surely. For $t>0$ with $D(t)>0$,
\[
 \frac{t}{D(t)}-1-s(t-1)
 =\frac{(t-1)^2[sAdt+L(s-1)]}{D(t)}\ge0 .
\]
Conditional Jensen for the reciprocal, applied on compact subintervals
of $0<T<\infty$ if needed, gives
$E[w/u]\ge E[T/D(T)]\ge1+s(E T-1)=1$,
again impossible.
\end{proof}

For $r=1,2$ this covers $X\to0$, $Y\to(2-r)Y+r Z$,
$Z\to X+Y$, $X+Y\to2X$ at rates $a,b,c,k$, respectively.
Indeed normalize $x,y,z$ by $x_*=b/k$,
$y_*=a/((r+1)k)$, $z_*=r b y_*/c$.

\subsection{Exhaustion of the product assignments}
\label{sec:single-exhaust}
For $X,Y,Z,X+Y$ form the ordered product tuple $(P_X,P_Y,P_Z,P_M)$
by choosing each complex among the ten of size at most two other
than its own source. A self-reaction would violate rank or the
positive circuit. The following is the complete decision procedure
implemented with integer arithmetic in \path{code/test_single_mixed.py}.
The first applicable test determines each count.
\begin{enumerate}
\item Discard a singular linear block or failure of strict positivity
of the circulation with fourth entry one, by Cramer's rule.
\item Test \eqref{eq:clock-order-sign} with all $b\in\{0,1\}^3$,
both orientations and all sign choices with $\epsilon_1=1$.
\item In order, test $P_Z=0$, $P_M=0$, $P_M\in\{X,Y\}$, and the
hypotheses of Proposition~\ref{prop:one-reactant-return} in either
orientation.
\item If $P_M=2X$ (exchange $X,Y$ if needed), test
Corollary~\ref{cor:linear-transfer}, then the two assignments
following Proposition~\ref{prop:filtered-ratio}, then
Proposition~\ref{prop:feeding-chain} with the species exchanged.
\item Apply the coefficient test of
Theorem~\ref{thm:linear-mixed-energy} to all remaining assignments.
\end{enumerate}
Running \texttt{make quick} checks the following counts
and fails on any unclassified assignment.
\[
\begin{array}{lr@{\qquad}lr}
\text{rank or circulation}&6209 &\text{order}&73\\
\text{planar}&24&\text{annihilation}&83\\
\text{catalytic loss}&102&\text{return of one reactant}&16\\
\text{pure transfer}&12&\text{filtered ratio}&4\\
\text{linear chain}&6&\text{moment inequalities}&32
\end{array}
\]
The sum is $9^4=6561$. The tests use no sampling of rates.
Together with Lemma~\ref{lem:constant-bimolecular} and the order
reduction this proves the required zero-entropy assertion.

\section{Proof of the sharp forward-completeness threshold}
\label{app:forward-completeness}

\begin{proof}[Proof of Theorem~\ref{thm:forward-completeness}]
In this appendix $x,y$ denote concentration ratios, not the original
coordinates in \eqref{eq:fourrate}. Use the positive projective chart
\[
 x=\frac uw,\qquad y=\frac vw,\qquad \rho=\frac1w,
 \qquad \frac{d\eta}{d\tau}=\frac{uv}{w}=\frac{xy}{\rho}.
\]
Direct differentiation gives
\begin{equation}\label{eq:infinity-eta}
 x_\eta=\frac{\alpha y}{x}-\alpha-x+\frac{\rho}{y},\quad
 y_\eta=\beta-\frac{\beta}{x}-y+\frac{\rho}{x},\quad
 \rho_\eta=-\rho+\frac{\rho^2}{xy}.
\end{equation}
The face $\rho=0$ represents infinity. Its planar field is the weighted
gradient of
\[
 \Phi(x,y)=\beta y-\frac{\beta y}{x}-\frac{y^2}{2}
              -\beta\log x-\frac{\beta x}{\alpha}:
 \qquad
 x_\eta=\frac{\alpha x}{\beta}\Phi_x,\quad y_\eta=\Phi_y.
\]
Hence, on that face,
\[
 \Phi_\eta=G(x,y):=\frac{\alpha x}{\beta}\Phi_x^2+\Phi_y^2.
\]
A positive critical point has
$y=x+x^2/\alpha=\beta(1-1/x)$, so $x>1$ and
\[
 \beta=b_\alpha(x):=\frac{x^2(\alpha+x)}{\alpha(x-1)}.
\]
This function tends to infinity at both endpoints of $(1,\infty)$, and
\[
 b_\alpha'(x)=
 \frac{x[2x^2+(\alpha-3)x-2\alpha]}{\alpha(x-1)^2}.
\]
The numerator's quadratic factor has exactly one positive root,
$r_\alpha>1$. Thus the minimum is exactly $\beta_\infty(\alpha)$.

Suppose first that $\beta<\beta_\infty(\alpha)$ and, towards a
contradiction, a positive solution has finite maximal time $T$.
The positive orthant cannot be left at finite bounded state:
$v$ has a multiplicative equation, $w'=uv-w$, and $u$ has a positive
forcing term and linear loss. Thus a finite maximal time requires
unbounded state.
The function $e^\tau w(\tau)$ is increasing. Moreover,
\[
 v(\tau)\le v_0+\beta\int_0^\tau u(s)v(s)\,ds
 =v_0+\beta\left(w(\tau)-w_0+\int_0^\tau w(s)\,ds\right)
 \le v_0+\beta e^\tau w(\tau).
\]
Here $w(s)\le e^{\tau-s}w(\tau)$ for $s\le\tau$ was used.
If $w$ were bounded, this inequality and
$u(\tau)\le\max\{u_0,\sup_{s\le\tau}v(s)\}$ would bound the whole solution.
Consequently $w\to\infty$ as $\tau\uparrow T$, by monotonicity of $e^\tau w$.
The same inequalities give finite constants
\[
 0<y\le Y:=e^T(v_0/w_0+\beta),\qquad
 0<x\le X:=u_0e^T/w_0+Ye^T.
\]

To control the remaining boundary $y=0$, use a second positive clock,
$d\theta/d\tau=w=1/\rho$. Its polynomial chart is
\begin{equation}\label{eq:infinity-theta}
 \begin{aligned}
 x_\theta&=y(\alpha y-\alpha x-x^2)+\rho x,\\
 y_\theta&=y[\beta(x-1)-xy+\rho],\\
 \rho_\theta&=-xy\rho+\rho^2.
 \end{aligned}
\end{equation}
Since $(\log w)_\theta=xy-\rho\le XY$ and $w\to\infty$,
$\theta\to\infty$. Also
$\int_0^\infty\rho\,d\theta=T<\infty$ and $\rho\to0$.

There is a uniform lower bound $x\ge c>0$ along the eventual orbit.
Choose $\theta_0$ so that $\rho\le\beta/4$ for $\theta\ge\theta_0$.
On every excursion with $x\le1/2$,
\[
 y_\theta\le-\frac{\beta}{4}y,\qquad
 (\log x)_\theta\ge-(\alpha+1/2)y.
\]
The first inequality bounds the integral of $y$ during the excursion
by $4Y/\beta$. An excursion already in progress at $\theta_0$ starts
from $x(\theta_0)$; every later excursion enters at $x=1/2$.
A common lower bound for $\theta\ge\theta_0$ is
\[
 c=\min\{x(\theta_0),1/2\}
       \exp[-4(\alpha+1/2)Y/\beta]>0.
\]

On $[c,X]\times[0,Y]$, the function $\Phi$ and its first derivatives
are bounded. The function $G$ has a strictly positive minimum $m$:
there is no positive critical point below $\beta_\infty$, and on $y=0$
one has $\Phi_x=-\beta/x-\beta/\alpha\ne0$.
Equations \eqref{eq:infinity-theta} therefore give
\[
 \Phi_\theta=xyG+\rho(x\Phi_x+y\Phi_y)
       \ge cm\,y-C\rho
\]
for a finite constant $C$. Integration, using boundedness of $\Phi$ and
integrability of $\rho$, proves $\int_{\theta_0}^\infty y\,d\theta<\infty$.
But
\[
 (\log\rho)_\theta=-xy+\rho
\]
then has an absolutely integrable right-hand side. Its integral has a
finite limit, contradicting $\rho\to0$. This proves forward completeness.

For the converse, let $\beta\ge\beta_\infty(\alpha)$ and let $r\ge r_\alpha$
be the largest solution of $b_\alpha(r)=\beta$. Put
\[
 y_*=r+r^2/\alpha=\beta(1-1/r).
\]
Choose any $L>r$. Since $b_\alpha(L)>\beta$, there is a number $\mu$ with
\[
 \beta(1-1/L)<\mu<L+L^2/\alpha,\qquad \mu>y_*.
\]
In the rectangle $r\le x\le L$, $y_*\le y\le\mu$, the two lower faces
of the planar field in \eqref{eq:infinity-eta} point inward or tangentially.
The upper-face inward margins are
\[
 m_x=\alpha+L-\frac{\alpha\mu}{L}>0,\qquad
 m_y=\mu-\beta(1-1/L)>0.
\]
Choose
\[
 0<\rho_0<\min\{r y_*,\;y_*m_x,\;r m_y\}.
\]
The full box
$r\le x\le L$, $y_*\le y\le\mu$, $0\le\rho\le\rho_0$
is positively invariant for \eqref{eq:infinity-eta}.
The terms $\rho/y,\rho/x$ strengthen the lower-face inequalities and
are smaller than the upper-face margins. Also
\[
 \rho_\eta\le-\left(1-\frac{\rho_0}{r y_*}\right)\rho.
\]
The chart field is smooth on this compact box, so its interior orbits
exist for all $\eta\ge0$ and have $\rho\to0$. Their remaining normalized
time is bounded by
\[
 \int_0^\infty\frac{\rho}{xy}\,d\eta
 \le\frac{\rho_0}{r y_*-\rho_0}<\infty.
\]
Thus $u=x/\rho$, $v=y/\rho$, $w=1/\rho$ all diverge in finite time.
The strict interior of the box gives an open set of positive initial
conditions. This construction also works at the double root
$\beta=\beta_\infty(\alpha)$; no limiting or genericity argument is needed.
\end{proof}

\section{Two quadratic terms and two quadratic sources}
\label{app:two}
A quadratic monomial appearing in two equations counts twice in
Problem~5.5 of \cite{PlesaSprott2026}. A single reaction can produce
both occurrences. We first impose the bound on terms, then impose
it on reactions in a conserved system. In the first problem the
linear equation is a filter whose stationary averages constrain the
other two equations. In the second problem the useful linear object
is the positive relation among the four reaction vectors.

\subsection{The six-term problem}

\begin{theorem}[Two forms for the six-term problem]
\label{thm:six-two-forms}
Count coordinate monomials as in \cite[Definition~2.2 and
Problem~5.5]{PlesaSprott2026}, with arbitrary real coefficients
subject to the chemical signs. If a three-dimensional quadratic
$(6,2)$ system has positive time-one topological entropy on a
compact invariant subset of the closed orthant, then after a
permutation and positive diagonal scaling it has the form
\[
 x'=aF,\qquad y'=b(x-y),\qquad z'=cG,\qquad a,b,c>0 ,
\]
with one of the following pairs and the indicated rate restrictions.
\[
\begin{array}{c|c|c}
 F&G&\text{necessary restriction}\\ \hline
 x-xz&xy-z&c<(27+\sqrt{1161})b/54\\
 z-xy&z-yz&c>a,\quad b<\dfrac{c(c-a)(2c-a)}{c^2+a(c-a)}
\end{array}
\]
In particular the two quadratic terms must occur in distinct
equations. If either enters positively, only the first form is possible.
\end{theorem}
\begin{proof}
Work on a nonperiodic recurrent generic orbit as in
Theorem~\ref{thm:clock-order-obstruction}. All three coordinates
are positive and nonconstant, so each row has one term of each
sign. The dependence graph is strongly connected. Indeed an
autonomous scalar coordinate is constant by recurrence, and an
autonomous pair would be stationary or periodic. Over a periodic
pair the remaining scalar return is increasing, so a recurrent
point is fixed. Here recurrence at arbitrary times gives recurrence
at multiples of the base period by continuity. At least one row
has no quadratic term. Its negative term is linear in its own
coordinate and its positive term must be another coordinate.
Normalize this row to $y'=b(x-y)$.

Use the flow-stationary probability obtained by averaging the
generic measure over one time unit. Write $E$ for expectation.
We use $E[x\mid y]=y$, by stationarity of primitives of continuous
functions of $y$, and the corresponding identity for any scalar
filter. In particular $E x=E y$, $E xy=E y^2$ and
$E x^2>E y^2$. A stationary logarithmic derivative has mean zero
whenever one side is integrable. Indeed truncate the logarithm
below at $-n$, integrate its bounded derivative and use monotone
convergence separately on the two signs. This handles approaches
to the boundary throughout the proof.

\emph{Both quadratic terms in one row.}
Name that coordinate $x$. The two linear filters are either parallel,
$y'=b(x-y),\,z'=c(x-z)$, or serial,
$y'=b(x-y),\,z'=c(y-z)$, after rescaling. If $x'$ factors by $x$,
$(\log x)'$ is linear. Its coefficients must sum to zero since
$E x=E y=E z>0$. Thus it is a linear combination of $y',z'$,
allowing planar elimination of $x$. Otherwise a negative square
$-x^2$ gives a cooperative system. If the monomials share a factor
$U\in\{y,z\}$, the equation is $x'=aU(V-\lambda x)$ with
$V\in\{y,z\}$. For $\lambda\le1$ the minimum of the three
coordinates is nondecreasing. For $\lambda\ge1$ their maximum is
nonincreasing. Recurrence makes the chosen extremum constant, so
some coordinate equals that constant on a time interval and hence
identically by analyticity.

This leaves $x'=a(z^2-\lambda xy)$ up to interchanging the filters.
In the serial arrangement where $z$ is the first filter, reversed
time with signs $(+,+,-)$ is cooperative in the order $(x,y,z)$.
Otherwise $y$ is a first filter, and
\[
 \lambda E y^2=E z^2,\qquad \lambda E y=E[z^2/x]>E y
\]
by Cauchy--Schwarz, since equality would give $z=x$.
This excludes a second filter $z$ driven by $y$. In the parallel
case $c>b$ is necessary. Indeed for $c\le b$, $z$ is the convex
combination $(c/b)y+(1-c/b)Y$ where $Y'=c(y-Y)$ is the bounded
past response. This gives $E z^2\le E y^2$.
For $c>b$ put $w=y-(b/c)z$, so $w'=b((1-b/c)z-w)$ and $w>0$
on the orbit. At a positive maximum of $x$ on the closure,
$\lambda xy=z^2$, $z\le x$ and $w>0$ (a zero would force $z=0$
throughout the past). Hence $K=c/(\lambda b)>1$.
Writing $D=x-Kz$ gives
\[
 D'\le-(a\lambda y+Kc)D+Kc(1-K)z .
\]
Boundedness in the past gives $D\le0$. On this convex region
$\partial_z x'=a(2z-x/K)\ge0$ in $(x,z,w)$ coordinates.
The other nonzero cross derivatives have signs
$x\leftarrow w$ negative, $z\leftarrow x$ and $w\leftarrow z$
positive. Reversing time with signs $(+,-,+)$ gives order on the
region, excluding positive entropy by the planar projection in
Theorem~\ref{thm:clock-order-obstruction}.

\emph{One quadratic term in each of two rows.}
In the next table $U-V$ records just the positive and negative
monomials. Each of the two rows is either $Q-x_i$ or $P-x_i V$,
where $Q$ is quadratic, $P\in\{1,x,y,z\}$ and $V$ is a variable.
Delete $P=V$ by scalar monotonicity. Require $z$ in the first
row, $x$ or $y$ in the third, and $y$ in at least one of these rows.
Delete pairs with all cross signs nonnegative after signing the
coordinates and possibly reversing time. The remaining pairs are as follows.
\[
\begin{array}{c|l}
F&G\\ \hline
1-xz,\ x-xz & x-yz,\ xy-z\\
y-xz & x-yz,\ x-z^2,\ x^2-z,\ xy-z,\ xz-z\\
z-x^2,\ xz-x,\ z^2-x & y-xz\\
z-xy & 1-xz,\ 1-yz,\ x-yz,\ x-z^2,\ y-xz,\ y-z^2,\\
 & z-xz,\ z-yz,\ x^2-z,\ xy-z,\ xz-z,\ y^2-z,\ yz-z\\
yz-x & 1-xz,\ y-xz,\ z-xz
\end{array}
\]
For a direct check of the deletion rule take time sign $\tau$ and
coordinate signs $(1,\tau,s)$ with $\tau,s=\pm1$.
The required weak signs of $(F_y,F_z,G_x,G_y)$ are then
$(+, \tau s,\tau s,s)$, tested term by term. Coefficients can
now be normalized within each binomial by scaling $x,y$ together
and $z$ separately. Indeed substituting $x=y=u,z=v$ in the two
zero equations gives independent linear equations in $\log u,\log v$
except when the two ratios involve only $v$, or when the rows
are $z-xy,xy-z$. We retain the free coefficient in these cases.

\emph{The first two rows of the list.}
For $z'=c(x-yz)$ one has
\[
 E[xz]=E[yz^2]>E y,\qquad E z\le1 .
\]
The strict inequality follows from $E[yz]=E y$.
For the second, $v=y-(b/c)(z-1)$ solves $v'=cy(y-v)$.
It is the positive past response since $\int_{-\infty}^0 y=\infty$
almost surely by recurrence. Thus $E[y^2/v]=E y$ and $E v\ge E y$.
Writing $x'=a(\gamma P-xz)$ with $P=1,x,y$, we get
$E z=\gamma E[P/x]\ge\gamma E[P]/E x=E[xz]/E x>1$,
using $E[x/y]=1$ for $P=y$.

For $F=y-xz$ we have $E z=E[y/x]>1$ and $E[xz]=E x$.
If $G=x-z^2$, then $E[xz]=E z^3\ge E x\,E z$.
If $G=xz-z$, then $E x=1$ and $E[xz]=E z$.
Both are impossible. If $G=x^2-z$, then
$E z^2=E[x^2z]=E[xy]=E y^2\le E x^2=E z$.
For $G=xy-z$ and either $F=y-xz$ or $F=1-xz$ use
\[
 (E z)^{3}\le (E z^{3/2})^2
 =(E[xy\sqrt z])^2\le E[x^2z]\,E y^2=E[x^2z]\,E z .
\]
In the first case $E[x^2z]=E y^2=E z$ gives a contradiction.
In the second $E[x^2z]=E x\le\sqrt{E z}$, whereas
$E z=E[1/x]>1/E x$.

For $F=x-xz,G=xy-z$ we have $\operatorname{Cov}(x,z)=0$.
We derive a filter inequality using only $y'=b(x-y)$ and
$z'=c(xy-z)$. Put $\alpha=c/(2b)$ and let $Y'=c(y^2-Y)$ be
the bounded past response. Then $z=\alpha y^2+(1-\alpha)Y$.
Set $A=\operatorname{Cov}(y,y^2)>0$ and
$B=\operatorname{Cov}(y,Y)$. We have $-2A/25<B\le A$.
The upper bound follows from $E[yY]\le E y^3$ by H\"older
and Jensen. For the lower bound normalize $E y^2=E Y=1$
by scaling $y$ and $Y$ together with weights one and two.
This scales both covariances by the same factor. Write
$m=E[y\mid Y]$ and $k=2/25$. Stationarity gives $E[y^2\mid Y]=Y$,
so $0<m\le\sqrt Y$ and conditional Cauchy gives
$E[y^3\mid Y]\ge Y^2/m$. Hence
\[
 B+kA\ge E\big[m(Y-1-k)+kY^2/m\big].
\]
The integrand is at least $(1+k)(Y-1)$. Indeed for $Y\le1+2k$
the minimum over $m$ occurs at $\sqrt Y$, giving
$(1+k)\sqrt Y(Y-1)$, strictly larger than the bound when
$Y<1$. For $r=Y-1>2k$ use the arithmetic-geometric mean
inequality and
\[
 4k(r+1)^2(r-k)-(1+k)^2r^2
 =4k(r-4/5)^2(r-1/8)\ge0 .
\]
The variable $Y$ is nonconstant by its differential equation,
so $Y<1$ with positive probability. This proves strictness.
Return to the original scaling.
Now $E[y'z]=(\alpha-1)c(A-B)$ by integration by parts.
Since $x=y+y'/b$,
\[
 \operatorname{Cov}(x,z)=
 \alpha(2\alpha-1)A+(1-\alpha)(1+2\alpha)B.
\]
This is positive for $\alpha\ge1$ by $B\le A$, and for
$\alpha<1$ with $54\alpha^2-27\alpha-2\ge0$ by $B>-2A/25$.
This gives the first restriction.

For $F=z-xy,G=1-yz$ all three coordinates are bounded away
from zero on the compact invariant set. Indeed a zero of $z$,
then of $x$, then of $y$ is impossible at a minimum, in that
order. In the clock $\dd\sigma=y\dd t$ put $p=1/y$. Then
\[
 \frac{\dd z}{\dd\sigma}=c(p-z),\qquad
 \frac{\dd x}{\dd\sigma}=a(pz-x).
\]
Write $\langle\cdot\rangle$ for the stationary expectation
weighted by $y/E y$. Since $\dd y/\dd\sigma=b(px-1)$,
$\langle x\mid p\rangle=1/p$. Thus
\[
 m=\langle p\rangle=\langle z\rangle=\langle p^2x\rangle,
 \qquad n=\langle x\rangle=\langle 1/p\rangle
 =\langle pz\rangle=\langle z^2\rangle .
\]
In particular $mn>1$ and $m^2\le n$. For $\alpha=a/(2c)\ge1$
the preceding filter inequality for $(p,z,x)$ contradicts
$\operatorname{Cov}_{y}(p,x)=1-mn<0$. For $0<\alpha<1$
write $x=\alpha z^2+(1-\alpha)Y$ with
$\dd Y/\dd\sigma=a(z^2-Y)$ as in the filter calculation.
Then $\langle z^2\mid Y\rangle=Y>0$. By concavity of
$s\mapsto s/(\alpha s+(1-\alpha)Y)$, conditional Jensen
gives $\langle z^2/x\rangle\le1$. Cauchy's inequality yields
\[
 n^2=\langle pz\rangle^2
 \le\langle p^2x\rangle\langle z^2/x\rangle\le m .
\]
Together with $m^2\le n$ this gives $mn\le1$, a contradiction.

\emph{The column $G=y-xz$.}
Here $E[xz]=E x$ and $E[yz]=E[xz^2]>E x$.
If $F=xz-\lambda x$, balance forces $\lambda=1$ and
$x/a+y/b+z/c$ is constant. For $F=z^2-x$,
\[
 E[xz^3]=E[yz^2]=E[xy]-(b/a)E[x(x-y)]<E x^2=E[xz^2],
\]
contrary to nonnegative covariance of $z,z^2$ under the $x$ weight.
For $F=z-U$ with $U=x^2$ or $xy$,
\[
 E[yz]=E[yU]-(b/a)E[x(x-y)]<E[xU]=E[xz].
\]
Indeed $E[yx^2]\le E x^3$ by H\"older and $E[x\mid y]=y$,
and $E[xy^2]\le E[x^2y]$ by conditional Jensen.
Finally if $F=yz-\lambda x$ then $\lambda=E[yz]/E x>1$.
Write $p=x/y$, so $p'=az-a\lambda p-bp(p-1)$.
The negative quadratic term and bounded $z$ bound $p$ on the
full orbit by backward comparison. Integration by parts gives
\[
 E[xz]=\lambda E[yp^2]+(b/(2a))E[yp^2(p-1)]\ge\lambda E y
\]
by $E[yp]=E y$ and positive covariance of $p,p^2$ under the
$y$ weight. This contradicts $E[xz]=E y$.

\emph{The row $F=z-xy$.}
Except for $G$ proportional in support to $xy-z$, we have
\[
 E z=E y^2,\qquad E[xz]=E[x^2y]\ge E y^3,\qquad
 E[z/x]=E y .
\]
For $G=\gamma xy-z$ balance gives $\gamma=1$ and $x/a+z/c$
is constant. For $G=x^2-z$ we would have $E x^2=E y^2$.
For $G=1-xz$ we have $1=E[xz]\ge E y^3$, hence $E x\le1$
and $E z<1$, whereas $E x=E[1/z]$. For $G=x-yz$ the preceding
past response gives $E z\le1$, whereas $E[x/z]=E y$
forces $E y\ge1$. For $G=x-z^2$ we have
$E y=E z^2\ge(E y^2)^2$ and $E[x/z]=E z$ forces
$E y\, E y^2\ge1$, impossible since $E y<\sqrt{E y^2}$.
For $G=\pm z(x-1)$ we have $E y=1$ and
$E[xz]=E z=E y^2<E y^3$.

Differentiating $y'$ gives
$y''+(b+ay)y'=ab(z-y^2)$, so $E[zy']>0$.
This excludes $G=y-z^2,y^2-z,yz-z$, since each gives
$E[yz']\ge0$ by subtracting respectively $z^2,\sqrt z,1$
from $y$ in the expectation.

Finally take $G=z-yz$. The ratio $p=z/x$ satisfies
$p'=p(c+(a-c)y-ap)$, so is bounded by backward comparison
since $y$ is bounded. In particular $p$ and its products with
$y,y^2$ have bounded derivatives and we can average those
derivatives by stationarity. The logarithmic derivatives of $z,x$
give $E y=E p=1$, and averaging $p'$ gives
$a\operatorname{Var}(p)=(a-c)\operatorname{Cov}(p,y)$.
Suppose $c\le a$. Then $E[yp']\ge0$ by conditional centering
given $p$, since $E[p'\mid p]=0$.
Thus
\[
 \operatorname{Var}(y)=\operatorname{Cov}(x,p)
 =\operatorname{Cov}(y,p)-E[yp']/b
 \le\operatorname{Cov}(y,p),
\]
contradicting Cauchy--Schwarz and the variance identity.
Hence $w=c-a>0$. Write $f=(c-ap)/w$ and $e=y-f$.
Now $p'=-wpe$ and $E[y\mid p]=f$ since $p>0$ almost surely.
In particular $f\ge0$ and $p\le c/a$. Set
\[
 V=\operatorname{Var}(y),\qquad U=(a/w)\operatorname{Var}(p),
 \qquad A=V+U>0.
\]
Then $E[py]=1-U$ and $E[e^2]=V-\operatorname{Var}(f)=A-cU/w$.
Also $E[px]=E z=E y^2=1+V$ and $E[pxy]=E[zy]=E z$ by
stationarity of $z$. Averaging $(py)'$ gives
\[
 S=E[pe^2]=bA/w\le(c/a)(A-cU/w),\qquad
 U/A\le w/c-ab/c^2 .
\]
For $D=E[pe^2(y+f)]$ we have $E[py^2e]=D$ by conditional
centering. Thus averaging $(py^2)'$ gives
$E[py^2]=1+V-wD/(2b)$. It follows that
\[
 S\le S+E[p(f-1)^2]=E[p(y-1)^2]=A+U-wD/(2b).
\]
Since $y+f\ge |e|$ and $E p=1$, Jensen's inequality under
the weight $p$ gives $D\ge S^{3/2}$. Consequently
\[
 \frac bw+\frac12\sqrt{\frac{bA}{w}}
 \le 1+\frac UA\le 1+\frac wc-\frac{ab}{c^2}.
\]
Dropping the strictly positive square-root term gives the second
rate restriction.

\emph{The two remaining cases with $F=yz-x$.}
Here $G=1-xz$ or $G=z-xz$. Put
\[
 p=x/y,\quad r=yz/x,\quad
 U=(\log x)'=a(r-1),\quad V=(\log y)'=b(p-1),\quad
 W=(\log z)' .
\]
For $G=z-xz$ we have $W=c(1-x)$. For $G=1-xz$ we have
$W=c(1/z-x)$, also bounded since a zero of $z$ on the compact
orbit closure would be a minimum with $z'=c>0$.
The equations
\[
 p'=az+(b-a)p-bp^2,\qquad r'=r(V+W+a-ar)
\]
give bounds first on $p$ and then on $r$. Indeed, above a fixed
threshold each derivative is at most a negative constant times
the square of its variable, contradicting existence throughout
the past by integration of the reciprocal. Thus $U,V,W$ are
bounded and have mean zero by the logarithm argument above.
Also $p',r'$ are bounded and have mean zero by stationarity.
Using $p'=p(U-V)$ and $r'=r(V+W-U)$ gives
\[
 E[V(U-V)]=0,\qquad E[U(V+W-U)]=0,\qquad
 E[(U-V)^2]=E[UW].
\]
For $G=z-xz$ the last right hand side is
$cE[U-x']=0$.

For $G=1-xz$ write $f(p)=p(1+(b/a)(p-1))$. Since
$p'=a(z-f(p))$, stationarity of primitives of continuous functions
of $p$ gives $E[z\mid p]=f(p)$. In particular $f(p)\ge\min z>0$
almost surely, where the minimum is on the orbit closure.
On the positive branch $p>\max\{0,1-a/b\}$ the function $f$ is
strictly increasing, and the lower bound keeps $p$ away from zero.
Conditional Jensen and $E p=1$ now give
\[
 \frac{E[UW]}{ac}
 =E[1/p]-E[1/z]
 \le E[1/p-1/f(p)]
 =\frac ba E[(p-1)/f(p)]\le0 .
\]
The equality on the left uses $xU=x'$ and $r/z=1/p$.
The last inequality is the nonpositive covariance of $p$ with
the decreasing function $1/f(p)$.

In both cases $U=V$ almost surely, hence throughout the generic
orbit by continuity and stationarity. Thus $p$ is constant and
recurrence forces $V=0$. This makes $x,y$ constant and then
$z=x/y$, a contradiction. This exhausts the table.
\end{proof}

\subsection{A transverse contraction test for four reactions}
A positive exponent transverse to the flow would expand a small
parallelogram with one side in the flow direction. In reaction
coordinates its area can be measured by a weighted norm on
covectors. Each row of the stoichiometric matrix then gives a
separate test for contraction.

\begin{theorem}\label{thm:reaction-transverse}
Let four mass-action reactions of any molecularity on any number of
species have rank three and $\ker\Gamma=\R a$ for $a\gg0$.
Write $c_{\ell i}=\Gamma_{\ell i}a_i$ and put
$m_\ell=\min_i\alpha_{\ell i}$, $M_\ell=\max_i\alpha_{\ell i}$,
where $\alpha_{\ell i}$ is the reactant multiplicity.
Assume, row by row,
\[
 c_{\ell i}<0\Longrightarrow\alpha_{\ell i}=M_\ell,
 \qquad c_{\ell i}>0\Longrightarrow\alpha_{\ell i}=m_\ell .
\]
Then the time-one map has zero topological entropy on every
compact invariant subset of the closed orthant, for all positive
rate constants.
\end{theorem}

\begin{proof}
Suppose an ergodic time-one probability has positive entropy,
using the variational principle and ergodic decomposition.
It lives in one affine stoichiometric class since the linear
conservation laws are constant almost surely. All reactions are active
along a recurrent generic trajectory. Indeed on a positive time
interval and thereafter the active list is constant by analyticity
and persistence of positive coordinates. A nonempty proper sublist
is independent and a linear functional increasing strictly along
the orbit contradicts recurrence. An empty list gives rest.
Species identically absent have zero source multiplicities and zero
rows by balance and can be dropped.

Identify the tangent space of this class with
$V=\R^4/\R\mathbf 1$ through $C=\Gamma\operatorname{diag}(a)$.
Put $r_i=k_i x^{\alpha_i}/a_i$, so $\dot x=Cr$.
In these coordinates the field is $[r]$ and its derivative is induced by
\[
 J=\sum_\ell x_\ell^{-1}(r\odot\alpha_\ell)c_\ell^\top,
 \qquad J\mathbf 1=0,\qquad \dot r=Jr ,
\]
where $\odot$ denotes coordinatewise multiplication and species rows
are written as columns. Fix a constant volume form on $V$. For a
transported tangent vector $v$ let $z$ be the covector obtained by
inserting $[r],v$ into its first two slots. Represent it in four
coordinates, so $z^\top\mathbf 1=z^\top r=0$. Differentiation gives
$\dot z=(\operatorname{tr}J)z-J^\top z$, since the trace on the
quotient is unchanged. Set
\[
 w=\frac{r\odot z}{\prod_\ell x_\ell^{m_\ell+M_\ell}},
 \qquad \mathbf 1^\top w=0 .
\]
We claim $\|w\|_1$ is nonincreasing.

Fix a row $c=c_\ell$ and omit its common positive factor
$1/x_\ell$. Split $\alpha_\ell$ as $m_\ell\mathbf 1$ plus the
$M_\ell-m_\ell$ binary upper level indicators $\mathbf 1_A$ above
$m_\ell$. Assign $2m_\ell$ of the denominator exponent to the
constant part and one to each indicator. The constant part cancels because
the trace and the derivative of $r$ each give $m_\ell c^\top r$
times $w$, and the transpose term vanishes by $\mathbf 1^\top w=0$.
For an indicator, $c_i\le0$ on $A$ and $c_i\ge0$ off $A$. Put
$d=\sum_{i\in A}(-c_i)r_i$ and $b=\sum_{i\notin A} c_i r_i$.
The resulting generator on $w$ is
\[
 Lw=-d\mathbf 1_A\odot w-b\mathbf 1_{A^c}\odot w
        -(c\odot r)\sum_{i\in A}w_i .
\]
Indeed the trace contributes $-d$, while the logarithmic derivatives
of the numerator rates and denominator give
$-(b-d)\mathbf 1_{A^c}$.

For small $s>0$, $I+sL$ does not increase the norm on the
zero-sum subspace. It suffices to test $e_i-e_j$, since pairing positive
and negative masses expresses every zero-sum vector as a positive
combination of such differences without any loss of norm.
On the same side of $A$ the difference is scaled by $1-sd$ or
$1-sb$. Across the cut take $i\in A$, $j\notin A$. Its image has norm
at most $2-s(d+b)+s\|c\odot r\|_1=2$.
Adding the resulting nonpositive upper directional derivatives
by subadditivity proves the claim.

Ruelle's entropy inequality for smooth maps yields a positive Lyapunov
exponent on the class. The flow direction has exponent zero by
recurrence and boundedness, so wedging a vector of positive exponent
with the field gives positive exponent in the exterior square by
Oseledets' theorem. On a recurrent subsequence tending to the
initial positive point the diagonal rescaling from $z$ to $w$ and
its inverse stay bounded, contradicting the claim.
The smooth theorems apply after cutting off outside a neighborhood
of the compact support in its affine class.
\end{proof}

\subsection{Which conserved networks can use two quadratic reactions?}
\label{app:conservative-pairs}
Assume henceforth four species, four reactions, a strictly positive
conservation vector $m$, and complexes of size at most two.
Suppose exactly two sources are quadratic. As in the proof of
Theorem~\ref{thm:conservative-two-sources}, positive entropy
requires four distinct sources, rank three, a positive circuit
and an interior nonperiodic recurrent generic orbit. Write $A,B$
for the unary sources. The other species $C,D$ must both occur
among the reactants. We shall obtain the five pairs listed in
Corollary~\ref{cor:conservative-lists}. The letters for the species
also denote their concentrations.

\begin{theorem}[Two mixed sources with a common unary reactant]
Under the same conservation and molecularity assumptions the source
list $A,B,A+C,A+D$ has zero entropy at every choice of products and
positive rates.
\end{theorem}
\begin{proof}
Suppose otherwise and take the interior recurrent orbit and positive
kernel relation as above. Project the four columns onto $B,C,D$,
writing the resulting matrix as $[g\mid K]$ in source order.
The projection is injective on the stoichiometric space by conservation,
so $K$ is invertible. Here $g\ge0$, the off-diagonal entries of $K$
are nonnegative integers, and $Kh=-g$ for some $h>0$.
Every diagonal entry is negative, since a nonnegative one would force
a zero row. Each is therefore $-1$.

The directed graph of $K+I$, with columns as tails, is acyclic.
Indeed $h_i\ge h_j$ on an edge $j\to i$. Around a cycle all these
inequalities become equalities, forcing unit edge weights and no other
incoming edges to the cycle vertices. Their rows of $K$ then sum to
zero. Moreover every vertex is reachable from the support of $g$,
by following incoming edges backwards in $h=g+(K+I)h$.

Normalize the conserved weight of $A$ to one. In reverse topological
order the weights of $B,C,D$ are positive integers. Each equals the
weight of its corresponding product less the number of copies of
$A$ in its source. Thus the product from $A$ is a single species.
Use rates $a,b,r,s$ in source order and the clock $\dd u=A\,\dd t$.
If $A$ produces $C$, then $C$ has no incoming graph edge by reachability
and acyclicity. Consequently $\dd C/\dd u=a-rC$, forcing constant $C$
by recurrence. The same applies to $D$.

It remains that $A$ produces $B$ of weight one. Thus $B$ produces
a single species, say $D$ by reachability and symmetry. Now $D$ has
weight one and must feed $C$, the last vertex. The product from $A+C$
is $2A$, so $C$ also has weight one. The product from $A+D$ must be
$A+C$ or $2C$. Write $\delta=0,1$ respectively, $V=A+C$ and
$M=V+B+D$. The clock equations are
\[
 V'=s(M-V-B)-a,\qquad
 A'=r(V-A)-a-\delta s(M-V-B),\qquad B'=a-bB/A .
\]
Again reversing time and replacing $A$ by $-A$ makes all off-diagonal
derivatives nonnegative on the convex positive class. The same
projection argument excludes the orbit.
\end{proof}

\begin{theorem}[Distinct unary partners]\label{thm:distinct-unary-partners}
At the conservative minimum, with both sides of each reaction of
size at most two, the sources $A,B,A+C,B+D$ give zero time-one
entropy on every compact invariant set.
\end{theorem}
\begin{proof}
Suppose otherwise. Use the positive circuit and the interior
recurrent generic orbit from the preceding proof. Write $a,b,r,s$
for the rates in source order and $m_i$ for the conserved weights.
Each of $C,D$ occurs in only one source, so its reaction must
consume it strictly by balance. All source multiplicities are zero
or one. Thus Theorem~\ref{thm:reaction-transverse} applies unless
one of $A,B$ gains in its mixed reaction. By symmetry this gives
$A+C\to2A$ and $m_A=m_C$.

If the unary reaction from $A$ does not supply $D$, then
$\dot D=B(jb-sD)$ for the multiplicity $j$ of $D$ in the product
from $B$. Recurrence forces $D$ constant, giving a planar restriction.
Suppose therefore that $A$ supplies $D$. Unless $B+D\to2B$,
the unary loss of $B$ has to be compensated by $A\to B+D$.
Then $m_C=m_A=m_B+m_D$, so only $B+D\to C$ can supply $C$.
The columns from $A,A+C,B+D$ now sum to zero, contradicting
independence.

It remains that $B+D\to2B$, so $m_B=m_D$. The product from $A$
cannot contain both $C$ and $D$. Hence $B$ supplies $C$, and
$m_B\ge m_C=m_A\ge m_D=m_B$. The unary arrows are $A\to D$ and
$B\to C$. Set $U=A+C$ and $M=A+B+C+D$. Then
\[
 \dot U=bB-aA,\qquad
 \dot A=rA(U-A-a/r),\qquad \dot B=sB(M-U-B-b/s).
\]
Use stars for means under the phase average of the generic measure.
Integrating the logarithmic derivatives of $A,B$ along recurrent
times gives $C_*=a/r$, $D_*=b/s$, and averaging $\dot U$ gives
$aA_*=bB_*$. Put $I(x,y)=x-y-y\log(x/y)$. Along the orbit
\[
 \frac{\dd}{\dd t}\left[\tfrac12(U-U_*)^2+
  \frac ar I(A,A_*)+\frac bs I(B,B_*)\right]
 =-a(A-A_*)^2-b(B-B_*)^2 .
\]
Recurrence forces both squares to vanish identically, a contradiction.
\end{proof}

\begin{proposition}[A square and a mixed source]\label{prop:conservative-square-chain}
With sources $A,B,A+C,2D$ under the same hypotheses, positive
entropy requires $A+C\to2A$ and the unary product from $A$ must
contain $D$.
\end{proposition}
\begin{proof}
As before, $C,D$ are consumed at their sole source occurrences.
The only possible violation of Theorem~\ref{thm:reaction-transverse}
is $A+C\to2A$, so $m_C=m_A$. If $A$ supplies no $D$, it cannot
supply $C$ either, since $A\to C$ would reverse the mixed column.
It must therefore give only copies of $B$. Now $B$ must supply
$D$. Since $m_B\le m_A=m_C$, it cannot also supply $C$ or $A$.
Thus $B$ gives only copies of $D$, and $2D$ must supply $C$.

Rescale each concentration by its conserved weight, keeping the
same letters. The total $A+B+C+D$ is constant and the equations
take the form
\[
 \dot A=A(kC-a)+v sD^2,\qquad
 \dot B=aA+q sD^2-bB,\qquad \dot D=bB-sD^2 .
\]
Here $a,b,k,s>0$, with $sD^2$ the net mass loss rate of $D$,
and $q,v\ge0$ the fractions delivered to $B,A$ respectively.
In particular $q+v<1$. Write bars for stationary means and
$[\,\cdot\,]_T$ for averages up to recurrent times $T\to\infty$.
For $X=aA/(bB)$, $Y=bB/(sD^2)$ and $Z=sD^2/(aA)$, integration
of $\dot B/B$ and $\dot D/D^2$ gives
\[
 [X+q/Y]_T\longrightarrow1,\qquad [Y]_T\longrightarrow1.
\]
The endpoint terms vanish along the chosen returns to an interior
point. Jensen's inequality gives $\limsup [X]_T\le1-q$.
Since $XYZ=1$, H\"older's inequality gives
$[X]_T[Y]_T[Z]_T\ge1$. Consequently $\liminf[Z]_T\ge1/(1-q)$.
Integration of $\dot A/A$ gives $k\bar C\le a-va/(1-q)$.
Ordinary balance gives $(1-q)s\overline{D^2}=a\bar A$, hence
\[
 k\operatorname{Cov}(A,C)
 =\bar A\big(a-va/(1-q)-k\bar C\big)\ge0 .
\]
On the other hand $U=B+D$ satisfies $\dot U=aA-(1-q)sD^2$.
Averaging the derivatives of $U^2$ and $D^3$ gives
\[
 a\operatorname{Cov}(A,U)=(1-q)s\operatorname{Cov}(U,D^2),
 \qquad b\operatorname{Cov}(B,D^2)=s\operatorname{Var}(D^2).
\]
Since $\operatorname{Cov}(D,D^2)\ge0$, both $C$ and $U$ have
nonnegative covariance with $A$. Conservation forces
$\operatorname{Var}(A)=0$, excluding the recurrent orbit.
\end{proof}

\begin{theorem}[Three normalized models for the square chain]
\label{thm:conservative-square-models}
Under the hypotheses of Proposition~\ref{prop:conservative-square-chain},
positive entropy requires that, in concentrations multiplied by
their conserved weights, the equations have the form
\[
\begin{aligned}
 \dot A&=A(kC-a)+p bB,& \dot B&=sD^2-bB,\\
 \dot C&=(1-p-h)bB-kAC,& \dot D&=aA+h bB-sD^2 ,
\end{aligned}
\qquad a,b,k,s>0 .
\]
The possible fractions and necessary rate inequalities are
\[
\begin{array}{c|c|c}
 (p,h)&\text{product from }B&\text{necessary inequality}\\ \hline
 (0,0)& C\text{ or }2C & a>8b\\
 (1/2,0)& A+C & a>8b\\
 (0,1/2)& C+D & a>24b .
\end{array}
\]
Here $a,b$ are the original unary rates.
\end{theorem}
\begin{proof}
Normalize the conserved weights by $m_A=m_C=1$ and use the same
letters for the rescaled concentrations. Write
$x=aA$, $y=bB$, $z=sD^2$, where $z$ is the net rate of loss
of $D$ mass in the square reaction. Thus if its original rate
constant is $r$ and the product contains $j$ copies of $D$,
then $s=(2-j)r/m_D$. The rate of mass transfer from $C$ to $A$
is $kAC$. Write $E$ for expectation under the stationary phase
average of the recurrent generic orbit and $U=B+D$.
Every coordinate has positive variance, since constancy of one
along the orbit would give a planar restriction by conservation.
For a bounded scalar state function $L$ with continuous derivative
along the flow we use $E[\dot L\mid L]=0$, by averaging derivatives
of primitives of continuous functions of $L$.

\emph{The unary product from $A$.}
By Proposition~\ref{prop:conservative-square-chain} it contains
$D$. Suppose it is $B+D$. Then $m_B+m_D=1$, so $B$ can supply
only $D$, and $2D$ must supply $C$. Thus $m_B\ge m_D\ge1/2$,
giving $B\to D$ and $2D\to C$. Now
\[
 \dot A=A(kC-a),\qquad \dot B=x/2-y,\qquad
 \dot D=x/2+y-z .
\]
In particular $\operatorname{Cov}(x,C)=0$ by averaging $\dot A$
and integrating $\dot A/A$ up to recurrent times. Set $H=D-B$.
Since $\dot H=2y-z$, one has $E[z\mid H]=2bE[B\mid H]$.
At fixed $H$, $z=s(H+B)^2$ increases with $B$ on $D\ge0$.
Thus $\operatorname{Cov}(z,B)\ge0$ by conditioning on $H$,
as both the conditional covariance and the covariance of the
conditional means are nonnegative. From $\dot U=x-z$ we get
$\operatorname{Cov}(x,U)=\operatorname{Cov}(z,U)\ge0$.
This contradicts constancy of $A+C+U$.

\emph{A covariance restriction.}
Hence $A$ supplies only $D$, with $m_D\le1$. Let $p,h$ be the
fractions of the mass of $B$ delivered to $A,D$ respectively,
and $v,q$ the fractions of the net mass lost from $D$ delivered
to $A,B$ respectively. The equations become
\[
 \dot A=A(kC-a)+p y+v z,\qquad
 \dot B=qz-y,\qquad \dot D=x+h y-z.
\]
In particular $E y=qE z$, $E x=(1-hq)E z$, so $q>0$ and $hq<1$.
Use recurrent-time averages as in the preceding proposition.
Integration of $\dot B/B$ and $\dot D/D^2$ gives
\[
 [z/y]_T\longrightarrow 1/q,\qquad
 [x/z+h y/z]_T\longrightarrow1 .
\]
Jensen gives $\limsup[x/z]_T\le1-hq$. Apply Jensen to the
reciprocal and H\"older to $(x/z)(z/y)(y/x)=1$ to obtain
\[
 \liminf[z/x]_T\ge\frac1{1-hq},\qquad
 \liminf[y/x]_T\ge\frac q{1-hq}.
\]
Integrating $\dot A/A$ therefore yields
$kE C\le a-a(pq+v)/(1-hq)$. The right side equals
$kE[AC]/E A$ by ordinary balance. Consequently
\[
 \operatorname{Cov}(x,C)\ge0,\qquad
 \operatorname{Cov}(x,U)\le-\operatorname{Var}(x)/a<0 .
\]

Put $Y=y/q$, $P=\operatorname{Cov}(z,D)>0$,
$Q=-\operatorname{Cov}(Y,D)$. Then $E[z\mid Y]=Y$ by the
$B$ equation. Cauchy--Schwarz and Jensen give
\[
 E[zD]E[YD]\ge (E[D\sqrt{zY}])^2
 =s^{-1}(E[Y^{3/2}])^2
 \ge s^{-1}(E z)^3>(E z\,E D)^2 ,
\]
the strict step using $\operatorname{Var}(D)>0$.
Since $E Y=E z$, the arithmetic-geometric mean inequality gives
$P>Q$. From $\dot U=x-(1-h)y-(1-q)z$ we obtain
\[
 \operatorname{Cov}(x,U)=(1-q)P-q(1-h)Q
           +\frac{q(1-hq)}{b}\operatorname{Var}(Y).
\]
Here $\operatorname{Cov}(z,Y)=\operatorname{Var}(Y)$ by conditioning.
Negativity forces $q(1-h)>1-q$, hence $q>1/2$.
If the square reaction supplies $B$ and another species other
than $D$, that species has mass one unless it too is $B$.
In the former case $q=1-1/(2m_D)\le1/2$. Thus $q=1$, $v=0$.
Only the unary product from $B$ can supply $C$. Its possibilities
are those in the table. For $C+D$ one has
$1+m_D=m_B\le2m_D$, so $m_D=1$ and $h=1/2$.

\emph{Rate inequalities.}
Now $Y=y$. Put $X=x/(1-h)$, $R=\operatorname{Var}(X)$ and
$W=\operatorname{Var}(y)$. Since $\dot U=(1-h)(X-y)$,
\[
 -Q+W/b=\operatorname{Cov}(X,U)\le -(1-h)R/a .
\]
The $D$ equation gives $(1-h)\operatorname{Cov}(X,D)=P+hQ$.
Using $P>Q$ and $U=D+y/b$, we find
\[
 \sqrt{RW}\ge-\operatorname{Cov}(X,y)
 >\frac{2b}{a}R+\frac{1+h}{1-h}W .
\]
Both variances are positive. The arithmetic-geometric mean
inequality now gives $a>8b(1+h)/(1-h)$, as claimed.
\end{proof}

\begin{proposition}[A mixed source joining the unary species]\label{prop:conservative-disjoint-mixed}
Under the same conservation and molecularity hypotheses, positive
entropy for $A,B,A+B,C+D$ requires the following network up to
permutation and positive diagonal rescaling of concentrations.
\[
 A\to C,\qquad B\to D,\qquad A+B\to2A,\qquad C+D\to2B .
\]
\end{proposition}
\begin{proof}
Theorem~\ref{thm:reaction-transverse} and balance again require
a gain at the mixed source $A+B$, say $A+B\to2A$. Normalize
$m_A=m_B=1$. Both $C,D$ must be consumed by their sole source,
so both must be supplied by the unary arrows. Thus $m_C,m_D\le1$.
Neither unary arrow can point to the other unary species by
independence from the $A+B$ column. The product from $C+D$ uses
only $A,B$ and must supply $B$.

If this product has size two then $m_C+m_D=2$, so both weights
are one. The unary products are $C,D$ in some order. The product
$A+B$ from $C+D$ would give a dependence among these three
columns, leaving only $2B$. Otherwise $C+D\to B$ and
$m_C+m_D=1$. The unary products now have size two. Neither can
be $C+D$, since its column would sum with the $C+D$ column to
zero or the negative of the $A+B$ column. The unary products must
therefore be $2C,2D$ up to permutation and $m_C=m_D=1/2$.
Halving both concentrations $C,D$ gives the displayed system
with twice the rate for the last arrow.
\end{proof}

\begin{theorem}[A mass threshold for the two mixed sources]
\label{thm:conservative-mixed-threshold}
Give the displayed network of
Proposition~\ref{prop:conservative-disjoint-mixed} rates $a,b,r,s$
in that order. Write $M=A+B+C+D$ in those coordinates and set
\[
 M_0=\frac{a+b}{r}+2\sqrt{\frac{ab}{rs}} .
\]
For each fixed choice of positive rates there is $\eta>0$ such
that every recurrent trajectory with $M\le M_0+\eta$ is stationary.
In particular all these mass classes have zero time-one entropy.
At every positive equilibrium on any mass class, either all
eigenvalues within the class have negative real parts, one is
zero and the other two have negative real parts, or there is one
positive eigenvalue $h$ and both other real parts are below $-h$.
\end{theorem}
\begin{proof}
Use the coordinates and constants
\[
 x=rA/b,\quad y=rB/a,\quad (p,q)=r(C,D)/(ab),
 \quad k=sab/r,\quad t=k^{-1/2},\quad z=kpq .
\]
In the original clock, with primes denoting time derivatives,
\[
 x'=ax(y-1),\qquad y'=b(2z-(1+x)y),\qquad
 p'=x-z,\qquad q'=y-z .
\]
If $x=0$ then $p$ is nonincreasing. Recurrence forces $z=0$
throughout the orbit and then $y'= -by$ forces $y=0$.
For $x>0$ put
\[
 u=y-1,\qquad v=x-1,\qquad T=p+q,\qquad
 L=T+v/a+u/b=\frac{rM-a-b}{ab}.
\]
The positive equilibria satisfy $u=v=0$, $pq=t^2$ and $p+q=L$.
At such a point the linearization in $(v,u,p-q)$ on the class is
\[
 \begin{pmatrix}
 0&a&0\\
 -b(1+kT/a)&-2b-kT&-bk(p-q)\\
 1&-1&0
 \end{pmatrix}.
\]
Its characteristic polynomial $\lambda^3+c\lambda^2+d\lambda+e$
has $c=2b+kT$, $d=ab+2bkq$, $e=abk(p-q)$, so $cd>|e|$.
For $e>0$ there is no nonnegative real root and a root
$\alpha+i\beta$ with $\alpha\ge0$, $\beta\ne0$ would give
$e-cd=2\alpha((2\alpha+c)^2+d)\ge0$ by separating real and
imaginary parts. For $e=0$ the assertion follows by factoring.
For $e<0$ the unique positive root $h$ lies below $c$ by evaluation
at $c$. The remaining quadratic is
$\lambda^2+(c+h)\lambda+d+ch+h^2$. Translating
$\lambda=\mu-h$ gives positive linear and constant coefficients,
as required.

For the global estimate define
\[
 \begin{aligned}
 G&=\frac{uv}{2ab}+\frac{u^2}{4b^2}
       +\frac{x^2/2-\log x}{2a^2}+\frac{x-\log x}{2ab},\\
 W&=G-(L-3t)\left(\frac{\log x}{a}-q\right)
       +\frac{p-q}{a}+\left(\frac1a+\frac1b\right)\frac{\log x}{a}.
 \end{aligned}
\]
The equation for $y$ gives
$z-1=u'/(2b)+v/2+(1+x)u/2$. Multiply by $v/a+u/b$ and use
$v'=axu$ to obtain
\[
 (z-1)(L-T)=G'+\frac{v^2}{2a}+\frac{u^2}{2b}.
\]
Since $(\log x)'/a=u$ and $(p-q)'=v-u$, this yields
\[
 \begin{aligned}
 W'&=L-2t-\mathcal D,\\
 \mathcal D&=\frac{v^2}{2a}+\frac{u^2}{2b}
       +z(T-2t\sqrt z)+t(\sqrt z-1)^2(2\sqrt z+1).
 \end{aligned}
\]
The arithmetic-geometric mean inequality makes the third term
nonnegative. Equality $\mathcal D=0$ requires $x=y=1$ and
$p=q=t$. Thus for $L\le2t$ recurrence forces stationarity.

Suppose nonstationary recurrent trajectories exist with
$L\downarrow 2t$ from above. Their closures stay uniformly away
from $x=0$. Indeed the coefficient of $\log x$ in $W$ is
$1/(2a^2)+1/(2ab)+(3t-L)/a>0$ uniformly near the threshold.
All other terms are bounded there since mass is bounded.
A sufficiently low sublevel of $W$ therefore lies in $x<1/2$,
where $W'$ is strictly negative for all these classes sufficiently
near threshold. This forward invariant sublevel contains no
recurrent point and contains a uniform neighborhood of $x=0$
within $x>0$. On each compact invariant orbit closure both extrema
of $W$ occur at $W'=0$. The identity forces all such extremal
points to approach the unique threshold point with
$\mathcal D=0$. Hence the oscillation of $W$ tends to zero.
By continuous dependence every limit of points of the closures
lies on a trajectory with constant $W$ at threshold. It must be
that same point. Thus the whole closures shrink to it.

For clarity, the local exclusion needs only the splitting of the
threshold matrix into a simple zero and a stable plane. Use fixed
linear coordinates along this splitting and a norm on the plane
in which the stable linear flow contracts at rate $\alpha>0$.
Its square is the integral of the squared Euclidean norm of the
forward linear orbit from zero to infinity. For differences
$(\xi,\zeta)$ of two entire trajectories in the same nearby class
and in a sufficiently small convex neighborhood, the linearization
and mean value theorem give
\[
 |\xi'|\le\epsilon(|\xi|+\|\zeta\|),\qquad
 D^+\|\zeta\|\le-\alpha\|\zeta\|+\epsilon(|\xi|+\|\zeta\|),
 \qquad 4\epsilon<\alpha .
\]
Here $D^+$ denotes the upper right derivative. The cone
$\|\zeta\|\le|\xi|$ is forward invariant by the strict inequality
on its nonzero boundary. Outside it the stable difference would
grow exponentially backward, impossible for bounded entire orbits.
Thus projection onto the scalar coordinate is injective on each
such orbit closure. A nonstationary orbit cannot be periodic,
since a circle cannot inject continuously into the line. Its
scalar projection must then be strictly monotone by injectivity
and continuity, precluding recurrence. This contradicts the
shrinking closures. The entropy conclusion follows by recurrence
and the variational principle.
\end{proof}

\begin{proposition}[Spectral restriction for the square and the disjoint pair]
\label{prop:conservative-square-disjoint-spectrum}
For sources $A,B,2A,C+D$ at the conservative minimum, assume
rank three and a positive circuit. On the mass class no positive
equilibrium has a nonzero purely imaginary pair. If it has an
unstable real eigenvalue $h>0$ and a complex pair, their real
part is strictly below $-h$.
\end{proposition}
\begin{proof}
Use concentrations multiplied by their conserved weights. Fix a
positive equilibrium, writing $X,Y,P,Q$ for the reciprocals of
its four mass coordinates. Scale time so that the mass consumed
per unit time by $C+D$ there is one. Both $C,D$ are consumed
strictly at this sole occurrence by balance and rank. Their loss
fractions are $\rho,1-\rho$ and the gains of $A,B$ are
$\gamma,1-\gamma$. The equilibrium Jacobian is
\[
 \begin{pmatrix}
 -H&m&\gamma&\gamma\\
 f&-B_0&1-\gamma&1-\gamma\\
 g&n&-\rho&-\rho\\
 l&o&-(1-\rho)&-(1-\rho)
 \end{pmatrix}
 \operatorname{diag}(X,Y,P,Q).
\]
The first column records transfers from $A$ counted once for
the unary source and twice for the square, using the net loss
of $A$ if a copy is returned. The second records unary transfers
from $B$. Thus $H=f+g+l$, $B_0=m+n+o$, with nonnegative
transfers. Equilibrium balance gives
\[
 H\ge m+\gamma,\quad B_0\ge1-\gamma,\quad f\le2B_0,\quad
 g\le2\rho,\quad l\le2(1-\rho),\quad n\le\rho,\quad o\le1-\rho .
\]
Write $R=\rho P+(1-\rho)Q$, $K=HB_0-mf>0$,
$U=B_0\gamma+m(1-\gamma)$ and $V=H(1-\gamma)+\gamma f$.
Indeed equality in $HB_0\ge mf$ would leave no input for $C,D$.
The conserved total gives a zero on the quotient by the mass
plane. Summing principal minors therefore gives the coefficients
of the cubic $\lambda^3+c\lambda^2+d\lambda+e$ on that plane as
\[
 \begin{aligned}
 c&=HX+B_0Y+R,\\
 d&=KXY+X(HR-\gamma(gP+lQ))
              +Y(B_0R-(1-\gamma)(nP+oQ)),\\
 e&=XY(P-Q)(K\rho-Ug-Vn).
 \end{aligned}
\]
For the last identity the coefficients at $P,Q$ are opposite,
since $K=U(g+l)+V(n+o)$. Singular restriction to the plane
occurs precisely at $P=Q$. Indeed a kernel direction must induce
equal relative changes in all four rates of reaction, by the
one-dimensional circuit kernel. The sources $A,2A$ force this
change to be zero. Thus the first two mass variations vanish
and the other two must sum to zero both with weights $P,Q$ and
without weights. At $P=Q$ we have $d>0$ since
$H-\gamma(g+l)=V$ and $B_0-(1-\gamma)(n+o)=U$.

For $e>0$ interchange $C,D$ if needed so that $P>Q$. Then
\[
 0<K\rho-Ug-Vn\le B_0(H\rho-\gamma g).
\]
The $Y$ parenthesis in $d$ is nonnegative by the transfer bounds.
The $X$ parenthesis is $QV+(P-Q)(H\rho-\gamma g)$.
Consequently $d>0$ and $cd>e$ by $c>B_0Y$. A nonzero imaginary
pair would require $d>0$ and $e=cd$, impossible in all cases.

For $e<0$ there is a unique positive root $h$ by the coefficient
signs. Put $P\ge Q$ by relabeling. Since $H\ge\gamma$ and
$gP+lQ\le2R$, one has $d\ge-HXR\ge-c^2/4$.
Also $U\le B_0 H$ and $V\le3HB_0$ by the transfer bounds.
It follows that
\[
 |e|\le XY P(Ug+Vn)\le5HB_0XYR\le5c^3/27 .
\]
The cubic is therefore positive at $c$, so $h<c$. A complex
pair has real part $-(c+h)/2<-h$. These spectral restrictions
leave open real saddles and returns away from equilibria.
\end{proof}

\begin{corollary}[Source pairs and equilibrium counts]\label{cor:conservative-lists}
At exactly two quadratic reactions, only the following pairs of
quadratic sources remain possible for positive entropy, up to renaming
species so the unary sources are $A,B$. The right column parametrizes
all positive equilibria before fixing the mass class. Juxtaposition in
the left column denotes addition of molecules.
\[
\begin{array}{c|c}
 \text{pair}& (A,B,C,D)\\ \hline
 CC,CD & (at,bt,c\sqrt t,d\sqrt t)\\
 AC,DD & (at,bt,c,d\sqrt t)\\
 AC,CD & (at,bt,c,dt)\\
 AA,CD\ \text{or}\ AB,CD & (aT,bT,u,dT/u)
\end{array}
\]
Here $t,u>0$ vary freely. In the first three rows every mass above
the limiting mass at $t=0$ has exactly one positive equilibrium and
all lower masses have none, including the endpoint. In the last row
the counts below, at and above the minimum mass are $0,1,2$.
\end{corollary}
\begin{proof}
Both $C,D$ must occur. If they occur together the other quadratic
source is $CC,AC,AA$ or $AB$ up to symmetry. Otherwise their partners
give two squares, one square and one mixed source, or two mixed
sources with equal or distinct unary partners. Two squares give the order-preserving case of
Theorem~\ref{thm:conservative-two-sources}. The first two results
of this subsection exclude both choices of unary partners.

Divide the positive kernel generator entrywise by the rates to
obtain $(a,b,e,f)$ in the displayed source order. The four source
monomials must equal $t(a,b,e,f)$ at equilibrium, and conversely.
Thus $(c,d)$ in successive rows equals
$(\sqrt e,f/\sqrt e)$, $(e/a,\sqrt f)$ or
$(e/a,af/e)$. In the last row $d=f$ and $t=T=e/a^2$ or
$T=e/(ab)$ respectively. The mass assertions follow by strict
monotonicity in the first three rows and by minimizing a positive
linear combination of $u$ and $1/u$ in the last.
\end{proof}

\section{Can a rational change remove the trimolecular product?}
\label{app:rational}
The fused example of Corollary~\ref{cor:fused-pulse} answers the
reaction-count question. Its product constraint is a separate
issue. We allow a rational change of variables, even one that
is many-to-one, and an arbitrary positive change of time. We
shall see that a fully bimolecular four-reaction system cannot
map onto this example in that way. Here dominance means that
the image lies in no proper algebraic subset, or equivalently
that the three rational coordinate functions are algebraically
independent.

\subsection{Agreement on a chaotic set}
The first observation lets us work with polynomial identities even
if the proposed change is required only along chaotic trajectories.

\begin{lemma}\label{lem:chaotic-zariski}
Let $K$ be a compact invariant set of a smooth flow on an open subset
of $\R^3$. If the time-one map on $K$ has positive topological entropy,
no nonzero real polynomial vanishes on $K$.
\end{lemma}
\begin{proof}
Cut off the vector field smoothly outside a neighborhood of $K$ and
extend by zero to the three-sphere. Write $f=\phi_1$. By the variational
principle and ergodic decomposition there is an ergodic $f$-invariant
probability $\nu$ on $K$ with positive entropy. Almost everywhere the
flow direction is nonzero and has exponent zero, since its image under
$Df^n$ is the vector field at $f^nx$, bounded and recurrent to its
initial value along a subsequence. Ruelle's inequality for $f$ and
$f^{-1}$ gives one positive and one negative exponent.

At $\nu$-almost every $x$ the support of $\nu$ accumulates at $x$
within each of its one-dimensional local stable and unstable manifolds.
Indeed, take the increasing measurable partition $\xi$ subordinate to
unstable manifolds from \cite[Lemma~3.1.1 and Corollary~5.3]{LedrappierYoung1985}.
For its conditional probabilities $\nu_x^\xi$ the function
$I(x)=-\log\nu_x^\xi((f^{-1}\xi)(x))$ has integral $h_\nu(f)>0$.
By successive conditioning and invariance,
\[
 -\log\nu_x^\xi((f^{-n}\xi)(x))
       =\sum_{j=0}^{n-1}I(f^jx)\longrightarrow+\infty
\]
almost surely by the ergodic theorem. Thus the conditional measures
are nonatomic. They give full measure to the support of $\nu$, so
their typical points accumulate there in the intrinsic leaf topology
(each leaf is second countable). Apply the same argument to $f^{-1}$.

Put $S=\bigcup_{0\le t\le1}\phi_t(\operatorname{supp}\nu)\subset K$.
This set is invariant. If a polynomial $P$ vanishes on $S$, then for
each fixed $t$ the differential of $P\circ\phi_t$ at a typical $x$
annihilates both leaf directions by the accumulation just proved.
It annihilates the flow direction by invariance of $S$. The three
directions span, so $DP(\phi_t x)=0$. Continuity gives this conclusion
on the entire support for each $t$. Thus all first partial derivatives
vanish on $S$, contradicting minimal degree among nonzero polynomials
vanishing there.
\end{proof}

\subsection{The obstruction for the fused pulse}

\begin{theorem}[Obstruction to rational transport of the pulse]\label{thm:fused-pulse-rational-transport}
Let $a,b,c>0$ with $c(a-b)\le b^2$ and set
\[
 F(x,y,z)=\bigl(ax(z-1),\ b(z^2-y),\ c(y-xz)\bigr).
\]
No three-species mass-action field $G$ with at most four reactions
and at most two molecules on each side admits a dominant real
rational map $R$ such that
\[
                 DR\,G=\alpha\, F\circ R,\qquad \alpha>0
\]
on a nonempty open set in the regular domain of $R$. The same
holds for agreement just on a compact invariant set of $G$ with
positive time-one topological entropy in that domain.
\end{theorem}

In the family of Theorem~\ref{thm:fused-pulse-contact} the concentrations
$(X,Y,Z)=(qx,aqy,az)$ give this field with $b=1,c=q$. The inequality
holds both at $a=2$ and near the analytical contact at $a\to1$,
for sufficiently small $q$. The obstruction holds without the equal-coefficient
restriction. It leaves open the intrinsic dynamics of other
fully bimolecular networks.

\begin{proof}
Collinearity extends as a
rational identity by clearing denominators and, in the compact
case, using Lemma~\ref{lem:chaotic-zariski}. The proportionality
factor is nonzero generically since $R$ is dominant and the
agreement set cannot be contained in the inverse image of the
zero set of $F$.

\paragraph{Projective changes of the pulse.}
For any quadratic field used below with two coprime components
and nonradial leading part, the homogeneous wedges are primitive.
Indeed the common divisor of the three wedges involving the
homogenizing coordinate $s$ divides $s$, and nonradiality rules
out that factor. Here is why only invariant
planes can serve as infinity. Write $V=(0,V_1,V_2,V_3)$ for the
degree-two homogenization, $Y=MX$ for a projective change and
$\widetilde V(Y)=MV(M^{-1}Y)$. Invertible substitution and
$\bigwedge^2M$ preserve primitivity of $X\wedge V$. In the chart
$Y_0=1$ the three components
$\widetilde V_i-y_i\widetilde V_0$ are coprime. A common divisor
would also divide all remaining minors by subtraction, hence
after homogenization divide the primitive wedges. Any polynomial
field collinear with this triple is therefore a polynomial multiple
of it. Its cubic terms can vanish only if $Y_0$ divides
$\widetilde V_0$, the asserted invariance. In each resulting
chart with nonzero quadratic part, a quadratic representative is
unique up to a nonzero constant and an invertible affine change
of coordinates. We count monomials with nonzero vector coefficients,
each requiring at least one source.

The first two components of $F$ are coprime and its leading part
is nonradial. Its only finite invariant plane is $x=0$. Indeed
on $y=px+rz+l$ the $z^2$ coefficient of $\dot y-p\dot x-r\dot z$
is $b$. For a plane independent of $y$ the $y$ coefficient of
$\dot z$ leaves only a plane of constant $x$, necessarily zero.

In the original chart $DF$ has rank at least two everywhere,
by the independent $x,y$ columns. The span of the leading forms
is $\langle xz,z^2\rangle$. Thus four sources force two linear and
two quadratic monomials, with no constant. The new origin is an
equilibrium of rank two. The equilibria are $0$ and $(1,1,1)$,
the latter with determinant $-abc$, so the change is linear.
The square of the linear form $z$ uses at most two monomials,
forcing $z=\gamma Z$ after permutation. The support of $xz$ then
forces $x=\alpha_1 X+\delta Z$, and invertibility gives
$y=\rho X+\beta Y+\sigma Z$ with $\alpha_1\beta\gamma\ne0$.
The linear $X,Y$ columns are independent, so the $Z$ column
vanishes. The kernel of $DF(0)$ is the $z$-axis, giving
$\delta=\sigma=0$. The coefficient of $Z^2$ is now a nonzero
multiple of $(0,1,0)$. A negative coefficient would consume
absent $Y$ and a positive one would require at least three
product molecules.

With infinity $x=0$ use $(u,v,w)=(1/x,y/x,z/x)$ and time
multiplier $u$. The field is
\[
 \bigl(au(u-w),\ b(w^2-vu)+av(u-w),\ c(vu-w)+aw(u-w)\bigr).
\]
Its leading forms are independent by the $u^2,vw,uv$ coefficients.
Their sole projective zero is $[0:1:0]$, by setting $u=0$ or
$u=w$. There the derivative of the leading part has rank two
by the $u,w$ columns. Three supporting quadratic monomials
would require exactly two squares, since each missing square
gives an axis of zeros and three squares give none. With only
one mixed term the derivative at the missing axis has rank at
most one. A lower-degree term is also necessary since vanishing
of the first derivative row forces $u=w=0$, the second then
forces $v=0$ and the third has $w$ derivative $-c$. This
excludes all degree-one maps.

\paragraph{Reduction of the rational degree.}
For $d=\deg R\ge2$ write $Q=(Q_0,Q_1,Q_2,Q_3)$ for its
primitive homogeneous tuple and $U,V$ for the source and target
lifts with zeroth component zero. Collinearity and comparison of homogeneous degrees give
\[
 Q\wedge DQ\,U=h\,Q\wedge V(Q),\qquad \deg h=1-d .
\]
The reduced denominator of $h$ has degree at least $d-1$.
At a generic point of each pole divisor of order $e$, choose
a nonvanishing $Q_j$. Write $P$ for the target ratios in
that chart, $A$ for the chart field and $\delta$ for the source
chart derivative. Then $A(P)=L\delta P$ with $L=1/(hQ_j)$
of order $e$. In particular the image is singular. Taking the
trace after differentiation gives
\[
 (\operatorname{div} A)(P)=L\left(\operatorname{div}\delta+
             \frac{\delta(\det DP)}{\det DP}\right)+\delta L .
\]
The determinant is generically nonzero by dominance. Its
logarithmic derivative has at most a simple pole, and none on a
tangent divisor. Thus nonzero target trace forces a simple
transverse pole. Suppose such a divisor has constant image $p$.
Use local complex analytic flow coordinates $(t,z_1,z_2)$ near a
generic smooth point of the divisor, taking it as $t=0$ and
$\delta=\partial_t$. Write
\[
 A(P)=L(t,z)\partial_tP,\qquad
 L=\kappa(z)t+O(t^2),\qquad \kappa(z)\ne0.
\]
Since $P(0,z)=p$, comparison of the first nonzero coefficient
of $P-p$ in $t$, of locally generic order $m$, makes $m\kappa(z)$
an eigenvalue of $J=DA(p)$. Shrinking the neighborhood,
$\kappa$ is constant by finiteness of the spectrum. Set
\[
 s=t\exp\!\left(\int_0^t
      \left(\frac{\kappa}{L(u,z)}-\frac1u\right)\dd u\right).
\]
The integrand is regular and $L\partial_t=\kappa s\partial_s$.
The three columns of $M=(sP_s,P_{z_1},P_{z_2})$ vanish at $s=0$
and satisfy
\[
 \kappa s\partial_s M=DA(P)M .
\]
Dominance in characteristic zero gives generic full rank of $DP$.
Consequently one may fix $z$ with $\det M$ not identically zero in
$s$. A column of order $n$ has leading vector in the eigenspace
of $J$ for $n\kappa$. If the leading vectors are dependent, there
is a dependence within some group of equal orders, since distinct
eigenspaces form a direct sum. A constant invertible column operation
then raises one order while preserving the differential equation.
This terminates since the sum of orders is bounded by the order of
$\det M$. The resulting leading vectors give an eigenbasis of $J$,
with all eigenvalues positive integer multiples of $\kappa$.

Both finite singularities have nonzero trace. The origin has a
zero eigenvalue, and the positive equilibrium has polynomial
$t^3+(b+c)t^2+c(a-b)t+abc$. Three negative real roots would
require $(b+c)(a-b)>ab$, contrary to the hypothesis. In the
chart $z=1$ the field in $(s,x,y)$ is
\[
 (sB,\ x[a(1-s)+B],\ b(1-ys)+yB),\qquad B=c(x-ys).
\]
At infinity its only singular point is $(0,-a/c,b/a)$.
The derivative is lower triangular with all diagonal entries
$-a$ and $(3,2)$ entry $cb/a$, hence is not diagonalizable.
On the remaining line $s=z=0$, wherever $x\ne0$ use the
reciprocal chart above. There the trace is $-c$, but a simple
transverse pole is impossible since $L\delta u/u=a(u-w)$
would have nonzero limit on the left and zero on the right.
This also excludes nonconstant generic images in the line.

All poles therefore map to $[0:0:1:0]$. In the chart $y=1$
the pulled-back ratios $(u,v,w)=(s/y,x/y,z/y)$ vanish there
and satisfy
\[
 L\delta u/u=b(u-w^2),\qquad
 L(\delta v/v-\delta u/u)=a(w-u),\qquad
 L\delta w=c(u-vw)+bw(u-w^2).
\]
At a transverse divisor the first right side has order exactly
$e-1$, the second at least $e-1$. Thus $e>1$, both $u,w$ have
order at least $e-1$ by subtraction and $u$ has order exactly
$e-1$. This contradicts the third equation, where only $cu$
has this order. At a tangent divisor the same first two bounds
with $e$ in place of $e-1$ imply that $u,w$ have order at
least $e$. The third then gives order at least $e+1$ for $u$.
Summing the latter bound for $Q_0$ with divisor degrees as
weights leaves exactly one linear factor $q_0$, necessarily
real up to scaling, with $Q_0\propto q_0^d$, $h\propto q_0^{1-d}$.

In the chart $q_0=1$, the polynomial coordinates $(X,Y,Z)$
of $R$ have degrees at most $d-1,d,1$, respectively, with
$Y$ of degree exactly $d$ and $Z$ nonconstant. The multiplier
$hQ_0$ is constant there. Rescale time to obtain the target
equations exactly. The cubic part of the source chart field
is radial times a quadratic form and must vanish by Euler's
identity applied to the highest degree in $\dot X=aX(Z-1)$.
Now $D=Y-XZ=\dot Z/c$ has degree at most two and
\[
 X[\dot Z+aZ^2+(b-a)Z]=bZ^2-bD-\dot D .
\]
If $d\ge3$, then $\deg X=d-1$. The bracket cannot depend only
on $Z$, since $X,Y,Z$ are independent. The right side has
degree at most three, forcing $d=3$ and an affine bracket.
Then $D_2=-(a/c)Z_1^2$ in leading parts, so the cubic on the
right is a multiple of $Z_1^3$. The bracket's linear part is
proportional to $Z_1$, a contradiction.

\paragraph{Quadratic maps.}
Use affine coordinates $X,Z,v$ and write $Y=kv^2+Mv+J$
with $M$ affine in $X,Z$ and $J$ at most quadratic. If $k\ne0$,
complete the square so $M=0$. On $v=0$ we obtain
\[
 aX(Z-1)J_X+c(J-XZ)J_Z=b(Z^2-J).
\]
For $J_2=AX^2+BXZ+CZ^2$, comparing $Z^3,XZ^2,X^2Z$
successively gives $2cC^2=0$, $aB=0$, $2aA=0$.
An affine graph cannot supply the $bZ^2$ term. When $k=0$
and $M$ is constant, the additional $M\dot v$ has degree
at most two so the same cubic comparison contradicts $\deg Y=2$.

For nonconstant $M$, comparing the coefficient of $v$ and
the constant term along $M=0$ gives $\dot M=0$ there and
the graph equation above restricted to this line. If $X$ is
constant it must vanish, and $cJJ_Z=b(Z^2-J)$ admits no
polynomial of degree at most two by comparing degrees.
For $Z=mX+n$ with $m\ne0$, tangency gives
$J=XZ+(ma/c)X(Z-1)$ on the line. Its derivative along the
line has a cubic term unless $m=-c/a$. The points at $X=0$
and $Z=1$ are equilibria, forcing $n=0$ and $m=1$, impossible.
For constant $Z$ one has $J=XZ$ and the point at $X=0$ forces
$Z=0$. Hence $Y$ is divisible by $Z$, and after an affine choice
of $v$ the map is $Y=Zv$. The source chart field is
\[
 N=\bigl(aX(Z-1),\ cZ(v-X),\ b(Z-v)-cv(v-X)\bigr).
\]

\paragraph{All charts for the remaining field.}
The first two components of $N$ are coprime and the leading
part is nonradial. A finite invariant plane independent of $v$
is $X=0$ or $Z=0$ by the second component. Substitution of
$v=pX+rZ+l$ gives $-2cr^2=0$ from $Z^2$, then $-ap=0$
from $XZ$, while constant $v$ is impossible. The original source
chart must be among these two choices of infinity and the current
one, up to affine transformation and constant multiplier.

In the current chart the three leading forms are independent.
The derivative never vanishes since $a(Z-1)$ and $cZ$ cannot both
vanish. The equilibria $0,(0,0,-b/c),(1,1,1)$ all have derivative
rank at least two, by the $(X,v)$ principal minors at the first
two and the local conjugacy at the last. Thus neither a constant
alone nor one linear monomial alone can account for all lower
degrees, since these would require a point of zero derivative
or an equilibrium of derivative rank at most one.

For infinity $Z=0$ take $(u,x,w)=(1/Z,X/Z,v/Z)$, giving
\[
 \bigl(-cu(w-x),\ ax(1-u)-cx(w-x),\
               bu(1-w)-2cw(w-x)\bigr).
\]
The $x^2,w^2$ coefficients give independence of the three
leading forms. A zero derivative would force $u=0,w=x$ by
the first row, then $x=0$ by the $w$ derivative of the second
row, whose $x$ derivative is then $a$. The equilibria are
$0,(0,-a/c,0),(1,1,1)$. At the first two the minors in rows
$(2,3)$ and columns $(x,u)$, and in rows $(1,2)$ and columns
$(u,x)$, respectively, are nonzero. The last is nonsingular
by local conjugacy. Thus again at least two lower-degree
monomials are needed.

For infinity $X=0$ take $(u,z,w)=(1/X,Z/X,v/X)$, giving
\[
 \bigl(au(u-z),\ cz(w-1)-az(z-u),\
               bu(z-w)-cw(w-1)-aw(z-u)\bigr).
\]
The derivative cannot vanish since the first row forces
$u=z=0$, the second then $w=1$, and the $w$ derivative of
the third is then $-c$. The leading forms are independent by
their pure squares. They have no common projective zero.
Indeed $u=z\ne0$ forces $w=0$ and then $bz^2=0$, whereas
$u=0$ forces either $z=w=0$ or $z\ne0$, $cw=az$ and
$-2awz=0$. Thus three supporting quadratic monomials would
all have to be squares. But if $(lu+pz+rw)^2$ is in the
span, comparing the pure squares and $uz$ gives
$(l+p)^2+br^2/c=0$. Over the reals $r=0$, $l=-p$, and
the $zw$ coefficient then gives $p=0$. This excludes the
last chart and proves the theorem.
\end{proof}

\section{Checking the computer-assisted proofs}
\label{app:artifacts}

The verification archive contains the inputs and programs selected for
this article. It omits the development tree and the exploratory searches.
In the distribution directory, alongside the PDF and
\path{verification.tar.gz}, run \texttt{shasum -a 256 -c SHA256SUMS}.
Extract the archive and run the commands below in
\path{verification/main/}, where the Makefile and license are located.

\paragraph{Stored certificates.}
With uv and Python 3.14, \texttt{make quick} checks the reaction counts,
the crossing tests, the composition of the homoclinic enclosures,
the covering certificate, the two 27a transcripts and the short loop.
With SageMath 10.9, \texttt{make audit} adds the boundary coverage
and algebra checks. These commands do not reintegrate the flows.
In particular, checking coverage establishes that the saved reports
account for every prescribed cell. It relies on the interval enclosures
in those reports.

\paragraph{Long replays.}
The command \texttt{make check} adds three computations to the audit.
Run \texttt{make grazing} for the rational inclination, endpoint,
source and tail checks, \texttt{make basin} for the transport covers,
and \texttt{make cycles} for the trapping polygons and period counts.
The interval programs require Clang with C++20, pkg-config, MPFI,
thread-safe MPFR and GMP.

\paragraph{Fresh CAPD integrations.}
Use a Clang build of CAPD 6.1.0 with the NATIVE interval backend
at revision\par
\noindent\path{731079217a9254ea2948d742df2b170895effe7f}.\par
Set \path{CAPD_CONFIG} to the absolute path of \path{capd-config}.
For 27a, set \path{CAPD_SOURCE_COMMIT} to the actual source revision
if the checkout cannot be detected. A failed rounding self-test
invalidates a run. The following targets use \texttt{clang++}.
\begin{itemize}
\item \texttt{make contacts} checks both tangencies, the saddle and
determinant estimates, and the direct and higher-order checks for 27a.
\item \texttt{make square-replay} reintegrates the horseshoe and
trapping rectangle for 27a and checks the second chart.
\item \texttt{make cs6-replay} computes the CS6 period-four orbit,
local invariant manifolds and homoclinic core.
\item \texttt{make covering-replay} runs the CS6 covering calculation
from the chain specification. It prints fresh results and leaves
the archived certificate unchanged.
\end{itemize}

\paragraph{Trusted computing base.}
Every validated ODE, event, and variational enclosure behind
Theorems~\ref{thm:validated-period-four}, \ref{thm:validated-homoclinic}
and~\ref{thm:rate-box-horseshoe}, Lemma~\ref{lem:core-graphs}, and
the covering construction comes from
CAPD~6.1.0. Independent algebra audits recompute finite consequences of
those enclosures; they do not independently verify CAPD's flow layer.
The boundary calculation of Proposition~\ref{prop:boundary-trapping}
has instead been replayed by a structurally independent interval-Taylor
implementation. The analytical theorems use written proofs; their algebra
audits provide additional checks, not numerical substitutes for those proofs.

The basin calculation combines the analytical reductions with
two validated integrations. The first replays
\path{data/basin_transport.json} with \path{code/check_basin_transport.py}
and \path{code/reverse_transport.cpp}. The second uses
\path{code/independent_basin.cpp} and \path{data/independent_basin.json}.
They share the analytical bounds, local block and comparison argument.
Their covers, propagation schemes and exit-face tests differ.
The three parameter records and their producers are specified in
Theorem~\ref{thm:rate-box-horseshoe}. Table~\ref{tab:artifacts}
lists the central-rate homoclinic, trapping and entropy artifacts.
For the inner period counts, \path{data/four_cycle.json} records
the slice and return calculation, and
\path{code/check_eight_complete.cpp} verifies the complete
eight-step cover in Theorem~\ref{thm:eight-flip}.
The algebra of the analytical three-species construction is independently
audited by \path{code/sage/check_lotka_volterra_realization.py};
its return proof uses no numerical ODE enclosure.
The chart identities, threshold algebra, and escape-box controls in
Appendix~\ref{app:forward-completeness} are independently audited by
\path{code/sage/check_infinity_compactification.py}; this checks the algebra
of the analytical proof and uses no numerical ODE enclosure.

\begin{table}[ht]
\centering
\small
\caption{Proof artifacts; paths omit the \texttt{code/sage/} prefix where
unambiguous.}
\label{tab:artifacts}
\begin{tabular}{@{}p{0.17\textwidth}p{0.33\textwidth}p{0.42\textwidth}@{}}
\toprule
Claim & Producer & Independent checker \\
\midrule
Thm.~\ref{thm:validated-period-four}, Lem.~\ref{lem:core-graphs}
 & \path{code/capd/verify_period4.cpp},
   \path{verify_local_manifolds.cpp}
 & \path{check_component_algebra.py} \\[2pt]
Thm.~\ref{thm:validated-homoclinic}
 & \path{code/capd/verify_homoclinic_core.cpp}
 & \path{check_krawczyk_payload.py} on \path{cs6_krawczyk_payload.json},
   with \path{negative_controls.py} \\[2pt]
Composition of the three CAPD components
 & \path{code/capd/horseshoe_certificate.json}
 & \path{code/capd/check_horseshoe_composition.py} \\[2pt]
Prop.~\ref{prop:return-discriminants}
 & \path{generate_stable_terminal_source_certificate.py};
   \path{data/grazing_{endpoint,source,tail}_certificate.json}
 & \path{check_stable_terminal_source_certificate.py};
   \path{code/check_grazing_inclination.py} and the three
   \path{code/check_grazing_*_certificate.py} \\[2pt]
Thm.~\ref{thm:cs6-short-loop} (factor for $P^4$)
 & \path{code/capd/verify_covering_chain.cpp} on
   \path{code/capd/covering_chain_spec.json}, emitting
   \path{data/two_symbol_certificate.json}
 & \path{code/sage/check_covering_chain_spec.py} on the spec; the certified
   return times are the verifier's own output. The exact downstream audit is
   \path{code/check_covering_certificate.py}, with canonical claim
   \path{data/covering_entropy_claim.json}, followed by
   \path{code/check_short_loop.py} on \path{data/short_loop.json} \\[2pt]
Prop.~\ref{prop:boundary-trapping}
 & \path{data/boundary_edge{0,1,4}_certificate.json},
   \path{data/boundary_edges23_certificate.json}
 & \path{code/check_boundary_coverage.py} invokes the unchanged pinned
   \path{check_boundary_edges014_certificate.py} and
   \path{check_boundary_edges23_certificate.py}, against the replay-shard
   coverage reports under \path{data/boundary_edges014/*_replay/} and
   \path{data/boundary_edges23_replay/} \\
\bottomrule
\end{tabular}
\end{table}

The 130-component solve deliberately labels itself conditional on the local
graph theorem, and its own output records the composition gate as open. The
local component discharges precisely that condition on a shared compile-time
coordinate header, and
\path{code/capd/check_horseshoe_composition.py} recomputes the interface in
exact rational arithmetic: recorded digests against the files on disk, header
constants against every certificate, $\rho_{\rm global}\le\rho_{\rm local}$,
$L_{\rm global}\ge L_{\rm local}$, containment of the certified graph values in
the global assumption, nesting of the three interval-Newton enclosures of $q$,
the endpoint parameters inside the certified graph domain with $a_0>0$, and
strictness of the Krawczyk bounds. Twelve negative controls, one per interface
quantity, are required to fail closed.
For edges $0,1,4$, the coverage checker translates historical paths
in temporary copies of the reports. For edges $2,3$, it compares
each report directly with the current payload and checker.
For a fresh boundary calculation, the two boundary programs in
Table~\ref{tab:artifacts} describe the cell ranges in their
\texttt{--help} output.
The independent Sage checkers run at 200-bit MPFI (130-dimensional Krawczyk and
component algebra, with nine negative controls) and 220-bit MPFI (boundary
replay); the standard-library checkers use exact rational interval arithmetic
and are part of the proof.

\clearpage
\section*{Declarations}
\subsection*{Use of artificial intelligence}
During preparation of this work, the author used Fable (Claude Code),
Astra (OpenAI Codex) and Deep Review (Google) to assist with exploration,
manuscript revision and verification code. After using these tools, the
author reviewed and edited the content as needed and takes full
responsibility for the content of the publication.

\subsection*{Competing interests}
The author declares no conflict of interest.

\subsection*{Data and code availability}
The reserved Zenodo DOI for the article and its verification archive is
\href{https://doi.org/10.5281/zenodo.25833637}{10.5281/zenodo.25833637}.
Appendix~\ref{app:artifacts} describes the archive and distinguishes
checks of the stored certificates from fresh integrations.

\end{document}